\documentclass[a4paper]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{float}
\usepackage[hypertexnames=false]{hyperref}
\usepackage{doi}
\usepackage{adjustbox}
\allowdisplaybreaks[2]
\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{conjecture}[thm]{Conjecture}
\newtheorem{remark}[thm]{Remark}
\newcommand{\C}{\mathbb C}

\newcommand{\R}{\operatorname{Re}}
\newcommand{\I}{\operatorname{Im}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\step}[2]{\medskip\par\noindent\textbf{Step #1: #2.} }
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Borcea's variance conjecture for complex polynomials},pdfauthor={}}
\title[Borcea's variance conjecture]{Borcea's variance conjecture for complex polynomials}
\author[T.~Zhang]{Teng Zhang}

\address{School of Mathematics and Statistics, Xi'an Jiaotong University, Xi'an 710049, P. R. China}
\email{teng.zhang@stu.xjtu.edu.cn}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
We prove that every zero of a complex polynomial of degree at least two has a critical point at distance at most the mean deviation of the zeros. This establishes Borcea's $r$-variance conjecture for all $1\le r\le\infty$.
\end{abstract}

\maketitle
\raggedbottom

\section{Introduction}
\subsection{Borcea's variance conjecture}
The classical Sendov conjecture states that if all zeros of a polynomial
$p$ of degree $n\ge2$ lie in the closed unit disk, then for
every zero $a$ of $p$, there exists a critical point $\zeta$
of $p$ such that $|a-\zeta|\le1$.
This long-standing conjecture was recently proved by Mazur~\cite{Maz26},
and a streamlined exposition of the proof was subsequently
given by Tao on his blog \cite{Tao26}. More recently, building on
Tao's framework \cite{Tao26}, the author \cite{Zha26c} obtained a
new proof of Sendov's conjecture that requires no computer-assisted
verification. The establishment of stronger variants of Sendov's
conjecture has also attracted considerable attention, notably
Schmeisser's conjecture \cite{Zha26b} and the Tang--Zhang
conjecture \cite{Zha26d,Zha26e}.

Let $p$ be a complex polynomial of degree $n\ge 2$ with zeros
$z_1,\ldots,z_n$, counted with multiplicity. For $0<r\le\infty$,
the $r$-variance of $p$ is defined by
\begin{equation*}
 \begin{split}
 \sigma_r(p)&=\inf_{c\in\C}
 \left(\frac{1}{n}\sum_{i=1}^{n}|z_i-c|^r\right)^{\frac{1}{r}}
 \qquad(0<r<\infty),\\
 \sigma_\infty(p)&=\inf_{c\in\C}\max_{1\le i\le n}|z_i-c|.
 \end{split}
\end{equation*}
By the monotonicity of power means, we have
\[
\sigma_r(p)\le \sigma_s(p)
\qquad (0<r<s\le\infty).
\]

Certain values of $\sigma_r(p)$ are of particular importance;
see \cite[\S 2]{KPPSS11}.
The quantity $\sigma_1(p)$ is called the \emph{mean deviation}
of the zero set of $p$. For $r=2$, an elementary calculation
shows that the minimizing center is the centroid
$c_p=\frac{1}{n}\sum_{i=1}^{n} z_i$, and hence
\[
\sigma_2(p)^2
=\frac{1}{n}\sum_{i=1}^{n} |z_i-c_p|^2.
\]
Thus $\sigma_2(p)^2$ is the variance of the zeros of $p$, while
$\sigma_2(p)$ is their standard deviation. For $r=\infty$,
$\sigma_\infty(p)$ is called the \emph{Chebyshev radius} of the
zero set of $p$; equivalently, it is the radius of the smallest
closed disk containing all the zeros of $p$. A minimizing
center in the definition of $\sigma_\infty(p)$ is called a
\emph{Chebyshev center} of the zero set.

Motivated by his work on Sendov's conjecture
\cite{Bor96a,Bor96b,Bor98,Bor06,Bor07},
Borcea proposed a family of conjectures in which the radius
of the smallest disk containing the zeros is replaced by
their $r$-variance; see \cite[Conjecture~1]{KPPSS11}.

\begin{conjecture}[Borcea's $r$-variance conjectures]\label{conj:borcea}
Let $p$ be a complex polynomial of degree $n\ge 2$ and let
$1\le r\le\infty$. For every zero $a$ of $p$, there exists
a critical point $\zeta$ of $p$ such that
\[
    |a-\zeta|\le \sigma_r(p).
\]
\end{conjecture}

\begin{remark}
Since $\sigma_r(p)$ is nondecreasing in $r$, the case $r=1$
is the strongest form of Conjecture~\ref{conj:borcea}, whereas
the limiting case $r=\infty$ is the weakest and is equivalent
to Sendov's conjecture.
\end{remark}
\begin{remark}
Conjecture~\ref{conj:borcea} no longer holds for $0<r<1$.
Indeed, consider $p(z)=z(z-1)^{n-1}$. The distance from
the zero $0$ to the nearest critical point of $p$ is $1/n$,
whereas
\[
    \sigma_r(p)\le n^{-1/r}<\frac1n.
\]
Moreover, if $\zeta$ is a critical point of $p$ nearest to $0$, then
\[
    \frac{|\zeta|}{\sigma_r(p)}
    \ge n^{1/r-1}\to\infty
    \qquad\text{as }n\to\infty.
\]
Consequently, for $0<r<1$, there is no constant $C_r$
independent of the degree $n$ such that the inequality
$|a-\zeta|\le C_r\sigma_r(p)$ holds for every polynomial $p$
and every zero $a$ of $p$. Thus the range $1\le r\le\infty$
in Conjecture~\ref{conj:borcea} is optimal.
\end{remark}

The known results concerning Conjecture~\ref{conj:borcea}
are summarized in Table~\ref{tab:borcea}.
\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{|c|l|c|}
\hline
Upper bound & \multicolumn{1}{c|}{Hypotheses} & Reference \\
\hline
$\sigma_1(p)$
& $n\le3$
& Borcea \cite{KPPSS11} \\

$\sigma_1(p)$
& $n=4$
& Schubr \cite{Sch26} \\

$\sigma_1(p)$
& At most three distinct zeros
& Eriksson \cite{Eri26}, Schubr \cite{Sch26} \\

$\sigma_1(p)$
& \shortstack[l]{All zeros lie on a circle\\
centered at their centroid}
& Eriksson \cite{Eri26} \\
\hline

$\sigma_2(p)$
& At most three distinct zeros
& Khavinson et al. \cite{KPPSS11} \\

$\sigma_2(p)$
&  $n\ge2$
& Bouthat--Fallat \cite{BF26}, Zhang \cite{Zha26a} \\
\hline

$\dfrac{\sigma_2(p)}{\sqrt{n-1}}$
& All zeros are real
& Borcea \cite{KPPSS11} \\

$\begin{gathered}
 \left[1+2\left(1+16\sum_{j=1}^{n-1}\frac{1}{j}\right)^{1/r}\right]\sigma_r(p)
 \end{gathered}$
& $1\le r\le2$
& Eriksson \cite{Eri26} \\
\hline
\end{tabular}
\vspace{0.1in}
\caption{Known cases and refinements of
Conjecture~\ref{conj:borcea}.}
\label{tab:borcea}
\end{table}

In this paper, we prove the strongest form of
Conjecture~\ref{conj:borcea}, namely the case $r=1$,
thereby establishing Borcea's $r$-variance conjectures
in full generality.

\begin{thm}\label{thm:main}
Let $p$ be a complex polynomial of degree $n\ge2$.
For every zero $a$ of $p$, there exists a critical
point $\zeta$ of $p$ such that
\[
    |a-\zeta|\le \sigma_1(p).
\]
In particular, Conjecture~\ref{conj:borcea} holds for
all $1\le r\le\infty$.
\end{thm}

\subsection{Notation}\label{subsec:borcea-notation}

Let $z_1,\ldots,z_n$ be the zeros of $p$ and let
$\zeta_1,\ldots,\zeta_{n-1}$ be the zeros of $p'$, in both cases
counted with multiplicity. A multiple zero of $p$ is already a
critical point, so we fix a simple zero $a$ and label it $z_n$.

A \emph{geometric median} of the zeros is a point at which
\[
 c\longmapsto \frac1n\sum_{i=1}^n |z_i-c|
\]
attains its minimum $\sigma_1(p)$. A minimum exists because the
function is continuous and tends to infinity as $|c|\to\infty$.
Since $n\ge2$ and $a$ is simple, the zeros cannot all coincide.
Hence $\sigma_1(p)>0$.

Translate a geometric median to the origin, divide all distances
by $\sigma_1(p)$, and rotate so that $a$ lies on the nonnegative
real axis. The chain rule shows that the critical points undergo
the same change of coordinates as the zeros. Multiplying the
transformed polynomial by a nonzero constant makes it monic
without changing either set of points. We keep the original
notation in the new coordinates. In particular,
\begin{equation}\label{ov:normalization}
 \sigma_1(p)=1,\qquad
 a+\sum_{i=1}^{n-1}|z_i|=n,\qquad
 p(z)=(z-a)\prod_{i=1}^{n-1}(z-z_i).
\end{equation}

In the coordinate $t=a-z$, the zero $a$ corresponds to $t=0$
and the chosen median to $t=a$. Since $p'(a)\ne0$, we may put
\[
 q_j=\frac1{a-\zeta_j}\quad(1\le j\le n-1),\qquad
 \mu=\frac1{n-1}\sum_{j=1}^{n-1}q_j.
\]
Factoring $p'$ gives
\begin{equation}\label{ov:H}
 H(t):=\frac{p'(a-t)}{p'(a)}
      =\prod_{j=1}^{n-1}(1-tq_j),\qquad
 H_j(t):=\prod_{\substack{1\le i\le n-1\\ i\ne j}}(1-tq_i).
\end{equation}
Thus $H(0)=1$ and $H'(t)=-\sum_{j=1}^{n-1}q_jH_j(t)$.

On a real segment $[0,T]$, with $T>0$, we shall integrate a
derivative that vanishes at a prescribed point $t_0$. Fix
$\kappa\in\mathbb R$ and $0\le t_0<1$ with $H(t_0)\ne0$. Set
\begin{equation}\label{ov:F}
 F(t)=\frac{(1-\kappa t)p'(a-t)-\Lambda p(a-t)}{p'(a)}.
\end{equation}
Since $p(a)=0$, we have $F(0)=1$ for every $\Lambda$.
Differentiating \eqref{ov:F} gives
\[
 F'(t)=(\Lambda-\kappa)H(t)+(1-\kappa t)H'(t).
\]
The condition $F'(t_0)=0$ therefore determines $\Lambda$ uniquely.
By \eqref{ov:H},
\begin{equation}\label{ov:Lambda}
 \Lambda=\kappa-(1-\kappa t_0)\frac{H'(t_0)}{H(t_0)}
 =\kappa+(1-\kappa t_0)\sum_{j=1}^{n-1}\frac{q_j}{1-t_0q_j}.
\end{equation}
We write
\begin{equation}\label{ov:EI}
 E=|F(T)|,\qquad I=\left|\int_0^T F'(t)\,dt\right|.
\end{equation}
Taking the modulus after integration allows cancellation between
the contributions from different parts of the segment.

\subsection{Overview of the proof}\label{subsec:borcea-overview}

For $T\in\mathbb C\setminus\{0\}$, integration along the segment
from $a$ to $a-T$ gives
\[
 p(a-T)=-T p'(a)\int_0^1 H(Ts)\,ds.
\]
Factoring $p(a-T)$ by \eqref{ov:normalization} and cancelling $|T|$
yields
\begin{equation}\label{ov:segment}
 \frac1{|p'(a)|}\prod_{i=1}^{n-1}|a-T-z_i|
 =\frac{|p(a-T)|}{|T|\,|p'(a)|}
 =\left|\int_0^1 H(Ts)\,ds\right|.
\end{equation}
We use two ways of controlling cancellation. On an oblique segment
we choose the direction of $T$ so that a single projection gives
a lower bound for the modulus of the integral in \eqref{ov:segment}.
On a real segment we use $F(0)=1$ and \eqref{ov:EI} to obtain
\begin{equation}\label{ov:one}
 1=\left|F(T)-\int_0^T F'(t)\,dt\right|\le E+I.
\end{equation}
Here the aim is to choose $T,t_0,\kappa$ so that $E+I<1$ under
the assumption that every critical point is too far from $a$.

\noindent\emph{Degrees two through four.}
For a quartic we use the three ways of pairing its zeros.
We state Proposition~\ref{ov:small} before normalization and
prove it in Section~\ref{sec:small}.

\begin{prop}\label{ov:small}
If $n=2$ or $3$, every zero of $p$ lies within distance
$\sigma_1(p)$ of a critical point. If $n=4$, every zero lies
within distance
\[
 \frac14\max_{\{i,j\}\,\dot\cup\,\{k,l\}=\{1,2,3,4\}}
 \bigl(|z_i-z_j|+|z_k-z_l|\bigr)
\]
of a critical point.
\end{prop}

\noindent\emph{Geometric restrictions on a counterexample.}
For the rest of the overview, let $n\ge5$, impose
\eqref{ov:normalization}, and suppose that
\begin{equation}\label{ov:contrary}
 |a-\zeta_j|>1\qquad(1\le j\le n-1).
\end{equation}
Then $|q_j|<1$ for every $j$, so \eqref{ov:H} gives $H(t)\ne0$
for $|t|\le1$. In particular, \eqref{ov:Lambda} is defined for
every $0\le t_0<1$. Evaluating $p'(a)$ first from
\eqref{ov:normalization} and then from the factorization of $p'$
gives
\begin{equation}\label{ov:derivative}
 \prod_{i=1}^{n-1}|a-z_i|=|p'(a)|
 =n\prod_{j=1}^{n-1}|a-\zeta_j|>n.
\end{equation}
If $a=0$, the arithmetic--geometric mean inequality and
\eqref{ov:normalization} would give
\[
 |p'(0)|=\prod_{i=1}^{n-1}|z_i|
 \le\left(1+\frac1{n-1}\right)^{n-1}<\mathrm e<n,
\]
contradicting \eqref{ov:derivative}. Thus $a>0$.

To pass from the zeros to the critical points we use the
de Bruijn--Springer inequality, proved independently by
Pereira~\cite{Per03} and Malamud~\cite{Mal05}.

\begin{lem}[\cite{Per03,Mal05}]\label{ov:convex}
For every convex function $f\colon\mathbb C\to\mathbb R$,
\[
 \frac1{n-1}\sum_{j=1}^{n-1} f(\zeta_j)
 \le\frac1n\sum_{i=1}^n f(z_i).
\]
\end{lem}

Apply Lemma~\ref{ov:convex} to $f(z)=|z|$. By
\eqref{ov:normalization} the mean of $|z_i|$ is one.
Since $1-aq_j=-\zeta_jq_j$ and $|q_j|<1$, we obtain
\begin{equation}\label{ov:budget}
 |1-a\mu|
 =\left|\frac1{n-1}\sum_{j=1}^{n-1}\zeta_jq_j\right|
 \le\frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j|\le1.
\end{equation}
Squaring $|1-a\mu|\le1$ and dividing by $2a$ gives
\begin{equation}\label{ov:positive}
 \Re\mu\ge\frac a2|\mu|^2\ge0.
\end{equation}

\noindent\emph{The segment from $0$ to $\bar\mu$.}
By \eqref{ov:H},
\[
 \left.\frac{d}{ds}H(s\bar\mu)\right|_{s=0}
 =-(n-1)|\mu|^2.
\]
Thus $H(s\bar\mu)$ has no imaginary term of first order at $s=0$.
The same direction also leads to the point where a useful upper
bound for $|H|$ is smallest. Indeed, the arithmetic--geometric
mean inequality and $|q_j|<1$ give, for every $t\in\mathbb C$,
\begin{equation}\label{ov:square}
 \begin{aligned}
 |H(t)|^{2/(n-1)}
 &\le\frac1{n-1}\sum_{j=1}^{n-1}|1-tq_j|^2\\
 &=1-2\Re(t\mu)+\frac{|t|^2}{n-1}\sum_{j=1}^{n-1}|q_j|^2\\
 &\le 1-|\mu|^2+|t-\bar\mu|^2.
 \end{aligned}
\end{equation}

For $\mu\ne0$, \eqref{ov:segment} with $T=\bar\mu$ gives
\begin{equation}\label{ov:firstsegment}
 \frac{|p(a-\bar\mu)|}{|p'(a)|}
 \ge |\mu|\int_0^1\Re H(s\bar\mu)\,ds.
\end{equation}
We obtain an upper bound for the same quotient by moving from
$a-\bar\mu$ towards the median. At distance $t$ along the second
segment, \eqref{ov:square} bounds the modulus of the normalized
derivative by $(1-|\mu|^2+t^2)^{(n-1)/2}$. Hence, for $0\le s\le1$,
\begin{equation}\label{ov:secondsegment}
 \frac{|p(a-\bar\mu)|}{|p'(a)|}
 \le \frac{|p((1-s)(a-\bar\mu))|}{|p'(a)|}
 +\int_0^{s|a-\bar\mu|}(1-|\mu|^2+t^2)^{(n-1)/2}\,dt.
\end{equation}
We use the product in \eqref{ov:normalization} to bound the first
term on the right of \eqref{ov:secondsegment}. Since
$|a-\bar\mu|^2=a^2-2a\Re\mu+|\mu|^2$, comparing
\eqref{ov:firstsegment} with \eqref{ov:secondsegment} restricts
both $|\mu|$ and $\Re\mu$.

\begin{prop}\label{ov:mean}
Under \eqref{ov:normalization} and \eqref{ov:contrary}, with $n\ge5$,
we have $|\mu|<0.8$. If $0<a\le5/2$, then
\begin{equation}\label{ov:modulus}
 n|\mu|^2<5\quad(12\le n\le18),\qquad
 |\mu|<\tfrac12\quad(n\ge19).
\end{equation}
For $0<a\le5/2$ we also have
\begin{align}
 n(a^2-2a\Re\mu)&>2.5
 &&\text{if } n\ge12 \text{ and } n|\mu|^2\ge1,
 \label{ov:real25}\\
 n(a^2-2a\Re\mu)&>4.4
 &&\text{if } n\ge19 \text{ and } n|\mu|^2\ge2.8.
 \label{ov:real44}
\end{align}
\end{prop}

Section~\ref{sec:uniform} proves $|\mu|<0.8$.
Section~\ref{sec:modulus} proves \eqref{ov:modulus}, and
Section~\ref{sec:real} proves \eqref{ov:real25} and \eqref{ov:real44}.

\noindent\emph{Cancellation on a real segment.}
Substituting \eqref{ov:Lambda} into the derivative of \eqref{ov:F}
and writing $H(t)=(1-tq_j)H_j(t)$ in the $j$th summand gives
\begin{equation}\label{ov:cancel}
 \begin{aligned}
 F'(t)
 &=\sum_{j=1}^{n-1}q_jH_j(t)
 \left(\frac{(1-\kappa t_0)(1-tq_j)}{1-t_0q_j}-(1-\kappa t)\right)\\
 &=(t_0-t)\sum_{j=1}^{n-1}
       \frac{q_j(q_j-\kappa)}{1-t_0q_j}H_j(t).
 \end{aligned}
\end{equation}
The factor $t_0-t$ lets us eliminate one node from a quadrature
sum for $\int_0^T F'(t)\,dt$. The choice of $\kappa$ determines
how we bound the coefficients at the other nodes.

For $\kappa=t_0$, the identity
\[
 |1-t_0q_j|^2-|q_j-t_0|^2=(1-t_0^2)(1-|q_j|^2)>0
\]
gives $|q_j(q_j-t_0)/(1-t_0q_j)|<1$.
For $\kappa=1/a$, we have
\[
 \frac{q_j(q_j-1/a)}{1-t_0q_j}
 =\frac{\zeta_jq_j^2}{a(1-t_0q_j)}.
\]
The weight $|\zeta_j|$ can now be averaged using \eqref{ov:budget}.
If $T=a$, the coefficient of $p'(a-T)$ in \eqref{ov:F} vanishes,
so $E=|\Lambda p(0)/p'(a)|$.

For $0<T<a$ and $\kappa=1/a$, differentiating the product in
\eqref{ov:normalization} and writing $a-T=(a-T-z_i)+z_i$ gives
\begin{equation}\label{ov:products}
 \begin{aligned}
 p'(a)F(T)
 &=\left(1+\Lambda T-\frac{nT}{a}\right)
   \prod_{i=1}^{n-1}(a-T-z_i)\\
 &\quad-\frac Ta\sum_{i=1}^{n-1}z_i
   \prod_{\substack{1\le\ell\le n-1\\ \ell\ne i}}(a-T-z_\ell).
 \end{aligned}
\end{equation}
Section~\ref{subsec:9-1} uses \eqref{ov:products} to bound $E$,
taking advantage of $\sum_{i=1}^{n-1}|z_i|=n-a$ in the second term.

The polynomial $p(z)=z^n-1$ illustrates why the strict inequality
in \eqref{ov:contrary} matters. By convexity and rotational
symmetry the origin is a geometric median, and $\sigma_1(p)=1$.
At $a=1$ all the critical points are at distance one. For
$\kappa=1$ we have $q_j=1$, $\Lambda=n$ and $F(t)\equiv1$.
Thus $E=1$ and $I=0$ for every $T>0$.

\noindent\emph{From an average over critical points to a product bound.}
The inequality \eqref{ov:budget} does not imply $|\zeta_j|\le1$
for each $j$. We therefore seek an upper bound for
$\log|1-tq_j|$ in which the coefficient of $|\zeta_j|-1$ is
nonnegative and independent of $j$. Section~\ref{sec:factor}
proves the required inequality.

\begin{lem}\label{ov:factor}
Let $1\le a\le5/2$ and $0\le t\le0.7a$. There exists
$k\in[0,1)$, depending only on $a$ and $t$, such that
\begin{equation}\label{ov:logfactor}
 \log\left|1-\frac{t}{a-\zeta}\right|
 \le k(|\zeta|-1)-c\min\left\{\frac{t^2}{a},\frac a4\right\}
\end{equation}
for every $\zeta\in\mathbb C$ with $|a-\zeta|\ge1$.
Here $c=0.43$ for $1\le a\le2$ and $c=0.405$ for $2<a\le5/2$.
We use the convention $\log0=-\infty$.
\end{lem}

By \eqref{ov:budget}, $\sum_{j=1}^{n-1}(|\zeta_j|-1)\le0$.
Summing \eqref{ov:logfactor} over all critical points gives
\[
 |H(t)|\le
 \exp\left(-c(n-1)\min\left\{\frac{t^2}{a},\frac a4\right\}\right).
\]
If we omit the $j$th factor, then
$\sum_{i\ne j}(|\zeta_i|-1)\le1-|\zeta_j|$. Consequently
\[
 |H_j(t)|\le
 \exp\left(k(1-|\zeta_j|)
 -c(n-2)\min\left\{\frac{t^2}{a},\frac a4\right\}\right).
\]
For $x>0$, the inequality $\log x\le x-1$ and the tangent
bound for $x^{1-k}$ at $1$ give
\[
 x\exp(k(1-x))\le x^{1-k}\le k+(1-k)x.
\]
The inequality extends to $x=0$ by continuity. Taking
$x=|\zeta_j|$, averaging over $j$, and applying \eqref{ov:budget}
once more yields
\begin{equation}\label{ov:omitted}
 \frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j|\,|H_j(t)|
 \le\exp\left(-c(n-2)\min\left\{\frac{t^2}{a},\frac a4\right\}\right).
\end{equation}
For $0\le t\le a/2$ the exponent in \eqref{ov:omitted} is
$-c(n-2)t^2/a$. This explains the choice of $t_0$ proportional
to $\sqrt{a/(n-1)}$ in Proposition~\ref{ov:middle}.

\noindent\emph{The range of $a$.}
As $a$ increases, \eqref{ov:normalization} leaves only $n-a$
for the sum of the distances of the other zeros from the median.
Section~\ref{sec:far} uses a winding number argument to prove
Proposition~\ref{ov:far}.

\begin{prop}\label{ov:far}
Under \eqref{ov:normalization} and \eqref{ov:contrary},
\begin{equation}\label{ov:arange}
 a<\frac n2\quad(n=5,6),\qquad
 a<\frac{n+2}{3}\quad(n\ge7).
\end{equation}
\end{prop}

\noindent\emph{Degrees five through eighteen.}
We choose between an oblique segment and a real segment
according to whether $a$ lies below or above $a_*$, where
\begin{equation}\label{ov:threshold}
 \begin{array}{c|ccccc}
 n & 5,6 & 7 & 8 & 9\le n\le11 & 12\le n\le18\\ \hline
 a_* & 13/8 & 31/20 & 139/100 & 27/20 & 1
 \end{array}.
\end{equation}
For $a\le a_*$, we project all terms of a Gauss--Legendre sum
onto a common line. Section~\ref{sec:oblique} develops the
projection argument, and Section~\ref{sec:short} chooses the
direction and length of the segment for each range in
\eqref{ov:threshold}.

\begin{prop}\label{ov:oblique}
Assume \eqref{ov:contrary}, $5\le n\le18$ and $0<a\le a_*$.
There exist $T\in\mathbb C\setminus\{0\}$ and a three- or
four-node Gauss--Legendre rule on $[0,1]$ whose sum $S$ for
$s\mapsto H(Ts)$ satisfies
\begin{equation}\label{ov:projection}
 \frac1{|p'(a)|}\prod_{i=1}^{n-1}|a-T-z_i|
 +\left|\int_0^1 H(Ts)\,ds-S\right|<|S|.
\end{equation}
\end{prop}

For $a\ge a_*$, we apply quadrature directly to $F'$ on $[0,T]$.
Choosing $t_0$ at a node makes its contribution zero by
\eqref{ov:cancel}.

\begin{prop}\label{ov:finite}
Assume \eqref{ov:contrary}, $5\le n\le18$ and $a\ge a_*$.
Take $\kappa=1/a$. In each row, number the Gauss--Legendre
nodes on $[0,T]$ from left to right and take $t_0$ to be the
indicated node. The last column gives a strict upper bound
for $E+I$, including the quadrature error.
\begin{equation}\label{ov:rules}
 \begin{array}{c|c|c|c|c|c}
 n & \text{Range of }a & T & \text{Nodes} & t_0 & \text{Bound}\\ \hline
 5,6          & [a_*,3]        &0.72a&3&\text{first}&0.998\\
 7\le n\le11  & [a_*,12/5]     &0.72a&4&\text{first}&0.995\\
 12\le n\le18 & [1,3/2]        &0.71a&7&\text{third}&0.991\\
 12\le n\le18 & [3/2,5/2]      &0.76a&9&\text{third}&0.963\\
 7,8          & [12/5,(n+2)/3] &a&4&\text{first}&0.965\\
 9\le n\le11  & [12/5,(n+2)/3] &a&5&\text{first}&0.975\\
 12\le n\le18 & [5/2,(n+2)/3]  &a&9&\text{first}&0.983
 \end{array}
\end{equation}
\end{prop}

Sections~\ref{sec:mid}, \ref{sec:seven} and~\ref{subsec:10-2}
prove rows 1--2, 3--4 and 5--7 of \eqref{ov:rules}, respectively.

\noindent\emph{Degrees at least nineteen.}
For $0<a\le5/2$ we stop at $a-T=0.33a$.
For $0<a\le1$, Section~\ref{sec:inner} uses $\kappa=t_0$ to
bound each coefficient in \eqref{ov:cancel} by one in modulus.

\begin{prop}\label{ov:inner}
Assume \eqref{ov:contrary}, $n\ge19$ and $0<a\le1$. Take
\[
 T=0.67a,\qquad \kappa=t_0=\frac{0.8}{\sqrt{n-1}},\qquad
 \rho=\frac{a\sqrt{n-1}}2.
\]
If $\rho\le1$ and $\sqrt{n-1}\Re\mu\le1$, then
\begin{equation}\label{ov:innerEI}
 E\le0.52\bigl(1+0.77\rho(1-\rho)\bigr),\qquad
 I\le\frac{0.8^2+0.54^2\rho^2}{2}.
\end{equation}
If $\rho>1$, then $E+I<0.999$.
\end{prop}

For $1\le a\le5/2$, the upper bound for $E$ grows with
$\Re\mu$. On the other hand, for real $t\ge0$, \eqref{ov:square}
gives
\[
 |H(t)|^{2/(n-1)}\le1-2t\Re\mu+t^2.
\]
For $t>0$ the right-hand side decreases as $\Re\mu$ increases.
Section~\ref{sec:middle} exploits the dependence on $\Re\mu$
by adding the bounds for $E$ and $I$ before maximizing their sum.

\begin{prop}\label{ov:middle}
Assume \eqref{ov:contrary}, $n\ge19$, $1\le a\le5/2$,
$|\mu|<1/2$ and $\Re\mu<a/2-2.2/(na)$. Take
\[
 T=0.67a,\qquad t_0=0.68\sqrt{\frac a{n-1}},\qquad \kappa=\frac1a.
\]
On each interval in \eqref{ov:endpoints}, $E+I$ admits a convex
majorant as a function of $\Re\mu$. The last two columns bound
the values of the majorant at the left and right endpoints.
\begin{equation}\label{ov:endpoints}
 \begin{array}{c|cc}
 \text{Interval}&\text{Left endpoint}&\text{Right endpoint}\\ \hline
 [0,0.35]&0.995&0.997\\
 {[0.35,0.5]}&0.9995&0.999
 \end{array}
\end{equation}
\end{prop}

For $a\ge5/2$ we take $T=a$ to eliminate the derivative term in
\eqref{ov:F}. Section~\ref{sec:outer} bounds the integral on
$[0,b]$ separately and treats the integral on $[b,a]$ together
with $E$.

\begin{prop}\label{ov:outer}
Assume \eqref{ov:contrary}, $n\ge19$ and $5/2\le a<(n+2)/3$.
Take
\[
 T=a,\qquad t_0=0.165\sqrt{\frac a{n-1}},\qquad \kappa=\frac1a,\qquad
 b=\begin{cases}
 0.4a,&a\le4,\\
 \min\{0.36a,3\},&a>4.
 \end{cases}
\]
Then
\begin{align}
 (1-t_0)\int_0^b |F'(t)|\,dt
 &<1-t_0-\frac1n-
 \begin{cases}
 0.052,&a\le4,\\
 0.0268,&a>4,
 \end{cases}\label{ov:initial}\\
 (1-t_0)\left(E+\int_b^a |F'(t)|\,dt\right)
 &\le
 \begin{cases}
 1.938/n,&a\le4,\\
 1.387/n,&4<a\le25/3,\\
 1/n+0.026,&a>25/3.
 \end{cases}\label{ov:tail}
\end{align}
\end{prop}

\begin{figure}[htbp]
\centering
\definecolor{proofblue}{HTML}{507EA0}
\definecolor{proofteal}{HTML}{16867D}
\definecolor{proofred}{HTML}{C66945}
\definecolor{proofink}{HTML}{142F48}
\definecolor{proofline}{HTML}{526A7D}
\begin{tikzpicture}[
  box/.style={rounded corners=2pt, line width=0.45pt, align=center,
    font=\small, text=proofink, inner xsep=4pt, inner ysep=3pt, outer sep=0pt},
  main/.style={box, draw=proofred, fill=proofred!4, text width=15.84cm},
  low/.style={box, draw=proofblue, fill=proofblue!4},
  high/.style={box, draw=proofteal, fill=proofteal!4},
  branch/.style={draw=proofline, line width=0.5pt},
  arrow/.style={branch, -{Stealth[length=4pt,width=3.5pt]}}
]
\node[main, minimum height=0.76cm] (start) at (8.06,0)
  {\textbf{Suppose that a zero $a$ of $p$ satisfies}
   \quad $|a-\zeta_j|>\sigma_1(p)$ \quad $(1\le j\le n-1)$.};

\node[low, text width=5.96cm, minimum height=1.40cm] (small) at (3.85,-1.60)
  {\textbf{Case I}\quad $2\le n\le4$\\
   By Proposition~\ref{ov:small} and the triangle\\
   inequality, $|a-\zeta_j|\le\sigma_1(p)$ for some $j$.};
\node[box, draw=proofline, fill=proofline!3, text width=8.32cm,
      minimum height=1.40cm] (normal) at (11.72,-1.60)
  {\textbf{Degrees $n\ge5$}\quad Normalize as in \eqref{ov:normalization}.\\
   By \eqref{ov:contrary} and \eqref{ov:derivative}, $|q_j|<1$ and $a>0$.\\
   Use \eqref{ov:arange} for $a$ and \eqref{ov:one} for $E+I$.};

\node[low, text width=6.98cm, minimum height=1.00cm] (finite) at (4.28,-3.32)
  {\textbf{Case II}\quad $5\le n\le18$\\
   Split at $a_*$ as defined in \eqref{ov:threshold}.};
\node[high, text width=6.98cm, minimum height=1.00cm] (large) at (12.36,-3.32)
  {\textbf{Cases III--V}\quad $n\ge19$\\
   Split the range of $a$ at $1$ and $5/2$.};

\node[low, text width=6.12cm, minimum height=2.25cm] (oblique) at (4.28,-5.46)
  {\textbf{Oblique segment}\quad $0<a\le a_*$\\
   Choose $T$ and $S$ by Proposition~\ref{ov:oblique}.\\
   The triangle inequality, \eqref{ov:segment} and\\
   \eqref{ov:projection} give $|S|<|S|$.};
\node[low, text width=6.12cm, minimum height=2.25cm] (real) at (4.28,-8.13)
  {\textbf{Real segment}\quad $a>a_*$\\
   Take $\kappa=1/a$ and choose $t_0$ at a node.\\
   Every row of \eqref{ov:rules} gives\\
   $E+I<0.998$.};

\node[high, text width=6.12cm, minimum height=1.40cm] (inner) at (12.36,-5.04)
  {\textbf{Case III}\quad $0<a\le1$\\
   Take $\kappa=t_0$. Use \eqref{ov:real25} and\\
   Proposition~\ref{ov:inner} to get $E+I<1$.};
\node[high, text width=6.12cm, minimum height=1.40cm] (middle) at (12.36,-6.80)
  {\textbf{Case IV}\quad $1\le a\le5/2$\\
   Use \eqref{ov:modulus} and \eqref{ov:real44}, then apply\\
   \eqref{ov:endpoints} to get $E+I\le0.9995$.};
\node[high, text width=6.12cm, minimum height=1.40cm] (outer) at (12.36,-8.56)
  {\textbf{Case V}\quad $a\ge5/2$\\
   Take $T=a$. Adding \eqref{ov:initial} and \eqref{ov:tail}\\
   gives $E+I<1$.};

\node[main, minimum height=1.08cm] (end) at (8.06,-10.32)
  {\textbf{Contradiction}\\
   Hence $\min_{1\le j\le n-1}|a-\zeta_j|
   \le\sigma_1(p)\le\sigma_r(p)$ for every $1\le r\le\infty$.};

\draw[branch] (start.south) -- (8.06,-0.64) coordinate (degrees);
\draw[arrow] (degrees) -| (small.north);
\draw[arrow] (degrees) -| (normal.north);
\draw[branch] (normal.south) -- (11.72,-2.56) coordinate (ranges);
\draw[arrow] (ranges) -| (finite.north);
\draw[arrow] (ranges) -| (large.north);

\draw[arrow] (small.west) -- (0.18,-1.60) -- (0.18,-9.78);
\draw[branch] (finite.south) -- (4.28,-4.08)
              -- (0.65,-4.08) -- (0.65,-8.13);
\foreach \case in {oblique,real}{
  \draw[arrow] (0.65,0 |- \case.west) -- (\case.west);
  \draw[branch] (\case.east) -- (7.91,0 |- \case.east);
}
\draw[arrow] (7.91,-5.46) -- (7.91,-9.52) -| (4.28,-9.78);
\draw[branch] (large.south) -- (12.36,-4.08)
              -- (8.73,-4.08) -- (8.73,-8.56);
\foreach \case in {inner,middle,outer}{
  \draw[arrow] (8.73,0 |- \case.west) -- (\case.west);
  \draw[branch] (\case.east) -- (15.99,0 |- \case.east);
}
\draw[arrow] (15.99,-5.04) -- (15.99,-9.52) -| (12.36,-9.78);
\end{tikzpicture}
\caption{Proof of Conjecture~\ref{conj:borcea} via Theorem~\ref{thm:main}.
The oblique segment contradicts \eqref{ov:segment}, while the chosen real
segments give $E+I<1$, contrary to \eqref{ov:one}.}
\label{fig:proof}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $a$ be a zero of $p$. If $p'(a)=0$, we may take $\zeta=a$.
We may therefore assume that $a$ is simple.

\noindent\textbf{Case I: $2\le n\le4$.}
For $n=2,3$ the conclusion follows from Proposition~\ref{ov:small}.
For $n=4$, the triangle inequality gives
\[
 |z_i-z_j|+|z_k-z_l|\le\sum_{\nu=1}^4|z_\nu-c|
\]
for every pairing and every $c\in\mathbb C$. Taking the maximum
over pairings on the left and the minimum over $c$ on the right
bounds the maximum by $4\sigma_1(p)$. Proposition~\ref{ov:small}
now gives the desired critical point.

For $n\ge5$, normalize as in \eqref{ov:normalization} and assume
\eqref{ov:contrary}. We have $a>0$ by \eqref{ov:derivative} and
the arithmetic--geometric mean inequality. The upper bound for
$a$ is given by \eqref{ov:arange}.

\noindent\textbf{Case II: $5\le n\le18$.}
Let $a_*$ be given by \eqref{ov:threshold}. If $a\le a_*$,
choose $T$ and $S$ as in Proposition~\ref{ov:oblique}. The
triangle inequality, \eqref{ov:segment} and \eqref{ov:projection}
give
\[
 |S|\le
 \left|\int_0^1 H(Ts)\,ds\right|
 +\left|\int_0^1 H(Ts)\,ds-S\right|<|S|.
\]
It remains to consider $a>a_*$. For $n=5,6$, \eqref{ov:arange}
gives $a<3$, so row 1 of \eqref{ov:rules} applies.
For $7\le n\le11$, row 2 covers $a\le12/5$, and rows 5 and 6
cover $12/5\le a<(n+2)/3$. For $12\le n\le18$, we have $a_*=1$,
and rows 3, 4 and 7 cover $1\le a<(n+2)/3$.
The largest entry in the last column of \eqref{ov:rules} is
$0.998$. Since every bound is strict, \eqref{ov:one} gives
$1\le E+I<0.998$, a contradiction.

\noindent\textbf{Case III: $n\ge19$ and $0<a\le1$.}
Use Proposition~\ref{ov:inner} with $\rho=a\sqrt{n-1}/2$.
If $\rho>1$, then $E+I<0.999$, contrary to \eqref{ov:one}.
Suppose $\rho\le1$. If $\sqrt{n-1}\Re\mu\ge1$, then
\[
 n|\mu|^2\ge n(\Re\mu)^2\ge\frac n{n-1}>1,\qquad
 a\le\frac2{\sqrt{n-1}}\le2\Re\mu.
\]
It follows that $n(a^2-2a\Re\mu)\le0$, contradicting
\eqref{ov:real25}. Hence $\sqrt{n-1}\Re\mu<1$, and we may
add the bounds in \eqref{ov:innerEI}. Completing the square gives
\[
 1\le E+I
 \le0.84+0.4004\rho-0.2546\rho^2
 \le0.84+\frac{0.4004^2}{4\cdot0.2546}<1.
\]

\noindent\textbf{Case IV: $n\ge19$ and $1\le a\le5/2$.}
By \eqref{ov:positive} and \eqref{ov:modulus},
$0\le\Re\mu\le|\mu|<1/2$. To apply Proposition~\ref{ov:middle},
we must also show that $\Re\mu<a/2-2.2/(na)$. Suppose instead that
\begin{equation}\label{ov:reverse}
 \Re\mu\ge\frac a2-\frac{2.2}{na}
 \ge\frac12-\frac{2.2}{19}.
\end{equation}
Then $n|\mu|^2\ge19(1/2-2.2/19)^2>2.8$, so \eqref{ov:real44}
gives $n(a^2-2a\Re\mu)>4.4$. But \eqref{ov:reverse} implies
$n(a^2-2a\Re\mu)\le4.4$, a contradiction.

On each of the two intervals in \eqref{ov:endpoints}, the convex
majorant from Proposition~\ref{ov:middle} is bounded above by
the larger of its endpoint values. The largest of the four
entries in \eqref{ov:endpoints} is $0.9995$. Thus \eqref{ov:one}
gives $1\le E+I\le0.9995<1$.

\noindent\textbf{Case V: $n\ge19$ and $a\ge5/2$.}
By \eqref{ov:arange}, $a<(n+2)/3$. Take $T,t_0,\kappa,b$ as in
Proposition~\ref{ov:outer}. Since $T=a$ and $t_0<1$, splitting
the integral in \eqref{ov:EI} at $b$ and using \eqref{ov:one}
gives
\[
 1-t_0\le (1-t_0)\int_0^b|F'(t)|\,dt
 +(1-t_0)\left(E+\int_b^a|F'(t)|\,dt\right).
\]
Adding \eqref{ov:initial} and \eqref{ov:tail} and subtracting
$1-t_0$ yields
\[
 0<
 \begin{cases}
 0.938/n-0.052,&5/2\le a\le4,\\
 0.387/n-0.0268,&4<a\le25/3,\\
 0.026-0.0268,&a>25/3.
 \end{cases}
\]
The first two expressions are negative because
$0.938<19\cdot0.052$ and $0.387<19\cdot0.0268$.
The third equals $-0.0008$. This rules out the last case.

Thus \eqref{ov:contrary} is impossible. Returning to the original
coordinates gives a critical point $\zeta$ with
$|a-\zeta|\le\sigma_1(p)$. Since $\sigma_1(p)\le\sigma_r(p)$
for every $1\le r\le\infty$, the same $\zeta$ works for all $r$
in that range.
\end{proof}
\subsection{Organization of this paper}\label{subsec:organization}

Section~\ref{sec:setup} gives the preliminary estimates, and
Section~\ref{sec:small} settles the case $2\le n\le4$.
In Section~\ref{sec:oblique} we develop a projection method for
integrals along oblique segments. In Sections~\ref{sec:uniform}--\ref{sec:real}
we compare two estimates for $|p(a-\bar\mu)|$ to bound $|\mu|$
and $\Re\mu$. Section~\ref{sec:short} applies the projection method
when $5\le n\le18$ and $0<a\le a_*$.

We turn to real segments in Section~\ref{sec:mid}, where we prove
the first two rows of \eqref{ov:rules}. Section~\ref{sec:far}
uses a winding number argument to bound $a$. We then integrate
up to the median in Sections~\ref{sec:far} and~\ref{sec:outer},
first for the last three rows of \eqref{ov:rules} and then for
$n\ge19$ and $a\ge5/2$.

In the remaining cases the segment stops short of the median.
Sections~\ref{sec:seven}--\ref{sec:middle} rely on the bounds
for the individual factors of $H$ proved in Section~\ref{sec:factor}.
Section~\ref{sec:seven} completes the proof of \eqref{ov:rules}
by treating rows 3 and 4. For $n\ge19$, Sections~\ref{sec:inner}
and~\ref{sec:middle} cover $0<a\le1$ and $1\le a\le5/2$,
respectively. Finally, Section~\ref{sec:hausdorff}
deduces a sharp bound for the Hausdorff distance between the
zero sets of $p$ and $p'$.
\subsection{Acknowledgments and AI tools disclosure}

This work was supported by the China Scholarship Council.

ChatGPT   was used for English-language editing and proofreading, and as an
exploratory tool for discussing possible approaches to selected parts of
the argument.  The mathematical arguments and proofs in the original manuscript were
independently developed, checked, and written by the author.
\section{Preliminary estimates}\label{sec:setup}

We use the notation of Section~\ref{subsec:borcea-notation}.
When arguing by contradiction for $n\ge5$, we assume
\eqref{ov:normalization} and \eqref{ov:contrary}. In particular,
$a>0$. The separation argument in Section~\ref{subsec:separation}
requires only \eqref{ov:contrary} and applies in every degree
$n\ge2$.

Since $p$ is monic and $a$ is a simple zero, factoring $p'$ gives
\begin{equation}\label{eq:qproduct}
 \frac{n}{|p'(a)|}=\prod_{j=1}^{n-1}|q_j|<1
\end{equation}
under \eqref{ov:contrary}. We shall also use the identities
\begin{equation}\label{eq:H}
 p(a-t)=-t\prod_{i=1}^{n-1}(a-t-z_i),\qquad
 2\sum_{i=1}^{n-1}\frac1{a-z_i}=(n-1)\mu.
\end{equation}
The first follows by separating the factor corresponding to $a$.
For the second, differentiating
$p(z)=(z-a)\prod_{i=1}^{n-1}(z-z_i)$ twice at $a$ gives
\[
 \frac{p''(a)}{p'(a)}=2\sum_{i=1}^{n-1}\frac1{a-z_i}.
\]
The logarithmic derivative of $p'$ gives the same quotient as
$\sum_{j=1}^{n-1}(a-\zeta_j)^{-1}=(n-1)\mu$.

For $x\in\mathbb R$ we write $x_+=\max\{x,0\}$. In upper bounds
for logarithms of moduli we adopt the convention $\log0=-\infty$.

\subsection{Separation of the zeros}\label{subsec:separation}

The separation bound follows from the Grace--Walsh--Szeg\H{o}
coincidence theorem~\cite[\S2.5]{COSW04}. We give a direct proof
for the open unit disk.

\begin{lem}\label{lem:sep}
Let $a$ be a simple zero of a polynomial of degree $n\ge2$.
If $|a-\zeta_j|>1$ for every critical point $\zeta_j$, then
\[
 |a-z_i|>2\sin(\pi/n)\qquad(1\le i\le n-1).
\]
\end{lem}

\begin{proof}
Fix $i<n$ and put $z=a-z_i\ne0$. Since $p(a-z)=p(a)=0$,
integration along the segment joining the two zeros gives
\begin{equation}\label{eq:sepzero}
 0=\int_0^1\frac{p'(a-tz)}{p'(a)}\,dt
  =\int_0^1\prod_{j=1}^{n-1}(1-tzq_j)\,dt.
\end{equation}
Regard the last integral as a polynomial in $q_1,\ldots,q_{n-1}$.
It is symmetric and has degree at most one in each variable.
We show that it vanishes when all the variables are set equal
to some $v$ with $|v|<1$.

Suppose that $d$ variables remain free after the others have
been fixed, and let $g(v)$ be the polynomial obtained by setting
all $d$ free variables equal to $v$. By symmetry, each partial
derivative on the diagonal equals $g'(v)/d$. Since the polynomial
is affine in each variable, fixing one more variable at $q$
changes the diagonal polynomial to
\begin{equation}\label{eq:sepdiag}
 g(v)+\frac{q-v}{d}g'(v).
\end{equation}

Suppose that $g$ has no zero in the open unit disk and $|q|<1$.
If \eqref{eq:sepdiag} vanished at some $|v|<1$, then $v\ne q$
and logarithmic differentiation would give
\begin{equation}\label{eq:sepinversion}
 \frac1{v-q}=\frac1d\sum_{\nu=1}^{\deg g}\frac1{v-\lambda_\nu},
\end{equation}
where the $\lambda_\nu$ are the zeros of $g$, counted with
multiplicity. For fixed $|v|<1$, the set
\[
 \{w:|vw-1|\ge|w|\}
 =\left\{w:\left|w+\frac{\bar v}{1-|v|^2}\right|
                 \le\frac1{1-|v|^2}\right\}
\]
is a closed disk containing zero. Indeed, for $w=1/(v-\lambda)$
we have $|vw-1|=|\lambda|\,|w|$. Thus every summand on the
right of \eqref{eq:sepinversion} belongs to the disk, since
$|\lambda_\nu|\ge1$. Adding $d-\deg g$ zero terms makes the
right-hand side an average of $d$ points in the disk.
The left-hand side lies outside it because $|q|<1$.
This contradiction proves that \eqref{eq:sepdiag} has no zero
in the open unit disk.

If the original diagonal polynomial had no zero there, we could
fix the variables successively at $q_1,\ldots,q_{n-1}$ and
obtain a nonzero constant, contrary to \eqref{eq:sepzero}.
Hence some $|v|<1$ satisfies
\[
 0=\int_0^1(1-tzv)^{n-1}\,dt
   =\frac{1-(1-zv)^n}{nzv}.
\]
Here $v\ne0$ because the integral equals one at $v=0$.
Thus $1-zv$ is an $n$th root of unity distinct from one, and
\[
 |a-z_i|=|z|>|zv|\ge2\sin(\pi/n).
\]
\end{proof}

\subsection{The coefficient of the endpoint term}

Under \eqref{ov:contrary}, we can estimate $\Lambda$ in terms
of $\mu$ and $t_0$. For $0\le t_0<1$, we have
\[
 |1-t_0q_j|^2-|q_j-t_0|^2
 =(1-t_0^2)(1-|q_j|^2)>0.
\]
It follows that
\[
 \left|(1-t_0^2)\frac{q_j}{1-t_0q_j}-q_j\right|
 =t_0|q_j|\left|\frac{q_j-t_0}{1-t_0q_j}\right|\le t_0.
\]
Summing over $j$ and using $\sum_{j=1}^{n-1}q_j=(n-1)\mu$ gives
\[
 \left|\sum_{j=1}^{n-1}\frac{q_j}{1-t_0q_j}
        -\frac{(n-1)\mu}{1-t_0^2}\right|
 \le\frac{(n-1)t_0}{1-t_0^2}.
\]
Multiplying by $|1-\kappa t_0|/n$ and using the formula for $\Lambda$
in Section~\ref{subsec:borcea-notation} yields
\begin{equation}\label{eq:lambda}
 \left|\frac{\Lambda}{n}-\frac{\kappa}{n}
       -\frac{(n-1)(1-\kappa t_0)}{n(1-t_0^2)}\mu\right|
 \le\frac{(n-1)|1-\kappa t_0|}{n(1-t_0^2)}t_0.
\end{equation}

\subsection{Scalar estimates}\label{bounds}

Every terminating decimal denotes an exact rational number.
A tabulated upper or lower bound is a one-sided inequality,
even when the last digit is zero. We describe how to verify
the numerical comparisons using rational arithmetic.

To bound a square root, square two nonnegative rational endpoints
and compare the results with the radicand. For a logarithm, write
the argument as $2^m t$ with $m\in\mathbb Z$ and $1\le t\le2$.
Put $x=(t-1)/(t+1)$. Integrating the geometric series for
$2/(1-x^2)$ from zero to $x$ gives
\begin{equation}\label{eq:logtail}
 0\le\log t-2\sum_{j=0}^{10}\frac{x^{2j+1}}{2j+1}
 \le\frac{2x^{23}}{23(1-x^2)}.
\end{equation}
Indeed, every denominator in the omitted terms is at least $23$.
For $\log2$, taking $x=1/3$ in \eqref{eq:logtail} bounds the
error by $9/(92\cdot3^{23})$. We then use
$\log(2^m t)=m\log2+\log t$.

For the exponential, halve the absolute value of the argument
until the result $z$ lies in $[0,1/2]$. Then
\begin{equation}\label{eq:exptail}
 0\le\mathrm e^z-\sum_{j=0}^{12}\frac{z^j}{j!}
 \le\frac{2z^{13}}{13!}.
\end{equation}
The first omitted term is $z^{13}/13!$, and each subsequent
term is at most half its predecessor. Evaluate the polynomial in
\eqref{eq:exptail} by Horner's rule, add the remainder bound to
the upper endpoint, and undo each halving by squaring. For a
negative argument, take reciprocals in reverse order. We use
\[
 \tanh t=\frac{\mathrm e^{2t}-1}{\mathrm e^{2t}+1},
 \qquad 2\cosh t=\mathrm e^t+\mathrm e^{-t}.
\]

All interval operations use outward rounding. For a product,
take the minimum and maximum of the four endpoint products.
For a difference, subtract the upper endpoint of the second
interval from the lower endpoint of the first to obtain the
lower bound, and reverse the roles of the endpoints for the
upper bound. For division, first enclose the reciprocal of the
denominator on an interval that excludes zero. For a maximum
or minimum, apply the same operation separately to the lower
and upper endpoints.

One may evaluate repeated occurrences of a variable independently,
at the cost of a wider interval. In the longer calculations we
usually retain twelve decimal places and evaluate the sums in
\eqref{eq:logtail} and \eqref{eq:exptail} as fractions before
rounding. Whenever rounding obscures a strict inequality, we
return to the defining expressions and increase the precision.
The printed intermediate bounds serve as checks.

\section{Proof of Proposition~\ref{ov:small}}\label{sec:small}

\subsection{Quadratics and cubics}

For $n=2$ the only critical point is $(z_1+z_2)/2$. The triangle
inequality gives $|z_1-c|+|z_2-c|\ge|z_1-z_2|$, with equality
at the midpoint. Hence the distance from either zero to the
critical point is $\sigma_1(p)=|z_1-z_2|/2$.

For cubics, Borcea's proof uses apolarity, as explained by
Khavinson et al.~\cite[\S4]{KPPSS11}. We give a proof based on
the angle at the chosen zero and the quadratic formula.

\begin{proof}[Proof of Proposition~\ref{ov:small} for $n=3$]
A multiple zero is itself a critical point. Translate the chosen
simple zero to the origin and rotate the bisector of the smaller
angle between the other two zeros onto the positive real axis.
After relabeling, we may write
\[
 z_1=r\mathrm e^{i\theta},\qquad z_2=s\mathrm e^{-i\theta},
 \qquad z_3=0,\qquad r,s>0,\quad 0\le\theta\le\pi/2.
\]

For every $c\in\mathbb C$, the identity
$\mathrm e^{-i\pi/3}+\mathrm e^{i\pi/3}=1$ gives
\[
 \begin{aligned}
 \sum_{j=1}^3|z_j-c|
 &\ge\Re\bigl(\mathrm e^{-i\pi/3}(z_1-c)
       +\mathrm e^{i\pi/3}(z_2-c)-(z_3-c)\bigr)\\
 &=(r+s)\cos(\pi/3-\theta).
 \end{aligned}
\]
Minimizing over $c$ yields
\begin{equation}\label{eq:cubicprojection}
 3\sigma_1(p)\ge(r+s)\cos(\pi/3-\theta).
\end{equation}
The critical points are the roots of
\begin{equation}\label{eq:cubiccritical}
 3t^2-2(z_1+z_2)t+rs=0.
\end{equation}

If $\pi/6\le\theta\le\pi/2$, then $|\pi/3-\theta|\le\pi/6$.
By \eqref{eq:cubicprojection},
\[
 3\sigma_1(p)\ge\frac{\sqrt3}{2}(r+s)\ge\sqrt{3rs}.
\]
Since the product of the roots of \eqref{eq:cubiccritical}
is $rs/3$, at least one has modulus at most
$\sqrt{rs/3}\le\sigma_1(p)$.

Now suppose $0\le\theta\le\pi/6$. Choose $w$ with
$w^2=(z_1+z_2)^2-3rs$ and $\Re w\ge0$. Since
$z_1+z_2=(r+s)\cos\theta+i(r-s)\sin\theta$, we have
\[
 \Re(w^2)
 =(r+s)^2\left(\cos^2\theta-\frac34\right)
 +(r-s)^2\left(\frac34-\sin^2\theta\right).
\]
Thus $(\Re w)^2\ge\Re(w^2)\ge(r+s)^2(\cos^2\theta-3/4)$.
One root of \eqref{eq:cubiccritical} therefore satisfies
\begin{align*}
 \left|\frac{z_1+z_2-w}{3}\right|
 &=\frac{rs}{|z_1+z_2+w|}\\
 &\le\frac{r+s}{4\bigl(\cos\theta+
                    \sqrt{\cos^2\theta-3/4}\bigr)}\\
 &=\frac{r+s}{3}
   \left(\cos\theta-\sqrt{\cos^2\theta-3/4}\right),
\end{align*}
where we used $4rs\le(r+s)^2$. Finally,
\[
 \cos^2\theta-\frac34
 -\left(\frac{\cos\theta-\sqrt3\sin\theta}{2}\right)^2
 =\frac{\sin\theta}{2}(\sqrt3\cos\theta-3\sin\theta)\ge0.
\]
It follows that
$\cos\theta-\sqrt{\cos^2\theta-3/4}\le\cos(\pi/3-\theta)$.
The conclusion follows from \eqref{eq:cubicprojection}.
\end{proof}

\subsection{The pairing bound for quartics}

Schubr~\cite{Sch26} proved the quartic case by combining local
estimates with a finite partition of the parameter space.
We give a different proof of the bound in terms of the circular
deviation.

For four zeros, the circular deviation defined by Khavinson
et al.~\cite[\S4]{KPPSS11} is
\begin{equation}\label{eq:pairing}
 R:=\frac14
 \max_{\substack{|v_i|=1\\v_1+v_2+v_3+v_4=0}}
 \left|\sum_{i=1}^4v_i z_i\right|
 =\frac14\max_{\{i,j\}\,\dot\cup\,\{k,l\}=\{1,2,3,4\}}
 \bigl(|z_i-z_j|+|z_k-z_l|\bigr).
\end{equation}
To see the second equality, observe that the chords with endpoints
$v_1,v_2$ and $-v_3,-v_4$ have the same midpoint. If the midpoint
is zero, both chords are diameters. Otherwise the midpoint uniquely
determines the unordered pair of endpoints on the unit circle.
In either case the four directions form two antipodal pairs.
For a fixed pairing, the two differences of zeros can be rotated
independently, so the maximum modulus of their sum is the sum
of their moduli.

\begin{proof}[Proof of Proposition~\ref{ov:small} for $n=4$]
It suffices to consider a simple zero $a$. We have $R>0$ by
\eqref{eq:pairing}. Take $R$ as the unit of length and retain
the original notation for the rescaled points. We may assume
that $p$ is monic. Suppose, to the contrary, that
$|a-\zeta_i|>1$ for $1\le i\le3$.

\step{1}{Two necessary inequalities}
In the coordinate $t=a-z$, the zeros are $0,w_1,w_2,w_3$,
where $w_i=a-z_i$. Throughout the proof, whenever $i$ is fixed,
$j$ and $k$ denote the other two indices in $\{1,2,3\}$. By
\eqref{eq:pairing},
\begin{equation}\label{eq:radial}
 r_i:=|w_i|,\qquad d_i:=|w_j-w_k|,\qquad r_i+d_i\le4.
\end{equation}
Lemma~\ref{lem:sep} and \eqref{eq:qproduct} give
\begin{equation}\label{eq:3-1}
 r_i>\sqrt2,\qquad r_1r_2r_3=|p'(a)|>4.
\end{equation}

Let $D=w_1w_2w_3$ and let $e_1,e_2,e_3$ be the elementary
symmetric functions of $q_1,q_2,q_3$. Comparing coefficients in
\[
 \frac{d}{dt}\left(t\prod_{i=1}^3(w_i-t)\right)
 =p'(a-t)=D\prod_{i=1}^3(1-tq_i)
\]
gives
\begin{equation}\label{eq:quarticcoeff}
 De_1=2\sum_{i<j}w_iw_j,\qquad
 De_2=3\sum_{i=1}^3w_i,\qquad De_3=4.
\end{equation}
We shall use the two quantities
\begin{equation}\label{eq:quarticforms}
 \begin{aligned}
 S={}&48-27\sum_{i=1}^3r_i^2
       +12\sum_{i<j}r_i^2r_j^2-3r_1^2r_2^2r_3^2
       -\sum_{i=1}^3(4r_i^2-9)d_i^2,\\
 \Phi={}&\left|\sum_{i=1}^3(3-8/r_i^2)w_i\right|^2
         -\left(|D|-\frac{16}{|D|}\right)^2.
 \end{aligned}
\end{equation}
We claim that
\begin{equation}\label{eq:3-2}
 S<0,\qquad \Phi<0.
\end{equation}

Indeed, substituting \eqref{eq:quarticcoeff} and using
$2\Re(w_j\bar w_k)=r_j^2+r_k^2-d_i^2$ gives
\[
 \begin{aligned}
 \frac{S}{|D|^2}
 &=|e_1|^2-|e_2|^2-3+3|e_3|^2\\
 &=-3\prod_{i=1}^3(1-|q_i|^2)
   -\sum_{i=1}^3(1-|q_i|^2)|q_j-q_k|^2<0.
 \end{aligned}
\]
The last equality follows by expanding the squares, and the
strict inequality follows from $|q_i|<1$.

For the second inequality, expand
$e_2-\bar e_1e_3=\sum_{i=1}^3(1-|q_i|^2)q_jq_k$.
Since $2|q_jq_k|\le|q_j|^2+|q_k|^2$,
\[
 \begin{aligned}
 |e_2-\bar e_1e_3|
 &\le\frac12\sum_{i=1}^3(1-|q_i|^2)(|q_j|^2+|q_k|^2)\\
 &=1-|e_3|^2-\prod_{i=1}^3(1-|q_i|^2)<1-|e_3|^2.
 \end{aligned}
\]
By \eqref{eq:quarticcoeff}, $e_1=2\sum_i1/w_i$, and hence
\[
 D(e_2-\bar e_1e_3)
 =3\sum_{i=1}^3w_i-8\sum_{i=1}^3\frac1{\bar w_i}
 =\sum_{i=1}^3(3-8/r_i^2)w_i.
\]
Since $|D|(1-|e_3|^2)=|D|-16/|D|>0$ by \eqref{eq:3-1},
squaring proves $\Phi<0$.

\step{2}{The case $r_1,r_2,r_3\ge2$}
We first show that $w_1,w_2,w_3$ lie in a disk of radius $3/2$
whose center $c$ satisfies $|c|=5/2$. By \eqref{eq:radial},
$2\le r_i\le4$. The condition $|w_i-c|\le3/2$ restricts the
argument of $c$ to an arc centered at $\arg w_i$ with half-angle
$\alpha_i$ given by
\[
 \cos\alpha_i=\frac{r_i^2+4}{5r_i}\ge\frac45.
\]
Also $d_k\le2$. If $\theta$ is the smaller angle between $w_i$
and $w_j$, then
\[
 4\ge d_k^2=(r_i-r_j)^2+4r_ir_j\sin^2(\theta/2),
\]
so $\theta\le\pi/3$. After a rotation we may take $\arg w_1=0$
and $\arg w_2,\arg w_3\in[-\pi/3,\pi/3]$. The three arcs can
therefore be treated as intervals on the real line. It suffices
to show that every two intersect.

Fix $i,j$ and consider the configuration at angular separation
$\alpha_i+\alpha_j$. The two points lie on the boundary of the
same disk, on opposite sides of the line through $0$ and $c$.
For $\nu=i,j$, let $\beta_\nu\in[0,\pi]$ be the angle between
$c$ and $w_\nu-c$ in this configuration. The cosine rule gives
\[
 \cos\beta_\nu=\frac{2r_\nu^2-17}{15}.
\]
The distance between the two boundary points is $3\sin t$, where
$t=(\beta_i+\beta_j)/2$. For the original points,
\begin{equation}\label{eq:chordbound}
 d_k\le\min\{2,8-r_i-r_j\},
\end{equation}
since $r_i-r_k\le d_j\le4-r_j$ and $d_k\le4-r_k$.

If $t\ge\pi/4$, then $t\le\arccos(-3/5)$ because $r_i,r_j\ge2$.
Hence $3\sin t>2$. If $t\le\pi/4$, then
\[
 8-r_i-r_j
 =\sum_{\nu\in\{i,j\}}\frac{15}{4+r_\nu}\sin^2(\beta_\nu/2)
 \le\frac52\sin^2t\le3\sin t.
\]
The first inequality follows from
$\sin^2t-\sin^2(\beta_i/2)-\sin^2(\beta_j/2)
=2\sin(\beta_i/2)\sin(\beta_j/2)\cos t\ge0$.
In either case \eqref{eq:chordbound} gives $d_k\le3\sin t$.
At fixed radii the distance increases with angular separation
on $[0,\pi]$, so the original separation is at most
$\alpha_i+\alpha_j$. The three intervals intersect pairwise
and hence have a common point. This proves the assertion about $c$.

For $0\le\lambda<1$, consider the polynomial
\[
 P_\lambda(t)=t\prod_{i=1}^3\bigl(t-c-\lambda(w_i-c)\bigr).
\]
We claim that every zero $w$ of $P_\lambda'$ belongs to one of
the two disks
\begin{equation}\label{eq:twodisks}
 |w-c|\le3\lambda/2,\qquad |4w-c|\le3\lambda/2.
\end{equation}
Indeed, the origin is a simple zero of $P_\lambda$, and all its
other zeros lie in the first disk. If $w$ lies outside that disk,
logarithmic differentiation gives
\[
 -\frac1{3w}
 =\frac13\sum_{i=1}^3\frac1{w-c-\lambda(w_i-c)}.
\]
The map $\xi\mapsto1/(w-\xi)$ sends the first disk to a closed
disk, since its pole lies outside. The average on the right
belongs to the image disk. Its inverse image is $4w$, which
proves the second inequality in \eqref{eq:twodisks}.

The centers in \eqref{eq:twodisks} are $15/8$ apart, whereas
the sum of the radii is $15\lambda/8$. Thus the disks are
disjoint for $\lambda<1$. By continuity of the roots of
$P_\lambda'$ as a multiset, the number of roots in each disk
is locally constant and hence constant on $[0,1)$.
At $\lambda=0$ we have $P_0'(t)=(t-c)^2(4t-c)$, so the second
disk contains one root. Letting $\lambda\uparrow1$ gives a zero
$w$ of $P_1'$ with $|4w-c|\le3/2$. Consequently $|w|\le1$.
Since $P_1(t)=p(a-t)$, the point $a-w$ is a critical point of
$p$, a contradiction.

\step{3}{The case in which two radii are at most $3/2$}
Relabel the zeros so that $x=r_1\ge y=r_2\ge z=r_3$.
Step~2 gives $z<2$. Suppose $y\le3/2$. By \eqref{eq:radial}
and \eqref{eq:3-1},
\[
 16/9<x\le4,\qquad 0<z^2-2\le y^2-2\le1/4.
\]
The parallelogram identity gives
$|w_2+w_3|^2=2y^2+2z^2-d_1^2$. Expanding the other two squared
distances and using $\sqrt{t}\le1+t/4$ for $t\ge0$, we obtain
\begin{equation}\label{eq:twodist}
 \begin{aligned}
 d_2^2+d_3^2
 &\ge2x^2+y^2+z^2-2x\sqrt{2y^2+2z^2-d_1^2}\\
 &\ge2x^2-2x+(1-x)(y^2+z^2)+\frac{x}{2}d_1^2.
 \end{aligned}
\end{equation}
In \eqref{eq:quarticforms}, replace the coefficient $9-4z^2$
of $d_3^2$ by $9-4y^2\ge0$ and apply \eqref{eq:twodist}.
The resulting coefficient of $d_1^2$ is
\[
 9-4x^2+\frac{x}{2}(9-4y^2)
 \le9-4x^2+\frac x2<0.
\]
We may therefore use $d_1\le4-x$ to obtain
\begin{equation}\label{eq:smallradii}
 \begin{aligned}
 S\ge{}&(x-2)^2(-4x^2+33x/2+34)\\
 &+(-2x^3+14x^2-9x-18)(y^2-2)\\
 &+\bigl(6x^2-x-2+(12-3x^2)(y^2-2)\bigr)(z^2-2)\\
 &+4(x-1)(y^2-2)(y^2+z^2-4).
 \end{aligned}
\end{equation}
The first parenthesis is at least $34$ since $x\le4$.
The coefficient of $z^2-2$ is at least
$6x^2-x-2-3x^2/4>0$. The coefficient of $y^2-2$ on the
second line is increasing on $[16/9,4]$, since its derivative
$-6x^2+28x-9$ is concave and positive at both endpoints.
The coefficient exceeds $-1$ at $16/9$ and is positive at $1.9$.
Thus for $x\le1.9$ the first two lines of \eqref{eq:smallradii}
sum to at least $34(0.1)^2-1/4>0$. For $x\ge1.9$ every term
is nonnegative. Both conclusions contradict \eqref{eq:3-2}.

\step{4}{Bounds for the two larger radii}
It remains to consider $x\ge y>3/2$ and $\sqrt2<z<2$. Put
\[
 h=\frac{x+y}{2},\qquad \delta=\frac{x-y}{2},\qquad \ell=z^2-2.
\]
Since $x-z\le d_2\le4-y$ and $z\le y\le h$, we have
\begin{equation}\label{eq:hkl}
 \frac32\le h\le2+\frac z2<3,\qquad
 0\le \delta\le h-\frac32,\qquad 0<\ell\le\min\{2,h^2-2\}.
\end{equation}
Define
\[
 \begin{aligned}
 f(s)&=(4s^2-9)(4-s)^2,\\
 A(h)&=282-144h-116h^2+64h^3-2h^4,\\
 G(h)&=21-3(h^2-4)^2.
 \end{aligned}
\]
The coefficients of $d_1^2,d_2^2$ in $S$ are negative.
By \eqref{eq:radial} their combined contribution is at least
$-f(h+\delta)-f(h-\delta)$. Substituting $x=h+\delta$,
$y=h-\delta$ and $z^2=2+\ell$ in \eqref{eq:quarticforms}
and collecting powers of $\delta$ gives
\begin{equation}\label{eq:3-3}
 S\ge A(h)+\ell G(h)+\delta^2B+(9-4z^2)d_3^2,
\end{equation}
where
\[
 B=-116+192h-60h^2-2\delta^2+\ell(24+6h^2-3\delta^2).
\]
In particular, $B\ge-116+192h-60h^2-2\delta^2$ by \eqref{eq:hkl}.

For the numerical bounds in this step we use the elementary
inequality
\begin{equation}\label{eq:curvature}
 P(s)\ge P(s_0)-\frac{P'(s_0)^2}{2c}
 \qquad\text{if }P''\ge c>0
\end{equation}
on an interval containing $s$ and $s_0$. Indeed, the quadratic
$P(s_0)+P'(s_0)(s-s_0)+c(s-s_0)^2/2$ is a lower bound for
$P(s)$, and its minimum is the right-hand side of
\eqref{eq:curvature}.

For $3/2\le z\le2$, we claim that
\begin{equation}\label{eq:thirdterm}
 (9-4z^2)d_3^2\ge-f(z)\ge2-18\ell.
\end{equation}
The first inequality follows from $d_3\le4-z$. For the second,
the polynomial
\[
 18(z^2-2)-2-f(z)=-4z^4+32z^3-37z^2-72z+106
\]
has second derivative $118-48(z-2)^2\ge106$. Its value at $1.7$
is $0.4776$ and its derivative there is $1.032$.
By \eqref{eq:curvature} the polynomial is positive throughout
$[3/2,2]$. For $z<3/2$ the term $(9-4z^2)d_3^2$ is nonnegative.

We first exclude $2\le h\le3$. In this range $\delta^2\le9/4$, so
$B\ge b(h):=-120.5+192h-60h^2$. For either range of $z$,
$(9-4z^2)d_3^2\ge-18\ell$. Since $\ell\le2$, \eqref{eq:3-3}
gives
\begin{equation}\label{eq:largeh}
 S\ge\min\{A(h),A(h)+2(G(h)-18)\}
     +\min\{0,9b(h)/4\}.
\end{equation}
To check positivity, consider the four possible sums in
\eqref{eq:largeh}. The second derivatives of $A$ and $A+2(G-18)$
are
\[
 -232+384h-24h^2,\qquad -136+384h-96h^2,
\]
respectively. Both are positive on $[2,3]$. At $h=2$ the two
functions have values $10$ and $16$, respectively, and both
have derivative $96$. The function $A+9b/4$ is convex and
lies above its tangent $62.875-12(h-2)>0$ at $h=2$.
Finally, $A+2(G-18)+9b/4$ has second derivative
$-406+384h-96h^2\le-22$. Its endpoint values are $68.875$
and $37.875$, so concavity gives positivity on the entire
interval. Thus \eqref{eq:largeh} contradicts \eqref{eq:3-2}.

We now have $3/2\le h\le2$. Since $\delta\le1/2$,
\begin{equation}\label{eq:Bbound}
 B\ge-116.5+192h-60h^2\ge27.5.
\end{equation}
The last inequality follows by evaluating the concave quadratic
at the endpoints. We also need
\begin{equation}\label{eq:3-4}
 A(h)>-1.05,\qquad A(h)+2+(G(h)-18)(h^2-2)>0.
\end{equation}
For the first inequality, $A''\ge290$, $A(1.76)>-1.04$ and
$|A'(1.76)|<2$. Thus \eqref{eq:curvature} gives
$A(h)>-1.04-4/580>-1.05$. The second expression in
\eqref{eq:3-4} has second derivative
\[
 -418+384h+336h^2-90h^4.
\]
This polynomial is concave on $[3/2,2]$ and is at least $254$
at both endpoints. At $h=1.71$ the expression itself exceeds
one and its derivative has modulus less than one. Applying
\eqref{eq:curvature} with $c=254$ proves the second inequality.

If $z\ge3/2$, then \eqref{eq:3-3}, \eqref{eq:thirdterm} and
\eqref{eq:Bbound} give
\[
 S\ge A(h)+2+(G(h)-18)\ell.
\]
The right-hand side is affine in $\ell$ and positive at both
$\ell=0$ and $\ell=h^2-2$ by \eqref{eq:3-4}. This contradicts
\eqref{eq:3-2}, so $z<3/2$.

Now $G(h)>0$ on $[3/2,2]$ and $(9-4z^2)d_3^2\ge0$. Hence
\eqref{eq:3-2}, \eqref{eq:3-3} and \eqref{eq:Bbound} force
$A(h)<0$. Since $A$ is convex and
\[
 A(1.68)>0.21,\quad A'(1.68)<0,\qquad
 A(1.84)>0.07,\quad A'(1.84)>0,
\]
we obtain $1.68<h<1.84$. On this smaller interval $G$ is
increasing and $G(1.68)>16$. The quadratic in \eqref{eq:Bbound}
exceeds $32$ at both endpoints. Consequently
\begin{equation}\label{eq:restricted}
 1.68<h<1.84,\quad G(h)>16,\quad B>32,\quad
 0>S\ge A(h)+16\ell+32\delta^2.
\end{equation}
In particular,
\begin{equation}\label{eq:3-5}
 \ell<0.066,\qquad \delta^2<0.033,\qquad y>1.55.
\end{equation}
Indeed, \eqref{eq:3-4} and \eqref{eq:restricted} give
$16\ell+32\delta^2<1.05$. If $y\le1.55$, then
$\delta\ge h-1.55$ and $S\ge A(h)+32(h-1.55)^2$.
The polynomial on the right has second derivative at least $354$,
value greater than $0.19$ at $1.73$, and derivative of modulus
less than one there. By \eqref{eq:curvature} it is positive,
a contradiction.

\step{5}{A lower bound for $2S+\Phi$}
Put $b_i=3-8/r_i^2$. By \eqref{eq:restricted} and \eqref{eq:3-5},
\[
 1.68<x=h+\delta<2.022,\qquad 1.55<y\le h<1.84,
 \qquad 2<z^2<2.066.
\]
It follows that
\begin{equation}\label{eq:bi}
 0<b_1<1.05,\qquad -0.34<b_2<0.64,\qquad -1<b_3<0.
\end{equation}
Using
\[
 \left|\sum_{i=1}^3b_iw_i\right|^2
 =\left(\sum_{i=1}^3b_i\right)\left(\sum_{i=1}^3b_i r_i^2\right)
  -\sum_{i=1}^3b_jb_k d_i^2,
\]
we see that the coefficient of $d_i^2$ in $2S+\Phi$ is
$-2(4r_i^2-9)-b_jb_k$. By \eqref{eq:bi}, the coefficients of
$d_1^2$ and $d_2^2$ are negative, since $4x^2-9\ge4y^2-9>0.61$.
The coefficient of $d_3^2$ is positive, since $9-4z^2>0.736$.

Let $S_*,\Phi_*$ denote the values of the expanded expressions
in \eqref{eq:quarticforms} after the formal substitutions
$d_1=4-x$, $d_2=4-y$, $d_3=0$. We use only the signs of the
coefficients and \eqref{eq:radial}, so the substituted distances
need not be realized by a configuration of points. We have
\begin{equation}\label{eq:star}
 2S+\Phi\ge2S_*+\Phi_*,\qquad
 S_*=A(h)+\ell G(h)+\delta^2B>-1.05+16\ell+32\delta^2,
\end{equation}
by \eqref{eq:3-3}, \eqref{eq:3-4} and \eqref{eq:restricted}.

Write $t=h-1.68$, so $0<t<0.16$. Since
$x^2+z^2-(4-y)^2=8h-14+\ell+(4h-8)\delta$, interchanging
$x$ and $y$ changes only the sign of the last term. Thus
\begin{equation}\label{eq:phistar}
 \begin{aligned}
 \Phi_*={}&(b_1+b_2)
 \bigl[6h^2+6\delta^2-16+b_3(8h-14+\ell)\bigr]\\
 &+b_3(4h-8)\delta(b_1-b_2)+b_3^2(2+\ell)
 -\frac{(|D|^2-16)^2}{|D|^2}.
 \end{aligned}
\end{equation}
The term $b_3(4h-8)\delta(b_1-b_2)$ is nonnegative because
$b_3<0$, $h<2$, $\delta\ge0$ and $b_1\ge b_2$.

For the first factor in \eqref{eq:phistar}, we have
\begin{equation}\label{eq:bsum}
 b_1+b_2
 =6-\frac{16}{h^2}
 -\frac{16\delta^2(3-\delta^2/h^2)}{(h^2-\delta^2)^2}
 >0.3+5t-7\delta^2>0.
\end{equation}
Indeed, $6-16/h^2$ exceeds $0.3$ at $h=1.68$ and has derivative
$32/h^3>5$ on $[1.68,1.84]$. Also
$48/(h^2-\delta^2)^2<7$ by \eqref{eq:3-5} and \eqref{eq:restricted}.

For the second factor, use $b_3=-1+4\ell/(2+\ell)$ and
$|8h-14|\le0.72$ to obtain
\begin{equation}\label{eq:bfactor}
 \begin{aligned}
 6h^2+6\delta^2-16+b_3(8h-14+\ell)
 &\ge6h^2-8h-2-2.44\ell\\
 &>1+12t.
 \end{aligned}
\end{equation}
The last inequality follows by substituting $h=1.68+t$ and
$\ell<0.066$. Moreover,
\begin{equation}\label{eq:bthird}
 b_3^2(2+\ell)=2-7\ell+\frac{16\ell^2}{2+\ell}\ge2-7\ell.
\end{equation}

It remains to bound the subtracted term in \eqref{eq:phistar}.
By \eqref{eq:3-1} and $h<1.84$,
\[
 16<|D|^2=(2+\ell)(h^2-\delta^2)^2\le2h^4+12\ell.
\]
The function $s\mapsto(s-16)_+^2/s$ on $(0,\infty)$ is
nondecreasing and has derivative between zero and one.
Consequently
\begin{equation}\label{eq:Dterm}
 \frac{(|D|^2-16)^2}{|D|^2}
 \le2\left(h^2-\frac8{h^2}\right)_+^2+12\ell
 \le100t^2+12\ell.
\end{equation}
For the last inequality, $h^2-8/h^2$ is negative at $1.68$,
and its derivative $2h+16/h^3$ is decreasing and less than
seven on $[1.68,1.84]$.

Both lower bounds in \eqref{eq:bsum} and \eqref{eq:bfactor}
are positive, so we may multiply them. Substituting the product,
\eqref{eq:bthird} and \eqref{eq:Dterm} into \eqref{eq:phistar}
and using \eqref{eq:star} gives
\[
 \begin{aligned}
 2S+\Phi
 &>-0.1+(0.3+5t)(1+12t)-100t^2
     +13\ell+(57-84t)\delta^2\\
 &\ge0.2+t(8.6-40t)>0,
 \end{aligned}
\]
since $0<t<0.16$. This contradicts \eqref{eq:3-2}.
Hence some critical point lies within distance one of $a$ in
the rescaled coordinates, or within distance $R$ in the
original coordinates.
\end{proof}

\section{Oblique segments for Proposition~\ref{ov:oblique}}\label{sec:oblique}

Assume \eqref{ov:normalization} and \eqref{ov:contrary}, with $n\ge5$.
For $s>0$ and $|\omega|=1$, the segment identity \eqref{ov:segment} gives
\begin{equation}\label{ob:segment}
 B_s:=\frac{n|p(a-\omega s)|}{s|p'(a)|}
 =\frac{n}{|p'(a)|}\prod_{i=1}^{n-1}|a-\omega s-z_i|
 =n\left|\int_0^1 H(\omega sx)\dd x\right|.
\end{equation}
We bound the product from above and the modulus of a quadrature sum
for the integral from below. The main difficulty is that the values
of $H$ at different nodes can have different arguments. We shall
choose a single direction onto which we project all the values.

\subsection{Choice of direction}\label{subsec:4-1}
After conjugation, if necessary, we may assume that $\I\mu\ge0$.
By \eqref{ov:budget}, $2a\Re\mu\ge a^2|\mu|^2$. Since $a>0$, we may
choose any $k\ge0$ and set
\begin{equation}\label{ob:direction}
 \omega=\frac{a+k\bar\mu}{|a+k\mu|},\qquad
 \omega\mu=X+i\sqrt L,\qquad
 \frac a\omega=A+ik\sqrt L.
\end{equation}
Indeed, $\I(\omega\mu)=a\I\mu/|a+k\mu|\ge0$ and
$a/\omega-k\omega\mu$ is real. Both $A$ and $X$ are nonnegative.
Taking moduli and then the real part of $(a/\omega)(\omega\mu)$ gives
\[
 A=\sqrt{a^2-k^2L},\qquad X^2+L=|\mu|^2,\qquad
 a\Re\mu=AX-kL.
\]
In particular, $X\ge\Re\mu$. If $\mu\ne0$, the inequality
$(|\mu|A-X/|\mu|)^2\ge0$ gives
\[
 a^2|\mu|^2+2kL\le2AX
 \le|\mu|^2(a^2-k^2L)+\frac{X^2}{|\mu|^2}.
\]
Substituting $X^2=|\mu|^2-L$ and collecting the terms in $L$, we obtain
\begin{equation}\label{eq:4-1}
 L\le\frac{|\mu|^2}{(1+k|\mu|^2)^2}.
\end{equation}
For $\mu=0$ we have $X=L=0$, so \eqref{eq:4-1} still holds.

\subsection{Projection at the endpoint}\label{subsec:4-2}
For a unit complex number $\xi$, write $\pi_\xi x=\R(\bar\xi x)$.
We shall truncate the projection at $-\ell$ to control the contribution
of zeros far from the endpoint. Put
\[
 N(D)=\frac{D-D^{-1}}{\log D}\quad(D>1),\qquad N(1)=2.
\]

\begin{lem}\label{lem:clip}
Let $\ell\ge0$. If $D\ge\max\{1,\pi_\xi a+\ell\}$, then
\begin{equation}\label{eq:4-2}
 \sum_{i=1}^n\max\{\pi_\xi z_i,-\ell\}
 \ge n\pi_\xi(a-\bar\mu)
   +\frac{n}{n-1}N(D)\log\frac{n}{|p'(a)|}.
\end{equation}
Let $h>0$, $y\ge0$, $b=hy\le1$ and $\lambda=h\tanh b$.
If $\ell\ge1/h-y$, then for every $x\in\C$,
\begin{equation}\label{eq:4-3}
 \log|x-y\xi|\le h|x|-1-\log h+\log\cosh b
 -\lambda\bigl(\max\{\pi_\xi x,-\ell\}-y\bigr).
\end{equation}
For $b\le3/4$ it suffices to assume $\ell\ge1/h-5y/4$.
We use the convention $\log 0=-\infty$.
\end{lem}
\begin{proof}
\step{1}{The sum of the truncated projections}
Fix $j$ and write $\rho=|a-\zeta_j|>1$. Since
$a-\bar q_j=(1-\rho^{-2})a+\rho^{-2}\zeta_j$, we have
\[
\begin{aligned}
 \pi_\xi(a-\bar q_j)-\max\{\pi_\xi\zeta_j,-\ell\}
 &\le(1-\rho^{-2})\min\{\pi_\xi(a-\zeta_j),\pi_\xi a+\ell\}\\
 &\le(1-\rho^{-2})\min\{\rho,D\}\le N(D)\log\rho.
\end{aligned}
\]
For the last inequality, use the monotonicity of $N(\rho)$ when
$\rho\le D$ and of $N(\rho)/\rho$ when $\rho\ge D$. In fact,
$N(\mathrm e^t)=2\sinh(t)/t$ increases and
$\mathrm e^{-t}N(\mathrm e^t)=(1-\mathrm e^{-2t})/t$ decreases for $t>0$.
Now sum over $j$ and use
$\sum_j\log|a-\zeta_j|=\log(|p'(a)|/n)$ from \eqref{ov:derivative}.
Lemma~\ref{ov:convex} applied to $x\mapsto\max\{\pi_\xi x,-\ell\}$
gives \eqref{eq:4-2}.

\step{2}{The logarithmic bound before truncation}
Suppose $x\ne y\xi$. Set $w=h(\bar\xi x-y)$, $r=|w|$,
$v=\R w/r$ and $B=r-\tanh(b)\R w>0$.
With $\pi_\xi x$ in place of the maximum in \eqref{eq:4-3},
the right side minus the left side is
\begin{equation}\label{eq:4-4}
\begin{aligned}
 &|w+b|-1-\log r+\log\cosh b-\tanh(b)\R w\\
 &\qquad\ge B-1-\log B+bv+\log(\cosh b-v\sinh b)\\
 &\qquad\ge B-1-\log B\ge0.
\end{aligned}
\end{equation}
The first inequality follows by projecting $w+b$ onto $w/r$.
For the second, the function $v\mapsto bv+\log(\cosh b-v\sinh b)$
is concave on $[-1,1]$ and vanishes at both endpoints.

\step{3}{The effect of truncation}
It remains to consider $\pi_\xi x<-\ell$. Since
$\log(h|x-y\xi|)\le\log(h|x|+b)\le h|x|+b-1$, it suffices to prove
\[
 b\le\log\cosh b+h(\ell+y)\tanh b.
\]
Equality holds at $b=0$. For $b>0$, concavity of $\tanh$ on $[0,b]$
gives $\log\cosh b\ge(b/2)\tanh b$. Also,
\[
 \frac{d}{db}\left((1+b^2/3)\sinh b-b\cosh b\right)
 =\frac b3(b\cosh b-\sinh b)\ge0.
\]
Consequently,
\[
 \frac{b-\log\cosh b}{\tanh b}\le1-\frac b2+\frac{b^2}3
 \le\begin{cases}
 1,&0<b\le1,\\
 1-b/4,&0<b\le3/4.
 \end{cases}
\]
The two lower bounds on $\ell$ give the corresponding lower bounds
on $h(\ell+y)$.
\end{proof}

Write $a-\omega s=y\xi$, where $y\ge0$ and $|\xi|=1$.
If $y=0$, choose any unit $\xi$. Fix $h,y_0>0$ with $y\le y_0$
and $hy_0\le1$. We shall use
\begin{equation}\label{ob:cutoff}
 D\ge1,\qquad \ell=D-\pi_\xi a\ge1/h-y,\qquad
 h\tanh(hy)N(D)\le\frac{n-1}{n}.
\end{equation}
When $hy\le3/4$, we may replace $1/h-y$ in \eqref{ob:cutoff}
by $1/h-5y/4$. A sufficient choice for \eqref{ob:cutoff} is
$D\ge\max\{1,a,s+1/h\}$ with $h\tanh(hy_0)N(D)\le(n-1)/n$,
since $\pi_\xi a=y+s\pi_\xi\omega\le y+s$.

As $\pi_\xi a+\ell=D>0$, truncation leaves the term at $z_n=a$
unchanged. Removing that term from \eqref{eq:4-2} gives
\begin{equation}\label{ob:sum}
\begin{aligned}
 \sum_{i=1}^{n-1}\bigl(\max\{\pi_\xi z_i,-\ell\}-y\bigr)
 &\ge(n-1)s\pi_\xi\omega-n\pi_\xi\bar\mu\\
 &\quad+\frac{n}{n-1}N(D)\log\frac n{|p'(a)|}.
\end{aligned}
\end{equation}
By \eqref{ob:direction}, $y\pi_\xi\omega=A-s$ and
$y\pi_\xi\bar\mu=(A-s)X-kL$. Thus
\begin{equation}\label{ob:projection}
\begin{aligned}
 P_*&:=y\bigl((n-1)s\pi_\xi\omega-n\pi_\xi\bar\mu\bigr)
     =\bigl((n-1)s-nX\bigr)(A-s)+nkL,\\
 y^2&=a^2+s^2-2sA.
\end{aligned}
\end{equation}
Apply \eqref{eq:4-3} to the product in \eqref{ob:segment} and use
\eqref{ob:sum}. The coefficient of $\log(n/|p'(a)|)$ is
$1-nh\tanh(hy)N(D)/(n-1)\ge0$ by \eqref{ob:cutoff}.
The logarithm is negative by \eqref{ov:derivative}, so we may drop
its contribution. Since $\sum_{i=1}^{n-1}|z_i|=n-a$, we obtain
\[
 \log B_s\le(n-1)\bigl(h-1-\log h+\log\cosh(hy)\bigr)
 -h(a-1)-\frac{h\tanh(hy)}yP_*.
\]
At $y=0$ the quotient has limiting value $h^2$ and $P_*=0$.

Put $\beta=h\tanh(hy_0)/y_0$. The function $\tanh t/t$ decreases
for $t>0$, so $\beta\le h\tanh(hy)/y\le h^2$. For the same reason,
$x\mapsto\log\cosh(h\sqrt x)$ is concave, with derivative $\beta/2$
at $x=y_0^2$. Its tangent there gives
\begin{equation}\label{eq:4-5}
\begin{aligned}
 \log B_s
 &\le(n-1)\left(h-1-\log h+\log\cosh(hy_0)
                    +\frac\beta2(y^2-y_0^2)\right)\\
 &\quad-h(a-1)-\min\{\beta P_*,h^2P_*\}.
\end{aligned}
\end{equation}
The minimum accounts for both signs of $P_*$.

\subsection{Projection onto a common direction}
The next lemma uses only $|q_j|<1$ and the mean of the rotated
points $\omega q_j$. In particular, it applies to any unit $\omega$
for which $\omega\mu=X+i\sqrt L$.
For $0\le t<1$, put $D_X(t)=1-2Xt+t^2$ and define
\begin{equation}\label{ob:phase}
 \phi(t)=(n-1)\int_0^t\frac{\dd r}{D_X(r)},\qquad
 g(t)=(n-1)(1-|\mu|^2)\int_0^t
             \frac{r\dd r}{(1-r^2)D_X(r)}.
\end{equation}

\begin{lem}\label{lem:phase}
For every $t,t_*\in[0,1)$,
\begin{equation}\label{eq:4-6}
 \R\!\left(\mathrm e^{i\sqrt L\,\phi(t_*)}H(\omega t)\right)
 \ge D_X(t)^{(n-1)/2}
 \left(\frac{1+\cos\bigl(\sqrt L\,(\phi(t)-\phi(t_*))\bigr)}
 {1+g(t)}-1\right).
\end{equation}
\end{lem}
\begin{proof}
\step{1}{A disk for the logarithmic derivative}
Let $\mathbb E$ denote the average over $q=\omega q_1,\ldots,\omega q_{n-1}$.
Put
\[
 w=\mathbb E\frac{q}{1-tq},\qquad
 \mathbb E\frac1{1-tq}=1+tw.
\]
The covariance of $q$ and $(1-tq)^{-1}$, with no conjugation,
is $w-\omega\mu(1+tw)$. Since $\mathbb E|q|^2\le1$ and
\[
 1+2t\R\frac{q}{1-tq}
 =\frac{1-t^2|q|^2}{|1-tq|^2}\ge\frac{1-t^2}{|1-tq|^2},
\]
Cauchy--Schwarz gives
\[
 |(1-t\omega\mu)w-\omega\mu|^2
 \le(1-|\mu|^2)\left(\frac{1+2t\R w}{1-t^2}-|1+tw|^2\right).
\]
On collecting the terms in $|w|^2$, the coefficient is
$|1-t\omega\mu|^2+t^2(1-|\mu|^2)=D_X(t)$. Completing the square
and using \eqref{ob:phase}, we obtain
\begin{equation}\label{ob:disk}
 \left|(n-1)w-\frac{(n-1)(\omega\mu-t)}{D_X(t)}-g'(t)\right|
 \le g'(t).
\end{equation}

\step{2}{Integration and projection}
No factor of $H(\omega t)$ vanishes for $0\le t<1$.
Choose the continuous logarithm with value zero at $t=0$.
Its derivative is $-(n-1)w$. Since
$D_X'(t)=2(t-X)$, integration of \eqref{ob:disk} gives
\begin{equation}\label{ob:integrated}
 H(\omega t)=D_X(t)^{(n-1)/2}
   \exp\bigl(-i\sqrt L\,\phi(t)-W\bigr),\qquad |W-g(t)|\le g(t).
\end{equation}
We claim that for $g\ge0$,
\begin{equation}\label{ob:expdisk}
 |W-g|\le g\quad\Longrightarrow\quad
 |(1+g)\mathrm e^{-W}-1|\le g.
\end{equation}
Write $W=x+iy$. Then $x\ge0$ and $x^2+y^2\le2gx$.
Squaring the desired inequality reduces it to
$\cosh x-g\sinh x\le\cos y$. Since
$\cosh x-1=\tanh(x/2)\sinh x\le(x/2)\sinh x$ and $g\ge x/2$,
\[
 \cosh x-g\sinh x\le1-(g-x/2)x\le1-y^2/2\le\cos y.
\]
By \eqref{ob:expdisk}, the disk containing $\mathrm e^{-W}$
has center $1/(1+g)$ and radius $g/(1+g)$. After rotation through
$\sqrt L\,(\phi(t_*)-\phi(t))$, the least real part in the disk
is the real part of its rotated center minus its radius.
Substitution in \eqref{ob:integrated} gives \eqref{eq:4-6}.
\end{proof}

\subsection{Bounds on a rectangle}
Fix $s>0$ and $t_*\in[0,1)$. We seek bounds valid for
\begin{equation}\label{ob:rectangle}
 0\le l\le X\le r<1,\qquad 0\le L\le L_+<1-l^2.
\end{equation}
At a node $0\le t<1$, let $z=\min\{t,l\}$. We first show that
\begin{equation}\label{eq:4-7}
\begin{aligned}
 g(t)&\le G\left(1-\frac{L}{1-l^2}\right),\\
 G&=\frac{n-1}{4}\bigl[\log D_l(z)-(1+l)\log(1-z)
                                  -(1-l)\log(1+z)\bigr]
      +\frac{n-1}{2}\log\frac{1-z^2}{1-t^2}.
\end{aligned}
\end{equation}
In the integral for $g$ in \eqref{ob:phase}, write
\[
 \frac{1-|\mu|^2}{D_X(v)}
 =\left(1-\frac{L}{1-X^2}\right)\frac{1-X^2}{D_X(v)}.
\]
The first factor is at most $1-L/(1-l^2)$. The derivative of the
second factor with respect to $X$ is $2(v-X)(1-Xv)/D_X(v)^2$.
For $v\le l$ the maximum is attained at $X=l$. For $v\ge l$
we use $D_X(v)=1-X^2+(v-X)^2\ge1-X^2$. Integrating over
$[0,z]$ and $[z,t]$ gives \eqref{eq:4-7}.

To bound the phase difference, put
\[
\begin{gathered}
 b_-=1-r^2+(r-\max(t,t_*))_+^2,\qquad
 b_+=\max(D_r(t),D_r(t_*)),\\
 \bar b=1-r(t+t_*)+(t^2+tt_*+t_*^2)/3.
\end{gathered}
\]
For $v$ between $t$ and $t_*$, we have $D_X(v)\ge D_r(v)$ and
$b_-\le D_r(v)\le b_+$. If $t\ne t_*$, the mean of $D_r$ on
the interval is $\bar b$. Applying the chord bound
$1/x\le(b_-+b_+-x)/(b_-b_+)$ to $x=D_r(v)$ and integrating in $v$ gives
\begin{equation}\label{eq:4-8}
 |\phi(t)-\phi(t_*)|\le K:=(n-1)|t-t_*|
                 \frac{b_-+b_+-\bar b}{b_-b_+}.
\end{equation}
For $t=t_*$ both sides vanish.

Choose $\alpha\in[0,\pi]$ separately at each node and set
\[
 c=1+\cos\alpha+\tfrac12\alpha\sin\alpha,\qquad
 d=\frac{K^2}{2}\frac{\sin\alpha}{\alpha},
\]
where $\sin\alpha/\alpha=1$ at $\alpha=0$.
The function $x\mapsto\cos\sqrt x$ is convex on $[0,\pi^2]$
because $\sin t/t$ decreases on $(0,\pi]$. Its tangent at
$\alpha^2$ is nonincreasing and is at most $-1$ for $x\ge\pi^2$.
Thus \eqref{eq:4-8} gives
$1+\cos(\sqrt L\,(\phi(t)-\phi(t_*)))\ge c-dL$.
By \eqref{eq:4-7}, the factor in parentheses in \eqref{eq:4-6}
is bounded below by
\begin{equation}\label{eq:4-9}
 \frac{c-dL}{1+G(1-L/(1-l^2))}-1.
\end{equation}
When $c-dL<0$, the bound follows directly from the nonnegativity
of $1+\cos(\sqrt L\,(\phi(t)-\phi(t_*)))$.

\subsection{Quadrature and its error}\label{subsec:4-5}
For a quadrature rule on $[0,1]$ with nodes $\tau_i$ and positive
weights $w_i$, put $T=\omega s$, $t_i=s\tau_i$ and write
\begin{equation}\label{ob:rule}
 S=\sum_{i=1}^N w_iH(T\tau_i),\qquad
 n\left|\int_0^1 H(Tx)\dd x-S\right|\le\epsilon.
\end{equation}
We first record the Gauss--Legendre rule in the normalization
used here and derive the error bound needed in \eqref{ob:rule}.

\begin{lem}\label{lem:nodes}
Let $L_0(x)=1$, $L_1(x)=x$ and
\[
 (j+1)L_{j+1}(x)=(2j+1)xL_j(x)-jL_{j-1}(x)\qquad(j\ge1).
\]
For $k\ge1$, let $\xi_1<\cdots<\xi_k$ be the zeros of $L_k$.
The rule on $[0,h]$, $h>0$, with
\begin{equation}\label{ob:weights}
 \tau_i=\frac h2(1+\xi_i),\qquad
 w_i=\frac{h}{(1-\xi_i^2)L'_k(\xi_i)^2}
\end{equation}
is exact for every polynomial of degree at most $2k-1$.
\end{lem}
\begin{proof}
We use the Legendre identities in
\cite[\S\S3.5(v), 18.5(ii), 18.9]{DLMF}.
By Rodrigues' formula,
\[
 L_k(x)=\frac1{2^k k!}\frac{\mathrm d^k}{\mathrm dx^k}(x^2-1)^k.
\]
Integrating by parts $k$ times shows that $L_k$ is orthogonal on
$[-1,1]$ to every polynomial of degree less than $k$. If $L_k$
changed sign at fewer than $k$ points in $(-1,1)$, multiplying it
by the product of the linear factors at the sign changes would give
a polynomial of constant sign with nonzero integral, contradicting
orthogonality. Hence all $k$ zeros are simple and lie in $(-1,1)$.

For a polynomial of degree at most $2k-1$, division by $L_k$ gives
a quotient and a remainder of degree at most $k-1$. The product
of the quotient and $L_k$ integrates to zero and vanishes at every
node. It remains to integrate the interpolating polynomial for
the remainder. Telescoping the recurrence gives
\[
 \sum_{j=0}^{k-1}(2j+1)L_j(x)L_j(\xi_i)
 =kL_{k-1}(\xi_i)\frac{L_k(x)}{x-\xi_i}.
\]
The sum integrates to $2$ and vanishes at every node except $\xi_i$,
where its value is $kL_{k-1}(\xi_i)L'_k(\xi_i)$.
Dividing by that value gives the $i$th Lagrange basis polynomial.
Now use $(1-\xi_i^2)L'_k(\xi_i)=kL_{k-1}(\xi_i)$ and rescale
$[-1,1]$ to $[0,h]$ to obtain \eqref{ob:weights}.
\end{proof}

For $k=7,9$ we shall need rational bounds on the nodes and weights.
In each row of \eqref{ob:roots}, a positive zero lies within $10^{-9}$
of $\widehat\xi$. The columns marked $-$ and $+$ enclose
$10^9L_k(\widehat\xi-10^{-9})$ and $10^9L_k(\widehat\xi+10^{-9})$,
respectively. The weight bound applies to both signs of the zero.
\begin{equation}\label{ob:roots}
\begin{array}{c|c|rr|c}
 k&\widehat\xi&-&+& \text{upper bound for } w_i/h\\ \hline
 7&0.405845151&(-4,-3)&(1,2)&0.190916\\
  &0.741531186&(2,3)&(-6,-5)&0.139853\\
  &0.949107912&(-17,-16)&(8,9)&0.064743\\ \hline
 9&0.324253423&(3,4)&(-2,-1)&0.156174\\
  &0.613371433&(-3,-2)&(4,5)&0.130306\\
  &0.836031107&(8,9)&(-5,-4)&0.090325\\
  &0.968160240&(-11,-10)&(29,30)&0.040638
\end{array}
\end{equation}
To verify the signs, take $d=10^9$, $b=d\widehat\xi\pm1$,
$U_0=1$ and $U_1=b$. The recurrence in Lemma~\ref{lem:nodes} gives
\[
 U_{j+1}=(2j+1)bU_j-j^2d^2 U_{j-1}
 \quad\text{gives}\quad U_j=j!d^j L_j(b/d).
\]
Thus the entries in the two sign columns bound $U_k/(k!d^{k-1})$.
The disjoint intervals, their reflections and the zero at the origin
account for all $k$ roots. To check the last column, evaluate the
recurrence up to $k-1$ by interval arithmetic and use
\[
 \frac{w_i}h=\frac{1-\xi_i^2}{(kL_{k-1}(\xi_i))^2}.
\]
For example, the last row gives $0.0406369<w_i/h<0.0406375$.
At zero, $w_i/h$ equals $256/1225$ for $k=7$ and $16384/99225$
for $k=9$. All quadrature identities use the exact nodes and weights.

For $k=4$ on $[0,1]$, \eqref{ob:weights} gives
\begin{equation}\label{ob:four}
 \tau_i=\frac12\left(1\pm\sqrt{\frac{15\pm2\sqrt{30}}{35}}\right),
 \qquad w_i=\frac{18\mp\sqrt{30}}{72}.
\end{equation}
The two signs in $\tau_i$ are independent. The sign in $w_i$ is
opposite to the inner sign in $\tau_i$. The monic polynomial
with roots $\tau_i$ is
\[
 (x-\tfrac12)^4-\frac3{14}(x-\tfrac12)^2+\frac3{560}.
\]
For $X\ge l$, we claim that \eqref{ob:rule} holds for
\eqref{ob:four} with
\begin{equation}\label{eq:4-10}
 \epsilon=
 \begin{cases}
 0,&n\le8,\\
 \displaystyle\frac n{44100}\binom{n-1}{8}s^8
                  \max\{1,D_l(s)\}^{(n-9)/2},&n\ge9.
 \end{cases}
\end{equation}
We prove \eqref{eq:4-10} after two lemmas that also apply to
the higher order rules.

\begin{lem}\label{lem:gauss}
Suppose a rule with $k$ distinct nodes in $[0,h]$ and real weights is exact through degree
$2k-1$. For any complex polynomial $f$,
\begin{equation}\label{eq:4-11}
\left|\int_0^h f(x)\,dx-\sum_{i=1}^{k} w_i f(\tau_i)\right|
 \le\frac{h^{2k+1}}{(2k+1)\binom{2k}k^2}
       \max_{0\le x\le h}\frac{|f^{(2k)}(x)|}{(2k)!}.
\end{equation}
\end{lem}
\begin{proof}
Put $J(x)=\prod_{i=1}^k(x-\tau_i)$. Multiply $f$ by a unit complex
number so that the quadrature error is real and nonnegative,
and let $F$ be the real part of the resulting polynomial.
Let $P$ be the polynomial of degree at most $2k-1$ satisfying $P(\tau_i)=F(\tau_i)$
and $P'(\tau_i)=F'(\tau_i)$ at every node.
For $x$ distinct from the nodes, the polynomial
\[
 F(t)-P(t)-\frac{F(x)-P(x)}{J(x)^2}J(t)^2
\]
has a double zero at every node and a zero at $x$. Applying Rolle's
theorem $2k$ times gives
\[
 |F(x)-P(x)|\le J(x)^2\max_{0\le t\le h}\frac{|f^{(2k)}(t)|}{(2k)!}.
\]
At a node the inequality holds with equality. By exactness on $P$,
the error is the integral of $F-P$.

For every polynomial $Q$ of degree less than $k$, exactness on
$JQ$ gives $\int_0^h JQ=0$. By integration by parts,
\[
 J(x)=\frac{k!}{(2k)!}\frac{\mathrm d^k}{\mathrm dx^k}
                       \bigl(x^k(x-h)^k\bigr),
\]
since the right side is monic of degree $k$ and has the same
orthogonality property. As $x^k-J(x)$ has degree less than $k$,
another $k$ integrations by parts give
\[
\int_0^h J^2=\int_0^h x^kJ(x)\,dx=\binom{2k}k^{-1}\int_0^h x^k(h-x)^k\,dx
 =\frac{h^{2k+1}}{(2k+1)\binom{2k}k^2}.
\]
Integrating the bound for $|F-P|$ proves \eqref{eq:4-11}.
The integral of $J^2$ also equals the error on
$x^{2k}$, since $x^{2k}-J^2$ has degree at most $2k-1$. For $h=1$
the constants are $1/44100$ at $k=4$ and $1/698544$ at $k=5$.
\end{proof}

\begin{lem}[{\cite[Theorem~1.1]{CLL06}}]\label{lem:perm}
Let $(a_{ij})_{1\le i,j\le d}$ be a matrix with nonnegative entries
and let $\mathfrak S_d$ denote the permutations of $\{1,\ldots,d\}$. Then
\[
 \frac{1}{d!}\sum_{\pi\in\mathfrak S_d}\prod_{j=1}^{d}a_{\pi(j),j}
 \le\prod_{j=1}^{d}\left(\frac{1}{d}\sum_{i=1}^{d}a_{ij}^2\right)^{1/2}.
\]
\end{lem}

\begin{proof}[Proof of \eqref{eq:4-10}]
For $n\le8$, Lemma~\ref{lem:nodes} gives exactness.
For $n\ge9$, take $f(x)=H(\omega sx)$. Each term in $f^{(8)}(x)/8!$
comes from differentiating eight distinct factors, each of which
contributes a factor of modulus at most $s$. Thus
\[
 \frac{|f^{(8)}(x)|}{8!}
 \le s^8\sum_{\substack{I\subseteq\{1,\ldots,n-1\}\\ |I|=n-9}}
             \prod_{j\in I}|1-sx\omega q_j|.
\]
Apply Lemma~\ref{lem:perm} with $n-9$ copies of the column
$(|1-sx\omega q_j|)_j$ and eight columns of ones.
Each subset $I$ occurs $8!(n-9)!$ times in the permutation sum.
Consequently,
\[
 \frac{|f^{(8)}(x)|}{8!}
 \le s^8\binom{n-1}8
 \left(\frac1{n-1}\sum_{j=1}^{n-1}|1-sx\omega q_j|^2\right)^{(n-9)/2}.
\]
The mean square is at most $D_l(sx)$ by \eqref{ob:direction}
and $|q_j|<1$. Convexity gives $D_l(sx)\le\max\{1,D_l(s)\}$
on $[0,1]$. Applying \eqref{eq:4-11} with $k=4$ and multiplying by
$n$ proves \eqref{eq:4-10}. The restriction $t_i<1$ is needed
only for the projection in \eqref{eq:4-6}.
\end{proof}

\subsection{Comparison at the four corners}
Fix the rectangle \eqref{ob:rectangle} and a rule \eqref{ob:rule}
with $t_i<1$ for every $i$. At $t=t_i$, compute $G_i,K_i$ from
\eqref{eq:4-7} and \eqref{eq:4-8}. For a fixed $\tau\ge0$, choose
$\alpha_i=\min\{3,K_i\sqrt{\tau L_+}\}$ and let $c_i,d_i$ be the
corresponding coefficients in \eqref{eq:4-9}.

We need a lower bound affine in $L$. Subtract the value of
\eqref{eq:4-9} at $L=0$ from its value at $L>0$ and divide by $L$.
The resulting quotient has constant numerator and a positive affine
denominator, so its minimum occurs at an endpoint, with the derivative
used at zero. Hence \eqref{eq:4-9} is at least
\begin{equation}\label{ob:minorant}
 f_i(L)=\frac{c_i}{1+G_i}-1+
 L\min_{z\in\{0,L_+\}}
 \frac{c_iG_i/(1-l^2)-d_i(1+G_i)}
 {(1+G_i)\bigl(1+G_i(1-z/(1-l^2))\bigr)}.
\end{equation}
Since the weights are positive and the rotation in \eqref{eq:4-6}
is the same for all nodes, \eqref{ob:minorant} gives
\begin{equation}\label{eq:4-12}
 \mathcal Q(X,L):=n\sum_{i=1}^N w_i f_i(L)D_X(t_i)^{(n-1)/2}
 \le n\R\!\left(\mathrm e^{i\sqrt L\,\phi(t_*)}S\right)\le n|S|.
\end{equation}

For the upper bound, fix $h,y_0$ as in \eqref{ob:cutoff} and suppose
\begin{equation}\label{ob:convexity}
 k\sqrt{L_+}\le a_-\le a\le a_+,\qquad 7(n-1)s\ge4nr.
\end{equation}
Substitute \eqref{ob:projection} into the right side of \eqref{eq:4-5}
and exponentiate. We show that the resulting function is convex
in each of $X,L,a$ separately.

The exponential is the maximum of two exponentials, with last term
$-\gamma P_*$ in the exponent for $\gamma=\beta$ or $h^2$.
Each exponent is affine in $X$. Its terms containing $A$ sum to
\[
 -\bigl((n-1)\beta s+\gamma((n-1)s-nX)\bigr)A.
\]
The coefficient in parentheses is nonnegative by \eqref{ob:convexity},
since $\beta/\gamma\ge\tanh(1)>3/4$. The function
$A=\sqrt{a^2-k^2L}$ is concave in $a$ and in $L$ separately.
All remaining terms are affine in each variable except for a positive
multiple of $a^2$. Exponentiation and taking the maximum preserve
separate convexity.

Let $\mathcal B(X,L)$ be the larger of the two values obtained
by setting $a=a_-$ and $a=a_+$ in the exponentiated bound.
Then $B_s\le\mathcal B(X,L)$ by convexity in $a$, and $\mathcal B$
is separately convex in $X,L$. Only the actual polynomial must
satisfy the endpoint conditions for \eqref{eq:4-5}. The formulas
for $\mathcal B$ and $\mathcal Q$ make sense even at corners
that do not correspond to a polynomial.

At each $L\in\{0,L_+\}$ choose $M$ so that
\begin{equation}\label{eq:4-13}
 \frac{\mathcal Q_{XX}(X,L)}{(n-1)(n-3)}
 \le n\sum_{i=1}^N w_i t_i^2
  \max_{x\in\{l,r\}}\bigl(f_i(L)D_x(t_i)^{(n-5)/2}\bigr)\le M.
\end{equation}
The first inequality follows by differentiating \eqref{eq:4-12}
twice. Since $n\ge5$ and $D_X(t_i)$ decreases with $X$,
the maximum uses $l$ for $f_i(L)\ge0$ and $r$ for $f_i(L)<0$.

\begin{lem}\label{lem:corners}
Suppose \eqref{ob:rectangle} and \eqref{ob:convexity} hold, and
that \eqref{eq:4-5} and \eqref{ob:rule} hold with fixed $h,y_0,\epsilon$
throughout the range under consideration. Let $t_*,t_i\in[0,1)$.
The inequality in Proposition~\ref{ov:oblique} holds for $T=\omega s$
and the chosen rule if, for $X\in\{l,r\}$ and $L\in\{0,L_+\}$,
\begin{equation}\label{eq:4-14}
 \mathcal Q(X,L)-\mathcal B(X,L)>
 \epsilon+\frac18(n-1)(n-3)M_+(r-l)^2,
\end{equation}
where $M_+=\max\{M,0\}$ uses the value of $M$ in \eqref{eq:4-13}
for the specified $L$.
\end{lem}
\begin{proof}
Fix $L=0$ or $L=L_+$. By \eqref{eq:4-13} and convexity of
$\mathcal B$ in $X$, the function
\[
 X\longmapsto\mathcal Q(X,L)-\mathcal B(X,L)
             -\tfrac12(n-1)(n-3)M_+X^2
\]
is concave. The chord of $X^2$ exceeds $X^2$ by
$(X-l)(r-X)\le(r-l)^2/4$. Hence \eqref{eq:4-14} implies
$\mathcal Q(X,L)-\mathcal B(X,L)>\epsilon$ for every $l\le X\le r$
at both endpoints in $L$. For fixed $X$, the difference is concave
in $L$ because $\mathcal Q$ is affine and $\mathcal B$ is convex.
The strict inequality therefore holds throughout \eqref{ob:rectangle}.
Using \eqref{ob:rule} and \eqref{eq:4-12}, we obtain
\[
 B_s+n\left|\int_0^1 H(Tx)\dd x-S\right|
 \le\mathcal B(X,L)+\epsilon<\mathcal Q(X,L)\le n|S|.
\]
Divide by $n$ and use \eqref{ob:segment}.
\end{proof}

\section{Proof of the uniform bound in Proposition~\ref{ov:mean}}\label{sec:uniform}

\subsection{The first segment}
For $\mu\ne0$, the direction $\omega=\bar\mu/|\mu|$ makes
$\omega\mu$ real. The phase in \eqref{ob:integrated} then vanishes.
We use the full disk for $W$ in \eqref{ob:integrated} to obtain a
lower bound for the integral along the segment.

\begin{lem}\label{lem:first}
Let $n\ge6$ and let $q_1,\ldots,q_{n-1}$ be arbitrary points of the
open unit disk. Let $\mu$ be their arithmetic mean and
$H(t)=\prod_{j=1}^{n-1}(1-tq_j)$. Put
\[
S=1-|\mu|^2,\quad x=n|\mu|^2,\quad
 K=n|\mu|\left|\int_0^{\bar\mu}H(t)\,dt\right|.
\]
Then
\begin{equation}\label{eq:5-1}
K\ge 1-c S-\left(1-c-r(n-1)|\mu|^2/S\right)S^n.
\end{equation}
The inequality is strict for $\mu\ne0$. The following choices of
$(c,r)$ are admissible.
\begin{equation}\label{un:constants}
 \begin{array}{c|cccc}
 & n=6 & n\ge7 & n\ge11 & n\ge19\\ \hline
 c&0.36&0.32&4/15&0.22\\
 r&2/9&2/9&2/9&0.15
 \end{array}
\end{equation}
In particular, for $x\ge1$ we have
\begin{equation}\label{eq:5-2}
K>1-cS-(1-c-rx)_+\mathrm{e}^{-x}.
\end{equation}
\end{lem}
\begin{proof}
If $\mu=0$, both sides of \eqref{eq:5-1} vanish. Assume $\mu\ne0$.
When $x\ge1$, we have $(n-1)|\mu|^2/S\ge x$ and $S^n\le\mathrm e^{-x}$.
Thus \eqref{eq:5-2} follows from the strict form of \eqref{eq:5-1}.

\step{1}{An exponential inequality}
For $b\ge0$ and $|z|\le b$ we claim that
\begin{equation}\label{eq:5-3}
 \mathrm e^b+\R(\mathrm e^z)\ge2+b^2.
\end{equation}
For fixed $z$ the difference increases with $b$, since
$\mathrm e^b\ge1+b+b^2/2>2b$. It suffices to treat $|z|=b$.
By conjugation we may write $z=b\mathrm e^{i\theta}=x+iy$ with
$0\le\theta\le\pi$. Suppose
\[
 f(b,\theta)=\mathrm e^b+\mathrm e^x\cos y-2-b^2
\]
takes a negative value. Then $f$ has a negative minimum on some
rectangle $[0,B]\times[0,\pi]$. At the minimum $b>0$ and
$0<\theta<\pi$, because $\mathrm e^b+\mathrm e^{-b}\ge2+b^2$.
At an interior minimum $f_b=0$, and at $b=B$ the left derivative
satisfies $f_b\le0$. In either case,
\[
 0=f_\theta=-b\mathrm e^x\sin(y+\theta),\qquad
 0\ge f_b=\mathrm e^b+\mathrm e^x\cos(y+\theta)-2b.
\]
Since $\mathrm e^b>2b$, we must have $\cos(y+\theta)=-1$. Hence
\[
 1+\cos\theta=1-\cos y\le y^2/2
 =\tfrac12 b^2(1-\cos\theta)(1+\cos\theta).
\]
Cancelling $1+\cos\theta>0$ gives $b(b-x)\ge2$, so $b>1$.
For $b\ge1$, the derivative of $b-1/b-2\log b$ is $(1-1/b)^2$.
It follows that
\[
 \mathrm e^b-\mathrm e^x\ge2\mathrm e^{b-1/b}\sinh(1/b)>2b,
\]
contrary to $f_b\le0$. This proves \eqref{eq:5-3}.

\step{2}{A lower bound for the real part}
Set $\omega=\bar\mu/|\mu|$. For $0\le t\le|\mu|$ put
\[
 A=1-2|\mu|t+t^2,\qquad P=1-|\mu|t,\qquad
 b=\frac{n-1}{2}\log\frac{A}{P^2}.
\]
Here $A-P^2=St^2$, so $b\ge0$. We claim that
\begin{equation}\label{eq:5-4}
 \R H(\omega t)\ge P^{n-1}(2+b^2)-A^{(n-1)/2}.
\end{equation}
In \eqref{ob:integrated} take $X=|\mu|$ and $L=0$. Then
$H(\omega t)=A^{(n-1)/2}\mathrm e^{-W}$ with $|W-g(t)|\le g(t)$.
Since $1-t^2\ge P$, \eqref{ob:phase} gives
\[
 g'(t)=\frac{(n-1)St}{(1-t^2)A}
 \le\frac{(n-1)St}{PA}=b'(t).
\]
Both functions vanish at zero, so $g(t)\le b$ and
$|b-W|\le b-g(t)+|g(t)-W|\le b$. Apply \eqref{eq:5-3} to $z=b-W$
and multiply by $P^{n-1}$. The identity
$P^{n-1}\mathrm e^b=A^{(n-1)/2}$ gives \eqref{eq:5-4}.

\step{3}{Integration of the quadratic term}
The inequality $\log x\ge2(x-1)/(x+1)$ for $x\ge1$ gives
$b\ge(n-1)St^2/(A+P^2)$. Thus
\begin{equation}\label{un:quadratic}
 P^{n-1}b^2\ge
 \left(\frac{(n-1)St^2}{2}\right)^2P^{n-4}
 \frac{4P^3}{(A+P^2)^2}.
\end{equation}
With $t=|\mu|v$ we have $P=1-|\mu|^2v$ and
$A=P-|\mu|^2v(1-v)$. Using $(1-x)^{-2}\ge1+2x$ for $0\le x<1$,
we find
\[
\begin{aligned}
 \frac{4P^3}{(A+P^2)^2}
 &\ge\frac{4P}{(1+P)^2}
 \left(1+\frac{2|\mu|^2v(1-v)}{P(1+P)}\right)\\
 &=1+\frac{|\mu|^2v}{(1+P)^3}
             \bigl(8(1-v)-(1-P^2)\bigr)\\
 &\ge1+\frac{|\mu|^2v(7-8v)}{(1+P)^3}.
\end{aligned}
\]
The term containing $7-8v$ makes a positive contribution to the
integral in \eqref{un:quadratic}. Indeed, $P^{n-4}/(1+P)^3$
decreases with $v$ for $n\ge6$. Comparing its value on each side
of $v=7/8$ with its value at $7/8$ gives
\[
 \int_0^1 v^5(7-8v)\frac{P^{n-4}}{(1+P)^3}\dd v
 \ge\left.\frac{P^{n-4}}{(1+P)^3}\right|_{v=7/8}
       \left(\frac76-\frac87\right)>0.
\]
Now $K\ge n|\mu|\int_0^{|\mu|}\R H(\omega t)\dd t$.
Integrate \eqref{eq:5-4}, using $t=|\mu|v$ for \eqref{un:quadratic}
and $t=|\mu|(1-v)$ for $A^{(n-1)/2}$. Since
$n|\mu|\int_0^{|\mu|}P^{n-1}\dd t=1-S^n$, we obtain
\begin{equation}\label{eq:5-5}
\begin{aligned}
 K&\ge2(1-S^n)-M+T,\\
 M&=n|\mu|^2\int_0^1(S+|\mu|^2v^2)^{(n-1)/2}\dd v,\\
 T&=n|\mu|^2\left(\frac{(n-1)S|\mu|^2}{2}\right)^2
                  \int_0^1v^4(1-|\mu|^2v)^{n-4}\dd v.
\end{aligned}
\end{equation}

\step{4}{Reduction to a polynomial inequality}
Put $w=|\mu|^2/S$, so that $S=(1+w)^{-1}$. Subtract the right
side of \eqref{eq:5-1} from the lower bound in \eqref{eq:5-5}
and multiply by $(1+w)^{n+1}$. The difference becomes
\begin{equation}\label{un:gap}
 D=c(1+w)^n-(1+c+r(n-1)w)(1+w)+(1+w)^{n+1}(T-M+1).
\end{equation}
To eliminate the integral in $M$, write
\[
 M=\frac{nw}{(1+w)^{(n+1)/2}}\int_0^1(1+wv^2)^{(n-1)/2}\dd v.
\]
Differentiating in $w$ and using
\[
 \left(1+2w\frac{\partial}{\partial w}\right)(1+wv^2)^{(n-1)/2}
 =\frac{\partial}{\partial v}\bigl(v(1+wv^2)^{(n-1)/2}\bigr)
\]
gives $2w(1+w)M'=(1-nw)M+nw$. Consequently,
\begin{equation}\label{eq:5-6}
\begin{aligned}
 \mathcal L f&:=2w(1+w)f'-(1+(n+2)w)f,\\
 \mathcal L\bigl[(1+w)^{n+1}(M-1)\bigr]&=(1+w)^{n+1}.
\end{aligned}
\end{equation}
If $f$ is differentiable on $[0,\infty)$, $f(0)=0$ and
$\mathcal L f\ge0$, then $f\ge0$. Indeed,
\[
 \frac{\mathrm d}{\mathrm dw}
 \left(\frac{f(w)}{\sqrt w(1+w)^{(n+1)/2}}\right)
 =\frac{\mathcal L f(w)}{2w^{3/2}(1+w)^{(n+3)/2}}\ge0,
\]
and the quotient tends to zero as $w\downarrow0$.

We shall prove $D\ge\mathcal P$ for the polynomial
\begin{equation}\label{un:polynomial}
\begin{aligned}
 \mathcal P(w)&=Aw+Bw^2+Cw^3-0.3w^4+0.1w^5,\\
 A&=(n-1)(c-r),\qquad B=\binom n2(c-1/3-2r/n),\\
 C&=\binom n3\left(c-\frac{n+1}{10(n-2)}\right).
\end{aligned}
\end{equation}
First, $\mathcal P(w)>0$ for $w>0$. In fact,
$0.1w^2-0.3w\ge-9/40$, so
$\mathcal P(w)/w\ge A+Bw+(C-9/40)w^2$. Here $A>0$ and
\[
\frac{4A(C-9/40)}{B^2}=
 \frac{8(n-2)(c-r)}{3n}
 \frac{c-\frac{n+1}{10(n-2)}-\frac9{40\binom n3}}{(c-1/3-2r/n)^2}>1.02.
\]
At the initial degrees $6,7,11,19$ in \eqref{un:constants},
the ratios exceed $18,4,1.11,1.022$, respectively, by direct
substitution. For each of the last three columns of
\eqref{un:constants}, the positive numerator factors increase
with $n$ and the denominator decreases. The quadratic therefore
has negative discriminant and is positive for every real $w$.

\step{5}{Coefficients of the transformed difference}
Expand $1-|\mu|^2v=S(1+w(1-v))$ in \eqref{eq:5-5}. Since
$\int_0^1 v^4(1-v)^i\dd v=24i!/(i+5)!$, we obtain
\begin{equation}\label{un:T}
(1+w)^{n+1}T=\sum_{j=3}^{n-1}
 \binom nj\frac{6(n-1)(n-j)}{(n-2)(n-3)(j+1)(j+2)}w^j.
\end{equation}
By \eqref{eq:5-6}, \eqref{un:gap} and \eqref{un:T},
$\mathcal L(D-\mathcal P)$ is a polynomial. To compute its
coefficients, use
\begin{equation}\label{un:monomial}
 \mathcal L(w^j)=(2j-1)w^j+(2j-n-2)w^{j+1}.
\end{equation}
Substitution of \eqref{un:polynomial} cancels all coefficients
through degree three. The coefficient of $w^4$ is
\[
7\left[\binom n4\left(c-\frac6{35}-\frac2{7(n-2)}-\frac2{5(n-3)}\right)+0.3\right]\ge0.
\]
The bracket equals $2/35$ at $n=6$ and zero at $n=7$.
For the remaining ranges $n\ge8$, $n\ge11$ and $n\ge19$,
the expression multiplying $\binom n4$ is positive at the
initial degree and increases with $n$.

For $5\le j\le n+1$, \eqref{un:monomial} takes contributions
from degrees $j$ and $j-1$. Inserting \eqref{un:T} and using
$\binom nj=\frac{n+1-j}{n+1}\binom{n+1}j$ and
$\binom n{j-1}=\frac j{n+1}\binom{n+1}j$, we get
\begin{equation}\label{un:coeff}
\begin{aligned}
 [w^j]\mathcal L(D-\mathcal P)
 &=\frac{\binom{n+1}j}{n+1}c_j+\delta_j,\\
 c_j&=\bigl((j-1)(n-1)-2\bigr)c-(n+1)\\
 &\quad+\frac{6(n-1)(n+1-j)((j-3)(n+1)-5)}
 {(n-2)(n-3)(j+1)(j+2)}.
\end{aligned}
\end{equation}
Here $[w^j]$ denotes the coefficient of $w^j$.
The terms from $-\mathcal L\mathcal P$ are
$\delta_5=-0.3(n-3)$, $\delta_6=0.1(n-8)$ and $\delta_j=0$ for $j\ge7$.

For $j=5$, \eqref{un:coeff} gives
\[
\frac{c_5}{n-1}=4c-1-\frac{2+2c}{n-1}+
 \frac17\left(2-\frac{n}{(n-2)(n-3)}\right).
\]
The right side increases with $n$ for fixed $c$. At $n=6,7,11,19$,
the corresponding values of $c_5$ exceed $0.55,0.45,0.77,0.36$,
respectively. Hence $c_5>1/3>36/(n(n-1)(n-2))$, which makes the
coefficient of $w^5$ positive even after adding $\delta_5$.

For $j\ge6$ we claim that
\[
 c_j\ge(5n-7)c-(n+1)+\frac{3(n-1)}{28}>1.
\]
At $j=6$, use $(n-5)/(n-3)\ge1/3$ and $(3n-2)/(n-2)>3$ in the
fraction in \eqref{un:coeff}. For $j\ge7$ the fraction is nonnegative
and the linear term in $c$ increases by at least $(n-1)c>3(n-1)/28$
relative to $j=6$. The lower bound exceeds one at each initial
degree in \eqref{un:constants} and increases with $n$ for fixed $c$.
Since $\binom{n+1}6/(n+1)\ge1$ and $\delta_6\ge-0.2$, the sixth
coefficient is positive as well.

We have proved $\mathcal L(D-\mathcal P)\ge0$ for $w\ge0$.
As $D(0)=\mathcal P(0)=0$, the comparison in Step~4 yields
$D\ge\mathcal P>0$ for $w>0$. By \eqref{un:gap} and \eqref{eq:5-5},
this proves \eqref{eq:5-1}.
\end{proof}

\subsection{A bound valid from degree five}
We return to the polynomial $p$ in \eqref{ov:normalization}.

\begin{prop}\label{p:mean}
Under \eqref{ov:normalization} and \eqref{ov:contrary}, we have
\begin{equation}\label{eq:5-7}
\begin{aligned}
 &|\mu|<0.80 &&(n\ge5),\\
 &|\mu|<0.74 &&(n=7,\ a\le2.4),\\
 &|\mu|<0.71 &&(n=8,\ a\le2.4),\\
 &|\mu|<0.69 &&(9\le n\le11,\ a\le2.4).
\end{aligned}
\end{equation}
\end{prop}
\begin{proof}
We first prove the uniform bound $|\mu|<0.80$ and then use it to
prove the three sharper bounds. In each case we assume $|\mu|\ge u_0$
and derive incompatible bounds for $|p(a-\bar\mu)|$. The parameters
for the five cases are
\begin{equation}\label{un:cases}
 \begin{array}{c|ccccc}
 n&5&n\ge6&7&8&9\le n\le11\\ \hline
 r&5&6&7&8&9\\
 u_0&0.80&0.80&0.74&0.71&0.69\\
 \kappa&0.49&0.14&0.25&0.25&0.25
 \end{array}
\end{equation}
In the last three columns $a\le2.4$. Throughout the proof, put
\[
 S=1-|\mu|^2,\qquad S_0=1-u_0^2,\qquad \nu=\frac{n-1}{2}.
\]
Thus $0<S\le S_0$, and $S>0.36$ in the last three columns once
the uniform bound has been proved. Write $a-\bar\mu=d\xi$ with
$d\ge0$ and $|\xi|=1$, choosing any unit $\xi$ when $d=0$.

\step{1}{A lower bound at the end of the first segment}
We claim that
\begin{equation}\label{eq:5-8}
 J:=\frac{n|p(d\xi)|}{|p'(a)|}
 =n\left|\int_0^{\bar\mu}H(t)\dd t\right|>1+\kappa S.
\end{equation}
The equality follows from \eqref{ov:segment}. If $n\ge6$, then
\eqref{un:cases} gives $2(n-1)|\mu|^2/(9S)\ge2(r-1)u_0^2/(9S_0)>1$.
Apply \eqref{eq:5-1} with $c=0.36$ for $n=6$ and $c=0.32$
for $n\ge7$, taking $2/9$ as the second constant in both cases.
Since $K=|\mu|J$, we obtain
\[
 J>\frac{1-cS}{\sqrt{1-S}}
 \ge1+(0.5-c)S+(0.375-0.5c)S^2.
\]
The last inequality follows by expanding $(1-S)^{-1/2}$ and
observing that all coefficients of $(1-cS)(1-S)^{-1/2}$ are positive.
The linear term suffices for $\kappa=0.14$. For $\kappa=0.25$,
use $S>0.36$ and $0.18+0.215\cdot0.36>0.25$.

For $n=5$ we can integrate the four factors directly. Write
\[
 1-\frac{\bar\mu}{|\mu|}q_j=\alpha_j+i\beta_j,\qquad
 s=1-|\mu|,\qquad l=\frac{s}{|\mu|}\le\frac14.
\]
Since $|q_j|<1$, we have $\alpha_j\ge0$ and $\beta_j^2\le2\alpha_j$.
Taking the sum over $j$ gives
\[
 \sum_{j=1}^4\alpha_j=4s,\qquad \sum_{j=1}^4\beta_j=0,\qquad
 B:=\sum_{j=1}^4\beta_j^2\le8s.
\]
Let $b_k$ be the real part of the $k$th elementary symmetric
function of the four numbers $\alpha_j+i\beta_j$. Expanding
$\prod_{j=1}^4((1-t)+t(\alpha_j+i\beta_j))$, taking real parts
and integrating from $0$ to $|\mu|$ gives
\begin{equation}\label{eq:5-9}
\begin{aligned}
 J&\ge5\sum_{k=0}^4 b_k\int_0^{|\mu|}t^k(1-t)^{4-k}\dd t\\
  &=1+s-(2+4|\mu|)s^5+|\mu|^5(A b_2+D b_3+b_4),\\
 A&=(1+5l+10l^2)/6,\qquad D=(1+5l)/4.
\end{aligned}
\end{equation}
Here $b_0=1$ and $b_1=4s$. Since $\sum_j\beta_j=0$,
Cauchy--Schwarz gives $\beta_j^2\le3(B-\beta_j^2)$.
For $i\ne j$, the two complementary pairs have opposite sums,
so $(\beta_i+\beta_j)^2\le B$ and $\beta_i\beta_j\le B/4$.
Writing $e_k(\alpha)$ for the elementary symmetric functions of
$\alpha_1,\ldots,\alpha_4$, we obtain
\[
\begin{aligned}
 b_2&=e_2(\alpha)+B/2,\\
 b_3&=e_3(\alpha)+\sum_{j=1}^4\alpha_j(B/2-\beta_j^2)\ge-sB,\\
 b_4&\ge-e_2(\alpha)B/4-(B/4)^2
      \ge-2s e_2(\alpha)-sB/2.
\end{aligned}
\]
For $b_4$ we used $|\beta_1\beta_2\beta_3\beta_4|\le(B/4)^2$.
It follows that
\[
 A b_2+D b_3+b_4\ge(A-2s)e_2(\alpha)+(A/2-sD-s/2)B\ge0,
\]
because $s\le1/5$, $s\le l\le1/4$ and
\[
 6(A-2s)\ge(1-5s)(1-2s),\qquad
 12(1+l)(A/2-sD-s/2)=1-3l+10l^3>0.
\]
Finally, $6s^4<0.01$ and $S=s(1+|\mu|)\le2s$, so \eqref{eq:5-9}
gives $J>1+0.99s>1+0.49S$. This proves \eqref{eq:5-8} for $n=5$.

\step{2}{A zero-free disk about $d\xi$}
We show that $|z_i-d\xi|>0.59$ for every zero $z_i$ of $p$.
Put $\theta=1-\frac1{n-1}\sum_{j=1}^{n-1}|q_j|^2$.
Keeping the term involving $\theta$ in \eqref{ov:square} gives
\begin{equation}\label{eq:5-10}
 |H(\bar\mu+h)|^{1/\nu}
 \le\frac1{n-1}\sum_{j=1}^{n-1}|1-(\bar\mu+h)q_j|^2
 =S+|h|^2-\theta|\bar\mu+h|^2.
\end{equation}
If $|z_i-d\xi|\le0.59$, integrating $p'$ from $d\xi$ to $z_i$
and using $p(z_i)=0$ would give
\begin{equation}\label{un:zero}
 J\le n\int_0^{0.59}(S_0+t^2)^\nu\dd t.
\end{equation}
For $k\ge5$ and $v\ge0$ define
\begin{equation}\label{un:majorant}
 W_k(v)=v^{\lfloor(k-1)/2\rfloor}
 \begin{cases}
 1,&k\text{ odd},\\
 0.3+5v/6,&k\text{ even}.
 \end{cases}
\end{equation}
The tangent to $\sqrt v$ at $v=0.36$ gives $v^{(k-1)/2}\le W_k(v)$.
For integers $j\ge0$, termwise integration gives
\begin{equation}\label{eq:5-11}
 \int_0^h(S+t^2)^j\dd t
 =h\sum_{i=0}^j\binom ji\frac{S^{j-i}h^{2i}}{2i+1}.
\end{equation}
In the second column of \eqref{un:cases}, the integrand including
the factor $n$ in \eqref{un:zero} decreases with $n\ge6$, since
$(7/6)\sqrt{0.36+0.59^2}<1$. We may therefore take $n=6$ there.
Using \eqref{un:majorant} and \eqref{eq:5-11} in \eqref{un:zero}
gives the following upper bounds.
\[
 \begin{array}{c|ccccccc}
 n&5&n\ge6&7&8&9&10&11\\ \hline
 u_0&0.80&0.80&0.74&0.71&0.69&0.69&0.69\\
 J\text{ at most}&0.71&0.62&0.84&1.01&1.05&1.04&0.91
 \end{array}
\]
The first two bounds contradict $J>1$ in \eqref{eq:5-8}. In the remaining columns
\eqref{eq:5-8} gives $J>1+0.25\cdot0.36=1.09$. We conclude that
\begin{equation}\label{un:disk}
 |z_i-d\xi|>0.59\qquad(1\le i\le n).
\end{equation}

\step{3}{The derivative along the second segment}
We now move from $d\xi$ towards the origin along $(1-t)d\xi$,
$0\le t\le\tau$. Set
\begin{equation}\label{un:second}
 \tau=0.31,\qquad y=(1-\tau)d,\qquad z=\min\{d,1\},\qquad
 \gamma=\frac{\tau(1-\tau)}2=0.10695.
\end{equation}
By \eqref{ov:budget} and $|q_j|<1$,
\[
 |1-a\mu|\le1,\qquad
 |(1-\theta)a-\bar\mu|
 =\left|\frac1{n-1}\sum_{j=1}^{n-1}|q_j|^2\zeta_j\right|\le1.
\]
Squaring the first inequality and applying the triangle inequality
to $(1-\theta)(a-\bar\mu)$ in the second gives
\begin{equation}\label{un:distance}
 d^2\le|\mu|^2+a^2 S,\qquad (1-\theta)d\le1+\theta|\mu|.
\end{equation}
For $|\mu|\ge0.80$, $a|\mu|\le2$ gives
$d\le2/|\mu|-|\mu|\le1.7$. In the last three columns of
\eqref{un:cases}, $a\le2.4$ and $|\mu|\ge0.69$ give $d<1.88$.
We claim that
\begin{equation}\label{eq:5-12}
 d|H(\bar\mu+td\xi)|\le1.08z(S+z^2t^2)^\nu
 \qquad(0\le t\le\tau).
\end{equation}
For $d\le1$, \eqref{eq:5-10} gives \eqref{eq:5-12} directly.
Suppose $d=1+x>1$. By \eqref{un:distance},
$\theta\ge x/(d+|\mu|)$ and $a^2\ge1+(d^2-1)/S$.
Substituting
$|\bar\mu+td\xi|^2=(1-t)(|\mu|^2-td^2)+ta^2$
in \eqref{eq:5-10}, we get
\begin{equation}\label{un:correction}
\begin{aligned}
 |H(\bar\mu+td\xi)|^{1/\nu}&\le S+t^2-xF(t),\\
 (d+|\mu|)F(t)
 &=(1-t)|\mu|^2+t\frac{|\mu|^2}{S}(d^2-1)
   -t^2\bigl((1+|\mu|)d+|\mu|\bigr).
\end{aligned}
\end{equation}
For fixed $t,d$, the derivative of $t(d^2-1)|\mu|^2/(S(d+|\mu|))$
with respect to $|\mu|$ is nonnegative. Hence
\[
 (d+|\mu|)^2\frac{\partial F(t)}{\partial|\mu|}
 \ge(1-t)|\mu|(2d+|\mu|)-t^2d^2>0
\]
for $|\mu|\ge0.69$, $d\le1.88$ and $0\le t\le0.31$.
Also, $F$ is concave in $t$. At $|\mu|=0.69$ and $t=0,\tau$,
the numerator in \eqref{un:correction} is nondecreasing in $d\ge1$
and positive at $d=1$. Hence $F(t)>0$ throughout the segment.

For $x\le0.08$ the positivity of $F$ suffices. For $x>0.08$,
use $(1-h)^{-\nu}\ge1+\nu h$ with $h=xF(t)/(S+t^2)$.
If $h=1$, the derivative vanishes. Otherwise \eqref{eq:5-12}
follows once we show
\begin{equation}\label{un:sufficient}
 1.08\nu xF(t)\ge(x-0.08)(S+t^2).
\end{equation}
The left side decreases when $|\mu|,\nu$ are replaced by
$u_0,(r-1)/2$, while the right side increases. After the replacement
the difference is concave in $t$, so it suffices to check $0,\tau$.
At zero, all five columns of \eqref{un:cases} satisfy
$0.54(r-1)u_0^2>(1.88+u_0)S_0$.

At $t=\tau$, multiply the difference in \eqref{un:sufficient}
by $d+u_0$ and put $b=0.54(r-1)$, $q=S_0+\tau^2$.
The coefficient of $x^3$ is $b\tau u_0^2/S_0>0$.
After discarding the cubic term, the coefficients of $x^2,x,1$
are, respectively,
\[
\begin{aligned}
 &b(2\tau u_0^2/S_0-\tau^2(1+u_0))-q,\\
 &b((1-\tau)u_0^2-\tau^2(1+2u_0))-q(1+u_0-0.08),\qquad 0.08q(1+u_0).
\end{aligned}
\]
The leading coefficient exceeds $1.1$ in every column of
\eqref{un:cases}. In order of increasing $r$, the discriminants
are less than $-0.270,-0.468,-0.199,-0.098,-0.051$, respectively.
Thus the quadratic is positive, which proves \eqref{un:sufficient}
and hence \eqref{eq:5-12}.

\step{4}{An upper bound involving the logarithmic derivative}
Since $\pi_\xi(a-\bar\mu)=d$ and $\pi_\xi a\le a$,
\eqref{eq:4-2} gives, for $\ell>0$,
\begin{equation}\label{eq:5-13}
 \sum_{i=1}^{n}\max(\pi_\xi z_i,-\ell)
 \ge nd+\frac{n}{n-1} N(\max(1,a+\ell))\log\frac{n}{|p'(a)|}.
\end{equation}
Put $L=1+0.53(d-1)_+$ and $b=y/L$. By \eqref{un:second} and
$d\le1.88$, we have $b<0.90$ and $\tau d<0.59$.
For each zero $z_i$, put $w=\bar\xi(y\xi-z_i)/L$.
By \eqref{un:disk},
\begin{equation}\label{un:w}
 |Lw+\tau d|=|d\xi-z_i|>0.59>\tau d.
\end{equation}
In particular $w\ne0$, so $p(y\xi)\ne0$. We shall prove
\begin{equation}\label{eq:5-14}
 \log|w|\le |w-b|-1+
 \frac b2\left(\min\{\R w,1.18\}+\R\frac1w\right).
\end{equation}
Write $\rho=|w|$ and $c=\R w/\rho$. Projection gives
$|w-b|\ge\rho-bc$. We also have
\begin{equation}\label{un:log}
 \rho-1-\log\rho
 =(\rho-1)^2\int_0^1\frac{t\dd t}{1+(\rho-1)t}
 \ge\frac{3(\rho-1)^2}{2(1+2\rho)}.
\end{equation}
For the inequality, integrate the tangent to
$t\mapsto1/(1+(\rho-1)t)$ at $t=2/3$ against $2t\dd t$ on $[0,1]$.

If $\R w\le1.18$, the right side of \eqref{eq:5-14} minus the
left side is at least
\[
 \rho-1-\log\rho+\frac{bc}{2\rho}(\rho-1)^2.
\]
For $c\ge0$ the expression is nonnegative. For $c<0$,
\eqref{un:log} reduces the claim to $3\rho/(1+2\rho)\ge b|c|$.
Solving \eqref{un:w} for $L\rho$ gives
\[
 L\rho>\tau d|c|+\sqrt{0.59^2-\tau^2d^2(1-c^2)}
 \ge(0.59+\tau d)|c|.
\]
For $d\le1$ we have $\rho>0.59|c|$ and $b\le0.69$.
For $1\le d\le1.88$, the ratio $(0.59+\tau d)/L$ is decreasing
and exceeds $0.79$, so $\rho>0.79|c|$ and $b<0.90$.
Since $|c|\le1$, the desired inequality follows from
\[
 \frac{3\cdot0.59}{1+2\cdot0.59}>0.69,\qquad
 \frac{3\cdot0.79}{1+2\cdot0.79}>0.90.
\]

If $\R w>1.18$, then $\rho>1.18$ and $c\le1$.
It suffices to show
\[
 \rho-1-\log\rho\ge b\left(0.41-\frac1{2\rho}\right).
\]
When the right side is positive, replace $b$ by $0.9$ and apply
\eqref{un:log}. Multiplying by $2\rho(1+2\rho)$ and putting
$h=\rho-1$ reduces the inequality to
\[
 3h^3+1.524h^2-1.89h+0.486\ge0.
\]
The tangent bound $h^3\ge0.27h-0.054$ for $h\ge0$ leaves
$1.524h^2-1.08h+0.324$, which has negative discriminant.
This completes the proof of \eqref{eq:5-14}.

We now sum \eqref{eq:5-14} over the zeros. Set $\ell=1.18L-y>0$.
For the term corresponding to $z_i$ we have
\[
 |w-b|=\frac{|z_i|}L,\qquad
 \min\{\R w,1.18\}=\frac{y-\max\{\pi_\xi z_i,-\ell\}}L,\qquad
 \frac1w=\frac{L\xi}{y\xi-z_i}.
\]
Using $\sum_i|z_i|=n$ and
$\sum_i(y\xi-z_i)^{-1}=p'(y\xi)/p(y\xi)$, we obtain from
\eqref{eq:5-13}, with $W=n|p(y\xi)|/|p'(a)|$,
\begin{equation}\label{un:sum}
\begin{aligned}
 \log W
 &\le n\left(\frac1L-1+\log L+\frac{y(y-d)}{2L^2}\right)
       +\frac y2\R\frac{\xi p'(y\xi)}{p(y\xi)}\\
 &\quad+\left(1-\frac{n}{n-1}\frac{y}{2L^2}
                   N(\max\{1,a+\ell\})\right)\log\frac n{|p'(a)|}.
\end{aligned}
\end{equation}
We check that the coefficient of $\log(n/|p'(a)|)$ is nonnegative.
Since $a\le d+1$, we have $a+\ell\le T:=\max\{2.49,1+\tau d+1.18L\}\le3.32$.
For $2.49\le t\le3.32$, the function
$(1.60+0.28t)\log t-t+1/t$ is concave and positive at both endpoints.
Taking $t=T$ and using monotonicity of $N$ gives
\[
 \frac{y}{2L^2}N(\max\{1,a+\ell\})
 \le\frac{0.345d}{L^2}(1.60+0.28T)
 <0.8\le\frac{n-1}n.
\]
For $d\le1$ the middle expression is largest at $d=1$.
For $d=1+x\ge1$, clearing denominators reduces the strict inequality
to $3359009x^2-872341x+186650>0$, whose discriminant is negative.

The last line of \eqref{un:sum} is therefore nonpositive by
\eqref{ov:derivative}. Since $y(y-d)=-2\gamma d^2$,
\begin{equation}\label{eq:5-15}
 \log W\le-nA+\frac y2\R\frac{\xi p'(y\xi)}{p(y\xi)},\qquad
 A:=\gamma\frac{d^2}{L^2}-\left(\frac1L-1+\log L\right)\ge\gamma z^2.
\end{equation}
For $d\le1$, $A=\gamma d^2$. For $1\le d\le1.88$,
\[
 L^3 A'(d)
 =2\gamma\cdot0.47d-0.53(L-1)L.
\]
The right side is a quadratic with negative leading coefficient
and is positive at $d=1$. It can change sign at most once for $d>1$,
from positive to negative. Hence the minimum of $A$ occurs at an
endpoint. We have $A(1)=\gamma$ and $A(1.88)>0.11>\gamma$.

\step{5}{Comparison with the lower bound for $J$}
Multiply \eqref{eq:5-15} by $W$ and use $W\log W\ge W-1$.
The factor $|p(y\xi)|$ in $W$ cancels the denominator in the
modulus of the logarithmic derivative. Since
$a-y\xi=\bar\mu+\tau d\xi$ and $y/2=0.345d$, \eqref{eq:5-12}
at $t=\tau$ bounds the derivative term. To bound $J-W$, integrate
\eqref{eq:5-12} along the second segment. We obtain
\begin{equation}\label{un:pair}
\begin{aligned}
 (1+n\gamma z^2)W
 &\le1+0.345\cdot1.08nz(S+\tau^2z^2)^\nu,\\
 J&\le W+1.08nz\int_0^\tau(S+t^2z^2)^\nu\dd t.
\end{aligned}
\end{equation}
For $0\le v\le S_0+\tau^2\le0.62$ and $n\ge5$,
$((n+1)/n)\sqrt v\le(6/5)\sqrt{0.62}<1$. Thus
$nv^{(n-1)/2}\le rv^{(r-1)/2}$ for $n\ge r$.
Replacing $n$ by $r$ in \eqref{un:pair} also decreases the
coefficient of $W$ on the left. Using \eqref{un:majorant} and
eliminating $W$, we obtain
\begin{equation}\label{un:G}
\begin{aligned}
 (1+r\gamma z^2)J&\le1+zG(z^2),\\
 G(h)&=1.08r\left((1+r\gamma h)\int_0^\tau W_r(S+t^2h)\dd t
                    +0.345W_r(S+\tau^2h)\right).
\end{aligned}
\end{equation}
We shall show that the right side of \eqref{un:G} is at most
$(1+r\gamma z^2)(1+\kappa S)$. The polynomial $G(h)$ has nonnegative
coefficients in $S,h$. For fixed $z\in[0,1]$, the difference
\[
 (1+r\gamma z^2)(1+\kappa S)-1-zG(z^2)
\]
is concave in $S$, so it suffices to check $S=0,S_0$.
At either endpoint use $G(z^2)\le(1-z^2)G(0)+z^2G(1)$.
Putting $B=\kappa S$ and $H_0=r\gamma(1+B)$, we find that the
difference is at least
\begin{equation}\label{un:chord}
\begin{aligned}
 &B+H_0z^2-z\bigl((1-z^2)G(0)+z^2G(1)\bigr)\\
 &\quad=(B+H_0-G(1))z^3\\
 &\qquad+(1-z)\bigl(B+(B-G(0))z+(B-G(0)+H_0)z^2\bigr).
\end{aligned}
\end{equation}
At $S=0$ we have $B=G(0)=0$ and $H_0-G(1)>0.51$ in all five
columns of \eqref{un:cases}. At $S=S_0$, the entries in the table
are strict lower bounds for the coefficient of $z^3$ in the first
term of \eqref{un:chord} and for the negative of the discriminant
of the quadratic in the second term.
\[
\begin{array}{c|ccccc}
 r&5&6&7&8&9\\\hline
 B+H_0-G(1)&0.0209&0.0870&0.0451&0.0461&0.1500\\
 4B(B-G(0)+H_0)-(B-G(0))^2&0.165&0.0013&0.101&0.158&0.266
\end{array}
\]
To verify the table, expand $W_r$ by \eqref{un:majorant} and
integrate each power by \eqref{eq:5-11} with $j\le4$.
For example, at $r=6$ and $S=0.36$,
\[
 B=0.0504,\quad G(0)=0.330044544,\quad H_0=0.67404168,\quad
 0.63742<G(1)<0.63743.
\]
Since $B>0$ at $S=S_0$, the negative discriminant makes the
quadratic positive for every real $z$. Thus \eqref{un:chord}
is nonnegative at both endpoints in $S$. We conclude from
\eqref{un:G} that $J\le1+\kappa S$, contradicting \eqref{eq:5-8}.
The first two columns of \eqref{un:cases} prove $|\mu|<0.80$.
With the uniform bound established, the last three columns prove
the remaining assertions in \eqref{eq:5-7}.
\end{proof}

\section{Proof of the sharper modulus bounds in Proposition~\ref{ov:mean}}\label{sec:modulus}

Assume \eqref{ov:normalization} and \eqref{ov:contrary}.
Lemma~\ref{lem:first} gives a lower bound for $|p(a-\bar\mu)|$.
To obtain an upper bound, we move from $a-\bar\mu$ towards the
origin, estimate $|p|$ at the new endpoint, and integrate $p'$
along the intervening segment. The contribution of the zero $a$
to the product for $p$ will be important in both this section
and Section~\ref{sec:real}.

\subsection{The product estimate}\label{subsec:6-1}
Let $|\xi|=1$, $\alpha>0$ and $0\le h=\alpha y<1$.
Write $\beta=\alpha\tanh h$ and use $\pi_\xi$ and $N$ from
Section~\ref{subsec:4-2}. Choose
\begin{equation}\label{mod:cutoff}
 \ell=\frac1\alpha-y
 \quad\text{or, if }h\le\frac34,\quad
 \ell=\frac1\alpha-\frac{5y}{4}.
\end{equation}
We claim that if
\begin{equation}\label{mod:condition}
 \beta N(\max\{1,a+\ell\})\le\frac{n-1}{n},
\end{equation}
then
\begin{equation}\label{eq:6-1}
 \frac1n\log\frac{n|p(y\xi)|}{|p'(a)|}
 \le\alpha-1-\log\alpha+\log\cosh h
      -\beta\bigl(\pi_\xi(a-\bar\mu)-y\bigr).
\end{equation}
At a zero of $p$ we interpret \eqref{eq:6-1} in exponential form.

Indeed, apply \eqref{eq:4-3} with slope $\alpha$ to each zero $z_i$.
Sum over $i$, use $\sum_i|z_i|=n$, and apply \eqref{eq:4-2}
with $D=\max\{1,a+\ell\}$. After division by $n$, the only term
in addition to the right side of \eqref{eq:6-1} is
\[
 \left(\frac1n-\frac{\beta N(D)}{n-1}\right)\log\frac n{|p'(a)|}.
\]
It is nonpositive by \eqref{mod:condition} and \eqref{ov:derivative}.
If $\alpha(1+y)\ge1$, both choices in \eqref{mod:cutoff} give
$\ell\le1$, so $\beta N(a+1)\le(n-1)/n$ suffices.

To estimate the exponent in \eqref{eq:6-1}, we shall use
\begin{equation}\label{eq:6-2}
 \log\cosh y\le\left(\frac y2+\frac{y^3}{12}\right)\tanh y
 \qquad(y\ge0).
\end{equation}
The difference between the right and left sides vanishes at zero.
Its derivative, multiplied by $\cosh^2 y$, is
\[
 \left(\frac{y^2}{4}-\frac12\right)\frac{\sinh(2y)}2
       +\frac y2+\frac{y^3}{12}.
\]
The coefficients of $y$ and $y^3$ vanish. For $j\ge2$ the coefficient
of $y^{2j+1}$ is
$2^{2j-4}\bigl((2j)(2j+1)-8\bigr)/(2j+1)!>0$.
This proves \eqref{eq:6-2}.

Suppose now that $a-\bar\mu=(1+\lambda)y\xi$ with $\lambda>0$
and that $\pi_\xi a\ge-\ell$. We can multiply the upper bound for
$n|p(y\xi)|/|p'(a)|$ obtained by exponentiating $n$ times
\eqref{eq:6-1} by the factor
\begin{equation}\label{eq:6-3}
 R\mathrm e^{1-R},\qquad
 \frac12\left(\lambda+\frac{\alpha^2|\mu|^2}{\lambda}\right)
 \le R\le1.
\end{equation}
To see this, retain the term $B-1-\log B$ in \eqref{eq:4-4}
for the zero $a$. Here
\[
 w=\alpha(\bar\xi a-y),\qquad r=|w|,\qquad
 B=r-\tanh(h)\R w.
\]
If $w=0$, then $p(y\xi)=0$. Otherwise $B>0$.
Since $|w-\lambda h|^2=\alpha^2|\mu|^2$, for $h>0$ we have
\[
\begin{aligned}
 B&=r-\frac{\tanh h}{2\lambda h}
            (r^2+\lambda^2h^2-\alpha^2|\mu|^2)\\
 &\le\frac{\lambda}{2}\frac{2h}{\sinh(2h)}
       +\frac{\alpha^2|\mu|^2}{2\lambda}\frac{\tanh h}{h}\le R,
\end{aligned}
\]
where the first inequality follows by maximizing the quadratic in $r$.
For $h=0$, the arithmetic--geometric mean inequality gives
$B=\alpha|\mu|\le R$. The retained term contributes the factor
$B\mathrm e^{1-B}\le R\mathrm e^{1-R}$, since $x\mathrm e^{1-x}$
increases on $[0,1]$.

\subsection{A simultaneous estimate for the polynomial and its derivative}
In later applications we need to bound a linear combination of
$p(y)$ and $p'(y)$. We keep the cancellation between the two terms
by estimating the logarithmic derivative together with the product.

Let $n\ge12$, $\alpha>0$, $z=\alpha y\in[0,0.4]$, $t=\tanh z$
and $\lambda=1-t^2$. In this subsection the cutoff is measured
in the scaled coordinate $X=\alpha x$. Take $\ell=2$ for $t<1/4$
and $\ell=1$ for $t\ge1/4$. We assume
\begin{equation}\label{eq:6-4}
 \alpha(t+\lambda/17)N\bigl(\max\{1,a+\ell/\alpha\}\bigr)
 \le\frac{n-1}{n}.
\end{equation}
For $X\in\C\setminus\{z\}$ define
\begin{equation}\label{mod:Phi}
\begin{aligned}
 \Phi(X)&=|X|-1-\log|X-z|+\log\cosh z-t\R(X-z),\\
 g(X)&=\frac1{\overline{X-z}}-\lambda(X-z)+2t.
\end{aligned}
\end{equation}

\begin{lem}\label{lem:joint}
Assume \eqref{eq:6-4}. Let $k\ge0$, $b\in\C$ and $K=\alpha k$.
We may always take $\delta=0$, in which case all terms multiplied
by $\delta$ are omitted. If $a\ne y$ and either $\alpha a\le\ell$
or $t\ge\lambda/17$, we may also take $\delta=1$ and set
$\Phi_a=\Phi(\alpha a)$, $g_a=g(\alpha a)$. Then
\begin{equation}\label{eq:6-5}
\begin{gathered}
 \frac{n}{|p'(a)|}
 \left|\frac{k}{n}p'(y)
 +\bigl[K\bigl(\lambda(\alpha(a-\mu)-z)-2t\bigr)+b\bigr]p(y)\right|\\
 \le\exp\!\left\{n\bigl(\alpha-1-\log\alpha+\log\cosh z
       -t(\alpha(a-\Re\mu)-z)\bigr)-\delta\Phi_a\right\}\mathcal M,\\
 \mathcal M=\max_{\xi\ge0}\mathrm e^{-\xi}
 \left(\left|b-\frac{\delta K g_a}{n}\right|
       +0.13K\left(1-\frac\delta n\right)+\frac{17K}{n}\xi\right).
\end{gathered}
\end{equation}
\end{lem}
\begin{proof}
\step{1}{The contribution of one zero}
Write $X-z=d\omega$ with $d>0$ and $|\omega|=1$.
Set $c=\R\omega$, $R=d(1-tc)$ and $\psi(R)=R-1-\log R$.
We first prove
\begin{equation}\label{eq:6-6}
 \Phi(X)\ge\psi(R),\qquad
 |g(X)|\mathrm e^{-\Phi(X)}\le1.4\mathrm e,\qquad
 |g(X)|\le0.13+17\Phi(X)\quad\text{if }\psi(R)\le3/2.
\end{equation}
By \eqref{mod:Phi},
\begin{equation}\label{mod:split}
 \Phi(X)=\psi(R)+L+B,\qquad
 L=\log(1-tc)+zc+\log\cosh z,\qquad B=|X|-d-zc.
\end{equation}
Projection onto $\omega$ gives $B\ge0$. Since $z=\operatorname{arctanh}t$,
differentiation with respect to $t$ gives
\[
 L=(1-c^2)\int_0^t\frac{v\dd v}{(1-vc)(1-v^2)}\ge0.
\]
This proves the first inequality in \eqref{eq:6-6}. We also need
\begin{equation}\label{mod:LB}
 2L\ge t^2(1-c^2)
 \begin{cases}1,&c\ge0,\\5/6,&c<0,\end{cases}
 \qquad
 2B\ge\frac{t^2(1-c^2)}{d+0.4}.
\end{equation}
For $c\ge0$ the denominator in the integral is at most one.
For $c<0$ replace $c$ by $-1$ in the denominator and use $t<0.38$ to obtain
\[
 2\int_0^t\frac{v\dd v}{(1+v)(1-v^2)}
 =z-\frac t{1+t}
 \ge t^2\left(\frac1{1+t}+\frac t3\right)\ge\frac56t^2.
\]
The bound for $B$ follows from
$B(|X|+d+zc)=z^2(1-c^2)$ and $t\le z\le0.4$.

Put $A=(1-R)((1-tc)/R+1+tc)$. The component of $g(X)$ along
$\omega$ is $1/d-\lambda d+2tc=A+t^2d(1-c^2)$, and the square
of the perpendicular component is $4t^2(1-c^2)$. Hence
\begin{equation}\label{eq:6-7}
\begin{aligned}
 |g(X)|^2
 &=A^2+t^2(1-c^2)
       \bigl[6+4tcd-(2-t^2(1+c^2))d^2\bigr]\\
 &\le A^2+8(L+B).
\end{aligned}
\end{equation}
Indeed, by \eqref{mod:LB} and $t\le0.4$, it suffices to check
\[
 (2+1.6d-1.68d^2)(d+0.4)\le4\quad(c\ge0),\qquad
 (8/3-1.68d^2)(d+0.4)\le4\quad(c<0).
\]
Using $d^3\ge2d^2-d$ bounds the two products by
$0.8+4.32d-2.432d^2$ and $16/15+(8/3+1.68)d-4.032d^2$,
respectively. Both quadratics have maximum less than $4$.

Let $s=\min\{R,1/R\}$. Since $R-1/R\ge2\log R$ for $R\ge1$,
we have $\psi(R)\ge\psi(s)$. For either $R=s$ or $R=1/s$,
\[
 |A|\le f(s):=(1-s)(1.4/s+0.6).
\]
For $x\ge0$, maximizing in $x$ gives
$\sqrt{f(s)^2+8x}\,\mathrm e^{-x}\le\max\{2,f(s)\}$.
Moreover,
\[
 f(s)\mathrm e^{-\psi(s)}
 =(1-s)(1.4+0.6s)\mathrm e^{1-s}\le1.4\mathrm e.
\]
Taking $x=L+B$ in \eqref{eq:6-7} and using \eqref{mod:split}
proves the second inequality in \eqref{eq:6-6}.

\step{2}{A linear bound when $\psi(R)\le3/2$}
Since $\psi(s)\le3/2<\psi(0.089)$ and $s\le1$, we have $s>0.089$.
By \eqref{mod:split} and \eqref{eq:6-7}, it suffices to prove
\begin{equation}\label{eq:6-8}
 \sqrt{f(s)^2+8x}-17x-17\psi(s)\le0.13
 \qquad(x\ge0,\ 0.089\le s\le1).
\end{equation}
If $f(s)\ge4/17$, the left side is largest at $x=0$. Now
\[
 \frac{\mathrm d}{\mathrm ds}\bigl(f(s)-17\psi(s)\bigr)
 =\frac{-17.6s^2+17s-1.4}{s^2}.
\]
The maximum on $[0.089,1]$ occurs at $0.089$ or at the larger
root $7/8$ of the numerator. The value at $0.089$ is negative.
At $7/8$ it is
\[
 0.275-17\bigl(\log(8/7)-1/8\bigr)<0.13,
\]
since $\log(8/7)=2\operatorname{arctanh}(1/15)>
2(1/15+1/(3\cdot15^3))$.

If $f(s)<4/17$, the maximum over $x$ occurs when
$\sqrt{f(s)^2+8x}=4/17$ and equals
\[
 \frac2{17}+17\left(\frac{f(s)^2}{8}-\psi(s)\right).
\]
The expression in parentheses decreases with $s$, since
\[
 \frac{\mathrm d}{\mathrm ds}
 \left(\frac{f(s)^2}{8}-\psi(s)\right)
 =(1-s)\left(\frac1s-\frac14(1.4/s+0.6)(1.4/s^2+0.6)\right)\le0.
\]
Each factor in the product is at least $1+1/s$.
As $f$ decreases, comparison with the unique point where $f(s)=4/17$
proves \eqref{eq:6-8} and completes the proof of \eqref{eq:6-6}.

\step{3}{A common cutoff for all zeros}
For $|w-t|\le\lambda/17$, define
\begin{equation}\label{mod:trunc}
 B_w(X)=\bigl(-\R(\bar w X)-(t+\lambda/17)\ell\bigr)_+,\qquad
 \Psi(X)=\Phi(X)-B_w(X).
\end{equation}
We claim that whenever $B_w(X)>0$,
\begin{equation}\label{mod:active}
 \Psi(X)\ge0,\qquad |g(X)|\le0.13+17\Psi(X).
\end{equation}
Write $r=|X|$. Since $|w|\le t+\lambda/17$, the inequality
$B_w(X)>0$ implies $r>\ell$. We first show $|g(X)|\le d$.
If $\lambda d^2\ge1$, then \eqref{mod:Phi} gives
\[
 d|g(X)|\le\lambda d^2-1+2td=d^2-(1-td)^2\le d^2.
\]
If $\lambda d^2<1$, then $\ell=1$, since $\ell=2$ would give
$d\ge r-z>1.6$ and $\lambda>0.8556$. Thus $t\ge1/4$.
By \eqref{mod:trunc}, $t\R X<\lambda r/17$.
The ratio $z/\tanh z$ increases on $(0,0.4]$, so $t\le z\le1.06t$.
It follows that
\[
 d^2=r^2-2z\R X+z^2
 \ge r^2-\frac{2.12}{17}r+z^2
 >1-\frac{2.12}{17}+\frac1{16}>0.968^2.
\]
For $d>0.968$ we have $1+0.76d\le1.8556d^2$.
Hence $d|g(X)|\le1-\lambda d^2+2td\le d^2$ also in this case.

To estimate $\Psi$, use $d\le r+z$, $\R((\bar w-t)X)\ge-\lambda r/17$
and $\log\cosh z=-\tfrac12\log(1-t^2)\ge t^2/2$ in
\eqref{mod:Phi} and \eqref{mod:trunc}. We obtain
\[
 \Psi(X)\ge r-1-\log(r+z)+\tfrac32t^2+t\ell-(r-\ell)/17.
\]
Applying $v-1\ge\log v$ at $v=15(r+z)/17$ and using $z\le1.06t$
gives
\[
 \Psi(X)-\frac{r+z-0.13}{17}
 \ge\frac32t^2+
 \left(\ell-\frac{16\cdot1.06}{17}\right)t
 +\frac{\ell+0.13}{17}-\log\frac{17}{15}.
\]
The right side increases with $t$ for each choice of $\ell$.
For $\ell=2$ its value at $t=0$ exceeds $0.00013$.
For $\ell=1$ its value at $t=1/4$ exceeds $0.035$.
Since $r>1$ and $|g(X)|\le d\le r+z$, we obtain \eqref{mod:active}.

\step{4}{The displacement of the centroid}
Let $c_p=n^{-1}\sum_{i=1}^n z_i$ and put $\Delta=a-\bar\mu-c_p$.
Choose $w=t+(\lambda/17)\Delta/|\Delta|$ if $\Delta\ne0$ and $w=t$
otherwise. Then $\R(\bar w\Delta)=t\R\Delta+\lambda|\Delta|/17$.
We claim that
\begin{equation}\label{eq:6-9}
 n\alpha\left(t\R\Delta+\frac{\lambda}{17}|\Delta|\right)
 \le-\log\frac n{|p'(a)|}+\sum_{i=1}^n B_w(\alpha z_i).
\end{equation}
For $w=0$ the left side vanishes and \eqref{ov:derivative} suffices.
For $w\ne0$, apply \eqref{eq:4-2} in the direction $w/|w|$
with cutoff $(t+\lambda/17)\ell/(\alpha|w|)$ and
\[
 D=\max\left\{1,a+\frac{(t+\lambda/17)\ell}{\alpha|w|}\right\}.
\]
After multiplication by $\alpha|w|$, the $i$th summand on the
left of \eqref{eq:4-2} is $\alpha\R(\bar w z_i)+B_w(\alpha z_i)$.
To bound the coefficient of the logarithm, observe that
\[
 |w|N(D)\le(t+\lambda/17)N(\max\{1,a+\ell/\alpha\}).
\]
Indeed, as $|w|$ increases to $t+\lambda/17$, the product
$|w|D=\max\{|w|,a|w|+(t+\lambda/17)\ell/\alpha\}$ increases,
and $N(D)/D$ increases because $D$ decreases.
Thus \eqref{eq:6-4} gives $n\alpha|w|N(D)/(n-1)\le1$.
Rearranging \eqref{eq:4-2} and using \eqref{ov:derivative}
proves \eqref{eq:6-9}.

\step{5}{Combining the product and the logarithmic derivative}
First suppose $p(y)\ne0$. Write $\Phi_i=\Phi(\alpha z_i)$,
$\Psi_i=\Psi(\alpha z_i)$ and $g_i=g(\alpha z_i)$.
For $\delta=1$ we keep the contribution of $z_n=a$ separate.
Indeed $B_w(\alpha a)=0$ if $\alpha a\le\ell$ or $\R w\ge0$,
and $t\ge\lambda/17$ implies $\R w\ge0$.

Summing \eqref{mod:Phi} and using $\sum_i|\alpha z_i|=n\alpha$
gives
\begin{equation}\label{mod:logproduct}
\begin{aligned}
 \log\frac{n|p(y)|}{|p'(a)|}
 &=n\bigl(\alpha-1-\log\alpha+\log\cosh z
                  -t(\alpha(a-\Re\mu)-z)\bigr)\\
 &\quad+\log\frac n{|p'(a)|}+n\alpha t\R\Delta-\sum_{i=1}^n\Phi_i.
\end{aligned}
\end{equation}
By \eqref{eq:6-9}, the second line of \eqref{mod:logproduct}
is at most $-n\alpha\lambda|\Delta|/17-\sum_i\Psi_i$.
On the other hand,
\[
 \frac{p'(y)}{p(y)}
 =-\alpha\sum_{i=1}^n
    \bigl(\bar g_i+\lambda(\alpha\bar z_i-z)-2t\bigr).
\]
Since $a-\mu-\bar c_p=\bar\Delta$, the combination in
\eqref{eq:6-5}, divided by $p(y)$, is
\begin{equation}\label{mod:cancel}
 b+K\alpha\lambda\bar\Delta-\frac K n\sum_{i=1}^n\bar g_i.
\end{equation}

Among $1\le i\le n-\delta$, call $i$ exceptional if
$B_w(\alpha z_i)=0$ and $\psi(R)>3/2$ at $X=\alpha z_i$.
Let $E$ be the set of exceptional indices and $j=|E|$.
For $i\in E$, \eqref{eq:6-6} gives $\Psi_i=\Phi_i>3/2$.
For every remaining index, \eqref{eq:6-6} and \eqref{mod:active}
give $\Psi_i\ge0$ and $|g_i|\le0.13+17\Psi_i$.
Set
\[
 \xi=\frac{n\alpha\lambda}{17}|\Delta|
       +\sum_{\substack{1\le i\le n-\delta\\i\notin E}}\Psi_i.
\]
Then
\[
 K\alpha\lambda|\Delta|
 +\frac K n\sum_{\substack{1\le i\le n-\delta\\i\notin E}}|g_i|
 \le\frac{17K}n\xi+0.13K(1-\delta/n).
\]
Since $g_a$ is real when $\delta=1$, \eqref{mod:logproduct} and
\eqref{mod:cancel} bound the left side of \eqref{eq:6-5}, divided
by the exponential on the right, by
\begin{equation}\label{mod:exceptions}
 \mathrm e^{-\xi}\prod_{i\in E}\mathrm e^{-\Phi_i}
 \left(\left|b-\frac{\delta K g_a}{n}\right|
 +0.13K(1-\delta/n)+\frac{17K}n\xi
 +\frac K n\sum_{i\in E}|g_i|\right).
\end{equation}
In \eqref{mod:exceptions} the first three terms in parentheses
contribute at most
$\mathrm e^{-3j/2}\mathcal M$. If $j\ge1$, the last term contributes
at most
\[
 \frac{1.4\mathrm e K}n\,j\mathrm e^{-3(j-1)/2}
 \le\frac{1.4\mathrm e K}n
\]
by \eqref{eq:6-6}. Taking $\xi=1$ in the definition of $\mathcal M$
gives $\mathcal M\ge17K/(n\mathrm e)$. Since
$1.4\mathrm e^2<17(1-\mathrm e^{-3/2})$, the sum of the contributions
is at most $\mathcal M$.

Finally, if $y$ is a multiple zero, both terms on the left of
\eqref{eq:6-5} vanish. If $y=z_i$ is a simple zero, then $i\le n-\delta$.
Here $B_w(z)=0$ because $z<\ell$. In the product
$p'(y)=\prod_{m\ne i}(y-z_m)$, summing \eqref{mod:Phi} over $m\ne i$
gives the identity
\[
 \begin{aligned}
 \log\frac{|p'(y)|}{\alpha}
 &=n\bigl(\alpha-1-\log\alpha+\log\cosh z
       -t(\alpha\R c_p-z)\bigr)\\
 &\quad+1-z-\log\cosh z-\sum_{m\ne i}\Phi_m.
\end{aligned}
\]
Here $\sum_{m\ne i}|\alpha z_m|=n\alpha-z$ and the omitted
projection $\R(\alpha z_i-z)$ is zero. Applying \eqref{eq:6-9} to
all $n$ zeros, we find that the left side of \eqref{eq:6-5}
divided by the exponential on the right is at most
\[
 \frac K n\frac{\mathrm e^{1-z}}{\cosh z}
 \exp\left(-\frac{n\alpha\lambda}{17}|\Delta|
       -\sum_{\substack{1\le m\le n-\delta\\m\ne i}}\Psi_m\right)
 \le\frac{K\mathrm e}n\le\mathcal M.
\]
This proves \eqref{eq:6-5}.
\end{proof}

For $\delta=0$, denote the maximum in \eqref{eq:6-5} by $D_n(K,|b|)$.
As a maximum of affine functions with nonnegative slopes, $D_n$
is convex and nondecreasing in its two arguments. It is also
nonincreasing in $n$. We have $D_n(0,|b|)=|b|$. For $K>0$, set
$h=n(|b|/K+0.13)/17$. The derivative with respect to $\xi$ has
the sign of $1-h-\xi$, so
\[
 D_n(K,|b|)=
 \begin{cases}
 |b|+0.13K,&h\ge1,\\
 (17K/n)\mathrm e^{h-1},&h<1.
 \end{cases}
\]
The second expression is also the maximum over $\xi\in\mathbb R$
for every $h$.

\subsection{The sharper bounds for degrees at least twelve}
\begin{prop}\label{p:strong}
Under \eqref{ov:normalization} and \eqref{ov:contrary}, if
$0\le a\le5/2$, then
\[
 n|\mu|^2<5\quad(12\le n\le18),\qquad
 |\mu|<1/2\quad(n\ge19).
\]
\end{prop}
\begin{proof}
Suppose that one of the bounds fails. We use the following
parameters, with $u_0$ denoting the threshold for $|\mu|$.
\begin{equation}\label{mod:parameters}
 \begin{array}{c|cccc}
 n&u_0&c&A&k\\ \hline
 12\le n\le18&\sqrt{5/n}&4/15&0.83&0.052\\
 n\ge19&1/2&0.22&0.81&0.059
 \end{array}
\end{equation}
By \eqref{eq:5-7}, $u_0\le|\mu|<0.8$. Write $a-\bar\mu=d\xi$
with $d\ge0$ and $|\xi|=1$, choosing any unit $\xi$ if $d=0$.
In the two rows of \eqref{mod:parameters},
$(n-1)|\mu|^2/(1-|\mu|^2)$ is at least $5$ and $6$, respectively.
Thus the coefficient of $(1-|\mu|^2)^n$ subtracted in
\eqref{eq:5-1} is negative for the corresponding choices of $c$
and of the second constant $2/9$ or $0.15$.
By \eqref{ov:segment} and \eqref{eq:5-1},
\begin{equation}\label{eq:6-10}
 |\mu|\frac{n|p(d\xi)|}{|p'(a)|}>M(|\mu|):=1-c+c|\mu|^2.
\end{equation}
We move from $d\xi$ to $y\xi$, where $\tau=0.47$ and $y=(1-\tau)d$.
Squaring $|1-a\mu|\le1$ in \eqref{ov:budget} gives
\begin{equation}\label{mod:d}
 d^2\le|\mu|^2+a^2(1-|\mu|^2)
 \le6.25-5.25|\mu|^2<2.25^2.
\end{equation}

\step{1}{Integration along the second segment}
Put $D=\max\{d,1\}$ and $z=\min\{d,1\}$, so $d=zD$. Define
\begin{equation}\label{mod:chord}
\begin{aligned}
 r^2&=1-|\mu|^2\left(1+\frac{D-1}{D+|\mu|}\right),\qquad
 T(t)=t+(1-t)r,\\
 \mathcal I&=D\int_0^\tau T(t)^{n-1}\dd t.
\end{aligned}
\end{equation}
We take the positive square root. Indeed, the term subtracted
from $1$ increases with $D$ and $|\mu|$ and is less than $0.91$
at $D=2.25$, $|\mu|=0.8$.

The function
\[
 t\longmapsto\frac1{n-1}\sum_{j=1}^{n-1}
 \left|1-(\bar\mu+td\xi)q_j\right|
\]
is convex. At $t=0$ its square is bounded by the mean square in
\eqref{eq:5-10} with $h=0$. To see why the mean square is at most
$r^2$, put $\theta=1-\frac1{n-1}\sum_j|q_j|^2$. By \eqref{ov:budget},
\[
 |(1-\theta)a-\bar\mu|
 =\left|\frac1{n-1}\sum_j|q_j|^2\zeta_j\right|\le1.
\]
Hence $(1-\theta)d\le1+\theta|\mu|$ and
$\theta\ge(D-1)/(D+|\mu|)$. At $t=1$ the mean modulus is at most
one, since $|1-aq_j|\le|\zeta_j|$ and \eqref{ov:budget} bounds the
mean of $|\zeta_j|$ by one. Convexity now bounds the mean modulus by
$T(t)$ on $[0,1]$. The arithmetic--geometric mean inequality gives
\[
 |H(\bar\mu+td\xi)|\le T(t)^{n-1}.
\]
Integrating $p'$ from $d\xi$ to $y\xi$ and using \eqref{eq:6-10},
we obtain
\begin{equation}\label{eq:6-11}
 \frac{M(|\mu|)}{|\mu|}
 <\frac{n|p(y\xi)|}{|p'(a)|}+nz\mathcal I.
\end{equation}

\step{2}{The contribution of the zero $a$}
Take $\lambda=\tau/(1-\tau)$, so $a-\bar\mu=(1+\lambda)y\xi$.
With $A$ from \eqref{mod:parameters}, set
\begin{equation}\label{mod:scale}
\begin{aligned}
 L&=1+(A-0.64)z+0.36(d-1)_+,\qquad
 \alpha=1/L,\qquad b=\alpha y,\\
 R&=\frac12\left(\lambda+\frac{|\mu|^2}{\lambda}\right),\qquad
 G=R\mathrm e^{1-R}.
\end{aligned}
\end{equation}
We shall prove
\begin{equation}\label{eq:6-12}
 \frac{n|p(y\xi)|}{|p'(a)|}\le G\mathrm e^{-nf},\qquad
 f=1-\alpha+\log\alpha-\log\cosh b+\lambda b\tanh b\ge kz^2.
\end{equation}

First we verify the hypotheses of \eqref{eq:6-1} and \eqref{eq:6-3}.
The function $b=0.53d/L$ increases with $d$ on both sides of $1$,
and \eqref{mod:d} gives $b<0.74$. We may take $\ell=L-5y/4$
in \eqref{mod:cutoff}. The projection of $a$ satisfies
$\pi_\xi a\ge d-|\mu|>5y/4-L$, so truncation leaves $a$ unchanged.
Also $\alpha\le1$ and $R<1$, as required in \eqref{eq:6-3}.

Since $a\le\min\{2.5,d+0.8\}$, we have
\[
 a+\ell\le\min\{2.5,d+0.8\}+L-5y/4.
\]
The right side increases up to $d=1.7$ and decreases thereafter.
Its maximum is less than $2.816$, so
$N(\max\{1,a+\ell\})\le N(2.816)<2.377$.
For $d\le1$,
\[
 \beta=\alpha\tanh b\le\frac{0.53d}{L^2}
 \le\frac{0.53}{(A+0.36)^2}.
\]
For $d\ge1$ we have $L=A+0.36d$, so $\alpha=(1-36b/53)/A$.
The tangent to $\tanh b$ at $0.64$ gives
\[
 \beta\le\frac{(1-36b/53)(0.1292+0.681b)}A.
\]
Maximizing the quadratic gives $\beta<0.385$ in the first row
of \eqref{mod:parameters} and $\beta<0.395$ in the second.
Since $0.385\cdot2.377<11/12$ and $0.395\cdot2.377<18/19$,
\eqref{mod:condition} holds. Now $\pi_\xi(a-\bar\mu)-y=\lambda y$,
so \eqref{eq:6-1} and \eqref{eq:6-3} give the first inequality
in \eqref{eq:6-12}.

\step{3}{A quadratic lower bound for $f$}
For $1\le d\le2.25$, we have $b>0.44$ and $\alpha=(1-36b/53)/A$.
As a function of $b$, $f$ satisfies
\[
 f''(b)=-\left(\frac{36}{53-36b}\right)^2
 +\frac{2\lambda-1-2\lambda b\tanh b}{\cosh^2 b}
 \le\lambda-\left(\frac{36}{53-36b}\right)^2<0.
\]
Thus $f$ is bounded below by the smaller of its endpoint values.
Substitution in \eqref{mod:scale} and \eqref{eq:6-12} gives
the strict lower bounds
\begin{equation}\label{mod:fends}
 \begin{array}{c|cc}
 A&d=1&d=2.25\\ \hline
 0.83&0.0547&0.0522\\
 0.81&0.0594&0.0599
 \end{array}
\end{equation}
In both rows $f>k$ for $d\ge1$.

For $0<d\le1$, we have $1-\alpha=(A-0.64)b/0.53$. Consequently,
\[
 \frac{1-\alpha+\log\alpha}{b^2}
 =-\sum_{j=2}^\infty\frac1j
    \left(\frac{A-0.64}{0.53}\right)^j b^{j-2}
\]
decreases with $b$. For the other terms in $f/b^2$, write
\[
 \frac{-\log\cosh b+\lambda b\tanh b}{b^2}
 =\frac{\tanh b}{b}
  \left(\lambda-\int_0^1\frac{\tanh(bt)}{\tanh b}\dd t\right).
\]
For $0<t\le1$ the logarithmic derivative of the integrand with
respect to $b$ is $2t/\sinh(2bt)-2/\sinh(2b)\ge0$.
The parenthesis therefore decreases with $b$ and is positive at
$d=1$ by \eqref{mod:fends} and $1-\alpha+\log\alpha\le0$.
It follows that $f/b^2$ decreases and remains positive.
Since $b/d=0.53/L$ also decreases, $f/d^2$ is bounded below by
its value at $d=1$. This proves $f\ge kz^2$ in \eqref{eq:6-12},
including $d=0$ by continuity.

\step{4}{Reduction to the smallest admissible value of $|\mu|$}
For brevity write $M=M(|\mu|)$ in the rest of the proof.
The chord of $v\mapsto\mathrm e^{-nkv}$ on $[0,1]$ gives
$\mathrm e^{-nkz^2}\le1-(1-\mathrm e^{-nk})z^2$.
By \eqref{eq:6-11} and \eqref{eq:6-12},
\[
 0<\frac{M}{|\mu|}-G
 <nz\mathcal I-G(1-\mathrm e^{-nk})z^2
 \le\frac{n^2\mathcal I^2}{4G(1-\mathrm e^{-nk})}.
\]
The first inequality uses $G\le1$ and
$M-|\mu|=(1-|\mu|)(1-c-c|\mu|)>0$.
We have thus obtained the necessary condition
\begin{equation}\label{eq:6-13}
 \mathcal I>\frac2n
 \sqrt{G\left(\frac M{|\mu|}-G\right)(1-\mathrm e^{-kn})}.
\end{equation}

For fixed $D,n$, the ratio of the left side of \eqref{eq:6-13}
to the right side decreases with $|\mu|$. To prove this, let
primes denote differentiation with respect to $|\mu|$.
By \eqref{mod:scale} and $R>0.58$,
\[
 0<G'=\frac{|\mu|}{\lambda}(1-R)\mathrm e^{1-R}<0.6.
\]
Differentiating $r^2$ in \eqref{mod:chord} gives $-rr'\ge|\mu|$.
Since $1-t\ge0.53$ and $T(t)\le1$ for $0\le t\le\tau$,
differentiation under the integral yields
\begin{equation}\label{mod:Iprime}
 -2|\mu|(\log\mathcal I)'
 \ge\frac{1.06(n-1)|\mu|^2}{r}>\frac2{1-|\mu|}.
\end{equation}
For the strict inequality, use $r\le\sqrt{1-|\mu|^2}$ and
$(n-1)|\mu|^2\ge4.5$ to obtain
\[
 \frac{(n-1)|\mu|^2(1-|\mu|)}r
 \ge\max\{4.5,11|\mu|^2\}\sqrt{\frac{1-|\mu|}{1+|\mu|}}>2.
\]
For $|\mu|\le0.64$ use $4.5$ and evaluate the square root at $0.64$.
On $[0.64,0.8]$ the product of $11|\mu|^2$ and the square root is
log-concave and exceeds $2$ at both endpoints.

For the other factor in \eqref{eq:6-13}, we have
\begin{equation}\label{mod:Mprime}
\begin{aligned}
 -|\mu|\left(\log\left(\frac M{|\mu|}-G\right)\right)'
 &=\frac{M-|\mu|M'+|\mu|^2G'}{M-|\mu|G}\\
 &\le\frac1{1-|\mu|}
   \left(1+\frac{c/4+0.6\cdot0.64}{1-c-0.8c}\right)
 <\frac{1.87}{1-|\mu|}.
\end{aligned}
\end{equation}
Here we used $M-|\mu|G\ge(1-|\mu|)(1-c-c|\mu|)$ and
$M-|\mu|M'=1-c-c|\mu|+c|\mu|(1-|\mu|)$.
By \eqref{mod:Iprime}, \eqref{mod:Mprime} and $G'>0$, the
logarithmic derivative of the ratio is negative. Hence it suffices
to rule out \eqref{eq:6-13} at $|\mu|=u_0$.

\step{5}{Upper bounds for the integral}
Set $|\mu|=u_0$. For $12\le n\le18$ we first bound $\mathcal I$
by its counterpart at $n=18$. In the denominator $D+u_0$ in
\eqref{mod:chord}, replace $u_0$ by $0.65$. This increases $r$
and gives the upper bound
\[
 r^2\le1-\frac Cn,\qquad
 C=5\left(1+\frac{D-1}{D+0.65}\right).
\]
With $r$ replaced by $\sqrt{1-C/n}$, the function $T(t)^{n-1}$
increases with $n$ for each fixed $t\in[0,\tau]$. Indeed,
$\log T\ge1-1/T$ gives
\[
 \frac{\partial}{\partial n}\log\bigl(T(t)^{n-1}\bigr)
 \ge\frac{1-t}{T(t)}
 \left(\frac{(n-1)C}{2n^2r}-(1-r)\right)\ge0.
\]
The last inequality is equivalent to $r\le(n-1)/(n+1)$, which
follows from $C\ge5$.

For $n\ge19$, $u_0=1/2$ and $T(\tau)\le0.47+0.53\sqrt{3/4}<0.95$.
Since $(n+1)T(\tau)/n\le1$ for $n\ge19$, it is $n\mathcal I$
that we bound by its value at $n=19$.

It remains to estimate the integral at $n=18$ with the enlarged
value of $r$, and at $n=19$ with the original value. In both cases,
\begin{equation}\label{mod:distance}
 \frac{r^2}{1-u_0^2}\le1-\frac{D-1}{3(D+0.5)}
 =\frac{4D+5}{6D+3}\le D^{-1/5}.
\end{equation}
At $n=18$, the first inequality follows from
$5/(13(D+0.65))\ge1/(3(D+0.5))$. At $n=19$ it is an equality.
For the last inequality, the derivative of
$D^{1/5}(4D+5)/(6D+3)$ has the sign of $24D^2-48D+15$.
The maximum on $[1,2.25]$ occurs at an endpoint and is at most one.

Replace $r$ in \eqref{mod:chord} by $\sqrt{1-u_0^2}\,D^{-1/10}$
using \eqref{mod:distance}. Expanding $DT(t)^{n-1}$ gives a sum
of powers $D^{1-j/10}$ with nonnegative coefficients. Each power
is convex as a function of $\log D$, so the integral is largest
at $D=1$ or $D=2.25$. For the substituted value of $r$ the integral
is $D(T(\tau)^n-r^n)/(n(1-r))$. Its strict upper bounds are
\begin{equation}\label{mod:Iends}
 \begin{array}{c|cc}
 n&D=1&D=2.25\\ \hline
 18&0.06338&0.05734\\
 19&0.07139&0.06064
 \end{array}
\end{equation}
For $D=2.25$, the enclosure
$0.9221079<2.25^{-1/10}<0.9221080$ follows by taking tenth powers.
By \eqref{mod:Iends} and the two comparisons in $n$,
\begin{equation}\label{mod:Iupper}
 \mathcal I<0.0634\quad(12\le n\le18),\qquad
 n\mathcal I<19\cdot0.0714\quad(n\ge19).
\end{equation}

\step{6}{Comparison with the necessary lower bound}
At $|\mu|=u_0$ put $v=M(u_0)/u_0$. By \eqref{mod:parameters}
and \eqref{mod:scale}, $v<1.68$ and $G>0.88$.
Since $G\mapsto G(v-G)$ decreases for $G>v/2$, we obtain a lower
bound for the right side of \eqref{eq:6-13} by increasing $G$
to $0.94$ for $12\le n\le18$ and to $0.89$ for $n\ge19$.
Indeed $G$ increases with $u_0$, so the upper bounds follow by
substituting $u_0=\sqrt{5/12}$ and $u_0=1/2$, respectively.

For $n\ge19$, $v=1.67$. At $n=19$ the resulting lower bound is
\[
 \frac2{19}\sqrt{0.89(1.67-0.89)(1-\mathrm e^{-19\cdot0.059})}
 >0.0719.
\]
After multiplication by $n$, the lower bound increases with $n$.
Thus \eqref{eq:6-13} would give $n\mathcal I>19\cdot0.0719$,
contrary to \eqref{mod:Iupper}.

For $12\le n\le18$, we have
$v=(1-c)\sqrt{n/5}+c\sqrt{5/n}$. The function
\[
 \frac2n\sqrt{0.94(v-0.94)(1-\mathrm e^{-kn})}
\]
is log-concave as a function of $\log n$. In fact, the derivative
of $\log(1-\mathrm e^{-kn})$ with respect to $\log n$ is
$kn/(\mathrm e^{kn}-1)$, which decreases with $n$.
With primes now denoting derivatives with respect to $\log n$,
\[
 4\bigl((v-0.94)v''-(v')^2\bigr)=4c(1-c)-0.94v<0.
\]
Thus $\log(v-0.94)$ is concave as well. At $n=12$ and $n=18$
the lower bound exceeds $0.0668$ and $0.0646$, respectively.
It is therefore greater than $0.0645$ on the whole interval,
again contradicting \eqref{mod:Iupper}. This proves
Proposition~\ref{p:strong}.
\end{proof}

\section{Proof of the real part bounds in Proposition~\ref{ov:mean}}\label{sec:real}

\subsection{The second segment}\label{subsec:7-1}
Assume \eqref{ov:normalization} and \eqref{ov:contrary}, with
$n\ge12$ and $0\le a\le5/2$. Write $a-\bar\mu=d\xi$, where
$d\ge0$ and $|\xi|=1$. If $d=0$, choose any unit $\xi$.
Set
\begin{equation}\label{real:distance}
 x=n|\mu|^2,\qquad D=\sqrt n\,d,\qquad
 D^2-x=n(a^2-2a\Re\mu).
\end{equation}
By Proposition~\ref{p:strong}, $x<5$ for $12\le n\le18$ and
$x/n<1/4$ for $n\ge19$.

\begin{prop}\label{p:shift}
Under \eqref{ov:normalization} and \eqref{ov:contrary}, with
$0\le a\le5/2$ and $x=n|\mu|^2$, we have
\begin{equation}\label{eq:7-1}
\begin{aligned}
 n(a^2-2a\Re\mu)&>2.5 &&(n\ge12,\ x\ge1),\\
 n(a^2-2a\Re\mu)&>4.4 &&(n\ge19,\ x\ge2.8).
\end{aligned}
\end{equation}
\end{prop}

By \eqref{real:distance}, failure of either assertion gives
$D^2\le x+b$, with $b=2.5$ in the first case and $b=4.4$ in the
second. We derive an upper bound for
\[
 K=|\mu|\frac{n|p(d\xi)|}{|p'(a)|}
   =n|\mu|\left|\int_0^{\bar\mu}H(t)\dd t\right|
\]
that will contradict \eqref{eq:5-2}. The equality follows from
\eqref{ov:segment}.

Move from $d\xi$ to $y\xi$ with $y=(1-\tau)d$. Put
\begin{equation}\label{real:parameters}
 \alpha=1-\frac1n,\qquad h=\alpha y,\qquad t=\tanh h,\qquad
 \lambda=\frac{\tau}{1-\tau},\qquad
 R=\frac12\left(\lambda+\frac{\alpha^2x}{n\lambda}\right).
\end{equation}
Whenever $0.24\le\tau\le0.35$, $h\le0.48$ and $R\le1$, we claim
that
\begin{equation}\label{eq:7-2}
 \frac{n|p(y\xi)|}{|p'(a)|}
 \le R\mathrm e^{1-R}
 \exp\!\left\{n\bigl(\alpha-1-\log\alpha+\log\cosh h-\lambda ht\bigr)\right\}.
\end{equation}
Indeed, take $\ell=1/\alpha-5y/4$ in \eqref{mod:cutoff}. Since
$a\le d+|\mu|$ and $1-5(1-\tau)/4\le0.19$, we have
\[
 a+\ell\le\frac1\alpha+\frac{\sqrt x+0.19D}{\sqrt n}
 \le\begin{cases}
 12/11+(\sqrt5+0.19\sqrt{7.5})/\sqrt{12},&12\le n\le18,\\
 19/18+1/2+0.19\sqrt{1/4+4.4/19},&n\ge19.
 \end{cases}
\]
Both upper bounds are less than $2$. Since $\tanh(0.48)N(2)<1$,
we obtain \eqref{mod:condition} with $\beta=\alpha t$.
Also $\pi_\xi a\ge d-|\mu|>5y/4-1/\alpha$, because
$5y/4\le0.95d$ and $|\mu|<1$. Thus \eqref{eq:6-1} and
\eqref{eq:6-3} give \eqref{eq:7-2}.

Along the second segment, \eqref{eq:5-10} gives
\[
 |H(\bar\mu+z\xi/\sqrt n)|
 \le\left(1+\frac{z^2-x}{n}\right)^{(n-1)/2}
 \le1.024\,\mathrm e^{(z^2-x)/2}\qquad(0\le z\le\tau D).
\]
For the last inequality, set $w=x-z^2<n$. The logarithmic
derivative of $(1-w/n)^{(n-1)/2}\mathrm e^{w/2}$ is
$(1-w)/(2(n-w))$, so the maximum occurs at $w=1$.
Using $\log(1-1/n)\le-1/n-1/(2n^2)$ bounds the maximum by
$\mathrm e^{1/(4(n-1))}<1.024$.
Integration from $d\xi$ to $y\xi$ now yields
\begin{equation}\label{eq:7-3}
 K\le\sqrt{\frac xn}\frac{n|p(y\xi)|}{|p'(a)|}
 +1.024\sqrt x\,\mathrm e^{-x/2}\int_0^{\tau D}\mathrm e^{z^2/2}\dd z.
\end{equation}

For the integral in \eqref{eq:7-3} we use
\begin{equation}\label{real:integral}
 \int_0^l\mathrm e^{z^2/2}\dd z\le l\mathrm e^{0.18l^2}
 \qquad(l\ge0,\ l^2\le1.1).
\end{equation}
After the substitution $z=lv$, it suffices to bound
$\log\int_0^1\mathrm e^{sv^2}\dd v$ by $0.36s$ on $[0,0.55]$.
The logarithm is convex in $s$, since its second derivative is
the variance of $v^2$ with respect to the probability density
proportional to $\mathrm e^{sv^2}$. Its value at $s=0$ is zero.
At $s=0.55$, the ratio of successive terms of the exponential
series after integration is less than $1/2$ from the seventh
term onward. Hence
\[
 \int_0^1\mathrm e^{0.55v^2}\dd v
 \le\sum_{j=0}^6\frac{0.55^j}{(2j+1)j!}
       +\frac{2\cdot0.55^7}{15\cdot7!}
 <\mathrm e^{0.198}.
\]
The chord between $s=0$ and $s=0.55$ proves \eqref{real:integral}.

\subsection{Choice of the length of the second segment}
\begin{proof}[Proof of Proposition~\ref{p:shift}]
For the first assertion we let $\tau$ depend on $x$ when
$1\le x\le3.1$. A fixed value of $\tau$ suffices for the rest
of the first assertion and for the entire second assertion.

\step{1}{The endpoint term for $1\le x\le3.1$}
Suppose $D^2\le x+2.5$. Choose
\begin{equation}\label{real:variable}
 b=2.5,\qquad \rho=0.46,\qquad
 \tau=\frac{\rho\sqrt x}{\sqrt{x+b}},\qquad
 L=\sqrt{x+b}-\rho\sqrt x.
\end{equation}
Then $\tau D\le\rho\sqrt x$, $(1-\tau)D\le L$ and
$\lambda=\rho\sqrt x/L$. Both $\tau$ and $L$ increase on $[1,3.1]$,
so $0.24<\tau<0.35$ and $1.41<L<1.56$.
Since $\alpha/\sqrt n$ decreases for $n\ge12$,
$h\le\alpha L/\sqrt n<0.42$. By \eqref{eq:6-2},
\begin{equation}\label{real:g}
 n(\log\cosh h-\lambda ht)\le\alpha^2g_+,\qquad
 g=0.515L^2-\rho L\sqrt x,\qquad g_+=\max\{g,0\}.
\end{equation}
In fact, $1/2+h^2/12<0.515$. If $0.515-\lambda\le0$ the left
side is nonpositive. Otherwise use $t\le h$ and $nh^2\le\alpha^2L^2$.

Put $w=1/n$. By \eqref{real:parameters},
\[
 R=\frac12\left(\lambda+\frac{w(1-w)^2x}{\lambda}\right),\qquad
 \frac{\partial R}{\partial w}
 =\frac{x(1-w)(1-3w)}{2\lambda}>0.6.
\]
At $w=1/12$ we have
\[
 \frac R{\sqrt x}
 =\frac12\left(\frac{\rho}{L}+\frac{(11/12)^2L}{12\rho}\right).
\]
The right side is convex in $L$ and less than $0.271$ at
$L=1.41,1.56$. Hence $R\le0.271\sqrt x<0.48$ and \eqref{eq:7-2}
applies. Expanding $g$ in \eqref{real:g} gives
\[
 g=0.515(x+b)+1.515\rho^2x-2.03\rho\sqrt{x(x+b)}.
\]
Thus $g$ is convex, and its endpoint values give $g<0.38$.

We next show that
\[
 R\mathrm e^{1-R}
 \exp\!\left\{n(\alpha-1-\log\alpha)+\alpha^2g_+\right\}
\]
increases with $w$. The logarithmic derivative of the first factor
is $(1/R-1)\partial R/\partial w>0.6$.
For the exponential, the expansion
\begin{equation}\label{real:series}
 n(\alpha-1-\log\alpha)=\sum_{j=1}^\infty\frac{w^j}{j+1}
 \le\frac1{2(n-1)}
\end{equation}
shows that the derivative of its exponent is at least
$1/2-2(1-w)g_+\ge1/2-2\cdot0.38$. The sum is positive.

Take $c=0.271$ and $\alpha_0=11/12$. By \eqref{eq:7-2} and
\eqref{real:g}, setting $w=1/12$ and increasing $R$ to $c\sqrt x$
gives
\begin{equation}\label{real:J}
\begin{aligned}
 \frac{n|p(y\xi)|}{\sqrt{12}\,|p'(a)|}
 &\le J(x),\\
 J(x)&=\frac{c\sqrt x}{\sqrt{12}}
 \exp\!\left\{1-c\sqrt x+12(\alpha_0-1-\log\alpha_0)+\alpha_0^2g_+\right\}.
\end{aligned}
\end{equation}
We show that $J(x)<0.245$ by considering the two choices $0$ and
$g$ in the maximum defining $g_+$. With $0$ in place of $g_+$,
the expression increases with $x$ and is less than $0.244$ at $3.1$.
With $g$ in place of $g_+$, denote the resulting function by $J_g$.
Then
\[
 4x^2(\log J_g)''
 =-2+c\sqrt x+\alpha_0^2
       \frac{2.03\rho b^2\sqrt x}{(x+b)^{3/2}}<0,
\]
because $\sqrt x/(x+b)^{3/2}$ is largest at $x=b/2$.
At $x=2.1$, direct substitution gives
$J_g(2.1)<0.24460$ and $0<(\log J_g)'(2.1)<0.001$.
The tangent to $\log J_g$ at $2.1$ therefore gives
$J_g(x)\le0.24460\,\mathrm e^{0.001}<0.245$ on $[1,3.1]$.

\step{2}{Contradiction for $1\le x\le3.1$}
By \eqref{real:variable}, $\tau D\le\rho\sqrt x$ and $\rho^2x<1.1$.
We may therefore combine
\eqref{eq:7-3}, \eqref{real:integral} and \eqref{real:J} to obtain
\begin{equation}\label{real:small}
 K<0.245\sqrt{12x/n}+1.024\rho x\,\mathrm e^{-0.46x}.
\end{equation}
Here $1/2-0.18\rho^2>0.46$. On the other hand, \eqref{eq:5-2}
with $c=4/15$ and $r=2/9$ gives
\[
 K>\frac{11}{15}+\frac{4x}{15n}
   -\left(\frac{11}{15}-\frac{2x}{9}\right)\mathrm e^{-x}.
\]
For $s=\sqrt{12/n}$, the function $0.245s\sqrt x-xs^2/45$
increases on $0\le s\le1$. Thus the difference between the upper
and lower bounds for $K$ is largest at $s=1$. Using
$\sqrt x\le(x+2.25)/3$ and multiplying by $\mathrm e^{0.46x}$,
we see that \eqref{real:small} would require $F(x)<0$, where
\begin{equation}\label{real:F}
 F(x)=\left(\frac{11}{15}+\frac x{45}-0.245\frac{x+2.25}{3}\right)
 \mathrm e^{0.46x}
 -\left(\frac{11}{15}-\frac{2x}9\right)\mathrm e^{-0.54x}-1.024\rho x.
\end{equation}
In fact $F(x)>0$ on $[1,3.1]$. For either exponential term in
\eqref{real:F}, including its sign, use
\[
 \frac{\mathrm d^4}{\mathrm dx^4}
 \bigl((A+Bx)\mathrm e^{tx}\bigr)
 =t^3\bigl(t(A+Bx)+4B\bigr)\mathrm e^{tx}.
\]
On $[1,3.1]$ the affine factor $t(A+Bx)+4B$ is negative for
$t=0.46$ and positive for $t=-0.54$. Hence $F^{(4)}<0$, and
$F'''(x)\ge F'''(3.1)>0.0286$. In particular $F'$ is convex.
Since $F'(2.2)>0.003$ and $-0.002<F''(2.2)<0$, its tangent at
$2.2$ gives $F'(x)>0.003-0.002\cdot0.9>0$ throughout the interval.
Now $F(x)\ge F(1)>0.007$, a contradiction.

\step{3}{A fixed length for the remaining ranges}
Take $\tau=0.345$ and suppose $D^2\le x+b$ in one of the two ranges
\begin{equation}\label{real:ranges}
 \begin{array}{c|c|c|c}
 n&n_0&b&x\\ \hline
 12\le n\le18&12&2.5&3.1\le x\le5\\
 n\ge19&19&4.4&x\ge2.8
 \end{array}
\end{equation}
For $n\ge19$ and $x\ge3.1$, the second assertion of \eqref{eq:7-1}
implies the first. Thus \eqref{real:ranges} covers all cases left
after Step~2.

Applying \eqref{eq:5-2} with $(c,r)=(4/15,2/9)$ in the first row
and $(c,r)=(0.22,0.15)$ in the second gives
\begin{equation}\label{eq:7-4}
 K>
 \begin{cases}
 0.73+4x/(15n),&12\le n\le18,\quad 3.1\le x\le5,\\
 0.758,&n\ge19,\quad x\ge2.8.
 \end{cases}
\end{equation}
Indeed, the exponential correction in \eqref{eq:5-2} is at most
$(11/15-2\cdot3.1/9)\mathrm e^{-3.1}<0.003$ in the first row
and $0.36\mathrm e^{-2.8}<0.022$ in the second.

For $12\le n\le18$ use $x\le5$ and the monotonicity of
$\alpha/\sqrt n$. For $n\ge19$ use $x/n<1/4$. We obtain
\[
 h\le\alpha(1-\tau)\sqrt{\frac{x+b}{n}}
 \le(1-\tau)\max\left\{\frac{11}{12}\sqrt{\frac{7.5}{12}},
                     \sqrt{\frac14+\frac{4.4}{19}}\right\}<0.48.
\]
Also $R<0.61$ by \eqref{real:parameters}, since $\alpha^2/n$
decreases with $n\ge12$ and $x/n<1/4$ in the second row.
Now $\lambda=0.345/0.655>1/2+0.48^2/12$, so \eqref{eq:6-2}
gives $\log\cosh h\le\lambda ht$. By \eqref{eq:7-2},
\eqref{eq:7-3} and \eqref{real:series},
\begin{equation}\label{real:fixed}
\begin{aligned}
 K&\le U_n(x)+1.024\sqrt x\,\mathrm e^{-x/2}
                  \int_0^{\tau\sqrt{x+b}}\mathrm e^{z^2/2}\dd z,\\
 U_n(x)&=\sqrt{\frac xn}\,R\exp\left(1-R+\frac1{2(n-1)}\right).
\end{aligned}
\end{equation}

Consider first $n\ge19$ and $x\ge19/4$. Here
$R\le\lambda/2+1/(8\lambda)$ and $\sqrt{x/n}<1/2$,
so $U_n(x)<0.425$. To bound the integral term in \eqref{real:fixed},
substitute $z=\tau\sqrt{x+b}\,v$. For fixed $v\in[0,1]$,
the logarithmic derivative in $x$ of the integrand, including
the prefactor, is
\[
 \frac12\left(\frac1x+\frac1{x+b}-1+\tau^2v^2\right)<0.
\]
It suffices to evaluate the integral term at $x=19/4$, where
$\tau^2(x+b)<1.1$. By \eqref{real:integral} the term is less
than $0.27$. Hence $K<0.425+0.27<0.758$, contrary to \eqref{eq:7-4}.

\step{4}{The two bounded intervals}
It remains to consider $[3.1,5]$ in the first row of
\eqref{real:ranges} and $[2.8,19/4]$ in the second.
On both intervals $\tau^2(x+b)<1.1$. By \eqref{real:integral}
and $0.18\tau^2<0.022$, the integral term in \eqref{real:fixed}
is bounded by
\[
 1.024\tau\sqrt{x(x+b)}\,\mathrm e^{0.022b-0.478x}.
\]
We may replace $n$ by $n_0$ in $U_n(x)$, even after subtracting
$4x/(15n)$ in the first row. Indeed, as a function of $w=1/n$,
$R$ increases and lies in $(1/4,1)$. Differentiating $U_n(x)$
with respect to $w$ and keeping only the derivative of $\sqrt{xw}$
gives
\[
 \frac{\partial U_n(x)}{\partial w}
 \ge\frac{\sqrt x}{2\sqrt w}R\mathrm e^{1-R}
 \ge\frac{\sqrt x\,\mathrm e^{3/4}}{8\sqrt w}>\frac{4x}{15}.
\]
The last inequality uses $x\le5$ and $w\le1/12$.

Take $j=1/45$ in the first row and $j=0$ in the second.
Then \eqref{eq:7-4} and \eqref{real:fixed} require
\begin{equation}\label{eq:7-5}
 U_{n_0}(x)-jx+1.024\tau\sqrt{x(x+b)}\,\mathrm e^{0.022b-0.478x}
 >
 \begin{cases}
 0.73,&n_0=12,\\
 0.758,&n_0=19.
 \end{cases}
\end{equation}

We bound $U_{n_0}(x)$ and $\sqrt{x(x+b)}$ by their tangents at
$x=4$. The second derivative of $\sqrt{x(x+b)}$ is
$-b^2/(4(x(x+b))^{3/2})$. To check concavity of $U_{n_0}$,
put $r=\lambda/2$ and evaluate $R$ at $n=n_0$. Since $R-r$
is proportional to $x$,
\[
 \frac{x^2U_{n_0}''(x)}{U_{n_0}(x)}
 =-\frac14+\frac{(R-r)(1-R)}R-\frac{(R-r)^2(2-R)}R
 \le-\frac14+(1-\sqrt r)^2\le0.
\]
Here $(R-r)(1-R)/R=1+r-R-r/R\le(1-\sqrt r)^2$
and $r>1/4$.

After the tangent substitutions, the left side of \eqref{eq:7-5}
is bounded above by
\begin{equation}\label{real:tangent}
\begin{aligned}
 V(x)&=U_{n_0}(4)+U_{n_0}'(4)(x-4)-jx\\
 &\quad+1.024\tau
 \left(\sqrt{4(4+b)}+\frac{8+b}{2\sqrt{4(4+b)}}(x-4)\right)
 \mathrm e^{0.022b-0.478x}.
\end{aligned}
\end{equation}
The second derivative of $(A+Bx)\mathrm e^{-0.478x}$ for $B>0$
has the sign of $0.478(A+Bx)-2B$. Thus $V''$ can change sign
only from negative to positive. If $V'$ is negative at the left
endpoint, $V$ attains its maximum at one of the endpoints.

For each interval $[x_-,x_+]$, substitution in \eqref{real:tangent}
gives the following strict upper bounds. The derivative of
$U_{n_0}$ at $4$ can be evaluated from
$xU_{n_0}'/U_{n_0}=1/2+(R-\lambda/2)(1-R)/R$.
\[
 \begin{array}{c|c|ccc}
 n_0 &[x_-,x_+]&V'(x_-)&V(x_-)&V(x_+)\\ \hline
 12 &[3.1,5]&-0.009&0.713&0.705\\
 19 &[2.8,19/4]&-0.009&0.747&0.680
 \end{array}
\]
It follows that $V(x)<0.73$ on $[3.1,5]$ for $n_0=12$
and $V(x)<0.758$ on $[2.8,19/4]$ for $n_0=19$.
Both conclusions contradict \eqref{eq:7-5}
and prove \eqref{eq:7-1}.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{ov:mean}]
The first line of \eqref{eq:5-7} gives $|\mu|<0.8$ for $n\ge5$.
For $a\le5/2$, Proposition~\ref{p:strong} gives the sharper
bounds on $|\mu|$ for $12\le n\le18$ and $n\ge19$.
With $x=n|\mu|^2$, the two inequalities in \eqref{eq:7-1}
give the required lower bounds for $n(a^2-2a\Re\mu)$.
\end{proof}

\section{Proof of Proposition~\ref{ov:oblique}}\label{sec:short}

Assume \eqref{ov:normalization} and \eqref{ov:contrary}.
We prove \eqref{ov:projection} for $0<a\le a_*$, with $a_*$
as in \eqref{ov:threshold}. For $5\le n\le11$ we first treat
the part of the interval adjoining $a_*$. Near the origin we use
the geometric median condition to obtain a lower bound for $a$.
For $12\le n\le18$ we also use the real part bound
\eqref{eq:7-1} to restrict the range of $X$.

\subsection{Intervals adjoining the median region}\label{subsec:8-1}
We choose $\omega$ as in \eqref{ob:direction}, so that
$\omega\mu=X+i\sqrt L$ and $a/\omega=A+ik\sqrt L$.
For each range of $a$ we shall choose $k$ and then divide the
range of $X$ into intervals on which Lemma~\ref{lem:corners} applies.

\begin{prop}\label{p:bridge}
Under \eqref{ov:contrary}, the inequality \eqref{ov:projection}
holds on the intervals in the second column of \eqref{short:bridge}.
The last two columns give an upper bound $u_0$ for $|\mu|$ and
the parameter $k$ in \eqref{ob:direction}.
\begin{equation}\label{short:bridge}
 \begin{array}{c|c|cc}
 n &[a_-,a_+]&u_0&k\\ \hline
 5,6 &[5/4,13/8]&0.80&0.75\\
 7 &[1,1.55]&0.74&0.75\\
 8 &[1,1.39]&0.74&0.75\\
 9,10,11 &[1,1.35]&0.69&1.10
 \end{array}
\end{equation}
\end{prop}
\begin{proof}
\step{1}{The rectangle and the endpoint bound}
By \eqref{eq:5-7}, $0\le X\le|\mu|<u_0$. On an interval
$l\le X\le r$ take $\tau=0.6$ in \eqref{ob:minorant} and set
\begin{equation}\label{short:L}
 L_+=\min\left\{\frac{u_0^2}{(1+ku_0^2)^2},\,u_0^2-l^2\right\}.
\end{equation}
Indeed, $x/(1+kx)^2$ increases for $0\le kx\le1$ and
$ku_0^2<1$ in every row of \eqref{short:bridge}. Thus
\eqref{eq:4-1} gives the first bound for $L$, and
$X^2+L=|\mu|^2$ gives the second.

For $n=5,6$ use the three-node Gauss--Legendre rule on $[0,1]$,
\begin{equation}\label{short:three}
 \tau_1=\frac{1-\sqrt{3/5}}2,\qquad \tau_2=\frac12,\qquad
 \tau_3=\frac{1+\sqrt{3/5}}2,\qquad
 w_1=w_3=\frac5{18},\quad w_2=\frac49.
\end{equation}
The central moments of orders $0,2,4$ are $1,1/12,1/80$,
respectively, and the odd central moments vanish. The rule is
therefore exact through degree five, so $\epsilon=0$.
For $7\le n\le11$ use the four-node rule \eqref{ob:four}
with error bound \eqref{eq:4-10}.

For each choice of $s$ put
\begin{equation}\label{short:y}
 y_0^2=\max_{a\in\{a_-,a_+\}}
 \left(a^2+s^2-2s\sqrt{a^2-k^2L_+}\right).
\end{equation}
By \eqref{ob:projection}, $y^2=|a-\omega s|^2$ increases with
$L$ and is convex in $a$. Hence $y\le y_0$ whenever
$a_-\ge k\sqrt{L_+}$.

To apply \eqref{eq:4-5} we use the shorter cutoff in
Lemma~\ref{lem:clip}. Write $a-\omega s=y\xi$ with $|\xi|=1$
and choose
\begin{equation}\label{short:D}
 D(y)=s+1/h-y/4,\qquad \ell=D(y)-\pi_\xi a.
\end{equation}
Since $\pi_\xi a=y+s\pi_\xi\omega\le y+s$, we have
$\ell\ge1/h-5y/4$. We shall verify $y_0<1$, $hy_0<3/4$
and $D(y_0)>1$, so $\ell>0$. It suffices to check
\begin{equation}\label{short:cut}
 \frac n{n-1}h\tanh(hy_0)N(D(y_0))\le1.
\end{equation}
Indeed, for $D>1$,
\[
 \frac{DN'(D)}{N(D)}
 =1+\frac2{D^2-1}-\frac1{\log D}\le1,
\]
because $2\log D\le D^2-1$. Thus for $0<y\le y_0$,
\[
 y\frac{\mathrm d}{\mathrm dy}\log\bigl(\tanh(hy)N(D(y))\bigr)
 \ge\frac{2hy}{\sinh(2hy)}-\frac{y}{4D(y)}
 >\frac12-\frac14>0.
\]
At $y=0$ the product vanishes. This proves that \eqref{short:cut}
implies the coefficient condition in \eqref{ob:cutoff} throughout
the interval.

\step{2}{The four corner comparisons}
Each triple in \eqref{short:mesh} lists $1000(r,s,h)$.
Start at $l=0$ and use the right endpoint $r$ of each interval
as the left endpoint of the next. After dividing by $1000$,
add $0.02$ to $h$ for $n=6$. For $n=8$ subtract $0.05$ from $s$
and add $0.05$ to $h$. Multiply the resulting $s$ by the entry
in the first column to obtain $t_*$.
\begin{equation}\label{short:mesh}
\begin{array}{c|ccc}
 t_*/s & 5,6 & 7,8 & 9,10,11\\\hline
 0.40& 550,807,685&480,724,720&360,574,754\\
 0.35& 615,907,716&560,815,749&445,665,781\\
 0.30& 655,951,734&605,858,768&490,714,797\\
 0.28& 700,986,754&648,893,788&530,751,809\\
 0.25& 745,1017,777&694,928,812&585,799,828\\
 0.25& 800,1053,808&740,962,840&690,875,885
\end{array}
\end{equation}
Substitution in \eqref{short:L}--\eqref{short:D} gives
$a_->k\sqrt{L_+}$, $y_0<1$, $hy_0<3/4$ and $D(y_0)>1$ in
all six intervals for each degree. The left side of
\eqref{short:cut} is less than $0.999$. Also $s\tau_i<1$ for
every node and $7(n-1)s>4nr$, as required by
Lemma~\ref{lem:corners}.

For the rest of this section, the margin at a corner $(X,L)$
means the difference
\begin{equation}\label{short:margin}
 \mathcal Q(X,L)-\mathcal B(X,L)-\epsilon
 -\frac18(n-1)(n-3)(r-l)^2M_+.
\end{equation}
For each $L\in\{0,L_+\}$ take $M$ equal to the sum in
\eqref{eq:4-13} and use that value at both $X=l$ and $X=r$.
Compute $\mathcal Q$ by \eqref{eq:4-12}. For $\mathcal B$,
exponentiate the right side of \eqref{eq:4-5} at $a_-$ and $a_+$
using the common value of $y_0$ in \eqref{short:y}, and take
the larger result.

The entries of \eqref{short:bridgebounds} are strict lower bounds
for $1000$ times the smallest of the four margins in \eqref{short:margin}.
Column $j$ corresponds to row $j$ of \eqref{short:mesh}.
\begin{equation}\label{short:bridgebounds}
\begin{array}{c|rrrrrr}
 n&1&2&3&4&5&6\\ \hline
 5&202&126&65&25&13&11\\
 6&42&27&12&5&14&24\\
 7&134&44&19&8&7&15\\
 8&145&135&111&97&85&80\\
 9&667&433&321&232&152&84\\
 10&376&236&173&118&76&73\\
 11&54&17&12&4&16&71
\end{array}
\end{equation}
For the numerical comparisons, use the rational enclosures in
Section~\ref{bounds}. For $0\le\alpha\le3$, the degree-$24$
Taylor polynomials of $\cos\alpha$ and $\sin\alpha/\alpha$ at zero
have errors at most $3^{26}/26!$ by the alternating series bound.
Both functions decrease on $[0,3]$, so the right endpoint of
an enclosure for $\alpha$ gives the lower bound and the left
endpoint gives the upper bound, after allowing for the remainder.

\step{3}{The smallest margin}
The smallest entry in \eqref{short:bridgebounds} occurs for
$n=11$ in the fourth interval of \eqref{short:mesh}. Here
\[
 [l,r]=[0.49,0.53],\qquad s=0.751,\quad h=0.809,\quad t_*=0.28s.
\]
Equations \eqref{short:L} and \eqref{short:y} give
$0.20506594<L_+<0.20506595$ and $0.7084369<y_0<0.7084370$.
With the nodes in increasing order, \eqref{eq:4-7},
\eqref{eq:4-8} and \eqref{ob:minorant} give the following
values to within $10^{-6}$.
\[
\begin{array}{c|rrrr}
 i & G_i & K_i & f_i(0)&f_i(L_+)\\\hline
 1&0.010696&1.805708&0.972375&0.668037\\
 2&0.278015&0.463882&0.564904&0.639582\\
 3&1.400113&3.888242&-0.219688&-0.623931\\
 4&3.291573&6.582654&-0.724809&-1.071185
\end{array}
\]
The value $f_4(L_+)<-1$ is allowed because \eqref{ob:minorant}
is a lower bound. At both $L=0$ and $L=L_+$, \eqref{eq:4-13}
gives $M<-0.28$, so the last term of \eqref{short:margin} vanishes.
The bounds at the four corners are
\[
 \begin{array}{c|rrrr}
 (X,L)&(l,0)&(r,0)&(l,L_+)&(r,L_+)\\ \hline
 \mathcal Q\text{ exceeds}&1.5319&1.6027&0.5862&0.8103\\
 \mathcal B\text{ is less than}&1.3668&1.5973&0.5751&0.6182
 \end{array}
\]
Since $\epsilon<0.00114$ by \eqref{eq:4-10}, even at $(r,0)$
the margin exceeds $1.6027-1.5973-0.00114>0.004$.
The positivity of every entry in \eqref{short:bridgebounds}
now gives \eqref{eq:4-14}. Lemma~\ref{lem:corners} proves
\eqref{ov:projection}.
\end{proof}

\subsection{The median condition}
\begin{lem}\label{lem:median}
Suppose the origin is a geometric median of the zeros and
\eqref{ov:normalization} and \eqref{ov:contrary} hold. Then
\begin{equation}\label{short:median}
 a>0.55\quad(4\le n\le11),\qquad a>0.77\quad(n=5,6),\qquad
 a>0.34\quad(12\le n\le18).
\end{equation}
\end{lem}
\begin{proof}
Write $r_i=|a-z_i|$ for $1\le i<n$. Lemma~\ref{lem:sep}
gives the strict lower bounds for $r_i$ in the second column
of \eqref{short:medianparams}. We prove each assertion by
assuming $a\le c$ with $c$ from the third column.
\begin{equation}\label{short:medianparams}
 \begin{array}{c|c|cc}
 n&r_i\text{ exceeds}&c&x\\ \hline
 4\le n\le11&0.56&0.55&1.1\\
 5,6&1&0.77&1.2\\
 12\le n\le18&0.34&0.34&1.1
 \end{array}
\end{equation}
For the decimal bounds on $r_i$, use $\pi>3.14$ and
$\sin t\ge t-t^3/6$ at $3.14/11$ and $3.14/18$.
We have $a>0$, since $a=0$ would imply
$|p'(a)|\le(n/(n-1))^{n-1}<\mathrm e<n$ by \eqref{ov:normalization},
contrary to \eqref{ov:derivative}. Thus $r_i>a>0$, and no zero
lies at the origin.

Set $E_i=\R z_i/|z_i|$. The derivative of
$u\mapsto |a-u|+\sum_{i=1}^{n-1}|z_i-u|$ at the real point $u=0$
vanishes, so $1+\sum_{i=1}^{n-1}E_i=0$. Hence
\begin{equation}\label{short:medianid}
 t_i:=|z_i|-aE_i,\qquad
 \sum_{i=1}^{n-1}t_i=n,\qquad r_i^2=t_i^2+a^2(1-E_i^2).
\end{equation}
Since $r_i^2>a^2$, we have $|z_i|>2aE_i$ and $t_i>0$.
In the second row, $r_i>1$ gives $t_i>\sqrt{1-c^2}$.

Let $f(t)=\tfrac12\log(t^2+c^2)$. We use its tangent at the
point $x$ in \eqref{short:medianparams}. Since $x>c$ and
$f''(t)=(c^2-t^2)/(t^2+c^2)^2$, the tangent dominates $f$
on $[c,\infty)$. On $[0,c]$ the tangent minus $f$ is concave,
so we need only check the left endpoint of the relevant range.
In the first and third rows the difference at zero is at least
$\tfrac12\log5-0.8>0$. In the second row the difference at
$\sqrt{1-c^2}$ exceeds $0.02$.

With $\tau=f'(x)=x/(x^2+c^2)$, \eqref{ov:derivative} and
\eqref{short:medianid} therefore give
\begin{equation}\label{short:medianlog}
 \log n<\sum_{i=1}^{n-1}\log r_i
 \le\sum_{i=1}^{n-1}f(t_i)
 \le n\tau+(n-1)\bigl(f(x)-\tau x\bigr).
\end{equation}
The difference between $\log n$ and the last expression in
\eqref{short:medianlog} is concave in $n$. At the two endpoint
degrees of each row of \eqref{short:medianparams}, the difference
exceeds $0.25$, $0.018$ and $0.80$, respectively. It is therefore
positive throughout each range, contradicting \eqref{short:medianlog}.
\end{proof}

\subsection{Zeros near the median}
\begin{prop}\label{p:inner}
Under \eqref{ov:contrary}, the inequality \eqref{ov:projection}
holds for $n=5,6$ and $0<a\le5/4$, and for $7\le n\le18$ and $0<a\le1$.
\end{prop}
\begin{proof}
We use the four-node rule \eqref{ob:four} in every degree, with
$\epsilon$ given by \eqref{eq:4-10}. In both steps we take
$D=s+1/h$, compute $y_0$ from \eqref{short:y}, and use the margin
\eqref{short:margin} with $M$ equal to the sum in \eqref{eq:4-13}.
By \eqref{ob:cutoff}, the endpoint estimate \eqref{eq:4-5} applies if
\begin{equation}\label{short:innercut}
 D>\max\{1,a_+\},\qquad hy_0\le1,\qquad
 \frac n{n-1}h\tanh(hy_0)N(D)\le1.
\end{equation}

\step{1}{Degrees five through eleven}
By Lemma~\ref{lem:median} and \eqref{eq:5-7}, it suffices to
consider the intervals for $a$ in \eqref{short:innermesh}, with
$|\mu|<u_0$ as in \eqref{short:bridge}. Take
$k=0.6$, $t_*=s/3$ and $\tau=1/2$. Since $ku_0^2<1$,
we may use \eqref{short:L}. Divide $[0,u_0]$ at the two points
in the third column. On the resulting intervals, in order from
left to right, take $h=0.81,0.90,0.90$ and the corresponding
values of $s$ in the last column.
\begin{equation}\label{short:innermesh}
 \begin{array}{c|c|c|c}
 n &[a_-,a_+]&\text{Division points for }X&s\\ \hline
 5,6 &[0.77,1.25]&0.62,\ 0.75&0.72,\ 0.84,\ 0.87\\
 7\le n\le11 &[0.55,1]&0.46,\ 0.615&0.50,\ 0.635,\ 0.715
 \end{array}
\end{equation}
For each interval, $a_->k\sqrt{L_+}$, $s\tau_i<1$ and
$7(n-1)s\ge4nr$. We have $D>a_+$, $hy_0<0.49$ and
$n h\tanh(hy_0)N(D)/(n-1)<0.99$, which verifies
\eqref{short:innercut}. Evaluating \eqref{short:margin} at
$X=l,r$ and $L=0,L_+$ gives the following strict lower bounds
for $1000$ times the smallest margin in each interval.
\begin{equation}\label{short:innerbounds}
\begin{array}{c|rrrrrrr}
 &5&6&7&8&9&10&11\\\hline
 1&245&76&925&760&559&307&25\\
 2&31&15&367&284&206&116&6\\
 3&13&5&64&8&91&49&6
\end{array}
\end{equation}
For example, in the third interval at $n=5$, take $X=0.8$ and
$L=L_+=0.0775$. Then $0.40485<y_0<0.40486$.
In increasing order of the nodes, the values of $f_i(L_+)$ in
\eqref{ob:minorant} differ by less than $10^{-5}$ from
$0.93344,0.84592,0.15552,-0.55692$, respectively.
Equations \eqref{eq:4-12} and \eqref{eq:4-13} give
$\mathcal Q>1.182$ and $M<0$, while \eqref{eq:4-5} gives
$\mathcal B<1.074$. No sign restriction on $A-s$ is needed,
since \eqref{eq:4-5} accounts for both signs of $P_*$.
By \eqref{short:innerbounds}, every margin exceeds $0.005$.

\step{2}{Degrees twelve through eighteen}
Take $k=1/2$ and $\tau=0.6$. Proposition~\ref{p:strong} gives
$|\mu|^2<5/n$. If $n|\mu|^2<1$, then $X\le|\mu|<1/\sqrt{12}$.
If $n|\mu|^2\ge1$, \eqref{ov:budget} and \eqref{eq:7-1} give
\[
 0\le\Re\mu<\frac{a^2-2.5/n}{2a},
 \qquad a^2>2.5/n.
\]
Using \eqref{ob:direction}, we deduce
\begin{equation}\label{short:X}
 X=\frac{a\Re\mu+|\mu|^2/2}
         {\sqrt{a^2+a\Re\mu+|\mu|^2/4}}
 <\frac{a+2.5/(na)}{\sqrt6}.
\end{equation}
Indeed, the quotient increases separately in $\Re\mu$ and
$|\mu|^2$ for nonnegative arguments. Substituting their upper
bounds gives denominator $a\sqrt{3/2}$. The right side of
\eqref{short:X} increases with $a$ when $a^2>2.5/n$.
Taking $a=0.65$ and $n=12$ gives an upper bound less than $0.40$.
Taking $a=1$ gives $r_n=(1+2.5/n)/\sqrt6$. Both bounds also hold
when $n|\mu|^2<1$.

By \eqref{short:L} with $u_0=\sqrt{5/n}$, we may take
\[
 L_+=\min\left\{\frac{5n}{(n+2.5)^2},\,\frac5n-l^2\right\}.
\]
In view of \eqref{short:median} and \eqref{short:X}, the following
four rectangles cover all possible values of $a$ and $X$.
\begin{equation}\label{short:largemesh}
 \begin{array}{c|c|ccc}
 [a_-,a_+]&[l,r]&s&h&t_*/s\\ \hline
 [0.34,0.65]&[0,0.40]&0.375&0.92&0.38\\
 {[0.65,1]} &[0,0.28]&0.40&0.84&0.38\\
 {[0.65,1]} &[0.28,0.37]&0.48&0.88&0.35\\
 {[0.65,1]} &[0.37,r_n]&0.57&0.96&0.26
 \end{array}
\end{equation}
The parameters in \eqref{short:largemesh} satisfy
$a_->k\sqrt{L_+}$, $s\tau_i<1$, $7(n-1)s>4nr$ and
\[
 D>a_+,\qquad hy_0<0.525,\qquad
 \frac n{n-1}h\tanh(hy_0)N(D)<0.93.
\]
For the parameter checks it suffices to take $n=12$, since
$L_+$ and $r_n$ decrease with $n$, $y_0$ increases with $L_+$,
and $(n-1)/n$ increases with $n$.

For the corner comparisons we evaluate every degree separately.
Row $j$ of \eqref{short:largebounds} gives strict lower bounds
for $1000$ times the smallest margin in row $j$ of
\eqref{short:largemesh}.
\begin{equation}\label{short:largebounds}
\begin{array}{c|rrrrrrr}
 &12&13&14&15&16&17&18\\\hline
 1&1935&1819&1693&1564&1372&1163&938\\
 2&2147&1927&1655&1328&953&533&65\\
 3&1379&1211&1023&814&586&348&89\\
 4&334&307&277&243&192&132&61
\end{array}
\end{equation}
For instance, take $n=18$, $X=0.37$ and $L=L_+=5/18-0.37^2$
in the last row. We obtain $\mathcal Q>0.74283$,
$\mathcal B<0.57023$, $M<0$ and $\epsilon<0.11057$, so
\eqref{short:margin} exceeds $0.06203$.
By \eqref{short:innerbounds} and \eqref{short:largebounds},
\eqref{eq:4-14} holds on every rectangle in both steps.
The result follows from Lemma~\ref{lem:corners}.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{ov:oblique}]
For $n=5,6$, Propositions~\ref{p:inner} and~\ref{p:bridge} cover
$(0,5/4]$ and $[5/4,13/8]$, respectively. For $7\le n\le11$,
they cover $(0,1]$ and $[1,a_*]$, with $a_*$ given by
\eqref{ov:threshold}. For $12\le n\le18$ we have $a_*=1$,
so Proposition~\ref{p:inner} alone proves \eqref{ov:projection}.
\end{proof}

\section{Proof of Proposition~\ref{ov:finite} for rows 1 and 2}\label{sec:mid}

We now consider the first two rows of \eqref{ov:rules}.
In both rows $\kappa=1/a$, $T=0.72a$ and $t_0$ is the first
Gauss--Legendre node on $[0,T]$. Recall from \eqref{ov:EI} that
$E=|F(T)|$ and $I=|\int_0^T F'(t)\dd t|$. We first bound $E$
using the zeros of $p$. We then estimate the quadrature terms
for $I$ using the critical points. Keeping the dependence on
$\Re\mu$ in both bounds allows us to maximize their sum.

\subsection{The endpoint as a sum of products}\label{subsec:9-1}
For the moment let $0<T<a$, $0\le t_0<1$ and $\kappa=1/a$.
Put $b=T/a$, $y=a-T$ and $\delta_i=a-z_i$ for $1\le i<n$.
Then
\[
 E=\frac{|(1-b)p'(y)-\Lambda p(y)|}{|p'(a)|}.
\]
By \eqref{ov:Lambda}, the coefficient of the full product in
\eqref{ov:products} is
\begin{equation}\label{mid:alpha}
 \alpha=1+\Lambda T-nb
 =1+T\sum_{j=1}^{n-1}\frac{q_j-1/a}{1-t_0q_j}.
\end{equation}
Since $y-z_i=\delta_i-T$ and $-z_i=\delta_i-a$,
\eqref{ov:products} becomes
\begin{equation}\label{eq:9-1}
 (1-b)p'(y)-\Lambda p(y)
 =\alpha\prod_{i=1}^{n-1}(\delta_i-T)+b\sum_{i=1}^{n-1}(\delta_i-a)
       \prod_{\substack{1\le \nu\le n-1\\ \nu\ne i}}(\delta_\nu-T).
\end{equation}
This identity remains valid when one or more factors $\delta_i-T$
vanish. The coefficients in the sum satisfy
$\sum_i|\delta_i-a|=n-a$ by \eqref{ov:normalization}.

For $D,X\ge0$ define
\begin{equation}\label{mid:Phi}
 \Phi(D,X)=
 \begin{cases}
 D\exp(X/D),&D>0,\quad 0\le X\le D,\\
 \mathrm e X,&X\ge D.
 \end{cases}
\end{equation}
The two formulas agree at $X=D>0$, and $\Phi(0,0)=0$.
For nonnegative $c_0,D_i,X_i$ we have
\begin{equation}\label{mid:product}
 c_0\prod_{i=1}^{n-1}D_i+
 \sum_{j=1}^{n-1}X_j\prod_{\substack{1\le i\le n-1\\ i\ne j}}D_i
 \le\mathrm e^{c_0-1}\prod_{i=1}^{n-1}\Phi(D_i,X_i).
\end{equation}
If $D_i=X_i=0$ for some $i$, both sides vanish. Otherwise increase
each $D_i$ on the left to $\max\{D_i,X_i\}$ and factor out the
product of the maxima. The remaining factor is
$c_0+\sum_i X_i/\max\{D_i,X_i\}$. Applying $t\le\mathrm e^{t-1}$
to that factor proves \eqref{mid:product}.

Let $0<\rho<1$ and $\gamma>\lambda\ge0$. Choose $L>1$ with
\begin{equation}\label{mid:L}
 L\ge\max\left\{a,\ T+\frac{1+\sqrt{1+4\gamma\rho y}}{2\gamma}\right\}.
\end{equation}
Suppose $S(a)$ satisfies
\begin{equation}\label{mid:single}
 \log\Phi(|z-T|,\rho|z-a|)-\gamma|z-a|-\lambda\min\{\R z,L\}
 \le S(a)\qquad(z\in\C).
\end{equation}
We claim that
\begin{equation}\label{eq:9-2}
\begin{aligned}
 E&\le\frac b{n\rho}
 \exp\left(\frac{\rho|\alpha|}b-1+(n-1)S(a)
                   +\gamma(n-a)+\lambda n\Re\mu\right)\\
 &\quad\times\left(\frac n{|p'(a)|}\right)^{1-\lambda nN(L)/(n-1)}.
\end{aligned}
\end{equation}
Indeed, take absolute values in \eqref{eq:9-1}, multiply by
$\rho/b$ and apply \eqref{mid:product} with
\[
 c_0=\rho|\alpha|/b,\qquad D_i=|\delta_i-T|,\qquad
 X_i=\rho|\delta_i-a|.
\]
To sum \eqref{mid:single} at $z=\delta_i$, use
$\min\{\R\delta_i,L\}=a-\max\{\R z_i,a-L\}$.
Taking $\xi=1$ and $\ell=L-a$ in \eqref{eq:4-2} and removing
the term at $z_n=a$ gives
\begin{equation}\label{mid:clip}
 \sum_{i=1}^{n-1}\min\{\R\delta_i,L\}
 \le n\Re\mu-\frac n{n-1}N(L)\log\frac n{|p'(a)|}.
\end{equation}
Combining \eqref{mid:clip} with $\sum_i|\delta_i-a|=n-a$ proves
\eqref{eq:9-2}. Its last factor is at most one if
$\lambda nN(L)\le n-1$, by \eqref{ov:derivative}.

We next maximize the left side of \eqref{mid:single}.
Assume $0<\rho\le0.15$ and put $k=\gamma-\lambda$.
If $ky\le1/2$, we may take
\begin{equation}\label{eq:9-3}
\begin{aligned}
 S(a)&=\rho-1-\lambda T+
       \max_{j=\pm1}\left\{\log r_j+
              j\left(\gamma y-\frac{2\rho y}{r_j}\right)\right\},\\
 r_j&=\frac{1+\sqrt{1+4j(\gamma+j\lambda)\rho y}}
                   {2(\gamma+j\lambda)}.
\end{aligned}
\end{equation}
We prove \eqref{mid:single} with this choice of $S(a)$.

\begin{proof}[Proof of \eqref{eq:9-3}]
\step{1}{The two real branches}
Write $r=|z-T|$ and $R=|z-a|$. For $r\ge\rho R$ and $z=T+jr$,
the left side of \eqref{mid:single} equals
\begin{equation}\label{mid:G}
 G_j(r)=\log r+\rho-\frac{j\rho y}r-(\gamma+j\lambda)r
          +j\gamma y-\lambda T
\end{equation}
when $j=-1$, or when $j=1$ and $a\le z\le L$.
Since
\[
 r^2G_j'(r)=r+j\rho y-(\gamma+j\lambda)r^2,
\]
$G_+$ has its maximum on $(0,\infty)$ at $r_+$.
For $G_-$ the two positive roots are distinct because
$4k\rho y\le0.3$. The smaller root gives a local minimum and
$r_-$ gives the maximum on $[1/(2k),\infty)$.
Substitution of the critical equations in \eqref{mid:G} gives
$S(a)=\max\{G_+(r_+),G_-(r_-)\}$.

\step{2}{Reduction to the real axis}
If $r\le\rho R$, use $\min\{\R z,L\}\ge a-R$ and
\eqref{mid:Phi}. The left side of \eqref{mid:single} is at most
\[
 1+\log(\rho R)-kR-\lambda a\le\log(\rho/k)-\lambda a.
\]
This is less than $G_-(1/k)$, since the difference is
$\rho-1-\log\rho-(1-\rho)ky>0$ for $\rho\le0.15$ and $ky\le1/2$.
Step~1 gives $G_-(1/k)\le G_-(r_-)$.

Now fix $r$ with $r\ge\rho R$. The possible values of $R$ satisfy
\[
 |r-y|\le R\le\min\{r+y,r/\rho\},\qquad
 \R z=T+\frac{r^2+y^2-R^2}{2y}.
\]
By \eqref{mid:Phi}, $\log\Phi=\log r+\rho R/r$.
The term $-\lambda\min\{\R z,L\}$ is the maximum of a convex
quadratic in $R$ and a constant. The whole expression in
\eqref{mid:single} is therefore convex in $R$. At $R=r/\rho$
the first part of Step~2 applies. The other endpoints,
$R=|r-y|$ and $R=r+y$, correspond to real $z$.

\step{3}{The remaining real intervals}
For $z=T-r$, the interval begins at $r=\rho y/(1-\rho)$,
where $r=\rho R$. By Step~1, the only possible interior maximum
is at $r_-$. For $T\le T+r\le a$ and $r\ge\rho R$, the derivative
of the left side of \eqref{mid:single}, multiplied by $r^2$,
equals $kr^2+r-\rho y$. This polynomial increases with $r$,
so the maximum occurs at $r=\rho R$ or $r=y$. The value at $r=y$
is $G_+(y)\le G_+(r_+)$. For $a\le T+r\le L$,
\eqref{mid:G} gives $G_+(r)\le G_+(r_+)$. Finally, for $T+r\ge L$
the derivative multiplied by $r^2$ is $-\gamma r^2+r+\rho y\le0$
by \eqref{mid:L}. This proves \eqref{mid:single} on all of $\C$.
\end{proof}

\subsection{Dependence on the real part of the mean}
Let $0<A\le a\le B$, $0<l<b<1$, $lB<1$ and $t_0=la$.
Assume $|\mu|\le u_0<1$. To compare coefficients at different
values of $a$ and $n$, keep the $n-1$ points $q_j$ fixed and put
\begin{equation}\label{mid:family}
 w(a)=\frac1{n-1}\sum_{j=1}^{n-1}\frac{q_j}{1-laq_j},
 \qquad \alpha_m(a)=1-mb+mab(1-l)w(a).
\end{equation}
Then $\alpha=\alpha_{n-1}(a)$ in \eqref{mid:alpha}. For
$1+1/b\le n_0\le n$ we claim
\begin{equation}\label{eq:9-4}
\begin{aligned}
 |\alpha_{n-1}(a)|
 &\le \frac{n-1}{n_0-1}\bigl(1+|\alpha_{n_0-1}(A)|\bigr)-1\\
 &\quad +(n-1)b(1-l)(a-A)\bigl[u_0+(1-lB)^{-2}-1\bigr].
\end{aligned}
\end{equation}
Indeed, the derivative of $aq_j/(1-laq_j)$ is
$q_j/(1-laq_j)^2$. In its power series the constant term has
mean $\mu$, while the mean of each higher power of $q_j$ has
modulus at most one. Hence
\[
 \left|\frac{\mathrm d}{\mathrm da}(aw(a))\right|
 \le u_0+\sum_{j=1}^\infty(j+1)(lB)^j=u_0+(1-lB)^{-2}-1.
\]
Integrate from $A$ to $a$ and use
\[
 \alpha_{n-1}(A)=\frac{n-1}{n_0-1}\alpha_{n_0-1}(A)
                 -\left(\frac{n-1}{n_0-1}-1\right)
\]
to obtain \eqref{eq:9-4}. This argument uses only the bounds on
$|q_j|$ and $|\mu|$ at the original polynomial.

We next bound $|\alpha_{n_0-1}(A)|$. In this calculation put
$t_0=lA$, $X=(n_0-1)b-1$ and $Y=(n_0-1)bA(1-l)$, and assume
$t_0Y<(1-t_0^2)X$. For $(\Re\mu)^2\le U\le1$ define
\begin{equation}\label{mid:disk}
\begin{aligned}
 D&=1-2t_0\Re\mu+t_0^2,\qquad r=\frac{Yt_0(1-U)}{1-t_0^2},\\
 W&=\sqrt{(XD+Y(t_0-\Re\mu)-r)^2+Y^2(U-(\Re\mu)^2)}.
\end{aligned}
\end{equation}
With $U=u_0^2$, we have
\begin{equation}\label{eq:9-5}
 |\alpha_{n_0-1}(A)|\le f(\Re\mu):=\frac{W+r}{D},
 \qquad f\ \text{decreasing and concave on }[0,u_0].
\end{equation}

To prove \eqref{eq:9-5}, first take $U=|\mu|^2$.
The disk estimate \eqref{ob:disk} at $\omega=1$ and $t=t_0$
gives
\[
 |YDw(A)-Y(\mu-t_0)-r|\le r.
\]
By \eqref{mid:family}, $D\alpha_{n_0-1}(A)$ lies in the disk
of radius $r$ centered at $-XD+Y(\mu-t_0)+r$. The modulus of the
center is $W$, so $|\alpha_{n_0-1}(A)|\le(W+r)/D$.

To study the dependence on $U$, temporarily regard $f=(W+r)/D$
as a function of $U$ and $\Re\mu$. Put $C=X(X+Y/t_0)$.
Squaring $Df-r=W$ and substituting \eqref{mid:disk} gives
\begin{equation}\label{mid:implicit}
 D(C-f^2)=Y\left(\frac{(1-t_0^2)X}{t_0}-Y\right)
              +r(2X+Y/t_0-2f).
\end{equation}
At $U=1$ we have $r=0$ and $f<\sqrt C$. Since
$2X+Y/t_0>2\sqrt C$, the right side of \eqref{mid:implicit}
would be positive at $f=\sqrt C$. Continuity therefore gives
$f<\sqrt C$ throughout $(\Re\mu)^2\le U\le1$.

For $U>(\Re\mu)^2$ we have $W>0$. Differentiating
\eqref{mid:implicit}, with primes denoting partial derivatives
with respect to $\Re\mu$, gives
\begin{equation}\label{mid:derivatives}
\begin{aligned}
 2W\frac{\partial f}{\partial U}
 &=\frac{Yt_0}{1-t_0^2}(2X+Y/t_0-2f)>0,\\
 Wf'&=t_0(f^2-C)<0,\qquad
 Wf''=(4t_0f-Df')f'<0.
\end{aligned}
\end{equation}
The first line allows us to increase $U$ from $|\mu|^2$ to $u_0^2$.
The second gives strict decrease and strict concavity in the
interior of $[0,u_0]$. Continuity at the endpoints proves
\eqref{eq:9-5}.

\subsection{Reduction to a ray and two circles}\label{subsec:9-3}
We now turn to the contribution of a single critical point to
a quadrature term for $I$. Let
\[
 1<A\le a\le B,\qquad 0<l<\tau<1,\qquad
 l+\tau\le1,\qquad lB^2<1,\qquad c=1-\tau.
\]
Write $\eta=a-\zeta$, $q=1/\eta$, $d=|\eta|\ge1$ and
$R=|\zeta|=|a-\eta|$. For $h>0$ put
\begin{equation}\label{mid:DXY}
 D=|1-\tau aq|,\qquad
 X=\frac{haR}{d|\eta-la|},\qquad Y=a\R q-1.
\end{equation}
The number $D$ is the modulus of a factor of $H(\tau a)$.
The identity $X=ha^2|q(q-1/a)|/|1-laq|$ accounts for the
denominator at the first node in \eqref{ov:cancel}.
For $s>0$ and $\beta\ge0$, with $\Phi$ as in \eqref{mid:Phi}, set
\begin{equation}\label{eq:9-6}
 g=\log\Phi(D,X)+\beta Y-s(R-1).
\end{equation}
The factors $D,X$ cannot vanish simultaneously, since $X=0$
implies $\eta=a$ and $D=c>0$. Assume
\begin{equation}\label{eq:9-7}
\begin{gathered}
 \beta B\le s,\quad As\le\min(5,4/\tau),\quad h<(\sqrt c+\sqrt{1-l})^2,\\
 s-\beta<1/B+1/(B-1),\qquad (s-\beta)(\tau B-1)<\tau.
\end{gathered}
\end{equation}
Choose $\sqrt c<r\le\min(\sqrt{3c},1+1/B)$ with
\begin{equation}\label{eq:9-8}
\max\left(\frac1{rA(1+l(rA)^2)},\frac{r\sqrt \tau}{2\sqrt{c(r^2-c)}}\right)
                 <s+\beta rA.
\end{equation}

\begin{lem}\label{lem:boundary}
Under \eqref{eq:9-7} and \eqref{eq:9-8}, any common upper bound
for $g$ on the ray
\[
 a=A,\qquad \eta=A(1+x),\quad x\ge0,
\]
and on the two circles $|\eta|=1$ at $a=A$ and $a=B$ holds for
all $A\le a\le B$ and $|\eta|\ge1$.
\end{lem}
\begin{proof}
Multiply $a$ and $\eta$ by $\max\{A/a,1/d\}$. By \eqref{mid:DXY},
$D,X,Y$ are unchanged and $R$ cannot increase. Thus $g$ cannot
decrease. It suffices to treat $a=A$ and $d=1$.
As $d\to\infty$, $D\to1$, $X\to0$, $Y\to-1$ and $R\to\infty$
uniformly in $a$, so $g\to-\infty$.

\step{1}{Nonreal interior points}
Fix $a=A$. If $\I\eta\ne0$ and $d>1$, then $R$ and $w=1/d^2$
are local coordinates, since the Jacobian of $(d^2,R^2)$
with respect to $(\R\eta,\I\eta)$ is $4a\I\eta\ne0$.
Put $t=(R^2-ca^2)w$. Eliminating $\R\eta$ by
$2a\R\eta=a^2+d^2-R^2$ gives
\begin{equation}\label{eq:9-9}
D^2=c+\tau t,\qquad Y=(\tau a^2w-t-1)/2,\qquad
 X=\frac{haRw}{\sqrt{1-l+lt-l(\tau-l)a^2w}}.
\end{equation}

For $t>0$, keep $t$ fixed. As $R$ increases, both
$w=t/(R^2-ca^2)$ and $Rw$ decrease. Thus $D$ stays fixed,
$X$ and $Y$ decrease, and the term $-s(R-1)$ decreases strictly.
Moving in the opposite direction increases $g$. If $t=0$,
keep $R$ fixed and increase $w$. Then $D$ stays fixed and both
$X$ and $Y$ increase, again excluding a local maximum.

Suppose $t<0$ and $X\ge D$. Increasing $w$ at fixed $R$ decreases
$D$ and increases $Y$. It also increases $X$, since the square
of the denominator in \eqref{eq:9-9} is
$1-l+l(R^2-(1-l)a^2)w$, with negative coefficient of $w$.
Thus $\Phi(D,X)=\mathrm e X$ increases, even if $X=D$ initially.

Finally, suppose $t<0$ and $X<D$. At fixed $t$,
$w=(-t)/(ca^2-R^2)$ is increasing and strictly convex in $R$.
By \eqref{eq:9-9}, $X$ is a product of positive increasing convex
functions of $R$, with at least one strictly convex factor.
Also $Y$ is convex and $D$ is constant. Since
$\log\Phi(D,X)=\log D+X/D$, the function $g$ is strictly convex
along the curve of constant $t$. It cannot have a local maximum
at an interior point of the curve.

\step{2}{Real points}
For $\eta=-d$ and $a=A$ we have
\[
 R=a+d,\qquad D=1+\tau a/d,\qquad
 X=\frac{ha(d+a)}{d(d+la)},\qquad Y=-a/d-1.
\]
Both $D$ and $X$ decrease with $d$, and
$\beta a/d^2-s\le\beta B-s\le0$. Hence $g$ is largest at $d=1$.

We next treat the two segments
\[
 a=A,\quad 1\le\eta\le A,\qquad\text{and}\qquad
 \eta=1,\quad A\le a\le B.
\]
On each segment put $w=a/\eta-1$. Then
\begin{equation}\label{mid:real}
 D=|c-\tau w|,\qquad X=\frac{hw(1+w)}{1-l-lw},\qquad
 g=\log\Phi(D,X)-U,\qquad U=s(R-1)-\beta w.
\end{equation}
On the first segment $R=Aw/(1+w)$ and $0\le w\le A-1$.
On the second $R=w$ and $A-1\le w\le B-1$. Thus
$U'=sA/(1+w)^2-\beta$ or $U'=s-\beta$, respectively.
In both cases $U'$ is nonnegative and nonincreasing by
\eqref{eq:9-7}. Also $X$ increases and is convex because
$1-l-lw\ge1-lB>0$.

Where $\tau w<c$ and $X<D$, differentiation gives
\[
 Dg'=-\tau+X'+\tau X/D-DU'.
\]
The right side increases with $w$, so $g'$ cannot change from
positive to negative there. We claim that $g'\ge0$ on the rest
of the two segments. Indeed, for $X\ge D$ the derivative of
$\log\Phi$ is $(\log X)'$, whereas for $0<X<D$ it is
\begin{equation}\label{mid:weighted}
 \frac{\mathrm d}{\mathrm dw}\log\Phi(D,X)
 =\left(1-\frac XD\right)(\log D)'+\frac XD(\log X)'.
\end{equation}
In the latter case we need only consider $\tau w>c$.
From \eqref{mid:real},
\[
 (\log X)'>\frac1w+\frac1{1+w},\qquad
 (\log D)'=\frac{\tau}{\tau w-c}\quad(\tau w>c).
\]
On the first segment, multiplying the lower bounds by $(1+w)^2$
gives $3+2w+1/w\ge3+2\sqrt2$ and
$\tau(1+w)^2/(\tau(1+w)-1)\ge4/\tau$, respectively.
Both bounds are at least $As$ by \eqref{eq:9-7}.
On the second segment the lower bounds decrease with $w$.
The last two inequalities in \eqref{eq:9-7} give the required
comparison with $s-\beta$ at $w=B-1$, whenever the corresponding
derivative is needed. This proves the claim. Consequently the
maximum on each segment occurs at an endpoint. If $\eta=1$ is
treated separately for all $a$, the last two inequalities in
\eqref{eq:9-7} are unnecessary.

It remains to consider $\eta=a(1+x)$ for $x\ge0$ at $a=A$.
Here
\[
 \frac XD=\frac{hx}{(c+x)(1-l+x)}
 \le\frac{h}{(\sqrt c+\sqrt{1-l})^2}<1.
\]
Putting $w=x/(1+x)$, we get
\begin{equation}\label{mid:ray}
\begin{aligned}
 g&=f(w)+s-\frac{sAw}{1-w},\\
 f(w)&=\log(c+\tau w)+\frac h{\tau-l}
       \left(\frac w{c+\tau w}-\frac w{1-l+lw}\right)-\beta w.
\end{aligned}
\end{equation}
Since $\tau c-l(1-l)=(\tau-l)(1-\tau-l)\ge0$ and
$c+\tau w\le1-l+lw$, we have
\[
 f''(w)=-\frac{\tau^2}{(c+\tau w)^2}
 -\frac{2h}{\tau-l}
 \left(\frac{\tau c}{(c+\tau w)^3}
       -\frac{l(1-l)}{(1-l+lw)^3}\right)<0.
\]
Replace $f$ in \eqref{mid:ray} by its tangent at $w_0\in[0,1)$.
The maximum of $w f'(w_0)-sAw/(1-w)$ occurs at $w=0$ if
$f'(w_0)\le sA$ and at $w=1-\sqrt{sA/f'(w_0)}$ otherwise.
This gives
\begin{equation}\label{eq:9-10}
g\le f(w_0)-w_0 f'(w_0)+s+\left(\sqrt{(f'(w_0))_+}-\sqrt{sA}\right)_+^2.
\end{equation}
In the numerical applications we take
\begin{equation}\label{mid:w0}
 w_0=\max\left\{0,\frac{\tau-0.6}3,
               \frac{1.05(f'(0)-sA)}{2sA-f''(0)}\right\}.
\end{equation}
The last entry is $1.05$ times the root obtained by linearizing
$f'(w)-sA/(1-w)^2$ at zero.

\step{3}{Variation on the unit circle}
For $d=1$ we may use $a,R$ as coordinates on the region
$A\le a\le B$, $a-1\le R\le a+1$. The formulas in
\eqref{mid:DXY} reduce to
\begin{equation}\label{mid:circle}
\begin{aligned}
 D^2&=\tau R^2-C,\qquad C=c(\tau a^2-1),\qquad
 Y=(a^2-R^2-1)/2,\\
 X&=\frac{haR}{\sqrt{J+lR^2}},\qquad J=(1-l)(1-la^2)>0.
\end{aligned}
\end{equation}
Suppose $R\ge ra$ and hold $a$ fixed. Differentiating in $R$
gives
\[
\begin{aligned}
 (\log D)'&=\frac{\tau R}{\tau R^2-C}
 \le\frac{\tau R}{c+\tau(1-c/r^2)R^2}
 \le\frac{r\sqrt{\tau}}{2\sqrt{c(r^2-c)}},\\
 (\log X)'&=\frac J{R(J+lR^2)}
 \le\frac1{R(1+lR^2)}
 \le\frac1{rA(1+l(rA)^2)}.
\end{aligned}
\]
By \eqref{eq:9-8}, both derivatives are less than
$s+\beta rA\le s+\beta R$. Using \eqref{mid:weighted} with $R$
as variable when $X<D$, and $\Phi(D,X)=\mathrm eX$ when $X\ge D$,
we obtain $\partial g/\partial R<0$. This also excludes the
upper endpoint $R=a+1$, since $r\le1+1/B$.

At an interior point with $X\ge D$, increasing $a$ at fixed $R$
increases $X$ and $Y$ and decreases $D$, so $g$ increases.
For $R<ra$ and $X<D$, keep $t=R^2-ca^2$ fixed. Then
$D^2=c+\tau t$ is constant, $Y=((R^2-t)/c-R^2-1)/2$ is convex
in $R$, and
\[
 X=\frac{hR\sqrt{R^2-t}}
        {\sqrt{c(1-l)+l(1-l)t-l(\tau-l)R^2}}.
\]
The numerator without $h$ is increasing and has second derivative
$R(2R^2-3t)/(R^2-t)^{3/2}>0$, since $R^2<r^2a^2\le3ca^2$.
The reciprocal of the denominator is positive, increasing and
convex. Thus $g=\log D+X/D+\beta Y-s(R-1)$ is strictly convex
along the curve. The only remaining boundary with $A<a<B$ is
$R=a-1$, which is the segment $\eta=1$ treated in Step~2.
\end{proof}

\subsection{A quadratic lower bound on each circle}
Fix $a=A$ or $a=B$, put $x=a-1$, and let $Z>0$.
We need $g<\log Z$ for $x\le R\le a+1$.
By \eqref{eq:9-6} and \eqref{mid:circle}, this is equivalent to
\begin{equation}\label{mid:target}
 \Phi(D,X)<Z\mathrm e^{U(R)},\qquad
 U(R)=s(R-1)-\frac{\beta}{2}(a^2-R^2-1).
\end{equation}

For $0<z\le0.37$ we have
\begin{equation}\label{mid:envelope}
 \Phi(D,X)\le\max\left\{2.8X,\,
   \mathrm e^z\sqrt{(1-z)D^2+X^2/z}\right\}.
\end{equation}
For $X\ge D$, use $\mathrm e<2.8$ in \eqref{mid:Phi}.
If $0.78\le X/D\le1$, the first term still suffices since
$\mathrm e^y/y$ decreases on $(0,1]$ and $\mathrm e^{0.78}/0.78<2.8$.
For $0<y=X/D\le0.78$ we compare $\mathrm e^{2y}$ with
$\mathrm e^{2z}(1-z+y^2/z)$. Differentiation gives
\[
 \frac{\mathrm d}{\mathrm dz}\bigl(\mathrm e^{2z}(1-z+y^2/z)\bigr)
 =\mathrm e^{2z}(1-2z)(1-y^2/z^2).
\]
For $y\le1/2$ the minimum over $0<z\le1/2$ is attained at $z=y$
and equals $\mathrm e^{2y}$. The case $y=0$ follows by continuity.
For $1/2\le y\le0.78$ the minimum over $0<z\le0.37$ occurs
at $z=0.37$. On $[1/2,0.78]$ the derivative of
$(0.63+y^2/0.37)\mathrm e^{-2y}$ has the sign of
$y(1-y)-0.37\cdot0.63$, so the minimum occurs at an endpoint.
The case $y=1/2$ is already proved, and at $y=0.78$ we have
$\mathrm e^{0.82}<0.63+0.78^2/0.37$. This proves \eqref{mid:envelope}.

For the first term of \eqref{mid:envelope}, use
$J+lR^2\ge J+lx^2=(1-la)^2$ in \eqref{mid:circle}.
Since $U'(R)=s+\beta R$, the maximum of $R\mathrm e^{-U(R)}$
on $[x,a+1]$ occurs at the positive solution of
$sR+\beta R^2=1$ if it belongs to the interval, and at the
nearer endpoint otherwise. It therefore suffices to check
\begin{equation}\label{eq:9-11}
 2.8haR_*<(1-la)Z\mathrm e^{U(R_*)},\qquad
 R_*=\min\left\{a+1,\max\left\{x,\frac2{s+\sqrt{s^2+4\beta}}\right\}\right\}.
\end{equation}

For the second term choose $x<t\le a+1$ and put
$z=\min\{0.37,X(t)/D(t)\}$. Here $D(t)>0$, since
$D(x)^2=(1-\tau a)^2$ and $D(R)^2$ increases strictly with $R$.
The function $v\mapsto h^2a^2v/(J+lv)$ is concave. Its tangent
at $v=t^2$ gives
\[
 X(R)^2\le\frac{h^2a^2(JR^2+lt^4)}{(J+lt^2)^2}.
\]
It follows from \eqref{mid:target} and \eqref{mid:envelope} that
the remaining condition is implied by
\begin{equation}\label{eq:9-12}
K(R):=Z^2\exp(2U(R)-2z)-(1-z)(\tau R^2-C)
 -\frac{h^2a^2(JR^2+lt^4)}{z(J+lt^2)^2}>0.
\end{equation}
Since $U'=s+\beta R>0$ and $U''=\beta\ge0$, we have
\[
 K'''(R)=Z^2\mathrm e^{2U(R)-2z}
 \bigl(8(U'(R))^3+12\beta U'(R)\bigr)>0.
\]
Let $P$ be the quadratic polynomial interpolating $K$ at $x$
and matching both $K$ and $K'$ at $t$. Explicitly,
\[
 P(R)=K(t)+K'(t)(R-t)
      +\frac{K(x)-K(t)+(t-x)K'(t)}{(t-x)^2}(R-t)^2.
\]
For $R\ne x,t$, subtract a multiple of $(v-x)(v-t)^2$ from
$K(v)-P(v)$ to make the difference vanish at $v=R$.
Three applications of Rolle's theorem give
$K(R)-P(R)=K'''(\xi)(R-x)(R-t)^2/6$ for some $\xi$ between
the interpolation points and $R$. Hence $K(R)\ge P(R)$.
The discriminant of $P$ is
\[
 \frac4{(t-x)^2}
 \left[\left(K(t)-\tfrac12(t-x)K'(t)\right)^2-K(x)K(t)\right].
\]
Since $P(t)=K(t)$, the following conditions imply \eqref{eq:9-12}.
\begin{equation}\label{eq:9-13}
K(x),K(t)>0,\qquad K(x)K(t)>\left(K(t)-\tfrac12(t-x)K'(t)\right)^2.
\end{equation}
If $t=a+1$ and $K'(t)\le0$, it suffices to check $K(x),K(t)>0$.
Indeed, $K'$ is convex, so once $K'$ becomes nonpositive on $[x,t]$
it remains nonpositive up to $t$. Thus $K$ attains its minimum
at an endpoint.

\subsection{The four-node error}\label{subsec:9-5}
Take $T=ba$ with $b=0.72$, order the nodes in \eqref{ob:four}
increasingly, and put $l=b\tau_1$, $t_0=la$.
For $\kappa=1/a$, the substitution $t=Tx$ in \eqref{ov:cancel}
gives
\begin{equation}\label{mid:integrand}
 TF'(Tx)=b^2(\tau_1-x)\sum_{j=1}^{n-1}
       \frac{a^2q_j(q_j-1/a)}{1-t_0q_j}H_j(Tx).
\end{equation}

\begin{lem}\label{lem:err}
Assume \eqref{ov:contrary}, $7\le n\le11$, $1.35\le a\le2.4$
and $0\le\Re\mu\le0.74$. The absolute error of the four-node
rule for the integral of \eqref{mid:integrand} over $[0,1]$
is at most
\begin{equation}\label{eq:9-14}
\frac{(n-8)_+^2}{9}
 \begin{cases}
 0.021,&1.35\le a\le1.55,\\
 0.038,&1.55\le a\le1.8,\\
 0.140,&1.8\le a\le2.4.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
The polynomial in \eqref{mid:integrand} has degree at most $n-1$.
The rule is exact through degree seven, so only $9\le n\le11$
requires proof.

\step{1}{The centered moments of the error}
Write $y=x-1/2$ and let $\mathcal E$ denote the integral over
$[0,1]$ minus the quadrature sum. The monic polynomial
$L=y^4-3y^2/14+3/560$ vanishes at all four nodes. By
Lemma~\ref{lem:gauss}, $\mathcal E(y^8)=\int_0^1L^2\dd x=1/44100$.
Symmetry gives $\mathcal E(y^9)=0$. Since
$y^{10}-(y^2+3/7)L^2$ has degree at most six and $y^2\le1/4$,
\begin{equation}\label{mid:moments}
 \mathcal E(y^8)=\frac1{44100},\qquad \mathcal E(y^9)=0,\qquad
 0\le\mathcal E(y^{10})
 =\int_0^1(y^2+3/7)L^2\dd x\le\frac1{44100}.
\end{equation}

\step{2}{Bounds for the coefficients}
Put
\[
 D_j=|1-Tq_j/2|,\quad
 U_j=\frac{a^2|q_j(q_j-1/a)|}{|1-t_0q_j|},\quad
 V=\frac{1+\Re\mu}{a},\quad J=1+0.1296a-0.5904a\Re\mu.
\]
We claim that
\begin{equation}\label{mid:means}
\begin{aligned}
 \frac{1}{n-1}\sum_{j=1}^{n-1}|q_j|^2&\le V,\qquad
 \frac{1}{n-1}\sum_{j=1}^{n-1}D_j^2\le J,\\
 \frac{1}{n-1}\sum_{j=1}^{n-1}U_j^2&\le\frac{a^2}{(1-t_0)^2}\,[1+a(1-\Re\mu)].
\end{aligned}
\end{equation}
The first inequality follows by averaging
$a|q_j|^2-\R q_j=|q_j|^2\R\zeta_j\le|\zeta_j|$
and applying \eqref{ov:budget}. Expanding $D_j^2$ gives the
second, since $1-T\Re\mu+T^2V/4=J$. For the third, use
\[
 U_j^2\le\frac{a^2}{(1-t_0)^2}|aq_j-1|^2,\qquad
 a^2V-2a\Re\mu+1=1+a(1-\Re\mu).
\]

Let $c_k$ denote the coefficient of $y^k$ in the polynomial
multiplying $\tau_1-x$ in \eqref{mid:integrand}. In each
$H_j(Tx)$ choose the linear term $-Tq_i y$ from $k$ factors
and the constant term $1-Tq_i/2$ from the other $n-2-k$.
Apply Lemma~\ref{lem:perm} with one column $(U_j)_j$, $k$ columns
$(|q_j|)_j$ and $n-2-k$ columns $(D_j)_j$. Each choice of the
distinguished index and the $k$ linear factors occurs
$k!(n-2-k)!$ times in the permutation sum. By \eqref{mid:means},
\begin{equation}\label{mid:coeff}
 |c_k|\le(n-1)b^2
 \left(\frac1{n-1}\sum_{j=1}^{n-1}U_j^2\right)^{1/2}
 \binom{n-2}k(T\sqrt V)^kJ^{(n-2-k)/2}.
\end{equation}

\step{3}{Comparison with degree eleven}
Since $\tau_1-x=\tau_1-1/2-y$, \eqref{mid:moments} gives
\[
 |\mathcal E(TF'(Tx))|
 \le\frac{|c_7|+0.431|c_8|+|c_9|}{44100},
\]
where $|\tau_1-1/2|<0.431$ and a missing coefficient is zero.
We compare \eqref{mid:coeff}, after inserting the bound for the
mean of $U_j^2$ in \eqref{mid:means}, with its value at $n=11$
for fixed $a$ and $\Re\mu$. Note that
$J\ge1+2.4(0.1296-0.5904\cdot0.74)>1/4$.
For $n=10$ and $k=7,8$,
\[
 \frac{\binom8k}{\binom9k\sqrt J}
 =\frac{9-k}{9\sqrt J}\le\frac2{9\sqrt J}<\frac49.
\]
For $n=9$ only $k=7$ contributes, with ratio $1/(36J)<1/9$.
Since the prefactor $n-1$ also decreases, the bound at degree
eleven multiplied by $(n-8)^2/9$ suffices for all three degrees.

At $n=11$ the terms with $k=7,8,9$ give, after removal of
the common factor $(T\sqrt V)^7$,
\[
 36J+9(0.431)T\sqrt{JV}+T^2V\le40J+2T^2V,
\]
because $9(0.431)<4$ and $(2\sqrt J-T\sqrt V)^2\ge0$.
We conclude that
\begin{equation}\label{mid:error}
 \frac{9|\mathcal E(TF'(Tx))|}{(n-8)^2}
 \le\frac{10b^9a^{9/2}}{44100(1-t_0)}
 (1+\Re\mu)^{7/2}\sqrt{1+a(1-\Re\mu)}\,(40J+2T^2V).
\end{equation}

\step{4}{The three ranges of $a$}
Apply the arithmetic--geometric mean inequality to the ten numbers
\[
\underbrace{\frac{60a(1+\Re\mu)}7,\ldots,\frac{60a(1+\Re\mu)}7}_{7\ \text{terms}},
 \qquad 16[1+a(1-\Re\mu)],\qquad 40J+2T^2V,\quad 40J+2T^2V.
\]
Their sum is $96+(55276-724\Re\mu)a/625\le96+90a$.
Taking the square root of the product bound and using
$l=0.72\tau_1<0.05$, we bound the right side of \eqref{mid:error} by
\[
\frac{10b^9}{4\cdot44100}\left(\frac7{60}\right)^{7/2}
 \frac{a(9.6+9a)^5}{1-0.05a}.
\]
The expression increases with $a$. At $1.55,1.8,2.4$ it is
less than $0.020,0.037,0.130$, respectively, as one verifies
by squaring. This proves \eqref{eq:9-14}.
\end{proof}

\subsection{The first two rows of the finite-degree estimate}
\begin{prop}\label{p:mid}
Assume \eqref{ov:contrary}. Take $T=0.72a$, $\kappa=1/a$ and
$t_0$ equal to the first Gauss--Legendre node on $[0,T]$. Then
\[
 E+I<
 \begin{cases}
 0.998 & (n=5,6,\ a_*\le a\le3,\ \text{three nodes}),\\
 0.995 & (7\le n\le11,\ a_*\le a\le12/5,\ \text{four nodes}).
 \end{cases}
\]
\end{prop}
\begin{proof}
Throughout the proof let $b=0.72$ and $T=ba$.
For $n=5,6$ use the three-node rule \eqref{short:three}, and for
$7\le n\le11$ use the four-node rule \eqref{ob:four}.
In either case, let $\tau_1<\cdots<\tau_N$ be the nodes on $[0,1]$
and $w_i$ the corresponding weights. Set $l=b\tau_1$ and $t_0=la$.
The identity \eqref{mid:integrand} holds for both rules and
$F'(T\tau_1)=0$. Thus the triangle inequality and
Lemma~\ref{lem:err} give
\begin{equation}\label{eq:9-15}
 E+I\le E+I_{\rm G}+\frac{\epsilon(n-8)_+^2}{9},
 \qquad I_{\rm G}=T\sum_{i=2}^{N}w_i|F'(T\tau_i)|.
\end{equation}
For $n=5,6$ the integrand has degree at most five, so we take
$\epsilon=0$. For the four-node rule take the coefficient from
\eqref{eq:9-14}, using the bound for the interval under consideration
when $a$ is a shared endpoint.

In Table~\ref{mid:rows}, the parameters specify the ranges
$A\le a\le B$, $n_0\le n\le n_1$ and
$v_0\le\Re\mu\le|\mu|<u_0$. We take $n_1=11$ in rows I--V
and $n_1=6$ in rows VI--IX. The last column gives the strict
upper bound for the right side of \eqref{eq:9-15} that we shall
prove in each row.
\begin{table}[htbp]
\centering\small
\caption{Parameters for the endpoint and quadrature bounds.}\label{mid:rows}
\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{@{}cccccccccc@{}}\toprule
 Row & $A,B$ & $n_0$ & $v_0$ & $u_0$ & $\beta$ & $\rho$ & $\gamma$ & $\lambda,L$ & Bound \\\midrule
I & $1.35,1.45$ & 9 & 0.20 & 0.69 & 0.13 & 0.10 & 1.12 & $0.408,2$ & 0.995\\
II & $1.39,1.45$ & 8 & 0.28 & 0.71 & 0.13 & 0.115 & 1.10 & $0.399,2$ & 0.995\\
III & $1.45,1.55$ & 8 & 0 & 0.71 & 0.07 & 0.11 & 1.075 & $0.398,2.1$ & 0.992\\
IV & $1.55,1.8$ & 7 & 0 & 0.74 & 0.07 & 0.12 & 1.03 & $0.38,2.33$ & 0.994\\
V & $1.8,2.4$ & 7 & 0 & 0.74 & 0.05 & 0.11 & 0.945 & $0.355,2.87$ & 0.976\\\midrule
VI & $1.625,1.75$ & 5 & 0.35 & 0.80 & $0.18,0.07$ & 0.145 & 0.975 & $0.354,2.36$ & 0.998\\
VII & $1.75,2$ & 5 & 0 & 0.80 & $0.11,0.04$ & 0.14 & 0.925 & $0.344,2.60$ & 0.982\\
VIII & $2,2.5$ & 5 & 0 & 0.80 & $0.09,0.01$ & 0.13 & 0.84 & $0.326,3.08$ & 0.956\\
IX & $2.5,3$ & 5 & 0 & 0.80 & $0.03,0.05$ & 0.11 & 0.75 & $0.308,3.60$ & 0.997\\\bottomrule\end{tabular}
\end{adjustbox}
\end{table}
The values of $u_0$ follow from \eqref{eq:5-7}. For $v_0=0$ we
use \eqref{ov:budget}. Step~1 proves the positive lower bounds
for $\Re\mu$. Row II is needed only for $n=8$ because row I
already covers the interval $[1.39,1.45]$ for $9\le n\le11$.
The numerical comparison in row II is valid up to $n=11$
provided $\Re\mu\ge0.28$. For the error in \eqref{eq:9-15} take
$\epsilon=0.021$ in rows I--III, $0.038$ in row IV and $0.140$
in row V.

\step{1}{The lower bounds for the real part}
We prove the bounds in rows I and II on the common interval
$[1.35,1.45]$ and the bound in row VI on $[1.625,1.75]$.
For this step only, take the following values of $\gamma$ and
the other parameters in \eqref{mid:realparams}.
\begin{equation}\label{mid:realparams}
 \begin{array}{c|cc|cc|cccc}
 \text{Rows}&A_0&B_0&r_0&D&\gamma&c&b_0&\delta\\ \hline
 \mathrm{I},\mathrm{II}&1.35&1.45&0.56&1.75&1.92&2.42&1.6&0.267\\
 \mathrm{VI}&1.625&1.75&1&2&2&2.72&2.5&0.35
 \end{array}
\end{equation}
For a zero $z_i\ne a$, let $r=|\delta_i|$ and $x=\R\delta_i/r$.
Lemma~\ref{lem:sep} gives $r>r_0$. We claim that
\begin{equation}\label{mid:realpoint}
 \min\{rx,D\}+\frac{b_0x}r+
 \gamma\left(\sqrt{r^2+a^2-2arx}-1\right)-c\log r>-\delta.
\end{equation}
For fixed $r,a$ the left side is concave in $x$, so we need
only check $x=-1$ and $x=1$.

At $x=-1$, the derivative with respect to $r$, multiplied by $r^2$,
is $(\gamma-1)r^2-cr+b_0$. The quadratic is positive in both
rows of \eqref{mid:realparams}, since its discriminant is negative.
The minimum over $r\ge r_0$ and $A_0\le a\le B_0$ therefore
occurs at $r=r_0$ and $a=A_0$.

At $x=1$, the square root is $|r-a|$. Since $a<D$ and $\gamma>1$,
the left side of \eqref{mid:realpoint} decreases for $r<a$.
It increases on $a<r<D$ and on $r>D$, respectively, by
\[
 1+\gamma>c/A_0+b_0/A_0^2,\qquad
 \gamma>c/D+b_0/D^2.
\]
At $r=a$ the expression is $a+b_0/a-\gamma-c\log a$, which
decreases with $a$ because $a\le B_0<c$. Thus the two values
to check are
\[
 (\gamma-1)r_0-b_0/r_0+\gamma(A_0-1)-c\log r_0,
 \qquad B_0+b_0/B_0-\gamma-c\log B_0.
\]
Their minimum exceeds $-0.267$ in the first row and $-0.35$
in the second, proving \eqref{mid:realpoint}.

Sum \eqref{mid:realpoint} over $i<n$. The square root is $|z_i|$,
so the sum of the terms multiplied by $\gamma$ is $\gamma(1-a)$.
By \eqref{eq:H} and \eqref{ov:derivative},
\[
 \sum_{i=1}^{n-1}\R\frac1{\delta_i}=\frac{n-1}{2}\Re\mu,\qquad
 \sum_{i=1}^{n-1}\log|\delta_i|=\log|p'(a)|.
\]
Applying \eqref{mid:clip} with $L=D$ leaves a term
$\bigl(nN(D)/(n-1)-c\bigr)\log(|p'(a)|/n)$ in the upper bound
for the sum. The term is negative because $nN(D)/(n-1)<c$
in both ranges. Dropping it and using $a\ge A_0$ gives
\begin{equation}\label{mid:realmean}
 \left(\frac n{n-1}+\frac{b_0}2\right)\Re\mu
 >-\delta+\frac{\gamma(A_0-1)+c\log n}{n-1}.
\end{equation}
After division by the coefficient of $\Re\mu$, the lower bounds
at $n=11,8,6$ exceed $0.20025,0.28200,0.35702$, respectively.
To obtain $\Re\mu>v_0$ for smaller degrees in rows I and VI,
subtract the left side of \eqref{mid:realmean} evaluated at $v_0$
from its right side. The only part depending on $n$ is
\[
 \frac{\gamma(A_0-1)-v_0+c\log n}{n-1},
\]
which decreases for $n\ge5$ since
$c(1-1/n)<\gamma(A_0-1)-v_0+c\log n$.

\step{2}{The remaining quadrature nodes}
For each $i\ge2$ apply Lemma~\ref{lem:boundary} with
$\tau=b\tau_i$. For the four-node rule set
$(\beta_2,\beta_3,\beta_4)=(\beta,\beta,0)$, using $\beta$
from Table~\ref{mid:rows}. For the three-node rule the two entries
in the $\beta$ column are $\beta_2,\beta_3$ in that order.
Table~\ref{mid:nodes} lists $10^4(h_i,s_i,Z_i)$.
\begin{table}[htbp]
\centering\small
\caption{Values of $10^4(h_i,s_i,Z_i)$ for the nonzero quadrature terms.}
\label{mid:nodes}
\begin{tabular}{@{}cccc@{}}\toprule
 Row & $i=2$ & $i=3$ & $i=4$ \\\midrule
I & $815,2278,9578$ & $835,5282,8882$ & $800,9396,9039$ \\
II & $915,2433,9728$ & $913,5422,8982$ & $880,9505,9084$ \\
III & $940,2947,10242$ & $987,5728,9261$ & $877,9462,8981$ \\
IV & $940,2947,10242$ & $965,5709,9208$ & $940,9510,8926$ \\
V & $730,2920,10213$ & $830,5540,9016$ & $870,9190,8489$ \\\midrule
VI & $1100,4276,9816$ & $1175,9276,9306$ & --- \\
VII & $950,4217,9759$ & $1125,9124,9120$ & --- \\
VIII & $760,4150,9693$ & $990,8720,8692$ & --- \\
IX & $595,3819,9675$ & $525,7469,7648$ & --- \\\bottomrule\end{tabular}
\end{table}

At node $i$ use $h=h_i$, $s=s_i$, $\beta=\beta_i$ in
\eqref{mid:DXY} and \eqref{eq:9-6}. Put $c=1-\tau$ and take
$r=\min\{\sqrt{3c},1+1/B\}$ in \eqref{eq:9-8}. Direct substitution
of Tables~\ref{mid:rows} and~\ref{mid:nodes} verifies
\eqref{eq:9-7}, \eqref{eq:9-8} and $0\le w_0<1$ in \eqref{mid:w0}.

For the comparison on the circles $a=A,B$, use $x=a-1$ and
$t=(A+a)/2+\Delta_i$, where
\begin{equation}\label{mid:delta}
\begin{aligned}
 (\Delta_2,\Delta_3,\Delta_4)
 &=(1.58-3(s_2+2\beta_2),-0.03,0.32-0.4A) &&(N=4),\\
 (\Delta_2,\Delta_3)
 &=(0.11-2\beta_2,-0.02-A/4) &&(N=3).
\end{aligned}
\end{equation}
In every case $x<t\le a+1$. We compare $g$ with $\log Z_i$
by checking the following five quantities, with $Z=Z_i$
in \eqref{eq:9-11} and \eqref{eq:9-12}.
\begin{equation}\label{mid:tests}
\begin{gathered}
 Z_i-\exp\left(f(w_0)-w_0 f'(w_0)+s+
                  \left(\sqrt{(f'(w_0))_+}-\sqrt{sA}\right)_+^2\right),\\
 (1-la)Z_i\mathrm e^{U(R_*)}-2.8haR_*,
 \qquad K(x),\qquad K(t),\qquad
 \frac{(K(t)-(t-x)K'(t)/2)^2}{K(x)K(t)}.
\end{gathered}
\end{equation}
Here $w_0$ is given by \eqref{mid:w0}, $R_*$ by \eqref{eq:9-11}
and $U$ by \eqref{mid:target}. For the ray, \eqref{mid:ray}
gives
\[
 f'(w)=\frac{\tau}{c+\tau w}
 +\frac h{\tau-l}\left(\frac{c}{(c+\tau w)^2}
                  -\frac{1-l}{(1-l+lw)^2}\right)-\beta.
\]
For the circle, differentiate \eqref{eq:9-12} with $z$ and $t$
held fixed to obtain
\[
 K'(t)=2(s+\beta t)Z_i^2\mathrm e^{2U(t)-2z}
       -2t\left((1-z)\tau+\frac{h^2a^2J}{z(J+lt^2)^2}\right).
\]
Using Section~\ref{bounds} to evaluate \eqref{mid:tests} gives
the bounds in \eqref{mid:testbounds}. In each row the first
four entries are strict lower bounds and the last is a strict
upper bound. The bounds cover every node listed in
Table~\ref{mid:nodes} and both circles where applicable.
\begin{equation}\label{mid:testbounds}
\begin{array}{c|rrrr|r}
 &\text{ray}&\text{circle difference}&K(x)&K(t)&\text{ratio}\\\hline
 \mathrm I&0.00035&0.54&0.035&0.00067&0.71\\
 \mathrm{II}&0.00021&0.50&0.036&0.00056&0.86\\
 \mathrm{III}&0.00034&0.47&0.070&0.00074&0.93\\
 \mathrm{IV}&0.00051&0.35&0.083&0.00132&0.64\\
 \mathrm V&0.00037&0.15&0.151&0.00123&0.52\\
 \mathrm{VI}&0.00011&0.19&0.098&0.00029&0.08\\
 \mathrm{VII}&0.00018&0.10&0.106&0.00016&0.55\\
 \mathrm{VIII}&0.00010&0.016&0.014&0.00770&0.55\\
 \mathrm{IX}&0.00237&0.004&0.018&0.00116&0.82
\end{array}
\end{equation}
For example, at the second node in row VII, with $a=B=2$,
\eqref{mid:delta} gives $t=1.765$. Here $x=1$, $z=0.37$,
$K(x)>0.135$, $0.000164<K(t)<0.000166$ and $|K'(t)|<0.00025$.
The last quotient in \eqref{mid:tests} is therefore less than
\[
 \frac{(0.000166+0.765\cdot0.00025/2)^2}{0.135\cdot0.000164}<0.004.
\]
By \eqref{mid:testbounds}, the ray bound \eqref{eq:9-10}
is less than $\log Z_i$, and \eqref{eq:9-11} and \eqref{eq:9-13}
hold on both circles. Lemma~\ref{lem:boundary} gives $g<\log Z_i$
on the full domain.

For fixed $i$, evaluate $D,X,Y$ in \eqref{mid:DXY} at
$\eta=a-\zeta_j$ and denote the results by $D_j,X_j,Y_j$.
By \eqref{mid:integrand} and \eqref{mid:product} with $c_0=0$,
\[
 T|F'(T\tau_i)|
 \le\frac{b^2(\tau_i-\tau_1)}{h_i}
 \sum_{j=1}^{n-1}X_j\prod_{\nu\ne j}D_\nu
 \le\frac{b^2(\tau_i-\tau_1)}{\mathrm e h_i}
       \prod_{j=1}^{n-1}\Phi(D_j,X_j).
\]
The bound $g<\log Z_i$ in \eqref{eq:9-6} implies
\[
 \sum_{j=1}^{n-1}\log\Phi(D_j,X_j)
 \le(n-1)\log Z_i+(n-1)\beta_i(1-A\Re\mu).
\]
Indeed, $\sum_j(|\zeta_j|-1)\le0$ by \eqref{ov:budget},
$\sum_jY_j=(n-1)(a\Re\mu-1)$ and $a\Re\mu\ge A\Re\mu$.
Multiplication by $w_i$ and summation over $i$ now give
\begin{equation}\label{eq:9-16}
I_{\rm G}\le\sum_{i=2}^{N}\frac{b^2w_i(\tau_i-\tau_1)}{h_i}
             Z_i^{n-1}\exp\big[-1+(n-1)\beta_i(1-A\Re\mu)\big].
\end{equation}

\step{3}{The endpoint bound and the two tangents}
We return to the parameters $\rho,\gamma,\lambda,L$ in
Table~\ref{mid:rows}. Every row satisfies
\[
 0<\rho\le0.15,\qquad
 (\gamma-\lambda)(1-b)B<1/2,\qquad
 \lambda N(L)<\frac{n_0-1}{n_0}.
\]
The right side of \eqref{mid:L} increases with $a$ and is at most
$L$ at $a=B$. Thus we may use \eqref{eq:9-3} in \eqref{eq:9-2}
and omit the last factor in \eqref{eq:9-2}.

To bound $S(a)$, differentiate each branch $G_j(r_j)$ of
\eqref{eq:9-3} with respect to $a$. Since $G_j'(r_j)=0$ in
\eqref{mid:G}, the derivative of $r_j$ makes no contribution.
With $T=ba$ and $y=(1-b)a$ we obtain
\[
 \frac{\mathrm d}{\mathrm da}G_j(r_j)
 =j(1-b)(\gamma-\rho/r_j)-b\lambda
 \le0.28\gamma-0.72\lambda-\rho/4.
\]
For $j=1$ use $\sqrt{1+v}\le1+v/2$ for $v\ge0$ to get
$r_+\le1/(\gamma+\lambda)+\rho(1-b)B<1.05$.
For $j=-1$ use $r_-\ge1/(2(\gamma-\lambda))$, so that
$\rho/r_-\le2\rho(\gamma-\lambda)$.
Integrating the two derivative bounds separately and taking
the maximum gives
\begin{equation}\label{mid:Sbound}
 S(a)\le S(A)+(0.28\gamma-0.72\lambda-\rho/4)(a-A).
\end{equation}

After inserting \eqref{eq:9-4} and \eqref{mid:Sbound} into
\eqref{eq:9-2}, the exponent is bounded by an affine function
of $a$ with slope
\[
 (n-1)\left(0.28\gamma-0.72\lambda-\frac\rho4
   +\rho(1-l)\bigl[u_0+(1-lB)^{-2}-1\bigr]\right)-\gamma.
\]
If the parenthesis is nonpositive, the slope is negative.
Otherwise it is largest at $n=n_1$, where substitution of
Table~\ref{mid:rows} gives a slope less than $-0.05$.
We may therefore evaluate the affine bound at $a=A$.

To apply \eqref{eq:9-5}, use $t_0=lA$ and $X,Y$ from the
definition of \eqref{mid:disk}. Since $l<0.082$, $A\le2.5$ and
$(n_0-1)b\ge2.88$, we have
\[
 t_0^2+\frac{t_0Y}{X}
 \le0.205^2+0.082\cdot2.5^2\frac{2.88}{1.88}<1.
\]
Take the tangents to the function $f$ in \eqref{eq:9-5} at
$t_1=u_0-0.27$ and $t_2=u_0-0.055$. Their pointwise minimum
\begin{equation}\label{mid:tangents}
 U(\Re\mu)=\min_{j=1,2}
 \bigl\{f(t_j)+(\Re\mu-t_j)f'(t_j)\bigr\}
\end{equation}
is an upper bound for $f(\Re\mu)$ by concavity.
Combining \eqref{eq:9-2}, \eqref{eq:9-4} and \eqref{mid:tangents}
at $a=A$ gives
\begin{equation}\label{eq:9-17}
\begin{aligned}
 E&\le\frac{b}{n\rho}\exp\left\{-1+
 \frac{\rho}b\left[\frac{n-1}{n_0-1}(1+U(\Re\mu))-1\right]\right.\\
 &\qquad\left.{}+(n-1)S(A)+\gamma(n-A)+\lambda n\Re\mu\right\}.
\end{aligned}
\end{equation}

\step{4}{Six comparisons in each row}
The two tangents in \eqref{mid:tangents} meet at
\begin{equation}\label{mid:intersection}
 v_*=\frac{f(t_2)-t_2f'(t_2)-f(t_1)+t_1f'(t_1)}
             {f'(t_1)-f'(t_2)}.
\end{equation}
Strict concavity in \eqref{mid:derivatives} gives
$f'(t_1)>f'(t_2)$. At $t_1$ the first tangent is strictly lower
than the second, and at $t_2$ the order is reversed.
Consequently $v_0<t_1<v_*<t_2<u_0$ in every row of
Table~\ref{mid:rows}.

Substitute the right sides of \eqref{eq:9-16} and \eqref{eq:9-17}
for $I_{\rm G}$ and $E$ in \eqref{eq:9-15}. For fixed $n$, the
resulting bound is convex in $\Re\mu$ on each of $[v_0,v_*]$ and
$[v_*,u_0]$, because $U$ is affine on each interval.
For fixed $\Re\mu$ it is also convex in $n$. Indeed, the logarithm
of the bound in \eqref{eq:9-17} is affine in $n$ apart from
$-\log n$, each summand in \eqref{eq:9-16} is the exponential of
an affine function of $n$, and $(n-8)_+^2$ is convex.
It therefore suffices to check
\[
 n\in\{n_0,n_1\},\qquad \Re\mu\in\{v_0,v_*,u_0\}.
\]

In \eqref{mid:values} the second column gives $v_*$ to within
$10^{-5}$. The six remaining columns give strict upper bounds
for the full sum in \eqref{eq:9-15}, including the error.
For the columns at $v_*$ use \eqref{mid:intersection} before
rounding, with the slopes evaluated by \eqref{mid:derivatives}.
\begin{equation}\label{mid:values}
\begin{array}{c|c|ccc|ccc}
 & &\multicolumn{3}{c|}{n=n_0}&\multicolumn{3}{c}{n=n_1}\\
 &v_*&v_0&v_*&u_0&v_0&v_*&u_0\\\hline
 \mathrm I&0.56623&0.9944&0.9756&0.9746&0.9654&0.9084&0.9089\\
 \mathrm{II}&0.58349&0.9827&0.9947&0.9828&0.9338&0.9233&0.9107\\
 \mathrm{III}&0.58184&0.9531&0.9767&0.9858&0.9915&0.9147&0.9198\\
 \mathrm{IV}&0.60512&0.9462&0.9698&0.9830&0.9933&0.9073&0.9242\\
 \mathrm V&0.59906&0.8954&0.8887&0.9013&0.9756&0.8734&0.8881\\
 \mathrm{VI}&0.65437&0.9964&0.9887&0.9964&0.9942&0.9731&0.9832\\
 \mathrm{VII}&0.65246&0.9733&0.9585&0.9793&0.9782&0.9274&0.9524\\
 \mathrm{VIII}&0.64984&0.9556&0.9312&0.9515&0.9351&0.8756&0.8996\\
 \mathrm{IX}&0.64751&0.9961&0.9716&0.9909&0.9078&0.8760&0.9018
\end{array}
\end{equation}

For example, consider row I at $n=9$ and $\Re\mu=0.20$.
Equation \eqref{eq:9-3} gives $-1.352970<S(A)<-1.352969$.
The intercepts of the tangents in \eqref{mid:tangents} are
within $10^{-6}$ of $8.257916$ and $14.002008$, and their slopes
are within $10^{-6}$ of $-8.035505$ and $-18.180001$.
Since $0.20<v_*$, the first tangent gives
\[
 U(0.20)<8.257917-0.20\cdot8.035504<6.650817.
\]
The exponent in \eqref{eq:9-17} is therefore less than
\[
 -1+\frac{0.10}{0.72}\,6.650817-8\cdot1.352969
      +1.12\cdot7.65+0.408\cdot9\cdot0.20<-1.59762 .
\]
Hence $E<0.8\exp(-1.59762)<0.16191$. The three summands in
\eqref{eq:9-16} are less than $0.300871$, $0.370132$ and
$0.159105$, respectively, so $I_{\rm G}<0.83011$.
By \eqref{eq:9-14} and \eqref{eq:9-15},
\[
 E+I\le E+I_{\rm G}+\frac{0.021}{9}
 <0.16191+0.83011+\frac{0.021}{9}<0.9944.
\]

For $n=5,6$, rows VI--IX cover $[13/8,3]$.
For $n=7$ we use rows IV--V, for $n=8$ rows II--V, and for
$9\le n\le11$ rows I and III--V. By \eqref{ov:threshold},
the corresponding intervals cover $[a_*,12/5]$ in each degree.
Taking the largest entries in \eqref{mid:values} gives
$E+I<0.9964<0.998$ for $n=5,6$ and
$E+I<0.9947<0.995$ for $7\le n\le11$.
This proves the first two rows of \eqref{ov:rules}.
\end{proof}

\section{Proof of Proposition~\ref{ov:far} and rows 5--7 of Proposition~\ref{ov:finite}}\label{sec:far}

\subsection{A winding number argument}

\begin{proof}[Proof of Proposition~\ref{ov:far}]
Assume \eqref{ov:normalization} and \eqref{ov:contrary}. If
\eqref{ov:arange} fails, then
\[
5\le n\le6,\quad a\ge n/2\qquad\text{or}\qquad
 n\ge7,\quad a\ge(n+2)/3.
\]
Among the zeros $z_1,\ldots,z_{n-1}$ we single out one farthest
from the median. We use the sum of the remaining moduli to
compute a winding number and derive a contradiction.

\step{1}{Choose the zero to be treated separately}
Write $\delta_i=a-z_i$ for $1\le i\le n-1$. By \eqref{eq:H},
logarithmic differentiation at $t\notin\{0,\delta_1,\ldots,\delta_{n-1}\}$
gives
\begin{equation}\label{far:critical}
 p'(a-t)=0\quad\Longleftrightarrow\quad
 \frac1t=\sum_{i=1}^{n-1}\frac1{\delta_i-t}.
\end{equation}
By \eqref{ov:contrary}, the equation on the right has no solution
in $|t|\le1$.

Let $D_s$ be the closed disk with diameter $[0,s]$, where $s>0$.
For $v\ne0$ we have
\begin{equation}\label{far:disk}
 v\in D_s\quad\Longleftrightarrow\quad |v|^2\le s\R v
 \quad\Longleftrightarrow\quad \R\frac1v\ge\frac1s.
\end{equation}
We shall use the fact that every continuous map $P:D_s\to D_s$
has a fixed point. Indeed, if $t-P(t)$ never vanished on $D_s$,
its winding number about zero along the positively oriented boundary
would be zero. On the boundary we can deform $P(t)$ linearly to
$s/2$. As soon as the deformation starts, the image lies in the
open disk, so the difference never vanishes. The final curve
$t-s/2$ has winding number one, a contradiction.

For $|v|>1$ put $\rho=|v-a|$. We claim that
\begin{equation}\label{far:maximum}
 \max_{t\in D_1}\R\frac{v-a}{v-t}
 =\frac12+\frac{(a+\rho)(1-a+\rho)}{2(|v|^2-\R v)}.
\end{equation}
In fact, substituting $t=v-1/w$ into $|t-1/2|\le1/2$ shows
that the image under $w=1/(v-t)$ is the disk with center
$(\bar v-1/2)/(|v|^2-\R v)$ and radius $1/(2(|v|^2-\R v))$.
Multiplication by $v-a$ gives \eqref{far:maximum}.
If $\rho\le a-1$, the numerator of the fraction in
\eqref{far:maximum} is nonpositive. Since
$2a\R v=|v|^2+a^2-\rho^2$, the denominator is largest at
$v=a+\rho$. Hence
\begin{equation}\label{far:small}
 \max_{t\in D_1}\R\frac{v-a}{v-t}
 \le\frac{\rho}{a-1+\rho}\le\rho,
\end{equation}
where the last inequality uses $a\ge5/2$.

Suppose for the moment that $|\delta_i|>1$ for every $i$.
If the maximum in \eqref{far:maximum} were at most
$|\delta_i-a|$ for every $v=\delta_i$, then
\[
 P(t)=\frac{a}{\displaystyle n-
                    \sum_{i=1}^{n-1}\frac{\delta_i-a}{\delta_i-t}}
\]
would map $D_1$ continuously into itself. Indeed,
\eqref{ov:normalization} gives
$\R(1/P(t))\ge(n-\sum_i|z_i|)/a=1$, so \eqref{far:disk} applies.
A fixed point would satisfy $t\ne0,a$ and
\[
 \frac at=1+(a-t)\sum_{i=1}^{n-1}\frac1{\delta_i-t},
\]
contrary to \eqref{far:critical} and \eqref{ov:contrary}.
Thus, if all $|\delta_i|>1$, at least one index satisfies
\begin{equation}\label{far:excess}
 \max_{t\in D_1}\R\frac{\delta_i-a}{\delta_i-t}>|\delta_i-a|.
\end{equation}

Choose $i_*$ so that $|z_{i_*}|=\max_{i<n}|z_i|$ and put
$z=\delta_{i_*}$ and $b=|z-a|=|z_{i_*}|$. If $b<a-1$,
then $|\delta_i|\ge a-b>1$ for every $i$, and
\eqref{far:small} rules out \eqref{far:excess}. Hence $b\ge a-1$.

\step{2}{Bound the sum of the remaining moduli}
Write the remaining $k=n-2$ numbers $\delta_i$ as $w_j=a+e_j$.
Set
\[
 B=\sum_{j=1}^k|e_j|=n-a-b,\qquad A=a+\frac Bk,\qquad
 \Delta=a-b.
\]
The assumed lower bound on $a$ gives $a\ge(k+4)/3$. Since
$2a+B\le n+1$ and $k\ge3$, we have
\begin{equation}\label{far:preliminary}
 B\le n+1-2a\le\frac{k+1}{3}\le a-1,\qquad
 A\le\frac{n+1}{2}\le k.
\end{equation}
For $k=3,4$ we also have $B\le1$ because $a\ge n/2$.

Take $s=A/k$. If $k>3$, then $s<1$ by \eqref{far:preliminary}.
If $k=3$, then $B\le1<a-1$. In either case $|e_j|+s<a$.
For $t\in D_s$ the inequality
\[
 \left|w_j-t-\frac{a+|e_j|}{2}\right|
 \le |e_j|+\frac s2+\frac{a-|e_j|-s}{2}
 =\frac{a+|e_j|}{2}
\]
places $w_j-t$ in $D_{a+|e_j|}$, and $\R(w_j-t)>0$.
By \eqref{far:disk} and convexity of the reciprocal,
\begin{equation}\label{far:reciprocal}
 \R\sum_{j=1}^k\frac1{w_j-t}
 \ge\sum_{j=1}^k\frac1{a+|e_j|}\ge\frac kA=\frac1s
 \qquad(t\in D_s).
\end{equation}
If $\R z>s$, then $\R(1/(z-t))>0$ throughout $D_s$.
By \eqref{far:reciprocal} the reciprocal of
$1/(z-t)+\sum_j1/(w_j-t)$ would be a continuous self-map of
$D_s$. Its fixed point would solve \eqref{far:critical} in
$|t|\le1$. We conclude that
\[
 2a-n+B=\Delta\le\R z\le A/k.
\]
Solving first for $A=a+B/k$ and then for $B$ gives
\begin{equation}\label{far:AB}
A\le M(B):=\frac{k}{2k-1}\big(n-(1-2/k)B\big),\qquad
 B\le\frac{n-(2-1/k)a}{1-1/k^2}
 \le\frac{k(k^2-k+4)}{3(k^2-1)}.
\end{equation}
Here we used $a\ge(k+4)/3$ to eliminate $a$ from the bound
for $B$. For $k\ge5$, $k^2-k+4\le k^2-1$, so \eqref{far:AB}
gives $B\le k/3$. For $k=3,4$ we
already have $B\le1$. In particular,
\begin{equation}\label{far:separation}
 B\le k/3,\qquad \R w_j\ge a-B\ge4/3.
\end{equation}

\step{3}{Bound the distance $|z|=|a-z_{i_*}|$}
Put $x=2a-1\ge4$. Suppose $|z|>1$. By \eqref{far:separation},
all $|\delta_i|>1$, and \eqref{far:small} applies to every $w_j$.
Thus $z$ must satisfy \eqref{far:excess}. Substituting
$b=a-\Delta$ and
$\R z=\Delta+(|z|^2-\Delta^2)/(x+1)$ into \eqref{far:maximum}
and using $x-2\Delta=2b-1>0$, we obtain
\begin{equation}\label{far:radius}
 x(|z|^2-1)<(1-\Delta^2)\left(1+\frac{x+1}{x-2\Delta}\right).
\end{equation}
For $J=1+1/(3x)$ we have $J^2\le x/3$ since $x\ge4$. Hence
\[
 J(1-2\Delta/x)-(1-\Delta^2)
 =(\Delta-J/x)^2+\frac1{3x}-\frac{J^2}{x^2}\ge0.
\]
In \eqref{far:radius} use $1-\Delta^2\le1$ for the first term
and $1-\Delta^2\le J(1-2\Delta/x)$ for the second. This gives
\[
 |z|^2<(1+1/x)^2+\frac{1+1/x}{3x^2}.
\]
Taking the tangent to the square root at $(1+1/x)^2$ and using
$x\ge(2k+5)/3$, we find
\begin{equation}\label{far:Y}
 |z|\le1+\frac1x+\frac1{6x^2}
 \le1+\frac1{x-1/6}\le 1+\frac6{4k+9}=:Y.
\end{equation}
The bound \eqref{far:Y} also holds when $|z|\le1$.

\step{4}{Control the reciprocal of the average}
For $|t|\le1$ let
\[
 G(t)=\left(\frac1k\sum_{j=1}^k\frac1{w_j-t}\right)^{-1}.
\]
By \eqref{far:separation}, every summand has positive real part.
Thus $G$ is analytic and nonzero on the closed unit disk, and
\eqref{far:reciprocal} at $t=0$ gives $|G(0)|\le A$.
To estimate the variation of $G$, write the matrix of
$\operatorname{diag}(w_1,\ldots,w_k)$ in an orthonormal basis
whose first vector is $(1,\ldots,1)/\sqrt{k}$ as
\[
 \begin{pmatrix}a+\varepsilon&f^*\\g&C\end{pmatrix},
 \qquad \varepsilon=\frac1k\sum_{j=1}^k e_j.
\]
The projection of each coordinate vector onto the orthogonal
complement of the first basis vector has squared norm $1-1/k$.
Consequently each coordinate projection, compressed to that
complement, has norm $1-1/k$. Summing with coefficients $e_j$
and using \eqref{far:separation} yields
\[
 \|C-aI\|\le(1-1/k)B,\qquad
 a-\|C-aI\|\ge\frac{k+4}3-\frac{k-1}3=\frac53.
\]
For every unit vector $\xi$ we therefore have
$\|(C-tI)\xi\|\ge5/3-|t|$. In particular,
\begin{equation}\label{far:resolvent}
 \|C^{-1}\|\le3/5,\qquad \|(C-tI)^{-1}\|\le3/2
 \qquad(|t|\le1).
\end{equation}
Computing the squared norms of the first row and column gives
\begin{equation}\label{far:variance}
 \|f\|^2=\|g\|^2
 =\frac1k\sum_{j=1}^k|e_j|^2-|\varepsilon|^2
 =\frac1{k^2}\sum_{i<j}|e_i-e_j|^2
 \le\frac{(k-1)B^2}{k^2}.
\end{equation}
Indeed, $\sum_{i<j}(|e_i|+|e_j|)^2=(k-2)\sum_j|e_j|^2+B^2$.

In the chosen basis, the first diagonal entry of
$(\operatorname{diag}(w_1,\ldots,w_k)-tI)^{-1}$ is
$k^{-1}\sum_j(w_j-t)^{-1}=1/G(t)$. Computing the same entry
by block inversion and then using the resolvent identity gives
\begin{equation}\label{far:G}
\begin{aligned}
 G(t)&=a+\varepsilon-t-h(t),\qquad h(t)=f^*(C-tI)^{-1}g,\\
 h(t)-h(0)&=t h_1(t),\qquad h_1(t)=f^*(C-tI)^{-1}C^{-1}g.
\end{aligned}
\end{equation}
For $|t|,|v|\le1$,
\[
 (C-tI)^{-1}-(C-vI)^{-1}
 =(t-v)(C-tI)^{-1}(C-vI)^{-1}.
\]
It follows from \eqref{far:resolvent} and \eqref{far:variance}
that $h$ and $h_1$ have Lipschitz constants at most $L$ and
$3L/5$, respectively, where $L=9(k-1)B^2/(4k^2)$.

\step{5}{Compute the winding number}
Differentiate $(-1)^np(a-t)=t(t-z)\prod_{j=1}^k(t-w_j)$.
Using \eqref{far:G} and $1/t=\bar t$ on $|t|=1$, we obtain
\begin{equation}\label{far:curve}
\begin{aligned}
 \frac{(-1)^nG(t)p'(a-t)}{t\prod_{j=1}^k(t-w_j)}
 &=k(t-z)-(2-z/t)G(t)\\
 &=nt-(k+1)z-2(a+\varepsilon)\\
 &\quad+zG(0)\bar t+2h(t)-zh_1(t).
\end{aligned}
\end{equation}
By \eqref{ov:contrary} and \eqref{far:separation}, all factors
on the left except $t$ are nonzero throughout the closed unit
disk. As $t$ traverses the unit circle counterclockwise, the
left side of \eqref{far:curve} therefore has winding number $-1$
about zero.

Extend the right side of \eqref{far:curve} to the closed disk
as $nt+P(t)$, where
\[
 P(t)=-(k+1)z-2(a+\varepsilon)+zG(0)\bar t+2h(t)-zh_1(t).
\]
Since complex conjugation preserves distances, \eqref{far:Y},
$|G(0)|\le A$ and the Lipschitz bounds for $h,h_1$ give the
inequality
\begin{equation}\label{far:lip}
 \operatorname{Lip}(P)\le YA+(2+3Y/5)L\le YM(B)+(2+3Y/5)L<n.
\end{equation}
The bound $A\le M(B)$ comes from \eqref{far:AB}. To prove
the strict inequality, observe that $YM(B)+(2+3Y/5)L$ is convex
in $B$, so it suffices by \eqref{far:separation} to check $0$
and $k/3$. At $B=0$ the inequality reduces to $Yk<2k-1$,
which follows from $k\ge3$. At $B=k/3$, multiplying
$n-YM(B)-(2+3Y/5)L$ by $60(2k-1)(4k+9)$ gives
\[
 8j^3+290j^2+1323j+90>0,\qquad j=k-3\ge0.
\]

If $nt+P(t)$ has no zero in the disk, its boundary curve has
winding number zero. Otherwise let $t_*$ be a zero. Since
\eqref{far:curve} is nonzero on the boundary, $|t_*|<1$.
For $|t|=1$, \eqref{far:lip} gives
\[
 nt+P(t)=n(t-t_*)+P(t)-P(t_*),\qquad
 |P(t)-P(t_*)|<n|t-t_*|.
\]
The straight-line deformation to $n(t-t_*)$ avoids zero, so the
winding number is one. Both possibilities contradict the winding
number $-1$ obtained from the left side of \eqref{far:curve}.
This proves \eqref{ov:arange}.
\end{proof}

\subsection{Integration up to the median}\label{subsec:10-2}
\begin{proof}[Proof of rows 5--7 of Proposition~\ref{ov:finite}]
Assume \eqref{ov:contrary}. We prove the bounds in rows 5--7
of \eqref{ov:rules} on the slightly larger rectangles
$n_0\le n\le n_1$, $A\le a\le B$ specified below. In each
column $B=(n_1+2)/3$, and $k$ is the number of quadrature nodes.
\begin{equation}\label{far:ranges}
\begin{array}{c|ccc}
 [n_0,n_1]&[7,8]&[9,11]&[12,18]\\ \hline
 (A,B,k)&(12/5,10/3,4)&(12/5,13/3,5)&(5/2,20/3,9)
\end{array}
\end{equation}

\step{1}{Reduce the integral to a bound at each node}
Take $T=a$ and $\kappa=1/a$. Let $\tau_1<\cdots<\tau_k$ and
$w_1,\ldots,w_k$ be the Gauss--Legendre nodes and weights on
$[0,1]$ given by \eqref{ob:weights}. We use \eqref{ob:four} for
$k=4$ and the root intervals in \eqref{ob:roots} for $k=9$.
For $k=5$ the midpoint has weight $64/225$. The other four
nodes and weights are
\begin{equation}\label{far:five}
 \tau=\frac12\left(1\pm\sqrt{\frac{35\pm2\sqrt{70}}{63}}\right),
 \qquad w=\frac{322\mp13\sqrt{70}}{1800}.
\end{equation}
The two signs in $\tau$ are independent, and the sign in $w$
is opposite to the inner sign in $\tau$.

Put $l=\tau_1$ and $t_0=la$. Substitution of $t=ax$ into
\eqref{ov:cancel} gives
\begin{equation}\label{far:integrand}
 aF'(ax)=(l-x)\sum_{j=1}^{n-1}
       \frac{a^2q_j(q_j-1/a)}{1-laq_j}H_j(ax).
\end{equation}
The first node contributes zero. At each remaining node take
$\tau=\tau_i$ and $h=h_i$ in \eqref{mid:DXY}. We shall choose
$h_i,s_i,Z_i>0$ so that for every critical point $\zeta_j$,
\begin{equation}\label{far:node}
 \Phi(D_j,X_j)\le Z_i\exp\bigl(s_i(|\zeta_j|-1)\bigr).
\end{equation}
Here $D_j=|1-\tau_i aq_j|$ and $X_j/h_i$ is the modulus of
the coefficient of $H_j$ in the sum in \eqref{far:integrand}.
By \eqref{ov:H} and \eqref{mid:product} with $c_0=0$,
\[
 |aF'(a\tau_i)|\le\frac{\tau_i-l}{h_i\mathrm e}
                 \prod_{j=1}^{n-1}\Phi(D_j,X_j)
 \le\frac{(\tau_i-l)Z_i^{n-1}}{h_i\mathrm e},
\]
where the last inequality uses \eqref{far:node} and
$\sum_j|\zeta_j|\le n-1$ from \eqref{ov:budget}.
Let $\epsilon_k$ denote the absolute quadrature error for the
integral of \eqref{far:integrand} over $[0,1]$. Since the
coefficient of $p'(0)$ in \eqref{ov:F} vanishes at $T=a$,
\eqref{ov:EI} gives
\begin{equation}\label{eq:10-1}
 E+I\le \frac{|\Lambda p(0)|}{|p'(a)|}
       +\sum_{i=2}^{k}\frac{w_i(\tau_i-l)Z_i^{n-1}}{h_i\mathrm e}
       +\epsilon_k.
\end{equation}

\step{2}{Bound the endpoint term}
For $0\le R\le a-1$, concavity of $\log(a-R)$ gives
$\log(a-R)\ge(1-R/(a-1))\log a$. For $R\ge a-1$ the right
side is nonpositive. Taking $R=|\zeta_j|$ and using
\eqref{ov:contrary} therefore gives
\[
 \log|a-\zeta_j|\ge\left(1-\frac{|\zeta_j|}{a-1}\right)\log a.
\]
Summing over $j$ and applying \eqref{ov:derivative} and
\eqref{ov:budget} yields the first inequality in
\eqref{far:products}. The second follows by applying the
arithmetic--geometric mean inequality to the $n-1$ moduli
$|z_i|$ in \eqref{ov:normalization}.
\begin{equation}\label{far:products}
 \frac{n}{|p'(a)|}\le a^{-(n-1)(a-2)/(a-1)},\qquad
 |p(0)|\le a\left(1-\frac{a-1}{n-1}\right)^{n-1}.
\end{equation}
In every column of \eqref{far:ranges} we have $lB^2<1$, hence
$t_0\le Bl<1$. Since $|q_j|<1$, \eqref{ov:Lambda} gives
$|\Lambda|\le1/a+(n-1)/(1-Bl)\le n/(1-Bl)$.
The exponent $1-(n-1)(a-2)/(a-1)$ is negative and decreases
in both $n$ and $a$. Also, $(1-x/m)^m$ increases with $m>x>0$,
as follows by differentiating its logarithm. Thus
\eqref{far:products} gives
\begin{equation}\label{far:end}
 \frac{|\Lambda p(0)|}{|p'(a)|}
 \le\frac{A^{1-(n_0-1)(A-2)/(A-1)}}{1-Bl}
       \left(1-\frac{A-1}{n_1-1}\right)^{n_1-1}
 <\begin{cases}
 0.147,&k=4,\\
 0.091,&k=5,\\
 0.021,&k=9.
 \end{cases}
\end{equation}

\step{3}{Estimate the quadrature error in degree eleven}
The polynomial in \eqref{far:integrand} has degree at most $n-1$.
By Lemma~\ref{lem:nodes} the rule is exact through degree $2k-1$,
so $\epsilon_k=0$ unless $n=11$ and $k=5$. In that case only
the coefficient of $x^{10}$ contributes to the error.
By \eqref{ov:H}, \eqref{eq:qproduct} and \eqref{far:integrand},
its modulus is
\[
 a^{11}\frac{n}{|p'(a)|}
 \left|\sum_{j=1}^{10}\frac{q_j-1/a}{1-t_0q_j}\right|.
\]
For $|q|=r\le1$ the squared modulus of the fraction is
\[
 \frac{r^2-2\R q/a+1/a^2}{1-2t_0\R q+t_0^2r^2}.
\]
Its derivative with respect to $\R q$ has the sign of
$(1-t_0/a)(t_0r^2-1/a)$, which is negative since $la^2<1$.
The maximum occurs at $q=-r$, and $(r+1/a)/(1+t_0r)$
increases with $r$. Each summand thus has modulus at most
$(1+1/a)/(1+t_0)$.

The error on $x^{10}$ is $1/698544$ by Lemma~\ref{lem:gauss}.
By \eqref{far:products}, $a^{11}n/|p'(a)|\le a^{1+10/(a-1)}$.
The power $a^{1+10/(a-1)}$ decreases on $[12/5,13/3]$, since
$\log a\ge2(a-1)/(a+1)$ gives
\[
 \frac{\mathrm d}{\mathrm da}
 \left[\left(1+\frac{10}{a-1}\right)\log a\right]
 \le\frac{a-9}{a(a+1)}<0.
\]
We conclude that for $n=11$,
\begin{equation}\label{far:error}
 \epsilon_5\le\frac{10}{698544} A^{1+10/(A-1)}
                        \frac{1+1/A}{1+Al}<0.023.
\end{equation}

\step{4}{Locate the maxima for the single-factor bound}
Table~\ref{far:nodes} gives the parameters in \eqref{far:node}.
Fix an entry and take $\tau=\tau_i$, $h=h_i$, $s=s_i$ and
$\beta=0$ in \eqref{eq:9-6}. Our goal is $g<\log Z_i$.

\begin{table}[htbp]
\centering\small
\caption{Values of $10^4(h_i,s_i,Z_i)$ for the nonzero quadrature terms.}
\label{far:nodes}
\begin{tabular}{@{}cccc@{}}\toprule
 $i$ & $k=4$ & $k=5$ & $k=9$ \\\midrule
$2$ & $530,3560,9580$ & $355,2590,9980$ & $160,1350,10510$ \\
$3$ & $670,8350,7650$ & $430,5140,8370$ & $225,2120,9980$ \\
$4$ & $510,17800,7160$ & $450,10620,6890$ & $395,3450,9370$ \\
$5$ & --- & $430,17400,7300$ & $540,5180,8400$ \\
$6$ & --- & --- & $460,7510,7190$ \\
$7$ & --- & --- & $360,11800,6580$ \\
$8$ & --- & --- & $450,17300,6250$ \\
$9$ & --- & --- & $320,16200,7080$ \\\bottomrule\end{tabular}
\end{table}

With $c=1-\tau$, direct substitution from Table~\ref{far:nodes}
gives $As<\min(5,4/\tau)$ and $h<(\sqrt c+\sqrt{1-l})^2$.
Symmetry of the nodes gives $l+\tau\le1$.
The scaling argument and Steps~1 and~2 in the proof of
Lemma~\ref{lem:boundary} reduce the problem to the ray
$\eta=A(1+x)$, $x\ge0$, at $a=A$ and the circles $|\eta|=1$
for $A\le a\le B$. We shall check $\eta=1$ for every $a$,
so the last two conditions in \eqref{eq:9-7} are unnecessary.
On the ray we use \eqref{eq:9-10} with \eqref{mid:w0}.

On $|\eta|=1$ we have $a-1\le R\le a+1$. We now show that
it suffices to check $R=a\pm1$ for every $a$ and, when
$\tau\le0.8$, the full circles at $a=A,B$.
As in Step~3 of the proof of Lemma~\ref{lem:boundary}, an interior
maximum with $X\ge D$ is impossible because $X$ increases with
$a$ at fixed $R$. For $X<D$ and $R^2<3ca^2$, strict convexity
along the curve $R^2-ca^2=\mathrm{constant}$ excludes an interior
maximum. To treat the rest of the circle, we use
\eqref{mid:circle} to write
\begin{equation}\label{far:slopes}
 \frac{\partial\log X}{\partial R}=\frac{J}{R(J+lR^2)},\qquad
 \frac{\partial\log D}{\partial R}
 =\frac{\tau R}{\tau R^2-c(\tau a^2-1)}\quad(D>0).
\end{equation}
Where both derivatives are less than $s$, \eqref{mid:weighted}
and \eqref{mid:Phi} give $\partial g/\partial R<0$.

For $\tau<0.4$, the nodes satisfy $\tau<0.331$ for $k=4,5$
and $\tau<0.338$ for $k=9$. Hence
$R^2/a^2\le(1+1/A)^2<3c$, and the convexity argument covers
the whole interior.

For $0.4\le\tau\le0.8$, put $r=\sqrt{3c}$. When $R\ge ra$,
\eqref{far:slopes} gives
\[
 \frac{\partial\log X}{\partial R}\le\frac1{rA},\qquad
 \frac{\partial\log D}{\partial R}
 \le\frac{R}{R^2-ca^2}\le\frac{r}{A(r^2-c)}.
\]
Both bounds are less than the corresponding $s$ in
Table~\ref{far:nodes}.

For $\tau>0.8$ we have $\tau A>1$. The logarithmic derivative
of $D$ in \eqref{far:slopes} decreases as $R$ increases,
and its value at $R=a-1$ decreases with $a$. Thus
\[
 \frac{\partial\log X}{\partial R}\le\frac1{A-1}<s,\qquad
 \frac{\partial\log D}{\partial R}
 \le\frac{\tau(A-1)}{(\tau A-1)^2}<s.
\]
For such nodes the maximum at fixed $a$ occurs at $R=a-1$.

\step{5}{Check the endpoints and the two boundary circles}
For $R=a+j$ with $j=\pm1$, \eqref{mid:circle} gives
\[
 D=|1+j\tau a|,\qquad X=\frac{ha(a+j)}{1+jla}.
\]
Both functions are convex in $a$, since $X''=2h(1-l)/(1+jla)^3$.
The identity
\[
 \Phi(D,X)=\max_{0\le v\le1}\bigl((1-v)D+X\bigr)\mathrm e^v
\]
follows from \eqref{mid:Phi} by differentiating in $v$.
It shows that $\Phi(D,X)$ is also convex in $a$.
Let $V$ be the chord of $\Phi(D,X)$ on $[A,B]$, except that
for $k=9$ and $i=3,4,5$ we use separate chords on $[A,9/2]$
and $[9/2,B]$. On each interval beginning at $a_0$ we need
\begin{equation}\label{far:chord}
 Z_i-V(a)\exp\bigl(-s(a+j-1)\bigr)>0.
\end{equation}
It suffices to test the endpoints and, if $V'>0$, the point
$a_0+1/s-V(a_0)/V'$ when it lies in the interval. Indeed,
the derivative of the subtracted term has the sign of $V'-sV$.

For $\tau\le0.8$ take $a=A,B$ in turn. Use
\[
 x=a-1,\qquad t=a+\min\{1,\max\{-0.9,A-0.4-4\tau\}\}
\]
in \eqref{eq:9-11}--\eqref{eq:9-13}, with $Z=Z_i$ and
$U(R)=s(R-1)$. In four cases $t=a+1$ and the derivative of
$K$ at $t$ is negative. Differentiating \eqref{eq:9-12} with
$z,t$ fixed gives the strict upper bounds
\begin{equation}\label{far:exceptions}
\begin{array}{c|rrrr}
 (k,i,a)&(5,2,A)&(9,2,A)&(9,2,B)&(9,3,A)\\ \hline
 K'(t)&-0.160&-0.117&-0.021&-0.367
\end{array}
\end{equation}
For each entry in \eqref{far:exceptions}, convexity of $K'$
implies that $K$ takes its minimum at $x$ or $t$. For every
other entry we check the full inequality \eqref{eq:9-13}.

The ray, circle, $K(x)$, $K(t)$ and ratio columns in
\eqref{far:checks} refer, in order, to the five expressions in
\eqref{mid:tests}. The endpoint column gives the left side of
\eqref{far:chord} for both signs of $j$. The first five numerical
columns give strict lower bounds, and the last gives strict upper
bounds. The last four columns use only $\tau\le0.8$, and the
ratio excludes the four entries in \eqref{far:exceptions}.
Using \eqref{ob:four}, \eqref{far:five} and \eqref{ob:roots}
for the nodes and Section~\ref{bounds} for the scalar evaluations,
we obtain
\begin{equation}\label{far:checks}
 \begin{array}{c|rrrrr|r}
 k&\text{ray}&\text{endpoints}&\text{circle}&K(x)&K(t)&\text{ratio}\\\hline
 4&0.0015&0.0010&0.012&0.115&0.0080&0.94\\
 5&0.0010&0.0015&0.005&0.026&0.0059&0.99\\
 9&0.00029&0.00037&0.011&0.228&0.0124&0.86
\end{array}
\end{equation}
The positive differences in \eqref{far:checks} and the ratios
below one prove \eqref{far:node} by \eqref{eq:9-10},
\eqref{far:chord} and \eqref{eq:9-11}--\eqref{eq:9-13}.

\step{6}{Sum the quadrature terms}
Each term in the sum over $i$ in \eqref{eq:10-1} is a positive multiple of
$\exp((n-1)\log Z_i)$, so the sum is convex in $n$ even if
$Z_i>1$. It suffices to evaluate the sum at $n_0$ and $n_1$.
Substituting the weights from \eqref{ob:weights} and the
parameters from Table~\ref{far:nodes} gives the strict upper
bounds in the middle two columns. The last column also includes
\eqref{far:end} and, for $k=5$, \eqref{far:error}.
\[
\begin{array}{c|cc|l}
 k& n=n_0 & n=n_1 & \text{upper bound for }E+I\\\hline
 4&0.818&0.707&0.147+0.818=0.965\\
 5&0.861&0.708&0.091+0.861+0.023=0.975\\
 9&0.962&0.874&0.021+0.962=0.983
\end{array}
\]
This proves rows 5--7 of \eqref{ov:rules}.
\end{proof}

\section{Proof of Proposition~\ref{ov:outer}}\label{sec:outer}

\subsection{An exponential bound for products}

For $\kappa=1/a$ the identity $q_j-1/a=\zeta_jq_j/a$
suggests keeping the factor $|\zeta_j|$ as a weight. Put
\begin{equation}\label{eq:weight}
 W(t)=\frac1{n-1}\sum_{j=1}^{n-1}
       \frac{|\zeta_j||q_j|^2}{|1-t_0q_j|}\,|H_j(t)|.
\end{equation}
By \eqref{ov:cancel},
\begin{equation}\label{outer:derivative}
 |F'(t)|\le\frac{n-1}{a}|t-t_0|W(t).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{ov:outer}]
Assume \eqref{ov:contrary}, $n\ge19$ and $5/2\le a<(n+2)/3$.
We take $T=a$, $\kappa=1/a$ and write
\begin{equation}\label{outer:parameters}
 B=\sqrt{\frac a{n-1}},\qquad d=0.165,\qquad t_0=Bd,\qquad
 b=\min\{la,3\},\qquad
 l=\begin{cases}0.4,&a\le4,\\0.36,&a>4.\end{cases}
\end{equation}
Since $B^2<(n+2)/(3(n-1))\le7/18$, we have
\begin{equation}\label{outer:ranges}
 B<0.625,\qquad B<0.472\ \text{if }a\le4,\qquad
 \frac bB=\min\{l\sqrt{a(n-1)},3/B\}>2.5.
\end{equation}
To bound $b/B$ in \eqref{outer:ranges}, use $a\ge5/2$ when $l=0.4$ and $a>4$
when $l=0.36$. In particular, $t_0<b$.
With $t=Bx$ on $[0,b]$ and $t=a\tau$ on $[b,a]$,
\eqref{outer:derivative} gives
\begin{equation}\label{eq:11-1}
\begin{aligned}
 (1-t_0)\int_0^b |F'(t)|\dd t
 &\le \int_0^{b/B}|x-d|\,(1-t_0)W(Bx)\dd x,\\
 (1-t_0)\left(E+\int_b^a|F'(t)|\dd t\right)
 &\le D_{\rm tail},
\end{aligned}
\end{equation}
where, by \eqref{ov:F} and \eqref{ov:EI},
\begin{equation}\label{outer:tail}
 D_{\rm tail}=\frac{(1-t_0)|\Lambda p(0)|}{|p'(a)|}
   +(n-1)a\int_{b/a}^{1}(\tau-t_0/a)(1-t_0)W(a\tau)\dd\tau.
\end{equation}
We first prove \eqref{ov:initial} by bounding the weighted
integral in \eqref{eq:11-1}. We then estimate the two terms
of \eqref{outer:tail} to prove \eqref{ov:tail}.

\step{1}{Account for the factor omitted from each product}
Write $R_j=|\zeta_j|$, $D_j(t)=|1-tq_j|$ and
$w_j=(1-t_0)|q_j|^2/D_j(t_0)$. By \eqref{ov:H} and \eqref{eq:weight},
\begin{equation}\label{outer:sum}
 (1-t_0)W(t)=\frac1{n-1}\sum_{j=1}^{n-1}
                 R_jw_j\prod_{i\ne j}D_i(t),\qquad
 \sum_{j=1}^{n-1}R_j\le n-1,
\end{equation}
where the inequality is \eqref{ov:budget}. In products over
$i\ne j$, the index $i$ ranges from $1$ to $n-1$.

Fix $t$ and suppose that $D_j(t)\le L(R_j)$ for all $j$, where
$L(R)=\beta\mathrm e^{sR}$, $\beta>0$ and $s\ge0$. If a constant
$M>0$ independent of $j$ satisfies
\begin{equation}\label{eq:11-2}
 M w_j\le D_j(t)+\frac{n-1}{R_j}\bigl(L(R_j)-D_j(t)\bigr)
 \qquad(R_j>0),
\end{equation}
then
\begin{equation}\label{outer:product}
 M(1-t_0)W(t)\le L(1)^{n-1}.
\end{equation}
To see this, put $g_j=D_j(t)/L(R_j)\in[0,1]$. Multiply
\eqref{eq:11-2} by $R_j\prod_{i\ne j}g_i/((n-1)L(R_j))$
and sum over $R_j>0$. Indices with $R_j=0$ contribute zero
to \eqref{outer:sum}. Including their nonnegative terms on
the right gives
\[
\begin{aligned}
 \frac{M(1-t_0)W(t)}{\prod_{i=1}^{n-1}L(R_i)}
 &\le \frac{\sum_j R_j}{n-1}\prod_{i=1}^{n-1}g_i
     +\sum_{j=1}^{n-1}(1-g_j)\prod_{i\ne j}g_i\\
 &\le\prod_{i=1}^{n-1}\bigl(g_i+(1-g_i)\bigr)=1.
\end{aligned}
\]
The expansion of $\prod_i(g_i+(1-g_i))$ contains only
nonnegative terms, including the
product of all $g_i$ and every term with one factor $1-g_j$.
Now $\prod_iL(R_i)\le L(1)^{n-1}$ by \eqref{outer:sum}.
This proves \eqref{outer:product} without dividing by any $D_j(t)$.

\step{2}{Bound each factor on the initial segment}
Write $t=a\tau$ and $\beta=1-\tau$. For $0<t\le b$ take
\[
 s=\frac1{a+1}\log\frac{1+t}{\beta},\qquad
 L(R)=\beta\mathrm e^{sR},\qquad M=L(a)=(1+t)\mathrm e^{-s}.
\]
We shall prove $D_j(t)\le L(R_j)$ in this step and
\eqref{eq:11-2} in Step~3. Then \eqref{outer:product} gives
\begin{equation}\label{eq:11-3}
 (1-t_0)W(Bx)\le \mathcal G(x):=
 \frac{(\beta\mathrm e^s)^{n-1}\mathrm e^s}{1+t},
 \qquad t=Bx,\quad 0\le x\le b/B.
\end{equation}
At $t=0$ the bound follows directly from \eqref{outer:sum}
since $w_j\le1$ and $\mathcal G(0)=1$.

For a fixed $j$, omit the index and write $R=|\zeta|$,
$D=D_j(t)$ and $w=w_j$. Expanding $|a-\zeta-t|^2$ and using
$|1-t_0q|\ge1-t_0$ gives, for $0\le\tau\le1$,
\begin{equation}\label{eq:11-4}
 D^2=\beta+\tau(R^2-a^2\beta)|q|^2,\qquad
 w\le |q|^2\le\frac1{\max\{1,|a-R|\}^2}.
\end{equation}

To compare $D$ with $L(R)$, put $y=(a+1)s$ and
$\lambda=\tau(a+1)/(1+t)^2$. When $a\le4$ we have $t\le1.6$
and $\beta\ge0.6$. When $a>4$ we have $t\le3$ and $\beta\ge0.64$.
Thus $0<y\le\log(25/4)<1.84$. We shall use
\begin{equation}\label{eq:11-5}
 \frac{5\tau}{4a\beta}\le s\le\tau,\qquad
 \frac{\lambda}{s}
 =\frac{(1-\mathrm e^{-y})(1+a\mathrm e^{-y})}{y}
 =\frac{f(y)}{\tau}\ge1,\qquad f(y)=\frac{(1-\mathrm e^{-y})^2}{y}.
\end{equation}
Indeed, $v=(a+1)\tau/\beta\le2(a+1)/3$ and
$\log(1+v)/v$ decreases with $v$. Hence
\[
 \frac{a\beta s}{\tau}
 =a\frac{\log(1+v)}v
 \ge\frac{3a}{2(a+1)}\log\frac{2a+5}3
 \ge\frac{15}{14}\log\frac{10}3>\frac54.
\]
Also, $t\le0.4a\le a-1$, so
$\mathrm ds/\mathrm dt=1/((1+t)(a-t))\le1/a$. Integration
from $0$ to $t$ gives $s\le\tau$.

The identities for $\lambda/s$ in \eqref{eq:11-5} follow from
$\mathrm e^{-y}=\beta/(1+t)$. At fixed $a$ the ratio decreases
with $y$, since both $(1-\mathrm e^{-y})/y$ and
$1+a\mathrm e^{-y}$ decrease. In particular,
\begin{equation}\label{outer:small-y}
 \frac\lambda s\ge(1-\mathrm e^{-1})(1+a\mathrm e^{-1})
 >0.63+0.23a>1\qquad(0<y\le1).
\end{equation}
The derivative of $f$ has the sign of $2y+1-\mathrm e^y$,
so the minimum of $f$ on any closed subinterval of $(0,\infty)$
occurs at an endpoint. Since $f(1),f(1.84)>0.38$, we get
$\lambda/s>1$ for $1\le y\le1.84$ and $\tau\le0.36$.
For $a\le4$ the ratio is smallest at $\tau=0.4$, where
$10/3\le\mathrm e^y\le13/3$. Both $f(\log(10/3))$ and
$f(\log(13/3))$ exceed $0.4$. This proves \eqref{eq:11-5}.

If $0\le R\le a\sqrt\beta$, the coefficient of $|q|^2$ in
\eqref{eq:11-4} is nonpositive. Substitution of
$|q|^2\ge1/(a+R)^2$ gives $D\le1-t/(a+R)$.
The function $\log(1-t/(a+R))$ is concave in $R$, with value
$\log\beta$ and slope $\tau/(a\beta)$ at zero. Its tangent
there and \eqref{eq:11-5} give
\begin{equation}\label{outer:inner}
 D\le1-\frac{t}{a+R}\le L(R)\mathrm e^{-sR/5}
 \qquad(0\le R\le a\sqrt\beta).
\end{equation}

If $a\sqrt\beta\le R\le a+1$, use $|q|^2\le1$ in \eqref{eq:11-4}.
The logarithmic derivative in $R$ of
$\sqrt{\beta+\tau(R^2-a^2\beta)}$ is
\[
 \frac{\tau R}{\beta+\tau(R^2-a^2\beta)}.
\]
Its derivative has the sign of $\beta(1-\tau a^2)-\tau R^2$,
so its minimum occurs at an endpoint. The endpoint values
$t/\sqrt\beta$ and $\lambda$ are at least $s$ by \eqref{eq:11-5}.
At $R=a+1$ the square root equals $1+t=L(a+1)$.
Integrating the logarithmic derivative from $R$ to $a+1$
therefore gives $D\le L(R)$. For $R\ge a+1$ we simply use
$D\le1+t\le L(R)$.

\step{3}{Verify the inequality for the omitted factor}
For $R\ge a$ we have $wL(a)\le L(R)$. The right side of
\eqref{eq:11-2} is at least $L(R)$ since $R\le n-1$ by
\eqref{outer:sum} and $D\le L(R)$ by Step~2.
For $0<R<a$ put $\Delta=a-R$. Dividing \eqref{eq:11-2}
by $L(R)$ and rearranging, we need to prove
\begin{equation}\label{eq:11-6}
 1-\frac D{L(R)}
 \ge\frac R{n-1-R}\bigl(w\mathrm e^{s\Delta}-1\bigr).
\end{equation}
The assumptions on $n,a$ imply
\begin{equation}\label{outer:degree}
 n-1-a>\frac{2n-5}3\ge11,\qquad
 \frac a{n-1-a}<\frac{n+2}{2n-5}\le\frac7{11}.
\end{equation}

\par\noindent\emph{The range $0<R\le a\sqrt\beta$.}
For $\Delta\le1$ we have $w\mathrm e^{s\Delta}\le\mathrm e^s$.
For $1\le\Delta\le a$, \eqref{eq:11-4} gives
$w\mathrm e^{s\Delta}\le\mathrm e^{s\Delta}/\Delta^2$.
Since $s-2/\Delta\le s-2/a<0$, the quotient decreases with
$\Delta$ and is at most its value $\mathrm e^s$ at $\Delta=1$.
By \eqref{outer:inner}, $1-\mathrm e^{-x}\ge x/(1+x)$ for
$x\ge0$, and \eqref{outer:degree},
\[
 \frac{n-1-R}{R}\left(1-\frac D{L(R)}\right)
 \ge\frac{(n-1-R)s}{5+sR}
 \ge\frac{(n-1-a)s}{5+as}>\frac54s\ge\mathrm e^s-1.
\]
The comparison $\mathrm e^s-1\le5s/4$ follows from convexity of the exponential
on $[0,0.4]$ and $\mathrm e^{0.4}<1.5$. This proves \eqref{eq:11-6}
for $R\le a\sqrt\beta$.

\par\noindent\emph{The range $a\sqrt\beta\le R<a$.}
Now $\Delta\le t/(1+\sqrt\beta)<2$. For $0\le x<2$,
$\mathrm e^x-1\le x/(1-x/2)$ by comparison of the power series.
Since $s\Delta/2\le\Delta/a$ and $R=a-\Delta$, the right side
of \eqref{eq:11-6} satisfies
\begin{equation}\label{outer:required}
 \frac R{n-1-R}\bigl(w\mathrm e^{s\Delta}-1\bigr)
 \le\frac{R s\Delta}{(n-1-R)(1-s\Delta/2)}
 \le\frac{as\Delta}{n-1-a}.
\end{equation}
Write $v=1+\Delta$, so that $L(R)=(1+t)\mathrm e^{-sv}$.

If $at\le1$, then $t\le0.4$, $\tau\le0.16$ and $\Delta<1/4$.
By \eqref{eq:11-4}, $D^2\le\beta+\tau at\le1$.
Since $s\le\tau$ by \eqref{eq:11-5},
\[
 \log L(R)=\log(1+t)-sv
 \ge t-t^2/2-\tfrac54\tau\ge0.3t.
\]
Consequently $1-D/L(R)\ge1-\mathrm e^{-0.3t}
\ge0.3t/(1+0.3t)>7t/110$.
By \eqref{outer:degree}, $as\Delta/(n-1-a)\le7\tau/44\le7t/110$,
as required by \eqref{outer:required}.

Suppose now that $at\ge1$. Then $\lambda\ge1/(a+1)$ because
$\tau(a+1)^2-(1+t)^2=\beta(at-1)$. Substituting $R=a+1-v$
into \eqref{eq:11-4} and using $|q|^2\le1$ gives
\begin{equation}\label{outer:quadratic}
 \frac{D^2}{(1+t)^2}\le
 (1-\lambda v)^2-\lambda\left(\lambda-\frac1{a+1}\right)v^2.
\end{equation}
For $0\le r\le v$ the quadratic on the right, evaluated at $r$,
equals
\[
 \frac{\beta+\tau((a+1-r)^2-a^2\beta)}{(1+t)^2}
 \ge\frac{\beta}{(1+t)^2}>0.
\]
Thus $1-\lambda r$ cannot vanish on $[0,v]$, and
$0<1-\lambda v\le1$. Taking square roots in
\eqref{outer:quadratic} and using
$\sqrt{A^2-B}\le A-B/(2A)$ for $A>0$ and $0\le B\le A^2$
gives
\[
 \frac D{1+t}\le1-\lambda v
       -\frac{\lambda}{2}\left(\lambda-\frac1{a+1}\right)v^2.
\]
Multiply by $\mathrm e^{sv}$ and use $\lambda\ge s$ from
\eqref{eq:11-5} to obtain
\begin{equation}\label{outer:deficit}
 1-\frac D{L(R)}
 \ge1-\mathrm e^{sv}(1-sv)+(\lambda-s)v
       +\frac s2\left(s-\frac1{a+1}\right)_+v^2.
\end{equation}
For $x\ge0$, integration of $r\mathrm e^r\ge r+r^2$ on $[0,x]$
gives $1-\mathrm e^x(1-x)\ge x^2/2+x^3/3$.
Since $0<\Delta<2$ and $v=1+\Delta$, we have
$v/\Delta\ge3/2$, $v^2/\Delta\ge4$ and $v^3/\Delta\ge27/4$.
Indeed, the minima of $(1+\Delta)^2/\Delta$ and
$(1+\Delta)^3/\Delta$ occur at $1$ and $1/2$, respectively. Dividing \eqref{outer:deficit} by $s\Delta$ gives
\begin{equation}\label{outer:normalized}
 \frac{1-D/L(R)}{s\Delta}\ge
 \frac32\left(\frac\lambda s-1\right)
 +\frac{2[y+(y-1)_+]}{a+1}+\frac94s^2.
\end{equation}

For $y\le1$, \eqref{outer:small-y} and $a\ge5/2$ give
\[
 \frac32\left(\frac\lambda s-1\right)>
 \frac32(0.23a-0.37)>\frac a{11}>\frac a{n-1-a}.
\]
For $1\le y\le1.84$, use $2(2y-1)/(a+1)\le3s$ and
$(3s/2-1/4)^2\ge0$ to get
\[
 \frac{2(2y-1)}{a+1}+\frac94s^2
 \ge\frac{5(2y-1)}{2(a+1)}-\frac1{16}.
\]
By \eqref{eq:11-5},
\[
 \frac\lambda s=f(y)+(a+1)\frac{\mathrm e^{-y}(1-\mathrm e^{-y})}{y}.
\]
On $[1,1.84]$ we have $f(y)>0.38$ and
$\mathrm e^{-y}(1-\mathrm e^{-y})(2-1/y)>0.19$.
For the second inequality, each factor is positive and
log-concave on the interval, so it suffices to check the endpoints.
Applying the arithmetic--geometric mean inequality to the terms
proportional to $a+1$ and $1/(a+1)$ in \eqref{outer:normalized}
now yields
\[
 \frac{1-D/L(R)}{s\Delta}>
 \frac32(0.38-1)+2\sqrt{3.75\cdot0.19}-\frac1{16}
 >0.69>\frac7{11}.
\]
Together with \eqref{outer:degree} and \eqref{outer:required},
the two ranges of $y$ give \eqref{eq:11-6}. This completes the
verification of \eqref{eq:11-2}, and \eqref{outer:product}
proves \eqref{eq:11-3}.

\step{4}{Integrate on the initial segment}
Put $V=(1-\tau)(1+t)$, with $t=Bx$ and $\tau=t/a$.
Then $V\mathcal G=(\beta\mathrm e^s)^n$ by \eqref{eq:11-3}.
Since $\mathrm ds/\mathrm dx=B/(aV)$ and
$\mathrm d(\log\beta)/\mathrm dx=-B/(a\beta)$, we get
$(\log(V\mathcal G))'=-nx/((n-1)V)$. Hence
\begin{equation}\label{eq:11-7}
-(V\mathcal G)'=\frac{n}{n-1}x\mathcal G,\qquad
 -(\log \mathcal G)'=\frac{\frac{n-2}{n-1}x+B(1-1/a)}{V}
 =\frac{x+B}{1+Bx}+\frac{B(x^2-1)}{aV},
\end{equation}
where primes denote differentiation in $x$.
The second identity in \eqref{eq:11-7} gives
$\mathcal G(x)\le\mathcal G(0)=1$. By the first identity,
\[
 \int_0^{b/B}x\mathcal G(x)\dd x
 =\frac{n-1}{n}\bigl(1-(V\mathcal G)(b/B)\bigr)\le1-\frac1n.
\]
Insert \eqref{eq:11-3} into the first line of \eqref{eq:11-1}
and write $|x-d|=x-d+2(d-x)_+$. The contribution of $2(d-x)_+$ is
at most $2\int_0^d(d-x)\dd x=d^2$. Since $t_0=Bd$, it follows that
\begin{equation}\label{eq:11-8}
 (1-t_0)\int_0^b|F'(t)|\dd t
 \le 1-t_0-\frac1n
       -d\left(\int_0^{b/B}\mathcal G(x)\dd x-B-d\right).
\end{equation}

We need a lower bound for the unweighted integral in
\eqref{eq:11-8}. On $[0,1]$ the last term of \eqref{eq:11-7}
is nonpositive, and $(x+B)/(1+Bx)$ increases with $B$.
For $B=0.625$ the fraction is concave in $x$. Its tangent at
$x=0.4$ gives $-(\log\mathcal G)'\le0.664+0.39x$.
For $1\le x\le b/B$, \eqref{eq:11-7} gives
\[
 x+(\log\mathcal G)'=(x-1)\frac{(1+x)B}{1+Bx}
          \left(1-\frac1{a(1-\tau)}\right)\ge0,
\]
because $a(1-\tau)\ge0.6a>1$. Integrating the two bounds for $-(\log\mathcal G)'$ on
$[0,1]$ and $[1,2.5]$ gives $\mathcal G(x)\ge\mathrm e^{-g(x)}$
on $[0,2.5]$, where
\[
g(x)=\begin{cases}0.664x+0.195x^2&0\le x\le1,\\
 0.359+x^2/2&1\le x\le2.5.\end{cases}
\]
On each of the two intervals, $(g')^2\ge g''$, so
$\mathrm e^{-g}$ is convex there. By \eqref{outer:ranges}
and the midpoint inequality on five intervals of length $1/2$,
\begin{equation}\label{outer:midpoints}
\begin{aligned}
 \int_0^{b/B}\mathcal G(x)\dd x
 &\ge\frac12\sum_{j=0}^4\exp\left(-g\left(\frac{2j+1}4\right)\right)\\
 &>\tfrac12(0.8367+0.5446+0.3197+0.1510+0.0555)>0.953.
\end{aligned}
\end{equation}
Using \eqref{outer:parameters}, \eqref{outer:ranges} and
\eqref{outer:midpoints} in \eqref{eq:11-8}, we can subtract
at least $0.165(0.953-0.472-0.165)>0.052$ when $a\le4$ and
$0.165(0.953-0.625-0.165)>0.0268$ when $a>4$.
This proves \eqref{ov:initial}.

\step{5}{Bound the factors for $l\le\tau\le1$}
For the rest of the proof we choose new values of $s$ on
each interval in Table~\ref{outer:rows}. Use row~1 for $a\le4$,
row~2 for $a>4$, and row~3 in both cases. In each row $A$ is a
lower bound for $a$. On $[L,U]$ let $s$ and $c$ be the affine
functions of $\tau$ with the indicated endpoint values.

\begin{table}[htbp]
\centering\small
\caption{Parameters for the integral over $la\le t\le a$.}
\label{outer:rows}
\begin{tabular}{@{}cccccc@{}}\toprule
 Row & $A$ & $[L,U]$ & $(s_L,s_U)$ & $(c_L,c_U)$ & $H_0$ \\\midrule
 1 & $2.5$ & $[0.4,0.64]$ & $(0.345,0.594)$ & $(0.161,0.348)$ & $2.13$\\
 2 & $4$ & $[0.36,0.64]$ & $(0.27,0.48)$ & $(0.172,0.44)$ & $2.34$\\
 3 & $2.5$ & $[0.64,1]$ & $(0.624,1.6)$ & $(0.39,0.39)$ & $2$\\
\bottomrule
\end{tabular}
\end{table}

We claim that in each row
\begin{equation}\label{eq:11-9}
 D_j(a\tau)\le\exp\bigl(s(R_j-1)-c\bigr),\qquad
 a(1-t_0)W(a\tau)\le H_0\mathrm e^{-(n-2)c}.
\end{equation}
We first prove the bound for $D=D_j(a\tau)$, writing $R=R_j$
and $\beta=1-\tau$ as in \eqref{eq:11-4}. Where $D=0$ the
bound is immediate.

\par\noindent\emph{The range $R\le a\sqrt\beta$.}
As in the derivation of \eqref{outer:inner}, \eqref{eq:11-4}
gives $D\le1-\tau a/(a+R)\le1-\tau A/(A+R)$. It suffices to show
\begin{equation}\label{eq:11-10}
 \log\left(1-\frac{\tau A}{A+R}\right)-s(R-1)+c\le0.
\end{equation}
For rows~1 and~2 take $\theta=0.45$ and $0.415$, respectively.
Using the tangent to $\log x$ at $x=1-\theta$ and
$R/(A+R)\le R/A$, we bound the left side of \eqref{eq:11-10} by
\[
 \log(1-\theta)+\frac{\theta-\tau}{1-\theta}+s+c
       +R\left(\frac{\tau}{A(1-\theta)}-s\right).
\]
The constant term and the coefficient of $R$ are affine in
$\tau$. At both $L$ and $U$ the constant term is less than
$-0.0009$ in row~1 and $-0.0001$ in row~2. The coefficient of
$R$ is less than $-0.05$ in both rows at both endpoints.

In row~3, $c$ is constant. The derivative in $\tau$ of the
left side of \eqref{eq:11-10} is
\[
 s'(1+A\beta)-s'(R+A\beta)-\frac A{R+A\beta}
 \le s'(1+A\beta)-2\sqrt{As'}<0,
\]
where the last inequality follows by taking $\beta=0.36$.
It remains to check $\tau=0.64$. The left side of
\eqref{eq:11-10} is concave in $R$ and attains its maximum at
\[
 R=\frac{\tau A+\sqrt{(\tau A)^2+4\tau A/s}}2-A.
\]
Substitution gives a value below $-0.003$.

\par\noindent\emph{The range $R\ge a\sqrt\beta$.}
Here $R^2-a^2\beta\ge0$. Since $a\ge A$, \eqref{eq:11-4} gives
\[
 D^2\le\beta+\frac{\tau(R^2-A^2\beta)}{\max\{1,A-R\}^2}.
\]
For $R<A-1$ the right side is $(A\tau/(A-R)-1)^2$.
Since $R\ge A\sqrt\beta\ge A\beta$, we have
$D\le A\tau/(A-R)-1$. Where the bound is positive its
logarithmic derivative is
\[
 \frac{A\tau}{(A-R)(R-A\beta)}\ge\frac4{A\tau}\ge s.
\]
The first inequality follows because the two factors in the
denominator sum to $A\tau$, and the second follows from
Table~\ref{outer:rows}. Hence a comparison at $R=A-1$ suffices
for the whole range $R<A-1$ under consideration.

For $R\ge A-1$ we have
\[
 D^2\le\tau(R^2-C_\tau),\qquad C_\tau=(1-\tau)(A^2-1/\tau)\ge0.
\]
We must therefore prove
\begin{equation}\label{eq:11-11}
 \tfrac12\log\bigl(\tau(R^2-C_\tau)\bigr)-s(R-1)+c\le0
 \qquad(R\ge A-1,\ R>\sqrt{C_\tau}).
\end{equation}
For $C\ge0$ define
\[
 \Psi(s,C)=\max_{R>\sqrt C}\left\{\tfrac12\log(R^2-C)-sR\right\},
 \qquad Y=\frac{1+\sqrt{1+4s^2 C}}{2s}.
\]
The derivative $R/(R^2-C)-s$ vanishes only at $Y$ and changes
from positive to negative there. With $C=C_\tau$, the maximizing
radius in \eqref{eq:11-11} is therefore $\max\{Y,A-1\}$.
We show that it suffices to evaluate the maximum at $\tau=L,U$.

From $s=Y/(Y^2-C)$ we have $Y_s<0$ and $Y_C>0$. Differentiation
at the maximum gives $\Psi_s=-Y$, $\Psi_C=-s/(2Y)$ and
\[
 \Psi_{ss}=\frac{Y^2}{s^2(Y^2+C)}\ge\frac1{2s^2},
 \qquad \Psi_{sC}=-Y_C<0,\qquad
 \Psi_{CC}=\frac{sY_C}{2Y^2}>0.
\]
Since $C_\tau'=1/\tau^2-A^2\le0$, $C_\tau''=-2/\tau^3<0$
and $s'>0$, the radius $Y$ decreases with $\tau$.
While $Y\ge A-1$, the maximum in \eqref{eq:11-11} is
$\tfrac12\log\tau+\Psi(s,C_\tau)+s+c$. Its second derivative
in $\tau$ is
\[
 -\frac1{2\tau^2}+\Psi_{ss}(s')^2+2\Psi_{sC}s'C_\tau'
       +\Psi_{CC}(C_\tau')^2+\Psi_C C_\tau''
 \ge-\frac1{2\tau^2}+\frac{(s')^2}{2s^2}\ge0,
\]
because $s'\ge s/\tau$ in each row of Table~\ref{outer:rows}.

In rows~1 and~2 we still have $Y>A-1$ at $\tau=U$.
In row~3, once $Y<A-1$, the maximum equals
$\log(A\tau-1)-s(A-2)+c$, since
$\tau((A-1)^2-C_\tau)=(A\tau-1)^2$.
Its derivative $A/(A\tau-1)-(A-2)s'$ is positive even at
$\tau=1$ and hence throughout the remaining interval.
Thus the maximum is convex up to the change of radius and
increasing thereafter. In all three rows its largest value
occurs at $L$ or $U$.

Evaluating \eqref{eq:11-11} at $R=\max\{Y,A-1\}$ gives the
following strict upper bounds, with the rows numbered as in
Table~\ref{outer:rows}.
\begin{equation}\label{outer:maxima}
\begin{array}{c|rr}
 \text{row}&\tau=L&\tau=U\\\hline
 1&-0.0082&-0.0045\\
 2&-0.0113&-0.0060\\
 3&-0.0033&-0.0045
\end{array}
\end{equation}
For example, at $\tau=0.64$ in row~3, $C_\tau=1.6875$ and
$2.32756<Y<2.32758$. Substituting $Y^2-C_\tau=Y/s$ in
\eqref{eq:11-11} gives
\[
 \tfrac12\log(0.64\cdot2.32758/0.624)
       -0.624(2.32756-1)+0.39<-0.0033.
\]
The negative entries in \eqref{outer:maxima} prove
\eqref{eq:11-11}. Together with \eqref{eq:11-10}, this proves
the first inequality in \eqref{eq:11-9}.

\step{6}{Pass from the individual factors to the tail integral}
For $R\le a-1$, the bound $w_j\le1/(a-R)^2$ in
\eqref{eq:11-4} and convexity of $-2\log(a-R)-s(R-1)$
reduce the estimate of $w_j\mathrm e^{-s(R-1)}$ to $R=0,a-1$.
For $R\ge a-1$ use $w_j\le1$. Thus
\begin{equation}\label{eq:11-12}
 a w_j\mathrm e^{-s(R_j-1)}
 \le\max\{a\mathrm e^{-s(a-2)},\,\mathrm e^s/a\}\le H_0.
\end{equation}
To verify the bound by $H_0$ in \eqref{eq:11-12}, maximize
$a\mathrm e^{-s(a-2)}$ at $s=s_L$, $a=\max\{A,1/s_L\}$ and
$\mathrm e^s/a$ at $s=s_U$, $a=A$.
The resulting maxima are below $2.126$, $2.331$ and $1.982$
in rows~1, 2 and~3, respectively.
Whenever $D_i(a\tau)\le\exp(s(R_i-1)-c)$ for all $i$, the
bound $\sum_i R_i\le n-1$ in \eqref{outer:sum} gives
\begin{equation}\label{outer:omitted}
 \prod_{i\ne j}D_i(a\tau)
 \le\exp\left(s\sum_{i\ne j}(R_i-1)-(n-2)c\right)
 \le\exp\bigl(s(1-R_j)-(n-2)c\bigr).
\end{equation}
By Step~5 we may apply \eqref{outer:omitted} in every row of
Table~\ref{outer:rows}. Multiplying by $aw_j$ and applying
\eqref{eq:11-12} gives
$aw_j\prod_{i\ne j}D_i(a\tau)\le H_0\mathrm e^{-(n-2)c}$.
Summing with weights $R_j/(n-1)$ in \eqref{outer:sum} proves
the second inequality in \eqref{eq:11-9}.

Let $D_0$ denote the expression in \eqref{outer:tail} with
the lower limit $b/a$ replaced by $l$. Thus $D_0$ includes
the endpoint term. Since $a|q_j|=|1+\zeta_jq_j|\le1+R_j$,
\eqref{ov:Lambda} and \eqref{outer:sum} imply
\[
 \frac{(1-t_0)|\Lambda|}{n}
 \le\frac{1+\sum_{j=1}^{n-1}(1+R_j)}{na}\le\frac2a.
\]
Also $|p(0)|\le1$ by the arithmetic--geometric mean inequality
applied to all $n$ moduli in \eqref{ov:normalization}.

Take $i_0=1$ for $a\le4$ and $i_0=2$ for $a>4$, and let $A$
be the lower bound in row $i_0$ of Table~\ref{outer:rows}.
Use subscripts $i$ to indicate the data from row $i$. Applying
\eqref{far:products} to the endpoint term and \eqref{eq:11-9}
to the integral, we obtain
\begin{equation}\label{outer:D0}
 D_0\le \frac2A A^{-(n-1)(A-2)/(A-1)}+
 (n-1)\sum_{i\in\{i_0,3\}} H_{0,i}
 \int_{L_i}^{U_i}\tau\exp\bigl(-(n-2)c_i(\tau)\bigr)\dd\tau.
\end{equation}
Here we used $\tau-t_0/a\le\tau$ and the fact that
$(a-2)\log a/(a-1)$ increases for $a>2$.

In rows~1 and~2 put $k=(n-2)c'>0$. Integration by parts gives
\[
 \int_L^U\tau\mathrm e^{-(n-2)c(\tau)}\dd\tau
 =\frac{\mathrm e^{-(n-2)c_L}}{k}
  \left[L+\frac1k-\left(U+\frac1k\right)\mathrm e^{-k(U-L)}\right].
\]
In row~3 the integral equals
$(U^2-L^2)\mathrm e^{-0.39(n-2)}/2$.
At $n=19$, multiplication by $(n-1)H_0$ gives strict upper
bounds $0.084$, $0.058$ and $0.0141$ for rows~1, 2 and~3,
respectively. The first term of \eqref{outer:D0} is below
$0.0033$ for $A=2.5$ and below $0.000001$ for $A=4$.
Consequently
\[
 D_0<
 \begin{cases}
 0.0033+0.084+0.0141<0.102,&a\le4,\\
 0.000001+0.058+0.0141<0.073,&a>4
 \end{cases}
 \qquad(n=19).
\]
In \eqref{outer:D0}, both $c_i(\tau)$ and
$(A-2)\log A/(A-1)$ are at least $0.161$ if $a\le4$ and
at least $0.172$ if $a>4$. Factoring out the decay from $n=19$
to $n$ and allowing for the prefactor $n-1$ gives
\begin{equation}\label{eq:11-13}
D_0<\frac{n-1}{18}\begin{cases}
 0.102\exp(-0.161(n-19)) & a\le4,\\
 0.073\exp(-0.172(n-19)) & a>4.
 \end{cases}
\end{equation}
After multiplication by $n$, both right sides in
\eqref{eq:11-13} decrease for $n\ge19$, because
$1/(n-1)+1/n<0.161$. If $a\le25/3$, then $b=la$ and
$D_{\rm tail}=D_0$. Taking $n=19$ gives
\[
 nD_{\rm tail}<
 \begin{cases}
 19\cdot0.102=1.938,&a\le4,\\
 19\cdot0.073=1.387,&4<a\le25/3.
 \end{cases}
\]
By \eqref{eq:11-1}, this proves the first two cases of
\eqref{ov:tail}.

\step{7}{Estimate the additional integral when $a>25/3$}
Now $b=3<la$ and $n>3a-2>23$. The monotonicity of the bound
for $nD_0$ in \eqref{eq:11-13} gives
\begin{equation}\label{outer:n24}
 nD_0<\frac{24\cdot23}{18}\,0.073\,\mathrm e^{-5\cdot0.172}<1.
\end{equation}
It remains to estimate the integral over $3\le t\le la$,
where $\tau=t/a\le0.36$. Since $1-tq=1-\tau-\tau\zeta q$,
\eqref{eq:11-4} gives
\[
 |1-tq|\le1-\tau+\frac{\tau R}{\max\{1,a-R\}}.
\]
For this interval set
\begin{equation}\label{outer:extra}
 s=\frac1{a-1}\log\left(1+\frac{(a-1)\tau}{1-\tau}\right),
 \qquad c=-\log(1-\tau)-s.
\end{equation}
For $0\le R\le a-1$, the logarithm of the upper bound for
$|1-tq|$ is
\[
 \log(1-\tau)+\log\left(a-\frac{1-2\tau}{1-\tau}R\right)
                    -\log(a-R).
\]
Its second derivative is nonnegative because
$0\le(1-2\tau)/(1-\tau)\le1$. The chord joining $R=0$
and $R=a-1$ is $s(R-1)-c$. For $R\ge a-1$ the logarithm of
the bound is $\log(1-\tau+\tau R)$. This concave function
agrees with the chord at $0$ and $a-1$, so for $R\ge a-1$
it lies below the extension of the chord. Hence
$D_j(t)\le\exp(s(R_j-1)-c)$ for all $j$.

Since $3/a\le\tau\le0.36$, \eqref{outer:extra} gives
$\log4/(a-1)\le s\le\log a/(a-1)$. In \eqref{outer:sum}
use \eqref{outer:omitted} with $s,c$ from \eqref{outer:extra}
and the first inequality of \eqref{eq:11-12}. This yields
\begin{equation}\label{outer:Wextra}
 (1-t_0)W(t)\le\mathrm e^{-(n-2)c}
 \max\{\mathrm e^{-s(a-2)},\,\mathrm e^s/a^2\}
 <0.31\,\mathrm e^{-(n-2)c}.
\end{equation}
Indeed, $\mathrm e^{-s(a-2)}\le4^{-(a-2)/(a-1)}<4^{-19/22}<0.31$
and $\mathrm e^s/a^2\le1/a<0.12$.

At $\tau=3/a$, \eqref{outer:extra} gives
\[
 ac=\frac a{a-1}
 \left((a-2)(-\log(1-3/a))-\log(4-6/a)\right)
 \ge\frac{(3-\log4)a-9/a}{a-1}>1.61.
\]
For the lower bound use $-\log(1-3/a)\ge3/a+9/(2a^2)$
and $\log(4-6/a)\le\log4-1.5/a$. Moreover,
\[
 \frac{\mathrm dc}{\mathrm d\tau}
 =\frac1{1-\tau}\frac{(a-2)\tau}{1+(a-2)\tau}
 \ge\frac34.
\]
Both factors increase with $\tau$, and their product at $3/a$
is $3a(a-2)/((a-3)(4a-6))>3/4$. Integration from $3/a$ to
$t/a$ therefore gives
\begin{equation}\label{outer:decay}
 ac\ge1.61+0.75(t-3)\qquad(3\le t\le la).
\end{equation}

Finally put $w=(n-2)/a$. Since $a<(n+2)/3$ and $n\ge24$,
we have $w>3(n-2)/(n+2)>2.53$ and $(n-1)/(n-2)\le23/22$.
Returning to $t=a\tau$ in \eqref{outer:tail} and using
$t-t_0\le t$, \eqref{outer:Wextra} and \eqref{outer:decay},
we find
\begin{equation}\label{outer:additional}
\begin{aligned}
 D_{\rm tail}-D_0
 &\le0.31\frac{n-1}{a}\int_3^\infty
      t\,\exp\bigl(-w(1.61+0.75(t-3))\bigr)\dd t\\
 &=0.31\frac{n-1}{n-2}\mathrm e^{-1.61w}
          \left(4+\frac1{0.75^2w}\right)\\
 &\le0.31\frac{23}{22}\mathrm e^{-1.61\cdot2.53}
          \left(4+\frac1{0.75^2\cdot2.53}\right)<0.026.
\end{aligned}
\end{equation}
By \eqref{outer:n24} and \eqref{outer:additional},
$D_{\rm tail}<1/n+0.026$.
The second line of \eqref{eq:11-1} now proves the last case
of \eqref{ov:tail}, completing the proof.
\end{proof}

\section{Proof of Lemma~\ref{ov:factor}}\label{sec:factor}

\subsection{Up to one unit from the median}\label{subsec:12-1}

Let $a>0$ and $|a-\zeta|\ge1$. Write $R=|\zeta|$ and
$q=1/(a-\zeta)$. We use the identity
\begin{equation}\label{fac:identity}
 |1-a\tau q|^2=1-\tau+\tau\bigl(R^2-a^2(1-\tau)\bigr)|q|^2,
\end{equation}
which follows by expanding $|a-\zeta-a\tau|^2$.
The sign of the coefficient of $|q|^2$ determines whether to use
the lower bound $1/(a+R)$ or the upper bound $1$ for $|q|$.

We first treat $a\le1$. In this range the estimate needed in
Section~\ref{sec:inner} is for the mean of $|H_j(s)|$.
Truncating $R-1$ at $a$ will allow us to control the contribution
of the omitted factor to that mean.

\begin{lem}\label{lem:one}
Assume $0<s<a\le1$ and $|a-\zeta|\ge1$. Set
\[
 \tau=s/a,\qquad w^2=s\min(s,a-s),\qquad b=0.28w^2,\qquad k=(1+b)\tau.
\]
Then
\begin{equation}\label{eq:12-1}
\log |1-sq|\le k\min(R-1,a)-0.43w^2.
\end{equation}
\end{lem}
\begin{proof}
We have $R\ge1-a$ and $0<w\le\min\{s,1/2\}$.
It suffices to prove \eqref{eq:12-1} for $R\le1+a$.
Indeed, for $R>1+a$ the right side is constant, and
$|1-sq|\le1+s$, with equality at $\zeta=1+a$.

\step{1}{The range $R^2\le a(a-s)$}
In \eqref{fac:identity} use $|q|\ge1/(a+R)$ to obtain
$|1-sq|\le1-s/(a+R)$. Put $u=(a+R-1)/a\ge0$. Since
$a+R=1+au\le1+u$ and $-\log(1-v)/v$ increases on $(0,1)$,
replacing $s$ by $w\le s$ gives
\begin{equation}\label{eq:12-2}
\frac{k(R-1)-\log|1-sq|}s\ge
 -\frac1w\log\left(1-\frac w{1+u}\right)-(1+b)(1-u).
\end{equation}
To minimize the right side over $u\ge0$, differentiate in $u$.
The derivative is
\[
 1+b-\frac1{(1+u)(1+u-w)}.
\]
It increases strictly and is nonnegative at $u=w/2$ because
$b=0.28w^2\ge w^2/(4-w^2)$. At a minimizing point we therefore
have $r=1+u-w/2\le1$. The power series for $\operatorname{artanh}$
gives
\[
 -\frac1w\log\left(1-\frac w{1+u}\right)
 =\frac2w\operatorname{artanh}\frac{w}{2r}
 \ge\frac1r+\frac{w^2}{12r^3}.
\]
Using $1/r+(1+b)r\ge2\sqrt{1+b}\ge2+b-b^2/4$, we obtain
\begin{equation}\label{fac:scalar}
 -\frac1w\log\left(1-\frac w{1+u}\right)-(1+b)(1-u)
 \ge w\left(\frac12-0.28w(1-w/2)-0.0196w^3+\frac w{12}\right)
 >0.43w.
\end{equation}
The polynomial in parentheses decreases on $[0,1/2]$ and
exceeds $0.43$ at $1/2$. Equations \eqref{eq:12-2} and
\eqref{fac:scalar} give \eqref{eq:12-1} since $sw\ge w^2$.

\step{2}{The range $a(a-s)\le R^2$ with $R\le1$}
For $R^2\ge a(a-s)$, \eqref{fac:identity} and $|q|\le1$ give
\begin{equation}\label{fac:B}
 |1-sq|^2\le B(R):=1-\tau+\tau\bigl(R^2-a(a-s)\bigr).
\end{equation}
On $[\max\{1-a,\sqrt{a(a-s)}\},1]$ the derivative of
$k(R-1)-\tfrac12\log B(R)$ has the sign of $(1+b)B(R)-R$.
This quadratic opens upwards and is negative at $R=1$, since
$B(1)=1-s(a-s)\le1-w^2$. The derivative cannot change from
negative to positive on the interval, so the minimum is at an
endpoint. At $R=1$, $-\tfrac12\log B(1)\ge w^2/2$.
At $R=\sqrt{a(a-s)}$ the bounds in Steps~1 and~2 agree by
\eqref{fac:identity}. If the left endpoint is $1-a$, then
$B(1-a)=(1-s)^2$, and \eqref{fac:scalar} applies with $u=0$.

\step{3}{The range $1\le R\le1+a$}
Put $z=2\tau(R-1)$. By \eqref{fac:B},
\[
B=(1+z/2)^2-s(a-s)\left(1-\frac{(R-1)^2}{a^2}\right)
 \le 1+z+z^2/2-w^2,
\]
where we used $s(a-s)\ge w^2$ and $w^2(R-1)^2/a^2\le z^2/4$.
Set $x=w^2$ and $D=1+z+z^2/2-x$. To prove \eqref{eq:12-1}
it suffices to show
\begin{equation}\label{fac:min}
 F(x,z):=(1+0.28x)z-\log D-0.86x\ge0
 \qquad(0\le x\le1/4,\ z\ge0).
\end{equation}
At $x=0$, \eqref{fac:min} follows from $1+z+z^2/2\le\mathrm e^z$.
For $x>0$ the derivative $F_z(x,0)$ is negative, and
$F(x,z)\to\infty$ as $z\to\infty$, uniformly in $x$.
At the minimum for fixed $x>0$ we have
\begin{equation}\label{fac:stationary}
 (1+0.28x)D=1+z,\qquad
 \frac{z^2}2+\frac{0.28x(1+z)}{1+0.28x}=x.
\end{equation}
The left side of the second equation increases in $z$ and
exceeds $x$ at $z=0.6$ for $0<x\le1/4$. Thus $0<z<0.6$.

At an interior minimum we would also have $1/D=0.86-0.28z$.
By \eqref{fac:stationary},
$(1+z)(0.86-0.28z)=1+0.28x\le1.07$. The left side increases
on $[0,0.6]$ and exceeds $1.07$ at $0.47$, so $z<0.47$.
The Hessian would then satisfy
\[
D^2(F_{xx}F_{zz}-F_{xz}^2)
 =0.84z-0.30-(0.28D)^2<0.84\cdot0.47-0.30-(0.28/0.86)^2<0,
\]
contrary to positive semidefiniteness. At $x=1/4$,
\eqref{fac:stationary} gives $0.54567<z<0.54568$. Substituting
the lower endpoint in $1.07z$ and the upper endpoint in
$\log D$ gives $F(1/4,z)>0.001$. This proves \eqref{fac:min}
and hence \eqref{eq:12-1}.
\end{proof}

We now average the products in \eqref{ov:H}. Set
$u_j=\max\{1-|\zeta_j|,-a\}$. Since $|\zeta_j|\ge1-a$,
we have $-a\le u_j\le a$, and \eqref{ov:budget} gives
$\sum_j u_j\ge\sum_j(1-|\zeta_j|)\ge0$. Summing
\eqref{eq:12-1} over $i\ne j$ leaves the factor $\mathrm e^{ku_j}$.
Its chord on $[-a,a]$ is $\cosh(ka)+(u_j/a)\sinh(ka)$. Thus
\begin{equation}\label{fac:mean}
\begin{aligned}
 \frac{1}{n-1}\sum_{j=1}^{n-1}|H_j(s)|
 &\le \exp\left(-0.43(n-2)w^2-k\sum_{j=1}^{n-1}u_j\right)\\
 &\quad{}\times\left(\cosh(ka)
 +\frac{\sinh(ka)}{a}\,\frac{1}{n-1}\sum_{j=1}^{n-1}u_j\right)\\
 &\le \mathrm{e}^{-0.43(n-2)w^2}\cosh(1.07s),
\end{aligned}
\end{equation}
Indeed, $\tanh(ka)\le ka$ and $1+x\le\mathrm e^x$ give
$1+\tanh(ka)\sum_j u_j/(a(n-1))\le\exp(k\sum_j u_j)$.
Finally $ka=(1+b)s\le1.07s$. The bound \eqref{fac:mean}
extends to $s=0$ by continuity.

\subsection{The range from one to five halves}

\begin{lem}\label{lem:onefar}
Take $(A,c)=(2,0.43)$ or $(5/2,0.405)$. For $1\le a\le A$
and $0\le\tau\le0.7$ there is a number $k\in[0,1)$, depending
only on $a$ and $\tau$, such that
\begin{equation}\label{eq:12-3}
\log |1-a\tau q|\le k(R-1)-ca\min(\tau^2,1/4).
\end{equation}
for every $\zeta$ with $|a-\zeta|\ge1$, where $R=|\zeta|$
and $q=1/(a-\zeta)$.
\end{lem}
\begin{proof}
For $\tau=0$ take $k=0$. For $\tau>0$ we choose a single slope
$k$ for the two bounds furnished by \eqref{fac:identity}.

\step{1}{Choose the slope and reduce to two scalar inequalities}
Write $k=\tau K$ and $\tau h=ca\min\{\tau^2,1/4\}$. Set
\begin{equation}\label{fac:K}
\begin{aligned}
 K&=\begin{cases}
 1+\alpha\tau+\beta\tau^2,&0\le\tau\le1/2,\\
 1.07-0.132(a-1)+0.28(1-0.5/\tau),&1/2\le\tau\le0.7,
 \end{cases}\\
 \alpha&=-0.42(a-1),\qquad \beta=0.28+0.312(a-1).
\end{aligned}
\end{equation}
The definitions agree at $\tau=1/2$. For fixed $\tau>0$,
$K$ is affine and decreasing in $a$. The minimum of the
quadratic at $a=5/2$ is at least $1-0.63^2/(4\cdot0.748)>0.86$.
Checking the endpoints at $a=1$ gives $K\le1.15$, so $0<k<1$.

If $R\le a\sqrt{1-\tau}$, \eqref{fac:identity} and
$|q|\ge1/(a+R)$ give $|1-a\tau q|\le1-a\tau/(a+R)$.
It suffices to prove
\begin{equation}\label{eq:12-4}
-\tau^{-1}\log(1-\tau/(1+\rho))+aK\rho\ge K+h,\qquad \rho=R/a.
\end{equation}
If $a\sqrt{1-\tau}\le R\le1+a$, use $|q|\le1$ in
\eqref{fac:identity}. We need
\begin{equation}\label{eq:12-5}
B=(1-\tau)(1-\tau a^2)+\tau R^2,\qquad F=\log B-2\tau K(R-1)+2\tau h\le0.
\end{equation}
For $R>1+a$ we have $|1-a\tau q|\le1+a\tau$, the value at
$\zeta=1+a$. The right side of \eqref{eq:12-3} increases with
$R$, so the comparison at $R=1+a$ suffices.

\step{2}{Prove \eqref{eq:12-4} for all $\rho\ge0$}
First let $0<\tau\le1/2$. The difference between the two sides
of \eqref{eq:12-4} is concave in $a$, since $aK$ is concave
and $K+h$ is affine. At $a=1$, \eqref{fac:scalar} with
$w=\tau$ and $u=\rho$ applies because $h=c\tau\le0.43\tau$.

At $a=A$ start with $\rho=0$. By the series for $-\log(1-\tau)$,
the difference in \eqref{eq:12-4}, divided by $\tau$, is at least
\[
 \sum_{i=0}^7\frac{\tau^i}{i+2}-\alpha-\beta\tau-cA.
\]
This polynomial is convex in $\tau$. For $A=2$ its tangent
at $0.32$ exceeds $0.01$ at $0$ and $1/2$. For $A=5/2$ the
tangent at $0.42$ exceeds $0.009$ at both endpoints.
The derivative of the difference in \eqref{eq:12-4} with
respect to $\rho$ is
\[
 AK-\frac1{(1+\rho)(1+\rho-\tau)}.
\]
It increases with $\rho$. Since $AK>2$ for $A=5/2$ and
$AK>1.85$ for $A=2$, the derivative at zero can be negative
only for $A=2$ and $\tau>0.45$. Even then the derivative exceeds
$-0.15$ at zero and is positive at $\rho=0.03$. The loss from
moving the minimum away from zero is at most
$0.03\cdot0.15<0.01\tau$, proving \eqref{eq:12-4}.

For $1/2\le\tau\le0.7$, multiply \eqref{eq:12-4} by $\tau$.
Now $\tau h$ is constant and $j=(\tau K)'=1.35-0.132(a-1)$
lies in $(0,16/9)$. The derivative in $\tau$ of the resulting
difference is
\[
 \frac1{1+\rho-\tau}+j(a\rho-1)
 \ge\frac1{0.5+\rho}+j(\rho-1)
 \ge2\sqrt j-1.5j>0.
\]
The comparison at $\tau=1/2$ therefore extends to $\tau=0.7$.

\step{3}{Check the boundary values in \eqref{eq:12-5}}
For $B>0$ we have $F_R=2\tau(R-KB)/B$. The quadratic
$R-KB$ opens downwards and is positive at $R=1$. Indeed,
$B(1)\le1-\tau(1-\tau)$, while $K\le1+0.14\tau$ for
$\tau\le1/2$ and $K\le1.15$ for $\tau\ge1/2$.
Thus on $[a\sqrt{1-\tau},1]$, when nonempty, $F$ can attain
its maximum only at an endpoint. At $R=a\sqrt{1-\tau}$ the
two bounds in \eqref{fac:identity} agree, so \eqref{eq:12-4}
applies. At $R=1$ the derivative is positive, so a maximum
over the full range cannot occur there.

At $R=1+a$ the condition $F\le0$ reduces to
\begin{equation}\label{fac:end}
 K-h/a\ge\frac{\log(1+a\tau)}{a\tau}.
\end{equation}
For $t\ge0$, differentiation gives
$\log(1+t)\le t-t^2/(2+4t/3)$. For $\tau\le1/2$ it therefore
suffices to check
\[
 (\alpha+\beta\tau-c)(2+4a\tau/3)+a>0.
\]
For fixed $\tau$ the left side is concave in $a$. At $a=1,A$
it is a quadratic in $\tau$, and completing the square gives
a lower bound of $0.039$ for both choices of $(A,c)$.
For $\tau\ge1/2$, $K$ increases, $h$ decreases and the right
side of \eqref{fac:end} decreases. This proves \eqref{fac:end}.

\step{4}{Exclude an interior maximum in $\tau$}
At $\tau=0$ the continuous extension of $F$ is zero.
If \eqref{eq:12-5} failed, $F$ would attain a positive maximum
on the compact region $1\le a\le A$, $0\le\tau\le0.7$,
$a\sqrt{1-\tau}\le R\le1+a$, where $B\ge1-\tau>0$.
Step~3 shows that at such a maximum
\begin{equation}\label{fac:critical}
 \max\{1,a\sqrt{1-\tau}\}<R<1+a,\qquad R=KB.
\end{equation}
Fix $a$. For $\tau$ interior to either interval in \eqref{fac:K},
vary $(\tau,R)$ along $(\tau+t,R+vt)$, where
$v=-B_\tau/(2\tau R)$. The first derivative of $B$ vanishes
along the line at $t=0$, and its second derivative is
$2a^2+4Rv+2\tau v^2$. In half the second derivative of $F$,
the term $2Rv/B$ from $\log B$ cancels $-2Kv$ by
\eqref{fac:critical}. The remaining expression is
\begin{equation}\label{eq:12-6}
\frac{a^2}B-(\tau K)''(R-1)+(\tau h)''+
 \tau\left(\frac{v^2}B-2K_\tau v\right).
\end{equation}
Here primes denote derivatives in $\tau$ at fixed $a$.

For $0<\tau<1/2$ we have
$(\tau K)''\le2\alpha+3\beta<1$ and $\tau K_\tau^2<0.04$.
To verify the second bound, use convexity in $a$ to take
$a=1,5/2$. The derivative in $\tau$ is
$(\alpha+2\beta\tau)(\alpha+6\beta\tau)$, so it suffices to
check $\tau=1/2$ and $-\alpha/(6\beta)$ when it lies in the
interval. The other critical point gives zero.
Completing the square in $v$ gives
$\tau(v^2/B-2K_\tau v)\ge-\tau BK_\tau^2$.
Since $B\le(1+a\tau)^2$, $B=R/K$ and $R-1<a$,
\eqref{eq:12-6} divided by $a$ is at least
\[
\frac a{(1+a\tau)^2}-1+2c-\frac{0.04(1+a)}{aK}
 \ge 4/9-1+0.81-0.08/0.86>0.
\]
Here $a/(1+a/2)^2\ge4/9$ on $[1,5/2]$.
For $1/2<\tau<0.7$, both $\tau K$ and $\tau h$ are affine.
Moreover $\tau B_\tau=B-1+a^2\tau^2>0$ by
$B=R/K>1/1.15$. Thus $v<0<K_\tau$ and \eqref{eq:12-6}
is again positive. A maximum requires a nonpositive second
derivative, leaving only $\tau=1/2$ and $\tau=0.7$.

\step{5}{Reduce to the endpoints in $a$}
For either remaining value of $\tau$ we have $l=-K_a=0.132$,
and $h$ is linear in $a$. The Hessian of $F$ in $(R,a)$,
multiplied by $B/(2\tau)$, is
\[
M=\begin{pmatrix}1&lB\\lB&-(1-\tau)\end{pmatrix}
 -\frac{2\tau}B\binom{R}{-(1-\tau)a}\begin{pmatrix}R&-(1-\tau)a\end{pmatrix}.
\]
Expansion gives
\[
 \frac{\det M}{1-\tau}
 =1-\frac{2(1-\tau)}B-4l\tau aR-\frac{l^2B^2}{1-\tau}.
\]
By \eqref{fac:critical} and the arithmetic--geometric mean inequality,
\[
 \frac{2(1-\tau)}B+4l\tau aR
 \ge2\sqrt{8l\tau(1-\tau)aK}>1.
\]
Indeed, $aK$ increases on $[1,5/2]$ and its values at $a=1$
are $1.07$ and $1.15$ for $\tau=1/2$ and $0.7$, respectively.
Thus $\det M<0$, excluding a maximum at $1<a<A$.

For $a=1,2,5/2$ take $c=0.43,0.43,0.405$, respectively.
At $a=1$ the bound with $c=0.43$ also implies the bound with
$c=0.405$. Solving $R=KB$ for the larger root gives the
candidate for a maximum on $1\le R\le1+a$,
\[
R_*=\min\left(1+a,\frac{1+\sqrt{1-4K^2\tau(1-\tau)(1-\tau a^2)}}{2\tau K}\right).
\]
In all six cases the root is less than $1+a$. Substituting
$B(R_*)=R_*/K$ gives the following strict lower bounds for
$-F(R_*)/(2\tau)=K(R_*-1)-h-\log(R_*/K)/(2\tau)$.
\begin{equation}\label{fac:values}
 \begin{array}{c|ccc}
 &a=1&a=2&a=5/2\\\hline
 \tau=0.5&0.00107&0.0117&0.0030\\
 \tau=0.7&0.0075&0.1162&0.1623
 \end{array}
\end{equation}
The positive entries in \eqref{fac:values} rule out a positive
maximum of $F$. This proves \eqref{eq:12-5} and hence
\eqref{eq:12-3}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ov:factor}]
Set $\tau=t/a$. Apply Lemma~\ref{lem:onefar} with $(A,c)=(2,0.43)$
for $1\le a\le2$ and $(A,c)=(5/2,0.405)$ for $2<a\le5/2$.
The coefficient $k$ is independent of $\zeta$. Since
$a\min\{\tau^2,1/4\}=\min\{t^2/a,a/4\}$, \eqref{eq:12-3}
gives \eqref{ov:logfactor}.
\end{proof}

\section{Proof of Proposition~\ref{ov:finite} for rows 3 and 4}\label{sec:seven}

\subsection{An application of Hadamard's inequality}
\begin{lem}\label{lem:had}
If $d_i,f_i,u_i\ge0$ for $1\le i\le n-1$ and $\sum_{i=1}^{n-1} u_i\le1$, then
\begin{equation}\label{eq:13-1}
 (1-\sum_{i=1}^{n-1} u_i)\prod_{i=1}^{n-1} d_i+\sum_{j=1}^{n-1} u_j f_j\prod_{\substack{1\le i\le n-1\\ i\ne j}}d_i
 \ \le\ \prod_{i=1}^{n-1}\sqrt{(1-u_i)d_i^2+u_i f_i^2}.
\end{equation}
\end{lem}
\begin{proof}
Set $u_0=1-\sum_{i=1}^{n-1}u_i$ and $d_0=f_0=1$.
Assume first that all $d_i$ are positive. The vector
$v=(\sqrt{u_i})_{i=0}^{n-1}$ has norm one. Complete $v$ to
an orthonormal basis with $v$ as its last vector, and let
$Q$ be the orthogonal matrix with that basis as its columns.
Replace the last column of $Q$ by $Fv$, where
$F=\operatorname{diag}(f_i/d_i)_{i=0}^{n-1}$.
Multiplying the new matrix on the left by $Q^{\mathsf T}$
shows that the modulus of its determinant is
$v^{\mathsf T}Fv=\sum_{i=0}^{n-1}u_i f_i/d_i$.
Row $i$ has squared norm $1-u_i+u_i(f_i/d_i)^2$.
The determinant is bounded by the product of the row norms,
as follows by orthogonalizing the rows. Multiplication by
$\prod_{i=1}^{n-1}d_i$ gives \eqref{eq:13-1}. If some $d_i$ vanish,
replace them by $\varepsilon>0$ and let $\varepsilon\to0$.
\end{proof}

Suppose $a\ge1$, $n-1\ge1+a$, $|a-\zeta_i|\ge1$ for every $i$,
and $\sum_i|\zeta_i|\le n-1$. For $\tau\ge0$, $0\le t_0<1/a$
and $\rho>0$, apply Lemma~\ref{lem:had} with
\[
 u_i=|\zeta_i|/(n-1),\qquad d_i=|1-a\tau q_i|,\qquad f_i=\frac{|q_i|^2}{\rho|1-t_0q_i|}.
\]
Drop the nonnegative first term in \eqref{eq:13-1} and multiply
by $\rho$. Substituting \eqref{fac:identity} at $\tau$ and
$t_0/a$ into the resulting product gives, by \eqref{eq:weight},
\begin{equation}\label{eq:13-2}
\begin{aligned}
 W(a\tau)&\le\rho\prod_{i=1}^{n-1}\sqrt{\Phi(|\zeta_i|,|q_i|^2)},\\
 \Phi(R,w)&=\left(1-\frac R{n-1}\right)
   \bigl[1-\tau+\tau(R^2-a^2(1-\tau))w\bigr]\\
 &\quad+\frac{R}{(n-1)\rho^2}
       \frac{w^2}{1-t_0/a+(t_0/a)(R^2-a^2+at_0)w}.
\end{aligned}
\end{equation}
The denominator in \eqref{eq:13-2} is affine in $w$.
At $w=0$ it equals $1-t_0/a>0$ and at $w=1$ it is at least
$(1-at_0)(1-t_0/a)>0$. Since
\[
 \frac{\mathrm d^2}{\mathrm dw^2}\frac{w^2}{b+cw}
 =\frac{2b^2}{(b+cw)^3},
\]
$\Phi(R,w)$ is convex in $w$ on $[0,1]$.
For $R=|\zeta_i|\le1+a$ we have $(a+R)^{-2}\le|q_i|^2\le1$,
so $\Phi(R,|q_i|^2)$ is at most the larger of the endpoint values
$\Phi_0(R)=\Phi(R,(a+R)^{-2})$ and $\Phi_1(R)=\Phi(R,1)$, where
\begin{equation}\label{eq:13-3}
\begin{aligned}
 \Phi_0(R)&=(1-R/(n-1))(1-a\tau/(a+R))^2+\frac{R}{(n-1)\rho^2(a+R)^2(a+R-t_0)^2},\\
 \Phi_1(R)&=(1-R/(n-1))[(1-\tau)(1-a^2\tau)+\tau R^2]
                +\frac{R}{(n-1)\rho^2((1-at_0)(1-t_0/a)+(t_0/a)R^2)}.
\end{aligned}
\end{equation}
For $R=|\zeta_i|>1+a$ we use $\Phi_1(1+a)$ instead.
Indeed, $|1-a\tau q_i|\le1+a\tau$ and
\[
 \frac{|q_i|^2}{|1-t_0q_i|}
 =\frac1{|a-\zeta_i|\,|a-t_0-\zeta_i|}
 \le\frac1{(R-a)(R-a+t_0)}.
\]
Both $1-R/(n-1)$ and $R/((R-a)^2(R-a+t_0)^2)$ decrease
on $[1+a,n-1]$. The sum of the two resulting bounds in
\eqref{eq:13-2} equals $\Phi_1(1+a)$ at $R=1+a$. We have proved
\begin{equation}\label{seven:reduce}
 \Phi(|\zeta_i|,|q_i|^2)\le
 \max\{\Phi_0(R_i),\Phi_1(R_i)\},\qquad R_i=\min\{|\zeta_i|,1+a\}.
\end{equation}

\subsection{Cancellation at the third node}
\begin{proof}[Proof of Proposition~\ref{ov:finite}, rows 3 and 4]
Assume \eqref{ov:contrary} and $12\le n\le18$.
We choose $t_0$ at the third node in each row of
\eqref{ov:rules} under consideration. This leaves six nonzero
quadrature terms for the seven-node rule and eight for the
nine-node rule. We first separate the two smallest nodes of
the nine-node rule so that the remaining six terms in each
row can be estimated in the same way.

\step{1}{Choose the interval and the quadrature rule}
By \eqref{ov:budget}, Proposition~\ref{p:strong} and
\eqref{eq:7-1}, for $1\le a\le5/2$ we have
\begin{equation}\label{seven:mean}
 \frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j|\le1,\qquad
 |\mu|<\sqrt{5/n}<0.646,\qquad
 \Re\mu\le\frac a2-\frac5{4na}.
\end{equation}
When $n|\mu|^2<1$, the real-part bound follows instead from
$\Re\mu<1/\sqrt n\le1/\sqrt{12}<1/2-5/48$.
Choose the parameters according to the range of $a$,
\begin{equation}\label{seven:parameters}
\begin{gathered}
 (a_0,a_1,k,s)=(1,1.5,7,0.29)\quad\text{or}\quad(1.5,2.5,9,0.24),\\
 a_0\le a\le a_1,\qquad \theta=\frac{a^2-a_0^2}{a_1^2-a_0^2},\quad
 y=sa,\quad T=a-y.
\end{gathered}
\end{equation}
Let $\tau_i,w_i$ be the nodes and weights in \eqref{ob:weights}
on $[0,1-s]$, ordered by increasing $\tau_i$. Take
$\kappa=1/a$, $t_0=a\tau_3$ and $b_i=w_i|\tau_i-\tau_3|$.
Since $q_j-1/a=\zeta_jq_j/a$, \eqref{ov:cancel} gives
\begin{equation}\label{seven:integrand}
 aF'(a\tau)=(t_0-a\tau)\sum_{j=1}^{n-1}
         \frac{\zeta_jq_j^2}{1-t_0q_j}H_j(a\tau).
\end{equation}
Apply quadrature to \eqref{seven:integrand} before taking the
modulus. By \eqref{eq:weight}, the modulus at $\tau_i$ is at
most $(n-1)a|\tau_i-\tau_3|W(a\tau_i)$. Thus
\eqref{ov:F} and \eqref{ov:EI} give
\begin{equation}\label{eq:13-4}
\begin{aligned}
 E+I&\le E+(n-1)a\sum_{i=1}^k b_i W(a\tau_i)+\epsilon_k,\\
 E&=\frac{|sp'(y)-\Lambda p(y)|}{|p'(a)|},\qquad
 \epsilon_7=0.002,\qquad\epsilon_9=0.
\end{aligned}
\end{equation}
We justify the error bounds $\epsilon_k$ next.

\step{2}{Bound the quadrature error}
Using the intervals in \eqref{ob:roots} in \eqref{ob:weights}
gives
\begin{equation}\label{seven:third}
 0.2108<\tau_3<0.211\quad(k=7),\qquad
 0.1469<\tau_3<0.147\quad(k=9).
\end{equation}
Consequently $at_0=a^2\tau_3<1$, as required in \eqref{eq:13-2}.
To bound the $b_i$ we use $b_i=(1-s)w_i|\xi_i-\xi_3|/2$
and the weight bounds in \eqref{ob:roots}, with the exact
midpoint weights given after \eqref{ob:roots}.

The polynomial in \eqref{seven:integrand} has degree at most
$17$, so the nine-node rule is exact by Lemma~\ref{lem:nodes}.
For $k=7$, each product $(t_0-a\tau)H_j(a\tau)$ contains at
most $17$ linear factors. On $[0,0.71]$ each factor has
modulus at most $1+1.5\cdot0.71<2.1$ and slope of modulus
at most $1.5$. To bound the fourteenth derivative divided by
$14!$, choose fourteen distinct factors to differentiate.
The sum of the coefficient moduli in \eqref{seven:integrand}
is at most $17/(1-0.3165)$ by \eqref{seven:mean} and
\eqref{seven:third}. Hence \eqref{eq:4-11} bounds the error by
\[
\frac{17}{1-0.3165}\cdot\frac{0.71^{15}}{15\binom{14}7^2}
                  \binom{17}{14}1.5^{14}\,2.1^3<0.002.
\]

\step{3}{Separate the first two nodes when $k=9$}
For $\tau=\tau_1,\tau_2$ in the nine-node rule, \eqref{ob:roots}
gives $\tau<0.064$. We may therefore apply \eqref{ov:omitted}
at $t=a\tau$. Since $|q_j|^2/|1-t_0q_j|\le1/(1-t_0)$,
\eqref{eq:weight} gives $W(a\tau)\le1/(1-t_0)$.
The weights satisfy $10^5 b_1<417$ and $10^5 b_2<581$, so
\begin{equation}\label{eq:13-5}
 (n-1)a\sum_{i=1}^2 b_i W(a\tau_i)
 <\frac{0.00998(n-1)a}{1-0.147a}
 \le(n-1)(0.0206+0.0204\theta).
\end{equation}
For the second inequality use the chord of $a/(1-0.147a)$ on
$[1.5,2.5]$ and then $a=\sqrt{2.25+4\theta}\le1.5625+\theta$,
the tangent bound at $a=2$.

\step{4}{Reduce the endpoint estimate to a scalar maximum}
We shall prove
\begin{equation}\label{eq:13-6}
E\le\begin{cases}
 (0.318+0.064\theta)\exp[-0.027(n-12)],&k=7,\\
 1.09\exp[-n(0.104+0.05\theta)],&k=9.
 \end{cases}
\end{equation}
Put $h=a-a_0$, $x=1/n$, $\gamma=1-x$ and
\[
 A=\begin{cases}1+0.75h,&k=7,\\1.5+h/6,&k=9.\end{cases}
\]
To apply Lemma~\ref{lem:joint} with derivative coefficient $s$,
set
\begin{equation}\label{seven:scale}
 \alpha=A/a,\qquad z=sA,\qquad t=\tanh z,\qquad
 \lambda=1-t^2,\qquad K=s\alpha,\qquad F=\alpha-1-\log\alpha.
\end{equation}
Then $z\le0.4$, $1/4<t<0.38$ and $0.855<\lambda<0.921$.
Thus the cutoff in \eqref{eq:6-4} is $1$, and $\delta=1$
is admissible since $a\ne y$ and $t>\lambda/17$.

By \eqref{seven:scale}, it remains to verify
$\alpha(t+\lambda/17)N(a+1/\alpha)<0.912<11/12$.
For $k=7$, $a+1/\alpha$ increases and
\[
 a^2\frac{\mathrm d}{\mathrm da}\bigl[\alpha(t+\lambda/17)\bigr]
 =0.2175a^2\alpha\lambda(1-2t/17)-(t+\lambda/17)/4>0.
\]
For $k=9$ let $D=a+1/\alpha$. Then $D\le4$ and $aD'/D\le1$.
For $D>1$,
\[
 \frac{DN'(D)}{N(D)}=\coth(\log D)-\frac1{\log D}
 \le\frac{\log D}{3},
\]
since $(1+r^2/3)\sinh r-r\cosh r$ has nonnegative power
series coefficients. Here $z'=0.04$ and $t+\lambda/17>0.39$.
The logarithmic derivative of the left side of \eqref{eq:6-4},
multiplied by $a$, is therefore at most
\[
 -1.25/A+0.04a/0.39+\log(4)/3<0.
\]
Evaluating at $a=1.5$ gives upper bounds $0.9114$ for $k=7$
and $0.9100$ for $k=9$.

Define
\begin{equation}\label{seven:DG}
 L=\frac{1-\tau_3}{1-t_0^2},\qquad G=\gamma L-K\alpha\lambda,
 \qquad d=\frac xT+\gamma K(\lambda\alpha T-2t).
\end{equation}
Both $G$ and $d$ are positive, since $L>0.78$, $K\le0.29$,
$\alpha\le1$ and $\lambda\alpha T>0.855(1-s)A>2z\ge2t$.
For $b=K[2t-\lambda\alpha(T-\mu)]-\Lambda/n$ the left side
of \eqref{eq:6-5} equals $E$. Substitution of
$g_a=1/(\alpha T)-\lambda\alpha T+2t$ from \eqref{mod:Phi}
and the estimate \eqref{eq:lambda} give
\[
 |b-xKg_a+d+G\mu|
 =|\Lambda/n-x/a-\gamma L\mu|\le\gamma Lt_0.
\]
By \eqref{seven:mean} and \eqref{eq:6-5} with $\delta=1$,
\begin{equation}\label{seven:joint}
\begin{aligned}
 E&\le \exp\{n[F+\log\cosh z-\alpha t(T-\Re\mu)]-\Phi_a\}
   \max_{\xi\ge0}\mathrm e^{-\xi}(M+17Kx\,\xi),\\
 M&=d+G\sqrt{5x}+\gamma Lt_0+0.13K\gamma,\\
 \Phi_a&=A-1-\log(\alpha T)+\log\cosh z-\alpha tT\ge0.
\end{aligned}
\end{equation}
For both choices of $k$ we use
\begin{equation}\label{seven:elementary}
 t\ge l:=z-z^3/3,\qquad
 F\le\frac{(1-\alpha)^2}{2}+\frac{(1-\alpha)^3}{3\alpha}.
\end{equation}
The first inequality follows by integrating
$\operatorname{sech}^2 z\ge1-z^2$. The second follows by
expanding $-\log\alpha$ in powers of $1-\alpha$.

\step{5}{The endpoint for the nine-node rule}
Increase $\sqrt{5x}$ in \eqref{seven:joint} to $0.646$ and
collect the two terms containing $\lambda$. By \eqref{seven:DG},
\[
 M\le\frac xT+\gamma L(0.646+t_0)
    +K\bigl[\lambda\alpha(\gamma T-0.646)+\gamma(0.13-2t)\bigr].
\]
Since $\gamma T>0.646$, replacing $\lambda$ by $1$ increases
the upper bound. The expression in brackets then becomes
$\gamma(\alpha T+0.13-2t)-0.646\alpha$.
Here $x/T<0.074$, $\gamma<0.945$, $L<0.987$ by
\eqref{seven:third}, $\alpha T\le0.76\cdot5/3<1.267$,
$t>0.344$ and $\alpha\ge2/3$. Thus
\[
M\le 0.074+0.945\cdot0.987\cdot1.014+0.24(1.267-0.688+0.13-0.43)<1.087.
\]
Replacing $M$ by $1.09>17Kx$ in \eqref{seven:joint} places
the maximum at $\xi=0$. To bound the exponent, use
$\Re\mu<0.646$, $\log\cosh z\le z^2/2$ and
\eqref{seven:elementary}. It remains to check
\begin{equation}\label{seven:nine}
\frac{(1-\alpha)^2}2+\frac{(1-\alpha)^3}{3\alpha}+\frac{z^2}2-\alpha l(T-0.646)<-0.104-0.05\theta.
\end{equation}
Multiply the right side of \eqref{seven:nine} minus the left
side by $a^2A$. In increasing powers of $h$, the coefficients
of the resulting polynomial, multiplied by $10^7$, differ
by less than one from
\[
 45809,\quad 4539655,\quad -1388833,\quad -2146881,\quad
 -147217,\quad -17810,\quad -212,\quad -5.
\]
All coefficients of degree at least two are negative. The
polynomial is therefore concave on $[0,1]$, and its values
at $0$ and $1$ exceed $0.004$ and $0.08$, respectively.
This proves \eqref{seven:nine} and the second line of
\eqref{eq:13-6}.

\step{6}{The endpoint for the seven-node rule}
For $k=7$ we have $0<\lambda\alpha T-2t<0.23$.
For the upper bound use $t\ge l$ from \eqref{seven:elementary},
so $\lambda\alpha T-2t\le(0.71-0.58)A+2z^3/3<0.23$.
By \eqref{seven:third} and \eqref{seven:DG},
$0.825<L<0.88$ and $G>0.48$. Hence
\[
 M>0.052+0.48\cdot0.527+0.157>17Kx,
\]
where $x/T>0.052$, $\sqrt{5x}>0.527$ and $\gamma Lt_0>0.157$.
Thus the maximum in \eqref{seven:joint} equals $M$.
Substitute $\Re\mu\le a/2-5x/(4a)$ from \eqref{seven:mean}
and separate the part of the exponent proportional to $n-12$.
We obtain
\begin{equation}\label{seven:exponent}
\begin{aligned}
 E&\le M\exp\{B+(n-12)f\},\\
 B&=12F+11\log\cosh z-(1.81+1.25/a^2)At+1-A+\log(0.71A),\\
 f&=F+\log\cosh z-0.21At.
\end{aligned}
\end{equation}
Regard $x$ as a continuous variable on $[1/18,1/12]$, with
$a$ fixed. Differentiating $M$ in \eqref{seven:joint} gives
\[
 M_x=\frac1T-L(\sqrt{5x}+t_0)-K(\lambda\alpha T-2t+0.13)
                      +\frac{5G}{2\sqrt{5x}}>1.8.
\]
Indeed, a lower bound is
$1/1.065-0.88(0.646+0.3165)-0.29(0.23+0.13)+5\cdot0.48/(2\cdot0.646)$.
We claim that
\begin{equation}\label{eq:13-7}
f<-0.017,\qquad B<-0.72,\qquad 0.487 M|_{x=1/12}<0.318+0.064\theta.
\end{equation}
Since $M_x>0$, \eqref{eq:13-7} gives
$M\le M|_{x=1/12}<0.382/0.487<0.8$. Thus
$(\log M)_x>2.25$. Integrating from $x=1/n$ to $1/12$ yields
\[
 M\le M|_{x=1/12}\exp\bigl(-2.25(n-12)/216\bigr),
\]
since $1/12-1/n\ge(n-12)/216$. Substitution in
\eqref{seven:exponent}, using $\mathrm e^{-0.72}<0.487$ and
$0.017+2.25/216>0.027$, gives the first line of \eqref{eq:13-6}.

To verify \eqref{eq:13-7}, put $g=1-0.71A$ and use
\begin{equation}\label{seven:logs}
\begin{aligned}
 \log(0.71A)&\le-g-g^2/2-g^3/3,\\
 \log\cosh z&\le z^2/2-z^4/12+z^6/45
\end{aligned}
\end{equation}
The first bound follows from the series for $\log(1-g)$.
For the second, integrate $(\log\cosh z)''=1-t^2\le1-l^2$
twice and discard the negative term of degree eight.
Use \eqref{seven:elementary} in $f$ and $B$, taking
$\log\cosh z\le z^2/2$ in $f$ and \eqref{seven:logs} in $B$.
For $M|_{x=1/12}$ first collect the $\lambda$ terms as in
Step~5, with $\sqrt{5x}$ replaced by $0.646$. Then take
\[
 t_0\le0.211a,\qquad L\le\frac{0.7892}{1-0.211^2a^2},
 \qquad t\ge l,\qquad \lambda\le1.
\]
The coefficient of $\lambda$ is positive because
$\gamma T\ge(11/12)0.71>0.646$.

Subtract the resulting upper bounds for $f,B,0.487M|_{x=1/12}$
from the corresponding right sides in \eqref{eq:13-7}.
Multiplication by $a^2A$, $a^2A$ and $a^2(1-0.211^2a^2)$,
respectively, gives polynomials $\sum_{j=0}^d c_jh^j$ of
degrees $7,9,7$. For $0\le h<1/2$ write $h=r/(2+2r)$.
By the binomial theorem the coefficient of $r^i$ after
multiplication by $(1+r)^d$ is
\begin{equation}\label{seven:coefficient}
 \binom di\sum_{j=0}^i c_j\frac{\binom ij}{2^j\binom dj}.
\end{equation}
The entries below are integer lower bounds for the sum in
\eqref{seven:coefficient} multiplied by $10^5$.
\begin{equation}\label{seven:positive}
\begin{array}{c|rrrrrrrrrr}
 &0&1&2&3&4&5&6&7&8&9\\\hline
 f&14&182&395&667&1016&1463&2030&2738&&\\
 B&2649&2470&2176&1811&1442&1160&1072&1309&2011&3334\\
 M&29&21&24&45&90&167&276&414&&
\end{array}
\end{equation}
All coefficients in \eqref{seven:coefficient} are positive
by \eqref{seven:positive}. For $h=1/2$ the polynomial equals
the coefficient with $i=d$, which is also positive. This proves
\eqref{eq:13-7}.

\step{7}{Reduce the six remaining nodes to four parameter pairs}
For each of the six nodes in Table~\ref{seven:nodes}, put
$\tau=\tau_i$ and $D=1+a_1$. With the corresponding parameters
$\rho,f_j,k_j$ define
\[
 Z_j(R)=\exp\bigl(2k_j(R-1)-2f_j\bigr)\quad(j=0,1),\qquad
 Z(R)=(1-\theta)Z_0(R)+\theta Z_1(R).
\]
We shall verify that for $a=a_j$, $j=0,1$, and $n=12,18$,
\begin{equation}\label{eq:13-8}
\Phi_0(R),\Phi_1(R)\le Z_j(R),\qquad 0\le R\le D.
\end{equation}
We first explain why the four pairs $(j,n)$ suffice.
Both functions in \eqref{eq:13-3} are affine in $1/(n-1)$
and convex in $a^2$, with $t_0=a\tau_3$. For $\Phi_0$ write
\[
 1-\frac{a\tau}{a+R}=1-\tau+\frac{\tau R}{a+R},\qquad
 a+R-t_0=(1-\tau_3)a+R.
\]
The factors of each term depending on $a$ are nonnegative,
decreasing and convex. Their products retain all three
properties, and composition with the square root preserves
convexity because the products are decreasing.
For $\Phi_1$ the first term is affine in $a^2$, and the second
is a nonnegative multiple of the reciprocal of a positive
affine function of $a^2$.
Thus \eqref{eq:13-8} implies $\Phi_0(R),\Phi_1(R)\le Z(R)$
throughout the ranges in \eqref{seven:parameters}.

The function $\log Z$ is nondecreasing since $k_0,k_1\ge0$.
Its second derivative is
$4\theta(1-\theta)(k_1-k_0)^2 Z_0Z_1/Z^2\ge0$.
By \eqref{seven:reduce} we may evaluate $Z$ at
$R_i=\min\{|\zeta_i|,1+a\}\le D$. The chord of $\log Z$
on $[0,D]$ and $\sum_i R_i\le n-1$ give
\[
 \sum_{i=1}^{n-1}\log Z(R_i)
 \le\frac{n-1}{D}\bigl((D-1)\log Z(0)+\log Z(D)\bigr).
\]
Exponentiating half the bound for $\sum_i\log Z(R_i)$ and
using \eqref{eq:13-2} gives
\begin{equation}\label{eq:13-9}
W(a\tau)\le\rho\,\left(Z(0)^{D-1}Z(D)\right)^{(n-1)/(2D)}.
\end{equation}

\begin{table}[htbp]
\centering\small
\caption{Parameters for \eqref{eq:13-8} and \eqref{eq:13-9}.
The third column gives upper bounds. The last four columns
specify the points of tangency in Step~8.}
\label{seven:nodes}
\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{@{}c r c r rr rr rrrr@{}}
\toprule
$k$&$i$&$10^5 b_i$&$100\rho$&$10^3 f_0$&$10^3 k_0$&$10^3 f_1$&$10^3 k_1$&$100u$&$100s_0$&$100s_1$&$100b$\\
\midrule
7&1&887 &116&10&1&7&0&20&90&90&50\\
 &2&1184&82&0&90&15&80&16&62&80&250\\
 &4&2138&80&61&345&108&327&16&152&229&50\\
 &5&3906&96&107&522&188&489&20&115&180&50\\
 &6&4045&114&124&704&244&681&20&100&145&50\\
 &7&2212&125&119&802&261&852&20&100&122&50\\\midrule
9&4&1305&70&54&242&87&208&5&281&60&345\\
 &5&2925&70&112&363&171&305&8&181&59&330\\
 &6&4229&85&184&502&278&420&15&172&55&275\\
 &7&4617&100&236&678&382&565&19&139&51&230\\
 &8&3781&120&260&869&459&725&22&119&49&195\\
 &9&1857&135&256&1026&497&856&23&107&47&170\\
\bottomrule\end{tabular}
\end{adjustbox}
\end{table}

\step{8}{Verify \eqref{eq:13-8} by two tangent inequalities}
Fix $(j,n)$ and take $a=a_j$. For $\Phi=\Phi_0$ or $\Phi_1$,
respectively, take
\[
 d(R)=(a+R)^2(a+R-t_0)^2
 \quad\text{or}\quad d(R)=(1-\tau_3)(1-\tau_3a^2)+\tau_3R^2.
\]
Both denominators are positive by \eqref{seven:third}. Set
\begin{equation}\label{seven:V}
 V(R)=\frac{d(R)(Z_j(R)-\Phi(R))}{R},\qquad C=d(0)(Z_j(0)-\Phi(0)).
\end{equation}
At $R=0$ we need $C\ge0$. For $0<R\le D$ it suffices to
prove $V(R)\ge0$. For $t_1>0$ put
\begin{equation}\label{seven:Y}
Y(R)=\frac{V(R)-V(t_1)-V'(t_1)(R-t_1)}{(R-t_1)^2},\qquad
 J(R)=Y(R)-\frac C{t_1^2R}.
\end{equation}
Use the continuous extensions at $R=t_1$. The contribution of
$C/R$ to $Y(R)$ is exactly $C/(t_1^2R)$, so $J$ is the
second divided difference in \eqref{seven:Y} with $V$ replaced
by $V-C/R$.

We claim that $J$ is convex. By \eqref{eq:13-3}, $d\Phi$ is
a polynomial of degree at most five whose coefficient of degree
five is nonpositive. Both $d$ and $Z_j$ have nonnegative
power series coefficients. Thus the series of
$(dZ_j-d\Phi-C)/R=V-C/R$ has nonnegative coefficients from
degree four onwards. For a monomial $R^m$ with $m\ge2$,
\[
 \frac{R^m-t_1^m-mt_1^{m-1}(R-t_1)}{(R-t_1)^2}
 =\sum_{i=0}^{m-2}(m-1-i)t_1^{m-2-i}R^i.
\]
It follows that the coefficients of $J$ from degree two onwards
are nonnegative, proving convexity.

For $C>0$ the tangent to $J$ at $t_2>0$ gives
\begin{equation}\label{seven:G}
Y(R)\ge G=J(t_2)-t_2J'(t_2)+\min_{0<r\le D}\left(rJ'(t_2)+\frac C{t_1^2r}\right).
\end{equation}
The minimum is at $r=D$ if $D^2J'(t_2)\le C/t_1^2$, and at
$r=\sqrt{C/J'(t_2)}/t_1$ otherwise. When $G>0$,
\eqref{seven:Y} and \eqref{seven:G} give
\begin{equation}\label{seven:square}
 V(R)\ge V(t_1)+V'(t_1)(R-t_1)+G(R-t_1)^2
       \ge V(t_1)-\frac{V'(t_1)^2}{4G}.
\end{equation}

Use the following choices from Table~\ref{seven:nodes}.
For $\Phi_0$ take $(t_1,t_2)=(u,0.5)$, except that
$(t_1,t_2)=(0.13,0.5)$ for $k=9$, $j=1$.
For $\Phi_1$ take $(t_1,t_2)=(s_j,b)$, except that
$(t_1,t_2)=(s_0,0.5)$ for $k=9$, $j=0$.

For reproducibility, \eqref{eq:13-3} and \eqref{seven:V} give
\begin{equation}\label{seven:RV}
\begin{aligned}
 RV&=dZ_j-\left(1-\frac R{n-1}\right)U-\frac{R}{(n-1)\rho^2},\\
 U&=\begin{cases}
 (a+R-a\tau)^2(a+R-t_0)^2,&\Phi=\Phi_0,\\
 d[(1-\tau)(1-a^2\tau)+\tau R^2],&\Phi=\Phi_1.
 \end{cases}
\end{aligned}
\end{equation}
The right side at $R=0$ gives $C$. At $R=t_1,t_2$ use
\begin{equation}\label{seven:derivatives}
\begin{aligned}
 (RV)'&=(d'+2k_jd)Z_j+U/(n-1)-(1-R/(n-1))U'-1/((n-1)\rho^2),\\
 V'&=((RV)'-V)/R,\\
 Y'(t_2)&=\frac{V'(t_2)-V'(t_1)-2(t_2-t_1)Y(t_2)}{(t_2-t_1)^2},\\
 J'(t_2)&=Y'(t_2)+C/(t_1^2t_2^2).
\end{aligned}
\end{equation}
Substitution into \eqref{seven:G} and \eqref{seven:square},
using the scalar bounds of Section~\ref{bounds}, gives the
integer lower bounds in \eqref{seven:margins}, scaled by $10^5$.
The $C,G$ columns give minima over both choices of $\Phi$ and
all four pairs $(j,n)$. For each indicated pair the entry in
the corresponding column bounds the smaller of the two values
of $V(t_1)-V'(t_1)^2/(4G)$.
\begin{equation}\label{seven:margins}
\begin{array}{cc|rr|rrrr}
 k&i&C&G&(0,12)&(0,18)&(1,12)&(1,18)\\\hline
 7&1&874&302&243&153&212&630\\
 &2&645&490&71&179&113&172\\
 &4&922&3854&235&378&2162&497\\
 &5&2073&11228&209&524&1429&295\\
 &6&2812&22190&159&386&661&215\\
 &7&3959&32027&172&194&123&125\\\hline
 9&4&312&795&665&387&172&418\\
 &5&862&1682&284&629&206&176\\
 &6&2249&3576&325&315&1535&331\\
 &7&2167&6358&251&314&540&225\\
 &8&4851&8209&209&212&302&201\\
 &9&4952&9965&143&185&103&64
\end{array}
\end{equation}
For example, consider $\Phi_1$ at $k=i=9$, $j=1$, $n=18$.
Then $t_1=0.47$, $t_2=1.7$. From \eqref{ob:roots} and
\eqref{ob:weights} we obtain
$0.146918855<\tau_3<0.146918856$ and
$0.747900890<\tau<0.747900892$. Equations \eqref{seven:RV}
and \eqref{seven:derivatives} give, to within $10^{-6}$,
\[
\begin{gathered}
 C\approx0.069265,\quad V(t_1)\approx0.161125,\quad V'(t_1)\approx-0.252922,\\
 Y(t_2)\approx0.099931,\qquad Y'(t_2)\approx-0.008195.
\end{gathered}
\]
Using the node intervals in \eqref{seven:derivatives} before
rounding gives
$0.1003029<J'(t_2)<0.1003031$. The minimum in \eqref{seven:G}
is therefore interior, and
\[
 0.0996569<J(t_2)-t_2J'(t_2)+2\sqrt{CJ'(t_2)}/t_1<0.0996575.
\]
With $V(t_1)>0.16112499$ and $|V'(t_1)|<0.25292244$,
\eqref{seven:square} yields
\[
 V(t_1)-V'(t_1)^2/(4G)>0.16112499-0.25292244^2/(4\cdot0.0996569)>0.000649.
\]
For every row of \eqref{seven:margins} we have $C>0$ at
$R=0$ and $G>0$ with a positive lower bound in
\eqref{seven:square} on $0<R\le D$. This proves \eqref{eq:13-8}.

\step{9}{Maximize the sum over $n$ and $\theta$}
Insert \eqref{eq:13-6} and \eqref{eq:13-9} into
\eqref{eq:13-4}, using the bounds for $b_i$ in
Table~\ref{seven:nodes}. For $k=9$ include \eqref{eq:13-5}.
Each of the six terms estimated by \eqref{eq:13-9} contains
the factor $(n-1)a$. We use the tangent bounds
\begin{equation}\label{seven:tangents}
\begin{aligned}
 \log(n-1)&\le\log(13.25)+\frac{n-14.25}{13.25},\\
 \log u(\theta)&\le\log u(0.275)
     +(\theta-0.275)\frac{u(1)-u(0)}{u(0.275)}.
\end{aligned}
\end{equation}
Apply the second inequality to the three positive affine
functions $Z(0),Z(D),a^2$ of $\theta$, dividing by two for
$\log a$. The logarithm of the resulting bound for each of the six
terms $(n-1)ab_i W(a\tau_i)$ is affine in $n$ at fixed $\theta$
and affine in $\theta$ at fixed $n$. The exponential is
therefore convex in each variable separately. The contributions
from \eqref{eq:13-5} and \eqref{eq:13-6} are also separately
convex. Applying convexity first in $\theta$ and then in $n$
reduces the comparison to four corners.

The first two rows of \eqref{seven:corners} bound the sum
of the six terms obtained from \eqref{eq:13-9} and
\eqref{seven:tangents}. The last two include the endpoint
term and, for $k=9$, the first two nodes. All entries are
strict upper bounds before the quadrature error.
\begin{equation}\label{seven:corners}
 \begin{array}{c|c|cccc}
 & k\ \backslash\ (\theta,n)&(0,12)&(0,18)&(1,12)&(1,18)\\\hline
 \text{six nodes}&7&0.67078&0.71847&0.60437&0.63886\\
                 &9&0.41145&0.27733&0.33198&0.19696\\\hline
 \text{total}&7&0.989&0.989&0.987&0.964\\
             &9&0.951&0.796&0.955&0.963
 \end{array}
\end{equation}
By \eqref{eq:13-4} and \eqref{seven:corners},
$E+I<0.989+0.002=0.991$ for $k=7$ and $E+I<0.963$ for $k=9$.
\end{proof}

This completes the proof of Proposition~\ref{ov:finite}.
Proposition~\ref{p:mid} proves rows 1 and 2 of \eqref{ov:rules}
with $T=0.72a$. Section~\ref{sec:seven} proves rows 3 and 4
with $T=0.71a$ and $T=0.76a$, respectively, and cancellation
at the third node. Section~\ref{subsec:10-2} proves rows 5--7
with $T=a$ and cancellation at the first node.

\section{Proof of Proposition~\ref{ov:inner}}\label{sec:inner}
\begin{proof}[Proof of Proposition~\ref{ov:inner}]
Assume \eqref{ov:contrary}, $n\ge19$ and $0<a\le1$.
We estimate $E$ and $I$ separately, keeping track of
$\sqrt{n-1}\,\Re\mu$ in both bounds. For large values of
$\sqrt{n-1}\,\Re\mu$ the resulting improvement in the estimate
of $I$ compensates for the increase in the bound for $E$.

\step{1}{Rescale the integral}
Set
\[
 \rho=\frac{a\sqrt{n-1}}2,\qquad
 \eta=\sqrt{n-1}\,\Re\mu,\qquad \gamma=\frac{n-1}{n}.
\]
Then $n|\mu|^2\ge\eta^2/\gamma$ and
$n(a^2-2a\Re\mu)=4\rho(\rho-\eta)/\gamma$.
Since $|1-a\mu|\le1$ by \eqref{ov:budget}, we have
$\Re\mu\ge0$. Proposition~\ref{p:strong} and the first line
of \eqref{eq:7-1} give
\begin{equation}\label{eq:14-1}
\eta\ge0,\quad |\mu|<1/2,\quad \rho^2\le (n-1)/4,\qquad
 \eta\ge1\ \Longrightarrow\ \eta<\rho-g/\rho,\quad g=0.592.
\end{equation}
Indeed, $\eta\ge1$ implies $n|\mu|^2\ge1$, so
$\rho(\rho-\eta)>2.5\gamma/4\ge2.5\cdot18/76>g$.
In particular $\eta\le1$ for $\rho\le1.4$, since
$1.4-g/1.4<1$.

Take $\kappa=t_0$ and put
\[
y=0.33a,\quad T=0.67a,\quad t=\tanh y,\quad \lambda=1-t^2,\quad
 t_0=0.8/\sqrt{n-1},\quad K=1-t_0T.
\]
Since $|q_j|<1$ and $0<t_0<1$, we have
\[
 |1-t_0q_j|^2-|q_j-t_0|^2=(1-t_0^2)(1-|q_j|^2)>0.
\]
Thus every coefficient $q_j(q_j-t_0)/(1-t_0q_j)$ in
\eqref{ov:cancel} has modulus at most one. Substituting
$x=\sqrt{n-1}\,s$ in the integral of $F'(s)$ and using
\eqref{ov:F} and \eqref{ov:EI} gives
\begin{equation}\label{eq:14-2}
\begin{aligned}
 E&=\frac{1}{|p'(a)|}|Kp'(y)-\Lambda p(y)|,\\
 I&\le\int_0^{1.34\rho}|x-0.8|
 \left(\frac{1}{n-1}\sum_{j=1}^{n-1}
 \left|H_j\left(\frac{x}{\sqrt{n-1}}\right)\right|\right)\,dx .
\end{aligned}
\end{equation}

\step{2}{Bound the endpoint term}
We shall prove
\begin{equation}\label{eq:14-3}
 E\le b_\rho\exp\bigl(-L\rho(\rho-\eta)\bigr),\qquad
 b_\rho=\begin{cases}0.52,&\rho<1,\\0.42,&\rho\ge1,\end{cases}
 \quad L=\begin{cases}0.636,&\eta\le\rho,\\0.697,&\eta>\rho.\end{cases}
\end{equation}
Since $\tanh y/y$ decreases, $0.318a\le t\le0.33a$ and $t<0.32$.
Equation \eqref{eq:6-2} gives
$\log\cosh y\le(y/2+y^3/12)t<0.17at$. Hence
\begin{equation}\label{inner:exponent}
 n\bigl(\log\cosh y-t(T-\Re\mu)\bigr)
 \le-\frac{2t}{a\gamma}\rho(\rho-\eta)
 \le-L\rho(\rho-\eta).
\end{equation}
For the second inequality we used $0.636\le2t/(a\gamma)\le0.697$
and chose the endpoint according to the sign of $\rho-\eta$.

Apply Lemma~\ref{lem:joint} with $\alpha=1$ and $k=K$.
For $t\ge1/4$ the left side of \eqref{eq:6-4} is at most
$0.409N(2.5)<18/19$. For $t<1/4$ it is at most
$(0.25+1/17)N(3)<18/19$. Choose the parameter $b$ of
\eqref{eq:6-5} to be $K(2t-\lambda(T-\mu))-\Lambda/n$.
By \eqref{eq:lambda},
$|\Lambda/n-t_0/n-\gamma\mu|\le\gamma t_0$.
With $\delta=0$, the modulus of the constant in
\eqref{eq:6-5} is therefore at most
\begin{equation}\label{inner:B}
 B=|D-G\mu|+\gamma t_0,\qquad
 D=K(2t-\lambda T)-t_0/n,\qquad G=\gamma-K\lambda.
\end{equation}
Using $D_n$ for the maximum in \eqref{eq:6-5} with $\delta=0$,
we obtain from \eqref{inner:exponent} and \eqref{inner:B}
\begin{equation}\label{inner:Dn}
 E\le D_n(K,B)\exp\bigl(-L\rho(\rho-\eta)\bigr).
\end{equation}

We claim that
\begin{equation}\label{inner:constants}
K>0.873,\qquad -0.012<D<0.037,\qquad -1/n\le G<0.164,\qquad B<0.274.
\end{equation}
The series for $y=\operatorname{artanh}t$ gives
$t^3/3\le y-t\le t^3/(3\lambda)$. Substituting in
$2t-\lambda T=-0.01a+0.67at^2-2(y-t)$ and using
$0.318a\le t\le0.33a$ and $\lambda>1-0.32^2$, we get
\[
-0.002\le -0.01a+0.04a^3\le2t-\lambda T\le(-0.01+0.458t^2)a<0.037.
\]
Also $K\ge1-0.536/\sqrt{18}>0.873$, $t_0/n<0.01$ and
$\gamma t_0<0.179$, which give the bounds for $K,D$.
For $G$ use
\[
 -1/n\le G=t^2+t_0T(1-t^2)-1/n
 \le0.32^2+\frac{0.536(1-0.32^2)}{\sqrt{n-1}}-\frac1n.
\]
The right side decreases for $n\ge19$, since
$n^2/(n-1)^{3/2}$ increases there and
$0.536(1-0.32^2)19^2>2\cdot18^{3/2}$.
Its value at $n=19$ is below $0.164$.
If $DG\ge0$, then $\Re\mu\ge0$ and \eqref{eq:14-1} give
$|D-G\mu|\le\sqrt{0.037^2+0.082^2}$. If $DG<0$, the bound
is $\max\{0.012+0.082,0.037+1/38\}$. Adding $\gamma t_0$
proves the bound for $B$ in \eqref{inner:constants}.

The maximum $D_n(K,B)$ is nondecreasing in $K,B$ and
nonincreasing in $n$. Since
\[
 D_{19}(1,0.274)<0.52,\qquad D_{32}(1,0.274)<0.42,
\]
\eqref{inner:Dn} proves \eqref{eq:14-3} except when
$19\le n\le31$ and $\rho\ge1$.

\step{3}{Retain the contribution of the zero $a$}
In the remaining range $a\ge2/\sqrt{30}>0.35$.
We may take $\delta=1$ in Lemma~\ref{lem:joint} because
$a\le1$ and the cutoff is at least one. By \eqref{mod:Phi} put
\[
 \Phi_a=a-1-\log T+\log\cosh y-tT,\qquad
 g_a=1/T-\lambda T+2t>0,\qquad
 \Psi=\Phi_a-(g_a-0.13)/17.
\]
By \eqref{inner:B} and \eqref{inner:constants}, the expression
to be maximized in \eqref{eq:6-5} is at most
\[
 \mathrm e^{-\xi}\left(0.274+0.13K
                 +\frac K n(g_a-0.13+17\xi)\right).
\]
On the real line the maximum occurs at
$\xi=1-n(0.274/K+0.13)/17-(g_a-0.13)/17$.
Multiplying by $\mathrm e^{-\Phi_a}$ and using
\eqref{inner:exponent}, we find that the coefficient
of $\exp(-L\rho(\rho-\eta))$ in the bound for $E$ is at most
\begin{equation}\label{inner:retained}
\mathrm{e}^{-\Psi}\frac{17K}n\exp\left(\frac n{17}\left(\frac{0.274}K+0.13\right)-1\right)
 = \mathrm{e}^{-\Psi}D_n(K,0.274),
\end{equation}
since $31(0.274/0.873+0.13)<17$.

At fixed $n$ the expression in \eqref{inner:retained} increases
with $a$. Indeed,
$g_a'=-1/(0.67a^2)+\lambda(0.4422at-0.01)$, and
$0.4422at>0.01$ for $a\ge0.35$. Hence
\[
\Psi'\le 1-1/a-0.34t-0.2211a\lambda+1/(17\cdot0.67a^2)
 \le 1-1/a-0.3a+0.088/a^2<-0.2.
\]
The function $1-1/a-0.3a+0.088/a^2$ increases on $[0.35,1]$
because $0.3a^2+0.176/a<1$, and its value at $1$ is $-0.212$.
Thus $-\Psi'>0.2$ compensates for $|K'|/K<0.146$ in the
logarithmic derivative of \eqref{inner:retained}. The term
involving $1/K$ is increasing as well. At $a=1$,
$\Psi>0.158$ and $K<0.903$ for $19\le n\le31$, so
\[
 \mathrm e^{-\Psi}D_n(K,0.274)
 \le\mathrm e^{-0.158}D_{19}(0.903,0.274)<0.42.
\]
This completes the proof of \eqref{eq:14-3}.

\step{4}{Estimate the mean of the products}
Set $c=0.374$, $d=0.336$ and $v=x\min\{x,2\rho-x\}$.
At $s=x/\sqrt{n-1}$ the quantity $w^2$ in Lemma~\ref{lem:one}
equals $v/(n-1)$. Applying \eqref{fac:mean} and
$\log\cosh z\le z^2/2$ gives
\begin{equation}\label{eq:14-4}
\begin{aligned}
 \log\left(\frac{1}{n-1}\sum_{j=1}^{n-1}
 \left|H_j\left(\frac{x}{\sqrt{n-1}}\right)\right|\right)
 &\le -0.43\frac{n-2}{n-1}v+\frac{0.573 x^2}{n-1}\\
 &\le -cv+(0.573/18)(x^2-v).
\end{aligned}
\end{equation}
Here $1.07^2/2<0.573$ and
$0.43-(0.43+0.573)/18>c$.
On $0\le x\le1.34\rho$ we have $v\ge33x^2/67$,
so the right side of \eqref{eq:14-4} is nonpositive.

If $\rho\le1$, then $\eta\le1$ by \eqref{eq:14-1}.
The exponent in \eqref{eq:14-3} is at most
$0.697\rho(1-\rho)$. On $[0,1/4]$ the chord of the exponential
gives $\mathrm e^{0.697z}\le1+0.77z$. By \eqref{eq:14-3},
\eqref{eq:14-2} and \eqref{eq:14-4},
\[
\begin{aligned}
 E&\le0.52\bigl(1+0.77\rho(1-\rho)\bigr),\\
 I&\le\int_0^{1.34\rho}|x-0.8|\dd x
 \le\frac{0.8^2+(1.34\rho-0.8)_+^2}{2}
 \le\frac{0.8^2+0.54^2\rho^2}{2}.
\end{aligned}
\]
This proves \eqref{ov:innerEI}.

\step{5}{Estimate the integral beyond $x=\rho$}
For $\rho\ge1$ we claim that
\begin{equation}\label{inner:f}
\begin{aligned}
 I&\le f(\rho):=\int_0^\rho|x-0.8|\mathrm e^{-cx^2}\dd x
                     +P_0(\rho)\mathrm e^{-d\rho^2},\\
 P_0(\rho)&=0.3978\rho^2-0.272\rho.
\end{aligned}
\end{equation}
On $[0,\rho]$ we have $v=x^2$, so the bound for the first
integral follows from \eqref{eq:14-4}. On $[\rho,1.34\rho]$
put $x=\rho(1+0.34z)$. The weight $(x-0.8)\dd x$ becomes
\[
 P_0(\rho)\bigl(1+u(z-1/2)\bigr)\dd z,\qquad
 u=\frac{0.34\rho}{1.17\rho-0.8}\in(0,1),\qquad 0\le z\le1.
\]
Now $v=\rho^2(1-0.34^2z^2)$. Adding $d\rho^2$ to the first
upper bound in \eqref{eq:14-4} gives
\[
 \rho^2[d-0.43(1-0.34^2 z^2)]+
 \frac{\rho^2}{n-1}[0.43(1-0.34^2 z^2)+0.573(1+0.34z)^2].
\]
The first bracket is negative and the second is positive.
Put $W=\min\{\rho^2,4.5\}$. Since $\rho^2/(n-1)\le W/18$
by \eqref{eq:14-1}, the sum is at most
\[
 W(-0.038+V(z)),\qquad V(z)=0.022z+0.051z^2.
\]
Consequently the part of \eqref{eq:14-2} over $[\rho,1.34\rho]$
is at most
\begin{equation}\label{inner:tail}
 P_0(\rho)\exp\bigl(-d\rho^2-0.038W+L(W)\bigr),\qquad
 L(t)=\log\int_0^1\mathrm e^{tV(z)}\bigl(1+u(z-1/2)\bigr)\dd z.
\end{equation}
We have $L(0)=0$. Differentiating twice shows that $L''(t)$ is
the variance of $V$ under the probability density proportional
to $\mathrm e^{tV(z)}(1+u(z-1/2))$. Since $0\le V\le0.073$,
the mean square deviation from $0.073/2$ is at most
$0.073^2/4$, so $L''(t)\le0.073^2/4$. Direct integration gives
\[
 \int_0^1 z\bigl(1+u(z-1/2)\bigr)\,dz\le\frac7{12},\qquad
 \int_0^1 z^2\bigl(1+u(z-1/2)\bigr)\,dz\le\frac5{12}.
\]
Taylor's formula at zero now gives
\[
 \frac{L(W)}{W}\le L'(0)+\frac{W\cdot0.073^2}{8}
 \le 0.022\cdot\frac7{12}+0.051\cdot\frac5{12}
      +\frac{4.5\cdot0.073^2}{8}<0.038.
\]
Thus \eqref{inner:tail} is at most $P_0(\rho)\mathrm e^{-d\rho^2}$,
which proves \eqref{inner:f}.

\step{6}{Use the real part of the mean on the initial interval}
Suppose $\eta\ge1$. For $0\le x\le\min\{\rho,1.58\}$ apply
Lemma~\ref{lem:perm} to the matrix with one column of ones and
$n-2$ identical columns with entries
$|1-xq_j/\sqrt{n-1}|$. Each omitted index occurs $(n-2)!$
times in the permanent. Hence
\begin{equation}\label{inner:permanent}
\begin{aligned}
 \frac{1}{n-1}\sum_{j=1}^{n-1}
 \left|H_j\left(\frac{x}{\sqrt{n-1}}\right)\right|
 &\le\left(\frac{1}{n-1}\sum_{j=1}^{n-1}
 \left|1-\frac{xq_j}{\sqrt{n-1}}\right|^2\right)^{(n-2)/2}\\
 &\le\mathrm{e}^{-0.944x(\eta-x/2)}.
\end{aligned}
\end{equation}
For the second inequality the mean square is at most
$1-2x(\eta-x/2)/(n-1)$ by $|q_j|<1$.
Use $1-r\le\mathrm e^{-r}$, $\eta-x/2>0$ and
$(n-2)/(n-1)>0.944$.

Replacing the bound $\mathrm e^{-cx^2}$ in \eqref{inner:f}
by \eqref{inner:permanent} on the initial interval gives
\begin{equation}\label{inner:S}
\begin{aligned}
 I&\le f(\rho)-S(\eta),\\
 S(\eta)&=\int_0^{1.58}|x-0.8|
   \left(\mathrm e^{-cx^2}-\mathrm e^{-0.944x(\eta-x/2)}\right)\dd x.
\end{aligned}
\end{equation}
To justify the fixed upper limit when $\rho<1.58$, note that
\eqref{eq:14-1} gives
$\eta/\rho<1-g/1.58^2<0.846/0.944$.
For $x\ge\rho$ it follows that $0.944\eta\le(c+0.472)x$.
The integrand in $S$ is therefore nonpositive on $[\rho,1.58]$.
Extending the integral to $1.58$ can only increase the upper
bound $f(\rho)-S(\eta)$.

\step{7}{Compute the two values needed for a chord of $S$}
For $j\ge0$, $b\in\mathbb R$ and $l\ge0.8$, write
\begin{equation}\label{inner:moment}
\begin{aligned}
 M_j(b,l)&=\int_0^l|x-0.8|(x-b)^{2j}\dd x
          =J(l)+J(0)-2J(0.8),\\
 J(x)&=\frac{(x-b)^{2j+2}}{2j+2}
          +(b-0.8)\frac{(x-b)^{2j+1}}{2j+1}.
\end{aligned}
\end{equation}
The formula follows by splitting the integral at $0.8$.
The degree-seven Taylor polynomial of $\mathrm e^{-v}$ is
a lower bound for $v\ge0$, so the first integral in
\eqref{inner:S} is at least
\[
 \sum_{j=0}^7\frac{(-c)^j M_j(0,1.58)}{j!}>0.46682.
\]
For the integral being subtracted, use
$\mathrm e^{-0.944x(\eta-x/2)}
=\mathrm e^{-0.472\eta^2}\mathrm e^{0.472(x-\eta)^2}$.
For $\eta=1,1.674$ and $0\le x\le1.58$ we have
$(x-\eta)^2\le\eta^2$. Starting with the term of degree five,
successive terms of the exponential series have ratio at most
$0.472\eta^2/6<1$. Thus an upper bound is
\[
 \mathrm e^{-0.472\eta^2}\left(
  \sum_{j=0}^{4}\frac{0.472^j M_j(\eta,1.58)}{j!}
  +\frac{0.472^5 M_5(\eta,1.58)}{5!(1-0.472\eta^2/6)}\right).
\]
Evaluation by \eqref{inner:moment} gives upper bounds $0.46618$
at $\eta=1$ and $0.31479$ at $\eta=1.674$. Consequently
\begin{equation}\label{inner:Svalues}
 S(1)>0.0006,\qquad S(1.674)>0.1518.
\end{equation}
The function $S$ is increasing and concave in $\eta$ by
\eqref{inner:S}. Its chord and \eqref{inner:Svalues} give
\begin{equation}\label{eq:14-5}
S(\eta)\ge 0.225(\eta-1)\quad(1\le \eta\le1.674).
\end{equation}

\step{8}{Reduce the comparison to three functions of $\rho$}
For $\rho\ge1$ put
\begin{equation}\label{inner:comparisons}
\begin{aligned}
 \mathcal F(\rho)&=f(\rho)+0.42\mathrm e^{-0.636\rho(\rho-1)},\\
 Z(\rho)&=f(\rho)+0.42\mathrm e^{-0.636g}-0.225(\rho-1-g/\rho).
\end{aligned}
\end{equation}
We will prove
\begin{equation}\label{eq:14-6}
f<0.925,\qquad \mathcal F<0.999,\qquad Z<0.999.
\end{equation}
For $\rho>1$ and $\eta\le1$, \eqref{eq:14-3} and
\eqref{inner:f} give $E+I\le\mathcal F(\rho)$.
If $1\le\eta\le1.674$, then $\eta<\rho-g/\rho$ by
\eqref{eq:14-1}. Equations \eqref{eq:14-3}, \eqref{inner:S}
and \eqref{eq:14-5} yield
\[
 E+I\le f(\rho)+0.42\mathrm e^{-0.636\rho(\rho-\eta)}
                           -0.225(\eta-1).
\]
The right side is convex in $\eta$ on $[1,\rho-g/\rho]$.
Its endpoint values are $\mathcal F(\rho)$ and $Z(\rho)$.
Only the comparison function is evaluated on the larger
interval. The chord estimate \eqref{eq:14-5} is used solely
at $\eta\le1.674$.

If $\eta\ge1.674$, then $n|\mu|^2\ge\eta^2>2.8$.
The second line of \eqref{eq:7-1} gives
$\rho(\rho-\eta)>4.4\cdot18/76>1.04$.
By monotonicity of $S$, \eqref{inner:Svalues} and
\eqref{eq:14-3}, the first bound in \eqref{eq:14-6} implies
\[
 E+I<0.925+0.42\mathrm e^{-0.636\cdot1.04}-0.1518<0.999.
\]
It remains to establish \eqref{eq:14-6}.

\step{9}{Bound the three maxima}
For $U=f,\mathcal F,Z$, let $V(\rho)=\mathrm e^{d\rho^2}U'(\rho)$.
We show that $V$ is strictly concave for $\rho\ge1$.
For $U=f$ write $V=V_0$ and $\delta=c-d$. Differentiating
\eqref{inner:f} gives
\begin{equation}\label{inner:concavity}
\begin{aligned}
 V_0&=(\rho-0.8)\mathrm e^{-\delta\rho^2}+P_0'-2d\rho P_0,\\
 V_0''&\le0.056\rho+4d\cdot0.272-12d\cdot0.3978\rho.
\end{aligned}
\end{equation}
Indeed, the second derivative of $(\rho-0.8)\mathrm e^{-\delta\rho^2}$
is at most $4\delta^2\rho^3\mathrm e^{-\delta\rho^2}
\le4\delta\rho/\mathrm e<0.056\rho$.
For $U=Z$, subtract $0.225(1+g/\rho^2)\mathrm e^{d\rho^2}$
from $V_0$. The subtracted function is convex because it is a
sum of two log-convex functions.
For $U=\mathcal F$ set $x=2\rho-1$ and $u=0.60\rho-0.636$.
By \eqref{inner:comparisons},
\[
\begin{aligned}
 V&=V_0-0.636\cdot0.42x \mathrm{e}^{-0.30\rho^2+0.636\rho},\\
 V''-V_0''&=0.636\cdot0.42\mathrm{e}^{-0.30\rho^2+0.636\rho}(4u+0.60x-xu^2)
 \le 0.38(3.6\rho-3.144),
\end{aligned}
\]
where $4u+0.60x=3.6\rho-3.144>0$ and completing the square
gives $0.636\cdot0.42\mathrm e^{-0.30\rho^2+0.636\rho}<0.38$.
Adding $0.38(3.6\rho-3.144)$ to the upper bound in
\eqref{inner:concavity} still gives a negative number.

For the numerical comparisons, use the degree-eight upper
Taylor bound for $\mathrm e^{-v}$, $v\ge0$, in \eqref{inner:f}.
Thus
\[
 f(r)\le\sum_{j=0}^{8}\frac{(-c)^jM_j(0,r)}{j!}
                      +P_0(r)\mathrm e^{-dr^2}.
\]
Using \eqref{inner:moment}, \eqref{inner:comparisons} and
Section~\ref{bounds} gives the bounds in \eqref{inner:values}.
The third column gives lower bounds and the last two columns
give upper bounds.
\begin{equation}\label{inner:values}
\begin{array}{c|c|c|c|r|c}
 U&r&V(1)&V(r)& V'(r)& U(r)\\\hline
 f&2.50&0.63&(0.023,0.024)&-2.76&0.9218\\
 \mathcal F&1.97&0.25&(0.112,0.113)&-1.00&0.9809\\
 Z&1.97&0.13&(0.015,0.016)&-2.02&0.9939
\end{array}
\end{equation}
By concavity and \eqref{inner:values}, $V$ is positive on
$[1,r]$, so $U$ increases there. For $\rho\ge r$ the tangent
at $r$ gives $V(\rho)\le0.12-0.9(\rho-r)$. Hence
\[
 U(\rho)-U(r)\le\mathrm e^{-dr^2}
     \int_0^\infty(0.12-0.9x)_+\dd x
 =\mathrm e^{-dr^2}\frac{0.12^2}{1.8}<0.003.
\]
Adding $0.003$ to the last column of \eqref{inner:values}
proves \eqref{eq:14-6}. Step~8 now gives $E+I<0.999$ for
$\rho>1$, and Step~4 proves \eqref{ov:innerEI} for $\rho\le1$.
\end{proof}

\section{Proof of Proposition~\ref{ov:middle}}\label{sec:middle}
\begin{proof}[Proof of Proposition~\ref{ov:middle}]
Assume \eqref{ov:contrary}, $n\ge19$, $1\le a\le5/2$ and
the two bounds on $\mu$ in Proposition~\ref{ov:middle}.
We keep $\Re\mu$ fixed until we have added the estimates for
$E$ and $I$. On each interval in \eqref{ov:endpoints} the
sum of the two bounds will be convex in $\Re\mu$.

\step{1}{Choose the parameters}
By the hypotheses, \eqref{ov:budget} and \eqref{ov:positive},
\begin{equation}\label{eq:15-1}
\frac{1}{n-1}\sum_{j=1}^{n-1}|\zeta_j|\le1,\qquad 0\le \Re\mu\le|\mu|<0.5,\qquad \Re\mu<a/2-2.2/(na).
\end{equation}
Fix a row of Table~\ref{middle:rows} with $A\le a\le D$ and
use the indicated scale $\alpha$. The last two columns give
strict upper bounds for the right side of \eqref{eq:15-11}
on the two intervals for $\Re\mu$. We shall verify the entries
in Step~8.

\begin{table}[htbp]
\centering\small
\caption{Scales and upper bounds for $E+I$ in the two ranges of $\Re\mu$.}
\label{middle:rows}
\begin{tabular}{@{}ccccc@{}}\toprule
$A$ & $D$ & $\alpha$ & $0\le \Re\mu\le 0.35$ & $0.35\le \Re\mu\le 0.5$\\\midrule
1 & 1.12 & 1 & 0.997 & 0.999\\
1.12 & 1.25 & 0.94 & 0.962 & 0.9995\\
1.25 & 1.5 & 0.94 & 0.960 & 0.999\\
1.5 & 2 & 0.80 & 0.966 & 0.976\\
2 & 2.5 & 0.70 & 0.995 & 0.910\\\bottomrule\end{tabular}
\end{table}

Let $\ell$ be the length of the initial interval in the scaled
variable $x$ on which we use a bound involving $\Re\mu$.
For the two columns choose
\begin{equation}\label{middle:intervals}
 (\ell,V)=
 \begin{cases}
 (0.95,\min\{D,1.35\}),&0\le\Re\mu\le0.35,\\
 (1.57,\min\{D,1.5\}),&0.35\le\Re\mu\le0.5.
 \end{cases}
\end{equation}
At $\Re\mu=0.35$ we evaluate each column with its own parameters.
Set $s=0.33$ and take $c=0.43$ in rows 1--4 and $c=0.405$
in row~5. When $a=2$ the stronger bound with $c=0.43$ implies
the one with $c=0.405$ as well.
For one critical point write $R=|\zeta|$, $q=1/(a-\zeta)$,
$w=|q|^2$ and $h=\R q$. A subscript $j$ denotes the choice
$\zeta=\zeta_j$. For $\tau=t/a\in[0,0.67]$, \eqref{ov:logfactor}
gives a common $k$ for all critical points such that
\begin{equation}\label{eq:15-2}
\log|1-tq|\le k(R-1)-G,\qquad
 G=ca\min(\tau^2,1/4),\qquad 0\le k<1.
\end{equation}
Take
\begin{equation}\label{middle:parameters}
y=sa,\quad T=a-y,\quad B=\sqrt{a/(n-1)},\quad \theta=0.68,\quad t_0=\theta B,
 \qquad \kappa=1/a.
\end{equation}
Substitute $t=Bx$ in \eqref{ov:cancel}. The identities
$q_j-1/a=\zeta_j q_j/a$ and $B^2=a/(n-1)$ give, by
\eqref{ov:F}, \eqref{ov:EI} and \eqref{eq:weight},
\begin{equation}\label{eq:15-3}
\begin{gathered}
 E=\frac{1}{|p'(a)|}|sp'(y)-\Lambda p(y)|,\\
 I\le \int_0^{T/B}|x-\theta|\,W(Bx)\,dx.
\end{gathered}
\end{equation}

\step{2}{Bound the weighted mean on the full segment}
Put
\begin{equation}\label{middle:J}
\begin{aligned}
 t_{\max}&=\theta\sqrt{D/18},\qquad
 J(\Re\mu)=\max\left\{\Re\mu,D\Re\mu-\frac{D-1}{D+1}\right\},\\
 C(\Re\mu)&=\frac{\exp(t_{\max}J(\Re\mu))}{1-t_{\max}^2}.
\end{aligned}
\end{equation}
We first prove
\begin{equation}\label{eq:15-4}
\frac{1}{n-1}\sum_{j=1}^{n-1}|\zeta_j| h_j\le a\Re\mu-\frac{a-1}{a+1}\le J(\Re\mu).
\end{equation}
The identity $2ah=1+(a^2-R^2)w$ gives
\[
 2a(R-a)h=R-a-(R-a)^2(R+a)w
        \le\frac{2a(R-a)}{R+a},
\]
where $w\ge1/(R+a)^2$. The function $(R-a)/(R+a)$ is
increasing and concave in $R$. Averaging over the critical points and applying
Jensen's inequality with \eqref{eq:15-1} gives
\[
 \frac1{n-1}\sum_{j=1}^{n-1}(R_j-a)h_j\le\frac{1-a}{1+a}.
\]
Since $\sum_jh_j=(n-1)\Re\mu$, we obtain the first inequality
in \eqref{eq:15-4}. The second follows by maximizing the convex
function $a\Re\mu-(a-1)/(a+1)$ at $a=1,D$.

Summing \eqref{eq:15-2} over $i\ne j$ and using
\eqref{eq:15-1} gives
$|H_j(t)|\le\exp(k(1-R_j)-(n-2)G)$. Also,
\begin{equation}\label{middle:weights}
 R\mathrm e^{k(1-R)}\le R^{1-k}\le k+(1-k)R,\qquad
 \frac{w}{|1-t_0q|}\le\frac1{1-t_0h}
 \le\frac{1+t_0h}{1-t_0^2}.
\end{equation}
For $R>0$ the first comparison follows from $1-R\le-\log R$
and the tangent to $R^{1-k}$ at $1$. At $R=0$ it holds by
continuity. For the second use $|1-t_0q|\ge1-t_0h>0$ and
$h^2\le w\le1$. By \eqref{eq:15-1} and \eqref{eq:15-4},
\[
 \frac1{n-1}\sum_{j=1}^{n-1}
 \bigl(k+(1-k)R_j\bigr)(1+t_0h_j)
 \le1+t_0 J(\Re\mu)\le\mathrm e^{t_{\max}J(\Re\mu)}.
\]
Substitution into \eqref{eq:weight} now gives
\begin{equation}\label{eq:15-5}
W(t)\le C(\Re\mu)\exp(-(n-2)G).
\end{equation}

\step{3}{Use $\Re\mu$ near the start of the segment}
To simplify formulas we write $J=J(\Re\mu)$ within this step.
Let
\begin{equation}\label{middle:b}
 \beta=\max\{0.5,J+t_{\max}\},\qquad
 b(\Re\mu)=\min_{r\in\{A,D\}}\sqrt{18r}\,(\Re\mu-\beta/18).
\end{equation}
For $0\le t=Bx\le1$ we claim that
\begin{equation}\label{eq:15-6}
W(Bx)\le C(\Re\mu)\exp(-b(\Re\mu)x+Vx^2/2).
\end{equation}
In fact,
$\log|1-tq|\le-th+t^2w/2$ follows from
$\log(1-2th+t^2w)\le-2th+t^2w$. Since $aw-h=w\R\zeta\le R$,
\eqref{eq:15-1} and \eqref{middle:intervals} give
\[
 \frac a{n-1}\sum_{j=1}^{n-1}w_j
 \le\min\{a,1+\Re\mu\}\le V.
\]
Thus $\sum_j(-th_j+t^2 w_j/2)\le-(n-1)t\Re\mu+Vx^2/2$.
To omit the $j$th summand we must add $th_j-t^2w_j/2$.
Using \eqref{middle:weights} in \eqref{eq:weight} yields
\begin{equation}\label{middle:omission}
 W(t)\le
 \frac{\exp(-(n-1)t\Re\mu+Vx^2/2)}{1-t_0^2}
 \frac1{n-1}\sum_{j=1}^{n-1}R_j(1+t_0h_j)
                    \exp(th_j-t^2w_j/2).
\end{equation}

For $0\le z\le1$, logarithmic differentiation gives
$\mathrm e^{z-z^2/2}\le1+z$ and
$\mathrm e^{-z-z^2/2}\le(1-z/2)^2$. Apply the first bound
when $h\ge0$ and the second when $h<0$, with $z=t|h|$.
Since $w\ge h^2$, we obtain
\begin{equation}\label{middle:single}
 (1+t_0h)\mathrm e^{th-t^2w/2}
 \le1+t_0h+t(h+t_0)+t^2(1-h)/8.
\end{equation}
Indeed, the cross term $tt_0h^2$ is at most $tt_0$. For $h<0$
the extra term is $t^2(1+t_0h)h^2/4\le t^2(1-h)/8$, since
$2h^2\le1-h$ on $[-1,0]$.
Multiply \eqref{middle:single} by $R$ and average. The coefficient
$t_0+t-t^2/8$ of $Rh$ is nonnegative, so \eqref{eq:15-4}
bounds the mean in \eqref{middle:omission} by
\[
 1+t_0J+t(J+t_0)+t^2(1-J)/8
 \le\exp(t_{\max}J+\beta t).
\]
Here $J\ge0$, $\beta\ge J+t_0$ and $\beta^2/2\ge1/8$,
so the terms through degree two of the exponential suffice.
Finally,
\[
 ((n-1)\Re\mu-\beta)B
 =\sqrt a\left(\sqrt{n-1}\,\Re\mu-\frac{\beta}{\sqrt{n-1}}\right)
 \ge b(\Re\mu).
\]
The expression increases with $n$. At $n=19$ its minimum over
$[A,D]$ occurs at one of the endpoints, with the choice depending
on the sign of $\Re\mu-\beta/18$. Substitution in
\eqref{middle:omission} proves \eqref{eq:15-6}.

\step{4}{Integrate the two bounds for $W$}
Put $L=\sqrt{a(n-1)}/2$ and $d=17c/18$.
By \eqref{middle:parameters}, $T/B=1.34L$, and by
\eqref{eq:15-2} we have
$(n-2)G\ge d\min\{x^2,L^2\}$. Splitting the integral of
$|x-\theta|\exp(-d\min\{x^2,L^2\})$ at $L>\theta$ gives
\begin{equation}\label{middle:f}
 f(L)=\int_0^L|x-\theta|\mathrm e^{-dx^2}\dd x
           +(0.3978L^2-0.34\theta L)\mathrm e^{-dL^2}.
\end{equation}
We use the bounds
\begin{equation}\label{eq:15-7}
 f(L)<U,\qquad U=
 \begin{cases}0.812,&\text{rows 1--4},\\0.842,&\text{row 5}.\end{cases}
\end{equation}
Differentiating \eqref{middle:f} gives
\[
 D_f(L):=\mathrm e^{dL^2}f'(L)
 =1.7956L-1.34\theta-2dL^2(0.3978L-0.34\theta).
\]
For both values of $d$, $D_f'(2)<-1$ and $D_f''(L)<0$ for
$L\ge2$. In rows 1--4 we have $L>2$ and $0<D_f(2.4)<0.014$.
Thus $f$ increases up to $2.4$, and beyond $2.4$ the increase
is at most $\int_0^\infty(0.014-r)_+\dd r=0.014^2/2$.
In row~5 we have $L\ge3$ and $D_f(3)<0$, so $f(L)\le f(3)$.

For the comparison on $[0,\ell]$ let $G_0=0.251$ for
$\ell=0.95$ and $G_0=0.4299$ for $\ell=1.57$. To check
the constants in \eqref{eq:15-7} and the lower bounds $G_0$,
we use, for $u\ge\theta$,
\begin{equation}\label{middle:moments}
 \int_0^u|x-\theta|x^j\dd x
 =\frac{u^{j+2}}{j+2}-\frac{\theta u^{j+1}}{j+1}
                   +\frac{2\theta^{j+2}}{(j+1)(j+2)}.
\end{equation}
Integrating the degree-twelve Taylor upper bound for
$\mathrm e^{-z}$ at $z=dx^2$ by \eqref{middle:moments}
gives $f(2.4)<0.81159$ in rows 1--4 and $f(3)<0.84132$
in row~5, proving \eqref{eq:15-7}.
For a common lower bound use $d\le17\cdot0.43/18$ and the
degree-five Taylor lower bound at $z=(17\cdot0.43/18)x^2$.
Equation \eqref{middle:moments} gives
\[
 \int_0^\ell |x-\theta|\mathrm e^{-dx^2}\dd x>
 \begin{cases}0.25120,&\ell=0.95,\\0.42995,&\ell=1.57.\end{cases}
\]

Since $\ell<L$ and $B\ell\le1.57\sqrt{2.5/18}<1$, we may
replace the bound \eqref{eq:15-5} on $[0,\ell]$ by
\eqref{eq:15-6}. Subtracting at least $G_0$ from
\eqref{middle:f} before adding the new integral gives
\begin{equation}\label{eq:15-8}
I\le C(\Re\mu)\left(U-G_0+\int_0^\ell |x-\theta|\mathrm{e}^{-b(\Re\mu)x+Vx^2/2}\,dx\right).
\end{equation}
The right side of \eqref{eq:15-8} is convex in $\Re\mu$ on
each interval in \eqref{middle:intervals}. Indeed, $J$ and
$\beta$ are convex by \eqref{middle:J} and \eqref{middle:b},
and $-b$ is a maximum of two convex functions. Multiplying
$C(\Re\mu)$ into the integral therefore gives an exponential
of a convex function for each $x\ge0$. The remaining term
$(U-G_0)C(\Re\mu)$ is convex since $U>G_0$.

\step{5}{A common form for the endpoint estimate}
Put $K=\alpha s$, $t_a=\tanh(Ka)$ and $\lambda_a=1-t_a^2$.
For the exponent and the contribution of the chosen zero $a$,
write
\begin{equation}\label{middle:exponent}
\begin{aligned}
 f_a(\Re\mu)&=\alpha-1-\log\alpha+\log\cosh(Ka)-\alpha t_a(T-\Re\mu),\\
 \Phi_a&=\alpha a-1-\log(\alpha T)+\log\cosh(Ka)-\alpha t_a T.
\end{aligned}
\end{equation}
By \eqref{eq:lambda},
\begin{equation}\label{eq:15-9}
 \left|\frac{\Lambda}{n}-\frac1{an}-\mathcal L\mu\right|\le\mathcal L t_0,
 \qquad \mathcal L=\frac{n-1}{n}\frac{1-t_0/a}{1-t_0^2}.
\end{equation}
We first show that $\Phi_a\ge\Phi_D$. In the variable
$x=\alpha a\le1.76$ the derivative of $\Phi_a$ is
\[
 1-1/x-0.34\tanh(sx)-s(1-s)x\operatorname{sech}^2(sx).
\]
It is negative for $x\le1$. On $[1,1.76]$ its derivative is
at least $1/1.76^2-0.3333\operatorname{sech}^2(s)>0$,
while its value at $1.76$ is still negative. Thus $\Phi_a$
decreases with $a$ in every row.

Our goal is an inequality of the form
\begin{equation}\label{eq:15-10}
E\le U_1\exp(n f_a(\Re\mu)-\Phi_D)+W_1.
\end{equation}
The constants $U_1,W_1$ will depend only on the row in
Table~\ref{middle:rows}. For all five rows we use
\begin{equation}\label{middle:T0}
 T_0=\frac{(1-t_{\max}/D)(0.5+t_{\max})}{1-t_{\max}^2},
 \qquad \mathcal L(0.5+t_0)\le(1-1/n)T_0.
\end{equation}
Indeed, $1-t_0/a\le1-t_0/D$, and $(1-x/D)(0.5+x)$ increases
on $[0,t_{\max}]$ because $D>0.5+2t_{\max}$.

\par\noindent\emph{Rows 3--5.}
Take
\begin{equation}\label{middle:late}
 U_1=T_0+(1/A-T_0)_+/19,\qquad W_1=s\exp(-18cA/4).
\end{equation}
By \eqref{eq:15-1}, \eqref{eq:15-9} and \eqref{middle:T0},
\[
 |\Lambda|/n\le T_0+(1/A-T_0)/n\le U_1.
\]
At $t=T$ we have $\tau=0.67$, so summing \eqref{eq:15-2}
over all critical points gives
$s|H(T)|\le s\exp(-(n-1)ca/4)\le W_1$.
For each of rows 3--5, Table~\ref{middle:rows} gives
\[
 \alpha sD<1,\qquad \alpha(1+sA)>1,\qquad
 \alpha\tanh(KD)N(D+1)<18/19.
\]
Thus \eqref{mod:condition} holds with $\xi=1$ and the first
cutoff in \eqref{mod:cutoff}. At the positive zero $a$
we have $\max\{a,y-1/\alpha\}=a$, so the difference
between the right and left sides of \eqref{eq:4-3} with
$h=\alpha$ is exactly $\Phi_a$ in \eqref{middle:exponent}.
Retaining the difference when summing \eqref{eq:4-3} in
the proof of \eqref{eq:6-1} gives
\[
 \frac{n|p(y)|}{|p'(a)|}\le\exp\bigl(nf_a(\Re\mu)-\Phi_a\bigr).
\]
Apply the triangle inequality in \eqref{eq:15-3} and use
$\Phi_a\ge\Phi_D$ to obtain \eqref{eq:15-10} with
\eqref{middle:late}.

\step{6}{Keep the cancellation in the first two rows}
For rows 1 and 2 we use Lemma~\ref{lem:joint} to estimate
$sp'(y)-\Lambda p(y)$ directly. Take $W_1=0$ and define
\begin{equation}\label{middle:BG}
 B_a=2t_a-\lambda_a\alpha T,\qquad
 D_a=K\frac{n-1}{n}B_a-\frac1{an(1-s)},\qquad
 G_a=\mathcal L-K\alpha\lambda_a.
\end{equation}
Here $t_A>1/4$, $KD<0.4$ and
$\alpha(t_D+\lambda_D/17)N(D+1/\alpha)<18/19$.
Since $t+(1-t^2)/17$ increases on $[0,1]$, \eqref{eq:6-4}
holds with cutoff $1$.
Take $k=s$, $z=Ka$ and $\delta=1$ in \eqref{eq:6-5}.
Then $g_a=1/(\alpha T)+B_a$ by \eqref{mod:Phi}.
With $b=K(B_a+\lambda_a\alpha\mu)-\Lambda/n$,
\eqref{eq:15-9} becomes
\[
 |b-Kg_a/n-D_a+G_a\mu|\le\mathcal L t_0.
\]
Consequently \eqref{eq:6-5} gives
\begin{equation}\label{middle:joint}
 E\le \mathrm e^{n f_a(\Re\mu)-\Phi_a}
 \max_{\xi\ge0}\mathrm e^{-\xi}\left(
 |D_a-G_a\mu|+\mathcal L t_0+0.13K+\frac{17K}n\xi\right).
\end{equation}

In both rows $B_A>0$, and the derivative of $B_a$ with respect
to $\alpha a$ equals
$\lambda_a(3s-1+2st_a(1-s)\alpha a)>0$.
Moreover,
\[
 \mathcal L\ge(18/19)(1-\theta/\sqrt{18A})
                >K\alpha\lambda_A\ge K\alpha\lambda_a,
\]
so $G_a>0$. By $|\mu|\le1/2$ and \eqref{middle:T0},
\[
 |D_a-G_a\mu|+\mathcal L t_0
 \le |D_a|+(1-1/n)T_0-K\alpha\lambda_D/2.
\]
For $D_a\ge0$ use $B_a\le B_D$ in \eqref{middle:BG}.
For $D_a<0$ use $B_a\ge B_A$ and $a\ge A$. We obtain
\[
 |D_a|+(1-1/n)T_0
 \le\max\left\{T_0+KB_D,\,
      (1-1/n)(T_0-KB_A)+\frac1{nA(1-s)}\right\}.
\]
The right side is convex in $1/n$ on $[0,1/19]$.
At $1/n=0$ the first entry is larger. At $1/n=1/19$ the
second exceeds the first by more than $0.020$ in row~1 and
$0.0079$ in row~2. We therefore take
\begin{equation}\label{middle:early}
 U_1=\frac{18(T_0-KB_A)+1/[A(1-s)]}{19}
   -K\alpha\lambda_D/2+0.13K,\qquad W_1=0.
\end{equation}
In each row $U_1>17K/19$. Thus
$\mathrm e^{-\xi}(U_1+17K\xi/n)$ is maximal at $\xi=0$.
Equation \eqref{middle:joint} and $\Phi_a\ge\Phi_D$ prove
\eqref{eq:15-10} with \eqref{middle:early}.

\step{7}{Eliminate $a$ and $n$ from the exponent}
At fixed $\Re\mu$, \eqref{middle:exponent} gives
\[
 \frac{\partial f_a(\Re\mu)}{\partial a}
 =\alpha(2s-1)\tanh(Ka)
 -\alpha K((1-s)a-\Re\mu)\operatorname{sech}^2(Ka)<0,
\]
since $s=0.33$, $a\ge1$ and $\Re\mu\le0.5$.
The function $f_A$ increases with $\Re\mu$ and
$f_A(0.5)<0$ in every row by Table~\ref{middle:rows}.
It follows that
\begin{equation}\label{middle:basic}
 nf_a(\Re\mu)\le19f_A(\Re\mu).
\end{equation}
For rows 1 and 2 we also claim that
\begin{equation}\label{middle:strong}
 nf_a(\Re\mu)\le -2.2(1-\lambda)\alpha\,t_D/D,\qquad
 \lambda=\begin{cases}0,&\text{row 1},\\0.15,&\text{row 2}.\end{cases}
\end{equation}
The number $\lambda$ here is a weight, distinct from
$\lambda_a=1-t_a^2$. By \eqref{eq:6-2} and
$1.5s-0.5+s^3(\alpha D)^2/12<0$ in both rows,
\[
 f_a(\Re\mu)\le\alpha-1-\log\alpha-\alpha t_a(a/2-\Re\mu).
\]
Taking a weighted average of $\Re\mu\le1/2$ and the last
inequality in \eqref{eq:15-1} gives
\[
 a/2-\Re\mu\ge\lambda(a-1)/2+(1-\lambda)\frac{2.2}{na}.
\]
In each row $\alpha-1-\log\alpha\le\lambda\alpha t_A(A-1)/2$.
Substitution and $t_a/a\ge t_D/D$ prove \eqref{middle:strong}.

When $\ell=1.57$ in rows 1 and 2, let $g_0(\Re\mu)$ be the
arithmetic mean of the right sides of \eqref{middle:basic}
and \eqref{middle:strong}. In all other cases put
$g_0(\Re\mu)=19f_A(\Re\mu)$. With
$H_*(x)=\exp(-b(\Re\mu)x+Vx^2/2)$,
\eqref{eq:15-8} and \eqref{eq:15-10} now give
\begin{equation}\label{eq:15-11}
\begin{aligned}
 E+I\le{}&C(\Re\mu)\left(U-G_0+
                 \int_0^\ell |x-\theta|H_*(x)\dd x\right)\\
          &+U_1\mathrm e^{g_0(\Re\mu)-\Phi_D}+W_1.
\end{aligned}
\end{equation}
For each row, the first term is convex in $\Re\mu$ by Step~4,
and the exponential in the second term has an affine exponent.
On each interval in \eqref{middle:intervals}, let $g(\Re\mu)$
be the maximum of the five right sides of \eqref{eq:15-11}.
The maximum of finitely many convex functions is convex.
Since one of the five rows contains $a$, we have $E+I\le g(\Re\mu)$.

\step{8}{Evaluate the bounds at the endpoints}
We use the following upper bound for the integral in
\eqref{eq:15-11}.
\begin{equation}\label{middle:cubic}
 \int_0^\ell |x-\theta|H_*(x)\dd x\le
 \sum_{u\in\{0,\ell\}}\frac{(u-\theta)^2}{72}
 \left[9H_*(u)+25H_*\left(\frac{3u+2\theta}5\right)+2H_*(\theta)\right].
\end{equation}
On the segment from $u$ to $\theta$, let $P$ be the cubic
which agrees with $H_*$ at both endpoints and matches its
value and derivative at $r=(3u+2\theta)/5$. Since
\[
 \frac{H_*^{(4)}(x)}{H_*(x)}
 =(Vx-b(\Re\mu))^4+6V(Vx-b(\Re\mu))^2+3V^2>0,
\]
we have $H_*(x)\le P(x)$ on the segment. Indeed, the
interpolation error is
$H_*^{(4)}(\xi)(x-u)(x-\theta)(x-r)^2/4!$ for some $\xi$
on the segment, by four applications of Rolle's theorem.
Under $x=u+(\theta-u)y$ the weight becomes
$(u-\theta)^2(1-y)\dd y$ after orienting the integral from
$0$ to $1$. For $0\le j\le3$ we have
\[
 \frac{9\cdot0^j+25(2/5)^j+2}{72}
 =\frac1{(j+1)(j+2)}\qquad(0\le j\le3,\ 0^0=1),
\]
Thus integration of the cubic uses only the values at
$y=0,2/5,1$. Summing the two integrals proves \eqref{middle:cubic}.

In \eqref{middle:values} each pair gives strict upper bounds
for the integral term in \eqref{eq:15-11}, including $C(\Re\mu)$
and $U-G_0$, and the endpoint term, including $W_1$, respectively.
Both entries are multiplied by $10^5$. We use \eqref{middle:cubic}
for the integral and \eqref{middle:early} or \eqref{middle:late}
for the coefficients, evaluating exponentials as in
Section~\ref{bounds}.
\begin{equation}\label{middle:values}
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\ell=0.95}&\multicolumn{2}{c}{\ell=1.57}\\
 A&\Re\mu=0&\Re\mu=0.35&\Re\mu=0.35&\Re\mu=0.5\\\hline
 1&(89754,2024)&(82825,16830)&(80826,18840)&(70192,29662)\\
 1.12&(90611,1614)&(83136,13021)&(81364,18567)&(70313,29046)\\
 1.25&(91745,3843)&(83905,12040)&(84651,12040)&(72415,27424)\\
 1.5&(93272,3050)&(85566,10988)&(82957,10988)&(74080,23464)\\
 2&(98015,1460)&(91832,5322)&(84435,5322)&(79531,11414)
\end{array}
\end{equation}
The largest sum occurs at $A=1.12$, $D=1.25$,
$\ell=1.57$ and $\Re\mu=0.35$. Equations \eqref{middle:intervals},
\eqref{middle:b} and \eqref{middle:J} give $V=1.25$,
$1.4394914<b(\Re\mu)<1.4394916$ and $C(\Re\mu)<1.100051$.
We also have $U_1<0.541855$, $\Phi_D>0.196747$ and
$g_0(\Re\mu)<-0.8743234$. At the five arguments
$0,0.272,0.68,1.214,1.57$, the weighted sum in
\eqref{middle:cubic} is below $0.357536$. Hence
\[
\begin{aligned}
 I&<1.100051(0.812-0.4299+0.357536)<0.81364,\\
 E&<0.541855\exp(-0.8743234-0.196747)<0.18567.
\end{aligned}
\]
The sum is below $0.99931$. Adding the two entries of each
pair in \eqref{middle:values} and taking the largest sum in
each column gives the following bounds for $g$.
\[
 \begin{array}{c|cc}
  \text{Interval}&\text{Left endpoint}&\text{Right endpoint}\\\hline
  [0,0.35]&0.99475<0.995&0.99655<0.997\\
  {[0.35,0.5]}&0.99931<0.9995&0.99854<0.999
 \end{array}
\]
By convexity of $g$ on each interval, the endpoint comparisons
establish \eqref{ov:endpoints}.
\end{proof}

\section{The Hausdorff distance}\label{sec:hausdorff}
\begin{cor}
The Hausdorff distance between the zero sets of $p$ and $p'$ is at most
$\sigma_1(p)$. Equality holds for $p(z)=z^n-1$.
\end{cor}
\begin{proof}
By Theorem~\ref{thm:main}, each zero of $p$ lies within
$\sigma_1(p)$ of a critical point. For the reverse direction
we give the argument of Khavinson et al.~\cite[Proposition~4.1]{KPPSS11}.

Let $\zeta$ be a critical point. If $p(\zeta)=0$ its distance
to the zero set of $p$ is zero. Otherwise set
$d=\min_{1\le i\le n}|z_i-\zeta|$ and let $b$ be a geometric
median of the zeros in the original coordinates.
Logarithmic differentiation gives
\[
 \sum_{i=1}^n\frac1{z_i-\zeta}=-\frac{p'(\zeta)}{p(\zeta)}=0.
\]
Writing $z_i-b=(z_i-\zeta)+(\zeta-b)$ therefore yields
\[
 nd=\left|\sum_{i=1}^n d\,\frac{z_i-b}{z_i-\zeta}\right|
 \le\sum_{i=1}^n |z_i-b|=n\sigma_1(p),
\]
where the inequality follows from $d\le|z_i-\zeta|$ for each
$i$. Thus every critical point lies within $\sigma_1(p)$ of
a zero. Taking the larger of the two directed distances proves
the Hausdorff bound.

For $p(z)=z^n-1$, the only critical point is $0$ and all
zeros have modulus one. Hence the Hausdorff distance is one.
The sum of the distances to the zeros is convex and invariant
under rotation by $2\pi/n$. Averaging any point over its $n$
rotations gives $0$, so convexity shows that $0$ is a geometric
median. Thus $\sigma_1(p)=1$, proving equality.
\end{proof}


\begin{thebibliography}{KPPSS11}
\raggedright

\bibitem[Bor96a]{Bor96a}
I.~Borcea,
\emph{On the Sendov conjecture for polynomials with at most six distinct roots},
J. Math. Anal. Appl. \textbf{200} (1996), no.~1, 182--206.
\doi{10.1006/jmaa.1996.0198}.

\bibitem[Bor96b]{Bor96b}
I.~Borcea,
\emph{The Sendov conjecture for polynomials with at most seven distinct zeros},
Analysis \textbf{16} (1996), no.~2, 137--160.
\doi{10.1524/anly.1996.16.2.137}.

\bibitem[Bor98]{Bor98}
J.~Borcea,
\emph{Two approaches to Sendov's conjecture},
Arch. Math. (Basel) \textbf{71} (1998), no.~1, 46--54.
\doi{10.1007/s000130050232}.

\bibitem[Bor06]{Bor06}
J.~Borcea,
\emph{Maximal and linearly inextensible polynomials},
Math. Scand. \textbf{99} (2006), no.~1, 53--75.
\doi{10.7146/math.scand.a-14999}.

\bibitem[Bor07]{Bor07}
J.~Borcea,
\emph{Equilibrium points of logarithmic potentials induced by positive charge distributions.~I. Generalized de Bruijn--Springer relations},
Trans. Amer. Math. Soc. \textbf{359} (2007), no.~7, 3209--3237.
\doi{10.1090/S0002-9947-07-04251-1}.

\bibitem[BF26]{BF26}
L.~Bouthat and S.~Fallat,
\emph{A proof of Borcea's quadratic variance conjecture},
preprint (2026), \arx{2610.12499}.

\bibitem[CLL06]{CLL06}
E.~Carlen, E.~H. Lieb, and M.~Loss,
\emph{An inequality of Hadamard type for permanents},
Methods Appl. Anal. \textbf{13} (2006), no.~1, 1--18.
\doi{10.4310/MAA.2006.v13.n1.a1}.

\bibitem[COSW04]{COSW04}
Y.-B. Choe, J.~G. Oxley, A.~D. Sokal, and D.~G. Wagner,
\emph{Homogeneous multivariate polynomials with the half-plane property},
Adv. in Appl. Math. \textbf{32} (2004), nos.~1--2, 88--187.
\doi{10.1016/S0196-8858(03)00078-2}.

\bibitem[Eri26]{Eri26}
L.~Eriksson,
\emph{Sharp phase transitions, universal logarithmic bounds, and exact
structural resolutions of Borcea's $L^1$-variance conjecture},
preprint (2026),
\href{https://airr.science/papers/ARR-2026-6G4VMGFC1Z9SVA3M/}
{AIRR: ARR-2026-6G4VMGFC1Z9SVA3M}.

\bibitem[KPPSS11]{KPPSS11}
D.~Khavinson, R.~Pereira, M.~Putinar, E.~B. Saff, and S.~Shimorin,
\emph{Borcea's variance conjectures on the critical points of polynomials},
Notions of Positivity and the Geometry of Polynomials
(P.~Br\"and\'en, M.~Passare, and M.~Putinar, eds.),
Trends Math., Birkh\"auser, Basel, 2011, pp.~283--309.
\doi{10.1007/978-3-0348-0142-3_16}.

\bibitem[Mal05]{Mal05}
S.~M. Malamud,
\emph{Inverse spectral problem for normal matrices and the
Gauss--Lucas theorem},
Trans. Amer. Math. Soc. \textbf{357} (2005), no.~10, 4043--4064.
\doi{10.1090/S0002-9947-04-03649-9}.

\bibitem[Maz26]{Maz26}
L.~Mazur,
\emph{A computer-assisted proof of Sendov's conjecture},
preprint (2026),
\href{https://www.proofatlas.ai/formalizations/sendov-conjecture/}
{ProofAtlas}, August 5, 2026.

\bibitem[DLMF]{DLMF}
National Institute of Standards and Technology,
\emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/}{https://dlmf.nist.gov/},
\href{https://dlmf.nist.gov/3.5\#v}{\S3.5(v)}
and \href{https://dlmf.nist.gov/18.9}{\S18.9}.

\bibitem[Per03]{Per03}
R.~Pereira,
\emph{Differentiators and the geometry of polynomials},
J. Math. Anal. Appl. \textbf{285} (2003), no.~1, 336--348.
\doi{10.1016/S0022-247X(03)00465-7}.

\bibitem[Sch26]{Sch26}
S.~Schubr,
\emph{Borcea's mean-deviation conjecture for quartic polynomials
and for polynomials with three distinct zeros},
preprint (2026).
\doi{10.5281/zenodo.25109672}.

\bibitem[Tao26]{Tao26}
T.~Tao,
\emph{A digestion of the proof of Sendov's conjecture},
\href{https://terrytao.wordpress.com/2026/08/12/a-digestion-of-the-proof-of-sendovs-conjecture/}
{What's New}, August 12, 2026.

\bibitem[Zha26a]{Zha26a}
T.~Zhang,
\emph{Borcea's $2$-variance conjecture},
preprint (2026), \arx{2610.02035}.

\bibitem[Zha26b]{Zha26b}
T.~Zhang,
\emph{A proof of Schmeisser's conjecture and its refinements},
preprint (2026), \arx{2611.19084}.

\bibitem[Zha26c]{Zha26c}
T.~Zhang,
\emph{When $D$-companion matrix meets Sendov's conjecture},
preprint (2026),
\href{https://hexagonmath.org/2611.01092v1}{Hexagon 2611.01092}.

\bibitem[Zha26d]{Zha26d}
T.~Zhang,
\emph{Proof of the Tang--Zhang conjecture},
preprint (2026),
\href{https://hexagonmath.org/2612.00883v1}{Hexagon 2612.00883}.

\bibitem[Zha26e]{Zha26e}
T.~Zhang,
\emph{Beyond Sendov's conjecture: the quadratic Tang--Zhang inequality},
preprint (2026), \arx{2609.19126}.

\end{thebibliography}
\end{document}